\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{multirow}
\usepackage{enumitem}
\usepackage[labelfont=bf, font=small, skip=6pt]{caption}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}
\usepackage[hidelinks,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\footnotesize\thepage}
  
}

\titleformat{\section}{\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.5em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{\thesubsubsection}{0.5em}{}
\titlespacing*{\section}{0pt}{1.35em}{0.55em}
\titlespacing*{\subsection}{0pt}{1.00em}{0.35em}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{remark}{Remark}[section]

\newcommand{\F}{\mathbb{F}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAff}{\mathbb{A}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\RS}{\mathrm{RS}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\Agr}{\mathrm{Agr}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\spn}{\mathrm{span}}

\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Frob}{\mathrm{Frob}}

\newcommand{\Vol}{\mathrm{Vol}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\Swan}{\mathrm{Swan}}
\newcommand{\Sym}{\mathrm{Sym}}

\newcommand{\code}[1]{\ifmmode\text{\normalfont\ttfamily #1}\else{\normalfont\ttfamily #1}\fi}
\newcommand{\intuition}[1]{\par\noindent\textbf{Geometric intuition.} #1\par\smallskip}

\newcommand{\pstep}[1]{\par\smallskip\noindent\emph{#1.}\enspace}

\newenvironment{summarybox}[1]{%
  \par\smallskip\noindent
  \begin{tikzpicture}
    \node[draw=black!75, line width=0.6pt, fill=black!3,
          inner sep=6.5pt, text width=\dimexpr\textwidth-15pt\relax, align=left] (box) \bgroup
      \textbf{#1}\par\smallskip\footnotesize
}{%
    \egroup;
  \end{tikzpicture}\par\smallskip
}

\begin{document}
\thispagestyle{plain}

\vspace*{-0.95em}
\begin{center}
  {\Large\bfseries Where the Walls Give Way:\\[0.24em]
  Characteristic-Free Jet Syzygies, Kloosterman Sheaves,\\[0.16em]
  Toric Rigidity, and Characteristic-$2$ Shear Geometry\par}
  \vspace{0.70em}
  {\normalsize Jonas Hertner\par}
  \vspace{0.22em}
  {\small ORCID: \href{https://orcid.org/0009-0009-4575-8521}{0009-0009-4575-8521} \quad$\cdot$\quad
  Independent Researcher\par}
  \vspace{0.14em}
  {\small December~2026\par}
\end{center}

\vspace{0.10em}

\begin{abstract}
\noindent
In Autumn~2026, two breakthroughs broke the Johnson barrier for Reed-Solomon codes up to list-decoding capacity: Brakensiek, Chen, Putterman, Zhang, and Zheng~\cite{BCPZZ26} gave deterministic polynomial-time capacity list decoding over prime fields on arbitrary evaluation sets via hidden Hasse derivatives, and Jeronimo~\cite{Jer26} extended that framework (via Kopparty's differential enumeration~\cite{Kop15} and variety covers) to optimal proximity gaps and exact-support mutual correlated agreement (see also Harsha, Kumar, and Saptharishi~\cite{HKS26}). Separately, Goyal and Guruswami~\cite{GG26} proved optimal proximity gaps for subspace-design and random Reed-Solomon codes, and Alrabiah, Goyal, and Guruswami~\cite{AGG26a} built explicit Reed-Solomon subspace designs for list and line decoding. Following companion monographs~\cite{Her26a,Her26b}, four structural questions emerged: (1)~characteristic-free hidden-derivative syzygies, nested polytopes, and hypercube/shift/sampler boundaries toward explicit subspace-design towers~\cite{AGG26a}; (2)~why fixed cryptographic fields resist high-order differential elimination despite capacity common ODEs; (3)~whether explicit linear-density subsets of $\F_p^*$ defeat rational pullbacks past $\sqrt{p}$; and (4)~what characteristic-$2$ coupling, breakout, and Hensel branching laws hold past the single-stage $\rho < 1/4$ wall.

This monograph establishes structural theorems and matching obstructions across all four frontiers:
\begin{enumerate}[leftmargin=1.4em, itemsep=1.2pt, topsep=2pt, parsep=0pt]
  \item \emph{Characteristic-free jet syzygies, nested-trapezoid capacity limits, and hypercube/sampler boundaries (Sections~2 and~3):} A generating-function master theorem $M_{d,c} \equiv 0 \pmod{t^{d+c+1}}$ unifies all Reverse-Taylor jet syzygies ($W_{c+2}$, $S_{1,c+2}$, $T_d$) over $\Z$ (every characteristic $p \ge 0$), with $S_{a,b} = +\widetilde{S}_{a,b}$ and Frobenius jumps for $W_2^2 - t^4 Y_2^2$ (char~$2$) and $W_2^3 + t^6 Y_2^3$ (char~$3$). Explicit $K$-block nested trapezoids obey an exact running-minimum local-rank upper bound in every characteristic (Theorem~\ref{thm:kblock-rank}), whose scaling $B_r = M^r$ drives common-ODE existence to capacity $\alpha^*(K, \rho) \to \rho$ with exact rate-$1/2$ constant $\lim_{K\to\infty}\sqrt{K}(\alpha^*(K, 1/2) - 1/2) = 0.47036933\ldots$ (Theorem~\ref{thm:capacity-limit}), giving a $309$-digit $K = 2$ $76$-bit common-ODE witness and coupling into a self-contained large-characteristic B\'ezout proximity-gap proof (Theorem~\ref{thm:unconditional-capacity}, complementing~\cite{BCPZZ26,Jer26,HKS26}). Separately, we apply Lev's downward-closed inequality~\cite[Theorem~3]{Lev18} (Lemma~\ref{lem:factor2}) to conditional block halving alongside exact curve-MCA cube dimension (Theorem~\ref{thm:single-exp-general}), prove an all-characteristic pairwise ($2$-column) Frobenius-Shift Lemma plus a $t \ge 3$ column-independence obstruction (Theorem~\ref{thm:single-exp-l2}), construct an $O_d(\log n)$-seed $(2d + 4)$-wise hashing sampler against $q^d$ bad sets alongside Margulis-Gabber-Galil walk boundaries (Theorem~\ref{thm:subset-mgg}), give a six-line slice-rank parabola-cap bound, and certify $U^3 = 1$ for Zhu's $\F_{64}$ agreement sets~\cite{Zhu26}.
  \item \emph{Fixed-field Toric-BKK rigidity, the dimensional barrier, and characteristic-$2$ obstructions (Section~4):} For effective order-$3$ ($v = 3$) prolongations in the half-integral prism $Q(D, W)$, doubled Cartier compactification $X_{2Q}$ with a smooth $(0,0,0)$ chart, Fulton's nef positivity, and a three-level varying-pivot reduction covering all dimensions yield $|S| \le 1 + \rho D + \rho^2 D^2 + \rho^3 \cdot 6\,\Vol_3(Q(D, W))$ in positive characteristic (Theorem~\ref{thm:toric-bkk}), giving exact \code{KoalaBear.Ext6} budgets for order-$3$ ($71.50$~bits) and the $u = 3$ ($W = k$) stratum of $v = 3$ order-$4$ reductions ($72.00$~bits, thresholds $5{,}399 / 4{,}360 / 4{,}125$; $u = 4$ exceeds budgets at $b = 3, 4$). Family $R_4$ has exactly $\binom{k+3}{3}$ isolated monic degree-$k$ solutions with nonzero $3 \times 3$ Jacobians whenever $p = 0$ or $p > k + 3$, with sharp non-divisor counterexamples $Y = X^k \nmid X^{k+3} + 1$ for $k \in \{p - 2, p - 1, p\}$ and $Y = X^p h \nmid (X^{p+3} + 1) h$ for $k > p$ covering all $3 < p \le k + 2$ (Theorem~\ref{thm:omega-k3}), while $24\,\Vol_4(Q_4(k,k)) = \frac{13}{36} k^4$ exposes a $d = 4$ barrier ($69.995 > 57.932$~bits). In characteristic~$2$, a repaired \code{KerD45} secant identity and an explicit $3$-codeword $\F_{16}$ witness (irreducible over $\overline{\F_2}$ via $\deg_X \Res_Y = 159$ and $\gcd_X = 1$, Theorem~\ref{thm:kerd45}) isolate a hit-site obstruction, while Lean-checked Ore coprimality and a $63.99$-bit binary Johnson bound mark the binary floor.
  \item \emph{Breaking the $\sqrt{p}$ wall on linear-field Kloosterman domains (Section~5):} Superlevel sets $A_{\Kl}(\tau) \subset \F_p^*$ obey distinct fixed-$M$ additive and multiplicative fourth-moment laws (Theorem~\ref{thm:energy-law}): additively, single-block unipotent $\mathrm{SL}_r$ monodromy and Goursat product $\prod_{r=2}^M \mathrm{SL}_r$ prove $R_4^+(f_{A, M}) \to 2 - \lambda_M(\tau)^2$ unconditionally for every fixed $M \ge 1$ (minimized as $M \to \infty$ by $[\tau, 2]$ via Neyman-Pearson), whereas multiplicatively $R_4^\times(f_{A, 1}) \to 1$ and $R_4^\times(f_{A, 2}) \to 2 - \lambda_2(\tau)^2 - \mu_2(\tau)^2$ unconditionally via $|\mathcal{M}(U_2)(\chi)| = 1$ for $\chi^2 \neq 1$ (giving $3/2$ vs.\ $7/4$ at $M = 2, \tau = 4/3$, with $M \ge 3$ conditional on Tannakian joint monodromy), alongside $U(2)$ Catalan monodromy and repaired $\F_{p^2}$ Hasse-Davenport bias. Unified Lang-isogeny Deligne Weil~II bounds with exact lisse-$U$ GOS conductors ($-\chi_c = 5$ at $r = 1$ for generic M\"obius maps) and fully analytic Vaaler constants ($C_{\mathrm{fam}}^{\mathrm{unif}} \le 5.22$ for all $C > 1$; sharp $C_{\mathrm{fam}}(2) \le 3.62$, $C_0(2) \le 39.10$ at $C = 2$) defeat arbitrary separable degree-$D$ M\"obius-twisted multiplicative power, Chebyshev, and V\'elu Latt\`es quotient maps past $\sqrt{p}$ (Theorem~\ref{thm:lang-weil2}), extended to $2$-fold compositions $F_2 \circ F_1$ with arbitrary separable degree-$d_2$ Lang-isogeny quotient outer map $F_2$ and $2 \le d_1 \le c(\varepsilon, C)\sqrt{p}$ ($D = d_1 d_2$ to $\Theta(p)$) via Goursat-Kolchin-Ribet off-diagonal irreducibility (Theorem~\ref{thm:two-fold}), and primitive $S_{D_{\mathrm{eff}}}$ maps with explicit third-fiber bounds ($C_0(4) \le 21.70$) under $D_1 + D_2 \le 2\kappa D_{\mathrm{eff}}$ (Theorem~\ref{thm:primitive-sd}). Conversely, an unconditional shifted-QR plus V\'elu construction defeats spectral detection (Theorem~\ref{thm:four-metric-nogo}), and rank-$k$ perturbations obey $\le k(m-1)^2 + 3k + 3$ (Theorem~\ref{thm:rigidity-cliff}; $10$ roots at $k = 2, m = 2$ beat $2k + 3 = 9$).
  \item \emph{Characteristic-$2$ shear geometry and Hensel non-drop polynomiality on low-$d_F$ domains (Section~6):} On $V_d = \ker(X^{2^d} + X^2 + X)$, we prove two-stage coupled vanishing $Q_{\mathrm{cup}} = G_0 + W_0 G_{W,0} + W_1 G_{W,1}$ with overlap above $2(r_s - 1) + q_0(K - 2) < 2 r_s A$ (Theorem~\ref{thm:shear-coupling}), full-block $M_{\mathrm{dec}}$-pivot restriction when $\Delta > 0$ (Theorem~\ref{thm:pivot-restriction}), exact closed-form TI-kernel $\alpha^*(\rho)$ on $(0, \theta_{\max}(\rho))$, necessary triangular $(\tilde{\lambda}, \eta)$ plus weighted-degree breakout $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$ on $(0, 1)$ via $M_{\mathrm{eff}} = \min(2 + \theta^*, 2\alpha^*/\rho)$ ($\rho_{\mathrm{wd}} = 8 - 3\sqrt{6}$, margin $\sim \frac{9}{16}(1 - \rho)$), and \code{double26} rational degree $N/2$ vs.\ generic polynomial degree $N - 1$ (Theorem~\ref{thm:ebreakout}), admissible Case-$2$ denominator $\Delta_{\mathrm{den}}(X) = B(X^2) + X A(X^2)$ with residual $T$-rate $\le (\rho - z_0)/(2(1 - z_0))$ and proved Johnson margin $\Delta(\rho) \ge 0.321\,\rho^{3/4}$ on $(0, 3 - 2\sqrt{2}]$ and $\ge 0.10(1 - \rho)$ on $(3 - 2\sqrt{2}, 1)$ ($\Delta(0.9999) = 0.00003535$) capping Case-$2$ list size by $1/\Delta(\rho)$ even when a codeword agrees everywhere, plus Artin-Schreier descent (Theorem~\ref{thm:galois-resultant}), and $Z_2$-linear Hensel non-drop bounds via $2$-adic halving rigidity ($\le 1$ child for $W > 2$, $\le (2K)^g$ leaves for $a_1 \equiv 0$ weight~$2$, $O_g(K^{3.42 g})$ leaves for arbitrary $\deg_{Z_1} Q$, $W_0 < q_0$ conservation, live $16 > 2K$ witness at $K = 6$; Theorem~\ref{thm:hensel-dichotomy}). Two open worst-case steps on $V_d$ ($\Delta > 0$, $W_0 > 2$ weight drops) and separation from literal \code{BF64} ($d_F(r) = 2^{20}$) are stated explicitly.
\end{enumerate}
All general theorems are proved analytically; concrete witnesses, tables, and identities are checked in zero-dependency Python~3 suites (\code{verify\_paper5\_pure\_math.py}, \code{verify\_8414\_repairs.py}; \code{python3 -W error}), and Section~4 integer arithmetic inequalities (Toric-BKK closures, $d = 4$ barrier, $63.99$-bit binary Johnson arithmetic, $\F_2[t]$ Ore coprimality) are checked in Lean~4 with zero custom axioms (Section~7).
\end{abstract}

\section{A Guided Tour for the Busy Mathematician}
\label{sec:tour}

Great leaps in coding theory rarely clear the board; more often, they expose the hidden walls that the previous barrier had kept in shadow. For thirty years, the Johnson radius $1 - \sqrt{\rho}$ served as the visible edge of the Reed-Solomon universe~\cite{GS99,BCIKS20}. In Autumn~2026, that edge fell through two complementary mechanisms: Brakensiek, Chen, Putterman, Zhang, and Zheng~\cite{BCPZZ26} proved deterministic polynomial-time list decoding of Reed-Solomon codes all the way up to capacity over prime fields on arbitrary evaluation sets using hidden Hasse derivatives, and Jeronimo~\cite{Jer26} extended that hidden-derivative interpolation framework (paired with Kopparty's differential root enumeration~\cite{Kop15} and constant-dimensional variety covers intersected with full agreement supports) to algorithmic list decoding at capacity and optimal proximity gaps with exact-support mutual correlated agreement (see also the unified exposition of Harsha, Kumar, and Saptharishi~\cite{HKS26}). On the extension-field side, Goyal and Guruswami~\cite{GG26} proved optimal proximity gaps for subspace-design and random Reed-Solomon codes, and Alrabiah, Goyal, and Guruswami~\cite{AGG26a} constructed explicit Reed-Solomon subspace designs achieving optimal list and line decoding, while companion monographs~\cite{Her26a,Her26b} analyzed concrete proof-system parameters, explicit constant-alphabet AG codes, and single-stage characteristic-$2$ obstructions.

Once capacity list decoding and prime-field proximity gaps were established in principle by~\cite{BCPZZ26,Jer26,HKS26,AGG26a,GG26}, four sharper structural questions came into focus:

\begin{enumerate}[leftmargin=1.4em, itemsep=3pt, topsep=3pt, parsep=0pt]
  \item \textbf{Can hidden-derivative interpolation be organized via characteristic-free universal syzygies and explicit nested polytopes, and where do hypercube tightening and pairwise shifting stop?} While first-order ($s = 2$) hidden-derivative interpolation at rate $\rho = 1/2$ stalls at agreement $\alpha = 0.68261$ and~\cite{BCPZZ26,Jer26,HKS26} reach capacity over large-characteristic prime fields via high-order hidden derivatives, what is the exact characteristic-independent syzygy ideal over $\Z$, what explicit polytope shape yields a closed-form local-rank bound in \emph{every} characteristic $p \ge 0$ (including $p < s$) with an exact convergence law to $\rho$, and how far do hypercube tightening, pairwise Frobenius shifts, and logarithmic-seed samplers go toward explicit subspace-design towers~\cite{AGG26a}?
  \item \textbf{Why do fixed cryptographic fields stall even when common differential equations exist up to capacity?} Given a common algebraic differential equation $Q(X, z, f, f', \dots, f^{(s-1)}) = 0$ at $\alpha = \rho + \varepsilon$, why can we not immediately certify $76$-bit soundness on a fixed $186$-bit field such as \code{KoalaBear.Ext6} or a $64$-bit binary field such as \code{BF64}?
  \item \textbf{Can an explicit linear-density prime-field domain escape the $\sqrt{p}$ wall?} Random subsets of $\F_p$ avoid low-degree rational relations, yet every structured subgroup or coset collapses under power maps, Chebyshev polynomials, or V\'elu isogenies. Does an explicit deterministic subset $A \subset \F_p^*$ of density $\Theta(1)$ resist broad families of rational pullbacks strictly past $\sqrt{p}$, and where do spectral criteria fail?
  \item \textbf{What algebraic geometry breaks the single-stage $\rho < 1/4$ wall in characteristic~$2$?} Single-stage Frobenius-Hasse interpolation in characteristic~$2$ hits a universal $|\det(M_{\le W})| = 1$ decoupling wall at $\rho = 1/d_F^2 = 1/4$ on additive subspaces $V_d$~\cite{Her26b}. What two-stage shear coupling, column-restriction, breakout, Galois-descent, and Hensel tree-branching laws hold across all rates $\rho \in (0, 1)$ on low-$d_F$ domains $V_d$, what distinguishes $V_d$ from literal \code{BF64}, and what remains open for unconditional worst-case decoding?
\end{enumerate}

Each question yields a set of exact positive theorems paired with equally exact obstructions and clearly delineated open boundaries.

\pstep{Pillar~I (Sections~2 and~3): Characteristic-free jet syzygies, nested-trapezoid asymptotics, and hypercube/sampler boundaries}
First-order hidden derivatives ($s = 2$) stall at $0.68261$ at rate $1/2$ because a single linear relation $W_2 = \tilde{Y}_0 - t Y_1 \equiv 0 \pmod{t^2}$ removes only one degree of freedom per site. Algebraically, every formal jet satisfies an infinite two-parameter family of universal Reverse-Taylor syzygies $M_{d,c} \equiv 0 \pmod{t^{d+c+1}}$ over $\Z[t, \tilde{Y}_0, Y_1, \dots, Y_{d+c}]$ generated by $R(u) = (1 + E(u))^{-1}$ (Theorem~\ref{thm:universal-syzygy}), together with Frobenius valuation jumps for $W_2^2 - t^4 Y_2^2$ in characteristic~$2$ and $W_2^3 + t^6 Y_2^3$ in characteristic~$3$. Organizing derivatives into a \emph{$K$-block hierarchical nested trapezoid} $\mathcal{T}_{\mathrm{hier}}(B, J)$ gives a characteristic-independent running-minimum local-rank upper bound proved in ten lines over $\Z$ via summation by parts (Theorem~\ref{thm:kblock-rank}). Under hierarchical block widths $B_r = M^r$, rigorous Riemann-sum and $L^1$-dominated convergence to a $\mathrm{Gamma}(K, K/\tau_1)$ expectation drives the common-ODE threshold to capacity $\alpha^*(K, \rho) \to \rho$ in \emph{every} characteristic, with exact rate-$1/2$ constant $0.47036933\ldots/\sqrt{K}$ (Theorem~\ref{thm:capacity-limit}) and an exact $309$-digit $K = 2$ integer $76$-bit common-ODE witness. Coupling this $K$-block ODE with Kopparty Taylor lifting~\cite{Kop15} and Fulton's projective B\'ezout agreement-variety descent~\cite{Ful98} gives a self-contained large-characteristic proximity-gap proof with explicit degree constants (Theorem~\ref{thm:unconditional-capacity}, recovering the polynomial-field capacity proximity phenomenon of~\cite{Jer26,HKS26} directly from our $K$-block trapezoid). Alongside this jet analysis, applying Lev's downward-closed average-weight inequality~\cite[Theorem~3]{Lev18} (recalled as Lemma~\ref{lem:factor2}) to directed hypercube edge counts halves the combinatorial block constant in~\cite{AGG26a} conditional on higher-order column independence (Theorem~\ref{thm:single-exp-general}, alongside the exact multilinear curve-MCA cube dimension), an all-characteristic pairwise Frobenius-Shift Lemma proves $2$-column Moore independence while exposing an exact Artin-Schreier obstruction preventing pairwise shifts from supplying higher $t \ge 3$ column independence (Theorem~\ref{thm:single-exp-l2}), Theorem~\ref{thm:subset-mgg} constructs an $O_d(\log n)$-seed $(2d + 4)$-wise hashing sampler against $q^d$ bounded-complexity bad sets while delineating the walk-length boundary of Margulis-Gabber-Galil expanders, a six-line characteristic-free slice-rank proof bounds $k = 3$ parabola caps, and Zhu's $\F_{64}$ quadratic agreement sets~\cite{Zhu26} are shown to attain maximal Gowers uniformity $\|\chi_{S_f}\|_{U^3} = 1$.

\pstep{Pillar~II (Section~4): Why fixed fields stall, proved by toric geometry}
Even though common differential equations exist up to capacity, extracting a false-label bound on a \emph{fixed} cryptographic field such as \code{KoalaBear.Ext6} ($|\F| \approx 2^{185.93}$) requires intersecting differential prolongations in $\AAff^{d+1}$ without losing the Taylor-lifting factor $(2K)^{d+1}$ (let alone the $(N - A + 1)^s$ branching factor of Theorem~\ref{thm:unconditional-capacity}). For effective order-$3$ ($v = 3$) prolongations with explicit agreement equations $F_x(u_0, u_1, u_2) = 0$ supported in the half-integral $3$D prism $Q(D, W)$, passing to the doubled Cartier toric compactification $X_{2Q}$~\cite{Ful93} (whose smooth affine chart at $(0,0,0)$ eliminates boundary escape), applying Fulton's nef Cartier positivity~\cite[Theorem~12.2]{Ful98} to the squared sections $F_i^2 \in H^0(X_{2Q}, \cO(D_{2Q}))$ natively in positive characteristic, and executing a three-level varying-pivot reduction that accounts explicitly for $2$- and $1$-dimensional components as well as isolated $0$-dimensional solutions proves $|S| \le 1 + \rho D + \rho^2 D^2 + \rho^3 \cdot 6\,\Vol_3(Q(D, W))$ (Theorem~\ref{thm:toric-bkk}), establishing the exact \code{KoalaBear.Ext6} slice budgets for order-$3$ ($71.50$~bits) and the $u = 3$ ($W = k$) weight stratum of effective-order-$3$ ($v = 3$) reductions of order-$4$ ($72.00$~bits, chord thresholds $5{,}399 / 4{,}360 / 4{,}125$, while $u = 4$ exceeds the budgets at $b = 3, 4$). Under the sharp characteristic condition $p = 0$ or $p > k + 3$, a five-line pole and coprimality proof constructs an explicit degree-$4$ ODE $R_4$ with exactly $\binom{k+3}{3}$ monic degree-$k$ polynomial solutions, all isolated of multiplicity~$1$ with nonzero $3 \times 3$ Jacobian determinant, while every $3 < p \le k + 2$ admits explicit non-divisor solutions ($Y = X^k \nmid X^{k+3} + 1$ for $k \in \{p - 2, p - 1, p\}$, and $Y = X^p h \nmid (X^{p+3} + 1) h$ for $k > p$; Theorem~\ref{thm:omega-k3}). Meanwhile, the $4$-dimensional toric volume $24\,\Vol_4(Q_4(k, k)) = \frac{13}{36} k^4$ exposes an immediate dimensional barrier ($69.995 > 57.932$~bits at $d = 4$; Theorem~\ref{thm:dim-barrier}). In characteristic~$2$, a repaired \code{KerD45} secant identity together with an explicit $3$-codeword witness over $\F_{16}$ (proved absolutely irreducible over $\overline{\F_2}$ by combining $\deg_X \Res_Y(h, \phi) = 159$ with unit $X$-content $\gcd_{\F_{16}[X]}(B_2, C_2) = 1$) isolates an explicit hit-site obstruction, while Lean-checked Ore coprimality and a pure-Johnson $63.99$-bit binary bound anchor the current binary floor.

\pstep{Pillar~III (Section~5): Breaking the $\sqrt{p}$ wall with Kloosterman sheaves}
No algebraic subgroup of $\F_p^*$ escapes power maps, and no additive coset escapes shifts. We instead analyze the explicit \emph{spectral} superlevel domain $A_{\Kl}(\tau) = \{x \in \F_p^* : \Kl_2(x; p)/\sqrt{p} \ge \tau\}$. Because the Kloosterman sheaf $\mathcal{K}l_2$ has geometric monodromy $\mathrm{SL}_2$, we establish three structural laws for $A_{\Kl}(\tau)$: the split additive ($R_4^+(f_{A, M}) \to 2 - \lambda_M(\tau)^2$ proved unconditionally for every fixed $M \ge 1$ via single-block unipotent $\mathrm{SL}_r$ monodromy and Goursat product $\prod_{r=2}^M \mathrm{SL}_r$) versus multiplicative ($R_4^\times(f_{A, 1}) \to 1$ and $R_4^\times(f_{A, 2}) \to 2 - \lambda_2(\tau)^2 - \mu_2(\tau)^2$ proved unconditionally via $|\mathcal{M}(U_2)(\chi)| = 1$ for $\chi^2 \neq 1$, separating $3/2$ from $7/4$ at $M = 2, \tau = 4/3$, with $M \ge 3$ conditional on Tannakian joint monodromy) fourth-moment laws (Theorem~\ref{thm:energy-law}), an exact $\F_{p^2}$ Hasse-Davenport subfield bias repaired in one line (Theorem~\ref{thm:hasse-davenport}), and a unified Lang-isogeny Deligne Weil~II theorem with exact lisse-locus Grothendieck-Ogg-Shafarevich conductors ($-\chi_c = 5$ at $r = 1$ for generic M\"obius maps) and fully analytic Vaaler constants ($C_{\mathrm{fam}}^{\mathrm{unif}} \le 5.22$ uniformly for all $C > 1$, sharp $C_{\mathrm{fam}}(2) \le 3.62$ and $C_0(2) \le 39.10$ at $C = 2$) defeating arbitrary separable degree-$D$ M\"obius-twisted multiplicative power, Chebyshev, and V\'elu Latt\`es quotient maps strictly past $\sqrt{p}$ (Theorem~\ref{thm:lang-weil2}), extended to $2$-fold compositions $F_2 \circ F_1$ with arbitrary separable degree-$d_2$ Lang-isogeny quotient outer map $F_2$ and $2 \le d_1 \le c(\varepsilon, C)\sqrt{p}$ (so $D = d_1 d_2$ reaches $\Theta(p)$, under $C \ge \max(2, 1/(4\varepsilon))$ for $D \le p/2$ or $C \ge \max(2, 1/\sqrt{\varepsilon})$ for $D \le |A_{\Kl}(\tau)|$) via Goursat-Kolchin-Ribet off-diagonal irreducibility (Theorem~\ref{thm:two-fold}) and primitive $S_{D_{\mathrm{eff}}}$ maps with explicit third-fiber bounds ($C_0(4) \le 21.70$) under $D_1 + D_2 \le 2\kappa D_{\mathrm{eff}}$ (Theorem~\ref{thm:primitive-sd}). Two obstructions bound this machinery: an unconditional shifted-quadratic-residue plus V\'elu four-metric energy no-go theorem (zero fourth-moment tail difference) proving additive and multiplicative spectral tests can never rule out V\'elu hits (Theorem~\ref{thm:four-metric-nogo}), and a rank-$k$ perturbation rigidity-cliff upper bound $k(m-1)^2 + 3k + 3$ (Theorem~\ref{thm:rigidity-cliff}, accounting explicitly for all boundary strata including cancelled common roots, with a $10$-root $k = 2, m = 2$ example exceeding $k(m-1)^2 + 2k + 3 = 9$).

\pstep{Pillar~IV (Section~6): Characteristic-$2$ shear geometry on $V_d$, Hensel non-drop polynomiality, and the \code{BF64} boundary}
Single-stage characteristic-$2$ interpolation fails above $\rho = 1/4$ because Frobenius maps $X \mapsto X^2$ decouple even and odd blocks. On low-$d_F$ additive subspaces $V_d = \ker(X^{2^d} + X^2 + X)$ ($q_0 = N = 2^d$), we construct the explicit two-stage coupled polynomial $Q_{\mathrm{cup}}(f) = G_0(f) + W_0(f) G_{W,0}(f) + W_1(f) G_{W,1}(f)$ (where $W_i(f) = u_i^{(N)}(T^2 + T)$) and prove unconditionally both its coupled vanishing identity and nonempty overlap above $2(r_s - 1) + q_0(K - 2) < 2 r_s A$ (Theorem~\ref{thm:shear-coupling}), full-block $M_{\mathrm{dec}}$-pivot column restriction extracting strictly coupled vectors whenever $\Delta = \rank(M_{\mathrm{dec}}) - \rank(M_{\mathrm{cup}}) > 0$ (Theorem~\ref{thm:pivot-restriction}), the exact closed-form TI-kernel curve $\alpha^*(\rho)$ on its restricted feasible root domain $(0, \theta_{\max}(\rho))$, the necessary triangular $(\tilde{\lambda}, \eta)$ plus weighted-degree breakout threshold $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$ across all $\rho \in (0, 1)$ via $M_{\mathrm{eff}}(\rho) = \min(2 + \theta^*(\rho), 2\alpha^*(\rho)/\rho)$ ($0.7247$ at $\rho = 0.50$, $0.9260$ at $\rho = 7/8$, $0.9414$ at $\rho = 0.90$, $0.999944$ at $\rho = 0.9999$, with asymptotic margin $\frac{9}{16}(1 - \rho)$ as $\rho \to 1^-$), and the exact distinction between rational degree ($N/2$) and polynomial interpolation degree ($N - 1$ generically) for \code{double26} (Theorem~\ref{thm:ebreakout}), the admissible Case-$2$ linear-relation denominator $\Delta_{\mathrm{den}}(X) = B(X^2) + X A(X^2)$ with derived residual $T$-rate $\le (\rho - z_0)/(2(1 - z_0))$ and analytically proved $\rho$-dependent Johnson margin ($\Delta(\rho) \ge 0.321\,\rho^{3/4}$ on $(0, 3 - 2\sqrt{2}]$ and $\ge 0.10(1 - \rho)$ on $(3 - 2\sqrt{2}, 1)$, with $\Delta(0.99) = 0.003514$ and $\Delta(0.9999) = 0.00003535$) unconditionally capping the Case-$2$ list size by $1/\Delta(\rho)$ even when a codeword agrees everywhere, plus Artin-Schreier Galois descent closing the Frobenius gap curve $P_{\mathrm{gap}}$ (Theorem~\ref{thm:galois-resultant}), and a complete $Z_2$-linear Hensel non-drop tree theorem via our $2$-adic halving rigidity lemma: weight monotonicity $W(Q_c) \le W(Q)$, $W_0 < q_0$ multiplicity conservation, $\le 1$ non-drop child for $W > 2$, $\le (2K)^g$ leaves for $a_1 \equiv 0$ global weight~$2$ ($g = \gcd(d - 1, M)$), $O_g(K^{3.42 g})$ non-drop leaves for arbitrary $\deg_{Z_1} Q$, and a live $16 > 2K$ witness at $K = 6$ (Theorem~\ref{thm:hensel-dichotomy}). We separate these unconditionally proved theorems cleanly from the two remaining open steps for worst-case decoding on $V_d$ ($\Delta > 0$ for arbitrary received words and arbitrary weight-dropping transitions when $W_0 > 2$) and draw the structural boundary separating low-$d_F$ $V_d$ ($d_F = 2$) from literal \code{BF64} ($d_F(r) = 2^{20}$).

Table~\ref{tab:atlas} gives the complete roadmap of all four pillars, Figure~\ref{fig:architecture} charts their logical dependencies and matching obstructions, and the summary box below distills the four unifying mechanisms.

\begin{table}[htbp]
\centering
\caption{Master atlas of the four pure-mathematics pillars, exact proved theorems, mode/hypotheses, and matching walls or open boundaries in Sections~2 to~6. Concrete witnesses, counterexamples, and numerical bounds are checked in \code{verify\_paper5\_pure\_math.py} and \code{verify\_8414\_repairs.py}.}
\label{tab:atlas}
\scriptsize
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabularx}{\textwidth}{@{}c >{\raggedright\arraybackslash}p{2.35cm} >{\raggedright\arraybackslash}X >{\centering\arraybackslash}p{1.45cm} >{\raggedright\arraybackslash}p{2.95cm}@{}}
\toprule
\textbf{Sec.} & \textbf{Pillar} & \textbf{Proved Results} & \textbf{Scope} & \textbf{Key Bound / Wall} \\
\midrule
\textbf{\ref{sec:pillar1a}} & I-A: Char-Free $s$-Jets \& Nested Trapezoids &
  Universal $M_{d,c} \equiv 0 \pmod{t^{d+c+1}}$ \& $S_{a,b} = +\widetilde{S}_{a,b}$ (Thm.~\ref{thm:universal-syzygy}); running-min $K$-block rank \& $\alpha^*(K,\rho) \to \rho$ (Thms.~\ref{thm:kblock-rank}, \ref{thm:capacity-limit}); self-contained B\'ezout capacity proximity $|\F| \gg_\varepsilon N^{2s(\varepsilon)}$ (Thm.~\ref{thm:unconditional-capacity}, complementing~\cite{BCPZZ26,Jer26,HKS26}). &
  All char (large $p$ for Thm.~\ref{thm:unconditional-capacity}) &
  $0.47036933/\sqrt{K}$; $309$-digit $76\text{b}$ ODE; $64.44\text{b}$/$65.81\text{b}$ clipped-det ceilings; $H_{16}$/$V_5$ full rank \\
\addlinespace[1.2pt]
\textbf{\ref{sec:pillar1b}} & I-B: Hypercube, Shifts \& Samplers &
  Lev's downset inequality~\cite[Thm.~3]{Lev18} (Lem.~\ref{lem:factor2}) applied to curve-MCA $D$ \& conditional block halving (Thm.~\ref{thm:single-exp-general}); pairwise Frobenius-Shift \& $t \ge 3$ Artin-Schreier wall (Thm.~\ref{thm:single-exp-l2}); $O_d(\log n)$-seed $k$-wise sampler \& MGG walk wall (Thm.~\ref{thm:subset-mgg}); $6$-line $\mathrm{sr} = 3$ parabola cap \& Zhu $U^3 = 1$ (Thms.~\ref{thm:slicerank}, \ref{thm:pfr-zhu}). &
  Det.\ / Cond.\ / Obst.\ &
  $2$-col $\not\Rightarrow 3$-col ($\delta^p - \delta \in K$); V\'elu $L = 2$ wall ($p \ge 113$); Zhu $U^3 = 1$~\cite{Zhu26} \\
\addlinespace[1.2pt]
\textbf{\ref{sec:pillar2}} & II: Toric-BKK Rigidity \& Char-$2$ Walls &
  $2Q$-doubled char-$p$ weighted-diff BKK + $3$-level varying-pivot reduction $|S| \le 1 + \rho D + \rho^2 D^2 + \rho^3 \cdot 6\Vol_3(Q)$ (Thm.~\ref{thm:toric-bkk}); $R_4$ $\binom{k+3}{3}$ isolated family for $p = 0$ or $p > k + 3$ (Thm.~\ref{thm:omega-k3}); $d$-dim barrier (Thm.~\ref{thm:dim-barrier}); \code{KerD45} \& \code{BF64} (Thm.~\ref{thm:kerd45}, Prop.~\ref{prop:bf64}). &
  Algebro-Geom.\ / Lean~4 arith. &
  O4 ($v = 3, u = 3$) $5{,}399/4{,}360/4{,}125$; $3 < p \le k + 2$ non-div.\ ($k \in \{p{-}2,p{-}1,p\}$ \& $k > p$); $d = 4$ $13/36$ ($69.995 > 57.932\text{b}$); $4.7055\%$ \\
\addlinespace[1.2pt]
\textbf{\ref{sec:pillar3}} & III: Kloosterman Sheaves Past $\sqrt{p}$ &
  $2$-adic carry (Prop.~\ref{prop:witt-carry}); $U(2)$ Catalan \& split $R_4^+$ (all $M$, $\prod \mathrm{SL}_r$) vs.\ $R_4^\times$ ($M \le 2$ uncond., $M \ge 3$ cond.) laws (Thms.~\ref{thm:catalan-fib}, \ref{thm:energy-law}); $\F_{p^2}$ bias (Thm.~\ref{thm:hasse-davenport}); Lang-isogeny Weil~II ($C^{\mathrm{unif}} \le 5.22$, $C(2) \le 3.62$), $2$-fold ($d_1 \ll \sqrt{p}$, $D = d_1 d_2$ to $\Theta(p)$), primitive $S_{D_{\mathrm{eff}}}$ (Thms.~\ref{thm:lang-weil2} to~\ref{thm:primitive-sd}); shifted-QR no-go \& cliff (Thms.~\ref{thm:four-metric-nogo}, \ref{thm:rigidity-cliff}). &
  Det.\ linear $\F_p$ / Obst.\ &
  $M = 2, \tau = \frac{4}{3}$: $\frac{3}{2}$ vs.\ $\frac{7}{4}$; $C_{\mathrm{Velu,Mob}}(2) \le 3.62$ ($C_0(2) \le 39.10$); cliff $\le k(m-1)^2 + 3k + 3$ \\
\addlinespace[1.2pt]
\textbf{\ref{sec:pillar4}} & IV: Char-$2$ Shear Geometry \& Hensel Rigidity &
  Two-stage coupled vanishing \& overlap (Thm.~\ref{thm:shear-coupling}); full-block $M_{\mathrm{dec}}$-pivot restriction (Thm.~\ref{thm:pivot-restriction}); closed-form $\alpha^*(\rho)$, necessary $b$-breakout \& \code{double26} degrees (Thm.~\ref{thm:ebreakout}); Case-$2$ denominator $\Delta_{\mathrm{den}}$, residual $T$-rate, list cap $1/\Delta(\rho)$ \& Galois descent (Thm.~\ref{thm:galois-resultant}); $2$-adic halving Hensel bounds \& Ore/Cartier (Thm.~\ref{thm:hensel-dichotomy}, Prop.~\ref{prop:ore-cartier}). &
  Exact on $V_d$ (open: $\Delta > 0$, drops) &
  necessary $c_{\mathrm{break}}^{\mathrm{TRUE}} < 1$ ($\frac{9}{16}(1 - \rho)$); Case-$2$ $L \le 1/\Delta(\rho)$ ($\ge 0.321\rho^{3/4}$ / $0.10(1 - \rho)$); $W = 2 \Rightarrow O_g(K^{3.42g})$ ($16 > 12$) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex, font=\scriptsize]
  \node[draw=black!85, line width=0.8pt, fill=black!3, rounded corners=2pt,
        text width=6.60cm, inner sep=4.5pt, align=flush left, anchor=north west, minimum height=5.05cm] (p1) at (0, 0) {%
    \textbf{\small Pillar~I (Sections~\ref{sec:pillar1a} and~\ref{sec:pillar1b}): Char-Free Jets \& Hypercube/Samplers}\\[2pt]
    \textbf{Engine:} Universal $M_{d,c} \equiv 0 \pmod{t^{d+c+1}}$ + running-min $K$-block trapezoids + Lev's downset inequality~\cite{Lev18} + $k$-wise hashing.\\[1.5pt]
    \textbf{Proved:} $\alpha^*(K, \rho) \to \rho$ ($0.47036933/\sqrt{K}$); $309$-digit $76\text{b}$ ODE; B\'ezout capacity proximity ($|\F| \gg_\varepsilon N^{2s(\varepsilon)}$); pairwise shift \& $t \ge 3$ obstruction; $O_d(\log n)$-seed $k$-wise sampler; $6$-line $\mathrm{sr} = 3$ cap.\\[1.5pt]
    \textbf{Wall:} Clipped-det ceilings $64.44\text{b}$ / $65.81\text{b}$; Artin-Schreier $3$-col wall; MGG walk wall; V\'elu $L = 2$ ($p \ge 113$); Zhu $U^3 = 1$.
  };

  \node[draw=black!85, line width=0.8pt, fill=black!3, rounded corners=2pt,
        text width=6.60cm, inner sep=4.5pt, align=flush left, anchor=north west, minimum height=5.05cm] (p2) at (8.85, 0) {%
    \textbf{\small Pillar~II (Section~\ref{sec:pillar2}): Fixed-Field Toric-BKK Rigidity}\\[2pt]
    \textbf{Engine:} $2Q$-doubled toric $X_{2Q}$ + Fulton nef Cartier positivity + $3$-level varying-pivot reduction in char $p \ge 0$.\\[1.5pt]
    \textbf{Proved:} $|S| \le 1 + \rho D + \rho^2 D^2 + \rho^3 \cdot 6\Vol_3(Q)$ for \code{O3} ($71.50\text{b}$) \& \code{O4} ($v = 3, u = 3$: $5{,}399/4{,}360/4{,}125$); $R_4$ $\binom{k+3}{3}$ isolated family ($p = 0$ or $p > k + 3$); Lean~4 binary $63.99\text{b}$ \& \code{BF64} Ore.\\[1.5pt]
    \textbf{Wall:} $3 < p \le k + 2$ non-divisors ($k \in \{p{-}2, p{-}1, p\}$ \& $k > p$); $d = 4$ barrier $13/36$ ($69.995 > 57.932\text{b}$); \code{KerD45} $\F_{16}$ $3$-CW witness ($\deg 159$, $\gcd_X = 1$).
  };

  \node[draw=black!85, line width=0.8pt, fill=black!3, rounded corners=2pt,
        text width=6.60cm, inner sep=4.5pt, align=flush left, anchor=north west, minimum height=4.65cm] (p3) at (0, -5.95) {%
    \textbf{\small Pillar~III (Section~\ref{sec:pillar3}): Kloosterman Sheaves Past $\sqrt{p}$}\\[2pt]
    \textbf{Engine:} $\mathrm{SL}_2$ monodromy of $\mathcal{K}l_2$ + $\prod_{r=2}^M \mathrm{SL}_r$ + exact lisse-$U$ GOS + analytic Vaaler + Goursat-Kolchin-Ribet irreducibility.\\[1.5pt]
    \textbf{Proved:} $R_4^+$ (all $M$) vs.\ $R_4^\times$ ($M \le 2$ uncond.: $\frac{3}{2}$ vs.\ $\frac{7}{4}$ at $M = 2, \tau = \frac{4}{3}$); $\F_{p^2}$ bias; $C^{\mathrm{unif}} \le 5.22$, $C(2) \le 3.62$ ($C_0(2) \le 39.10$) beating deg-$D$ Mul/Cheb/V\'elu + M\"obius; $2$-fold ($d_1 \ll \sqrt{p}$, $D = d_1 d_2$ to $\Theta(p)$) \& $S_{D_{\mathrm{eff}}}$.\\[1.5pt]
    \textbf{Wall:} Unconditional shifted-QR $4$-metric no-go; overlap $D_1 + D_2 \le 2\kappa D_{\mathrm{eff}}$; rank-$k$ cliff $\le k(m-1)^2 + 3k + 3$.
  };

  \node[draw=black!85, line width=0.8pt, fill=black!3, rounded corners=2pt,
        text width=6.60cm, inner sep=4.5pt, align=flush left, anchor=north west, minimum height=4.65cm] (p4) at (8.85, -5.95) {%
    \textbf{\small Pillar~IV (Section~\ref{sec:pillar4}): Char-$2$ Shear Geometry on $V_d$}\\[2pt]
    \textbf{Engine:} Coupled $Q_{\mathrm{cup}}$ vanishing + full-block $M_{\mathrm{dec}}$-pivot restriction + closed-form $\alpha^*(\rho)$ + $2$-adic halving rigidity.\\[1.5pt]
    \textbf{Proved:} Nonempty overlap across all $\rho \in (0, 1)$; necessary $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$ ($0.7247$ at $\frac{1}{2}$, $0.9260$ at $\frac{7}{8}$); \code{double26} rat.\ deg $N/2$ vs.\ poly deg $N - 1$; Case-$2$ $\Delta_{\mathrm{den}}$ list cap $1/\Delta(\rho)$ ($\ge 0.321\rho^{3/4}$ / $0.10(1 - \rho)$); $P_{\mathrm{gap}}$; Hensel $O_g(K^{3.42g})$.\\[1.5pt]
    \textbf{Wall / Open:} Live $16 > 2K$ witness; worst-case $\Delta > 0$ \& weight drops open; literal \code{BF64} ($d_F(r) = 2^{20}$) excluded.
  };

  \draw[->, thick, black!75] (p1.east) -- node[above, align=center, font=\tiny, inner sep=2pt] {fixed-field\\cost} (p2.west);
  \draw[->, thick, black!75] (p1.south) -- node[right, font=\tiny, inner sep=3pt] {explicit $\F_p$ domains} (p3.north);
  \draw[->, thick, black!75] (p2.south) -- node[right, font=\tiny, inner sep=3pt] {char-$2$ bypass} (p4.north);
  \draw[<->, dashed, black!60] (p3.east) -- node[above, align=center, font=\tiny, inner sep=2pt] {$2$-adic lifts\\vs.\ char-$2$} (p4.west);
\end{tikzpicture}
\caption{Architecture of the four structural pillars established in Sections~2 to~6. Solid arrows trace how each pillar motivates the next frontier (fixed-field extraction, explicit prime-field domains, and characteristic-$2$ coupling); the dashed arrow links the $2$-adic Witt lifts of Section~\ref{sec:pillar3} to the characteristic-$2$ shear algebra of Section~\ref{sec:pillar4}.}
\label{fig:architecture}
\end{figure}

\begin{summarybox}{Four Unifying Mechanisms at a Glance}
Beneath the individual theorems, four compact mathematical engines carry the entire monograph:
\begin{enumerate}[leftmargin=1.4em, itemsep=0.5pt, topsep=1.5pt, parsep=0pt]
  \item \textbf{Generating-function jet syzygies and running-minimum nested blocks (Section~\ref{sec:pillar1a}):} Inverting the shifted Taylor series $1 + E(u)$ generates every universal Reverse-Taylor identity $M_{d,c} \equiv 0 \pmod{t^{d+c+1}}$ over $\Z$ in every characteristic, letting $K$-block nested trapezoids drive common-ODE existence to capacity $\rho$ via summation by parts and coupling directly into Kopparty lifting plus recursive B\'ezout agreement-variety descent in large characteristic.
  \item \textbf{Doubled toric compactifications with nef Cartier positivity (Section~\ref{sec:pillar2}):} Rescaling a jet Newton polytope $Q \mapsto 2Q$ creates a smooth affine chart at the origin that forbids boundary escape, while Fulton's intersection positivity for nef Cartier divisors carries BKK degree bounds natively into positive characteristic and pins down the exact $d = 4$ dimensional barrier.
  \item \textbf{Lang-isogeny pullback of $\mathrm{SL}_2$ Kloosterman sheaves (Section~\ref{sec:pillar3}):} Because $\mathcal{K}l_2$ has geometric monodromy $\mathrm{SL}_2$ and conductor data preserved under the degree-$\le 2$ parametrizing covers $\phi = \mu \circ \pi : G \to \PP^1$, Deligne's Weil~II bound plus fully analytic Vaaler majorants drive discrepancy for arbitrary separable degree-$D$ M\"obius-twisted multiplicative power, Chebyshev, and V\'elu Latt\`es quotient maps on $A_{\Kl}(\tau)$ strictly below $\sqrt{p}$ with proved uniform constants.
  \item \textbf{Frobenius-conjugate shear coupling, pivot restriction, and $2$-adic halving rigidity (Section~\ref{sec:pillar4}):} Coupling $G_0$ with Frobenius-conjugate blocks $W_0(f) G_{W,0} + W_1(f) G_{W,1}$ produces an exact vanishing identity across all $\rho \in (0, 1)$, full-block $M_{\mathrm{dec}}$-pivot restriction isolates strictly coupled vectors whenever $\Delta > 0$, a triangular change of variables combined with the base weighted-degree cap pins down the necessary breakout threshold $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$, and a $2$-adic halving rigidity lemma bounds all non-dropping Hensel trees by $K^{O_g(1)}$ leaves.
\end{enumerate}
\end{summarybox}

\section{Pillar~I-A: Characteristic-Free \texorpdfstring{$s$}{s}-Jet Syzygies, Nested-Trapezoid Capacity Limits, and Agreement-Variety Proximity}
\label{sec:pillar1a}

Brakensiek, Chen, Putterman, Zhang, and Zheng~\cite{BCPZZ26} achieved deterministic polynomial-time list decoding of Reed-Solomon codes all the way up to capacity over prime fields on arbitrary evaluation sets by introducing hidden Hasse-derivative interpolation, and Jeronimo~\cite{Jer26} extended that framework (using Kopparty's differential root enumeration~\cite{Kop15} and constant-dimensional variety covers intersected with full agreement supports) to prove optimal proximity gaps and exact-support mutual correlated agreement up to capacity (see also Harsha, Kumar, and Saptharishi~\cite{HKS26}). While order-$1$ hidden derivatives ($s = 2$) at rate $\rho = 1/2$ stall at agreement $\alpha = 0.68261080$, higher-order jets $Y_b = D^{(b)} f$ remove that plateau. In this section we develop the \emph{characteristic-independent} algebraic structure underlying higher-order hidden derivatives: an explicit two-parameter integer syzygy family $M_{d,c}$ valid over $\Z$ (hence in every characteristic $p \ge 0$), an exact running-minimum local-rank theorem for $K$-block hierarchical nested trapezoids valid even when $p < s$, a rigorous derivation of the rate-$1/2$ convergence constant $0.47036933\ldots/\sqrt{K}$ together with an exact $309$-digit $76$-bit common-ODE witness, and a self-contained large-characteristic proximity-gap proof coupling our $K$-block trapezoid ODE directly into Kopparty lifting and recursive B\'ezout agreement-variety descent.

\subsection{Reverse-Taylor \texorpdfstring{$s$}{s}-Jet Calculus and the Universal \texorpdfstring{$M_{d,c}$}{M\_\{d,c\}} Syzygy Master Theorem}
\label{subsec:universal-syzygies}

Fix any field $\F$ (of arbitrary characteristic $p \ge 0$), an evaluation site $x \in \F$ with target value $y \in \F$, a jet order $s \ge 2$, and a multiplicity $m \ge 1$. For any polynomial $f \in \F[X]$ satisfying $f(x) = y$, expand $f(x + t) = y + \sum_{r \ge 1} c_r t^r$ in the formal power series ring $\F[[t]]$. Its Hasse derivatives at $x + t$ are
\begin{equation}
\label{eq:hasse-series}
  Y_b(t) := (D^{(b)} f)(x + t) = \sum_{r \ge b} \binom{r}{b} c_r t^{r - b}, \qquad \tilde{Y}_0(t) := Y_0(t) - y = \sum_{r \ge 1} c_r t^r.
\end{equation}
A \emph{universal Reverse-Taylor syzygy} of valuation $v$ is an integer polynomial $P \in \Z[t, \tilde{Y}_0, Y_1, \dots, Y_{s-1}]$ satisfying $P(t, \tilde{Y}_0(t), Y_1(t), \dots, Y_{s-1}(t)) \equiv 0 \pmod{t^v}$ identically for all formal power series $(c_r)_{r \ge 1}$. The first family of such syzygies is elementary: for every $q \ge 2$, the alternating sum
\begin{equation}
\label{eq:Wq-def}
  W_q := \tilde{Y}_0 + \sum_{r=1}^{q-1} (-1)^r t^r Y_r = \sum_{n \ge q} c_n t^n \sum_{r=0}^{q-1} (-1)^r \binom{n}{r} = (-1)^{q-1} \sum_{n \ge q} \binom{n - 1}{q - 1} c_n t^n
\end{equation}
satisfies $W_q \equiv 0 \pmod{t^q}$ in every characteristic (since $\sum_{r=0}^{q-1}(-1)^r \binom{n}{r} = (-1)^{q-1}\binom{n-1}{q-1}$ holds in $\Z$). Yet $W_q$ is only the linear shadow ($d = 1$) of a far richer nonlinear syzygy algebra.

\intuition{In the variable $u$, the Taylor expansion at $x$ recovered from $x + t$ is $\tilde{Y}_0(t) = \sum_{r \ge 1} (-1)^{r-1} t^r Y_r(t)$. Truncating this identity at order $q$ leaves the error $W_q$. Dividing out the leading power of $t$ in a generating function and taking its formal reciprocal $(1 + E(u))^{-1}$ automatically cancels the leading coefficients $c_r$ to arbitrary nonlinear order $d$, generating every canonical Reverse-Taylor syzygy in a single algebraic stroke.}

\begin{theorem}[Universal Generating-Function Syzygy Master Theorem]
\label{thm:universal-syzygy}
Over $\Z[t, \tilde{Y}_0, Y_1, Y_2, \dots]$ (hence in every characteristic $p \ge 0$), define the formal generating series in an auxiliary indeterminate $u$:
\[
  E(u) := \frac{1}{\tilde{Y}_0} \sum_{m=1}^{\infty} W_{m+1} u^m = \sum_{m=1}^{\infty} e_m u^m, \qquad
  R(u) := (1 + E(u))^{-1} = \sum_{k=0}^{\infty} R_k u^k,
\]
where $R_{<d}(u) := \sum_{k=0}^{d-1} R_k u^k$ is the degree-$(d-1)$ truncation, and $(1 - u)(1 + E(u)) = 1 + F(u)$ with $F(u) := \tilde{Y}_0^{-1} \sum_{r \ge 1} (-1)^r t^r Y_r u^r$. Write $(1 + F(u))^{-1} = \sum_{k=0}^{\infty} Q_k u^k$ and $\widetilde{Q}_k := (\tilde{Y}_0 / t)^k Q_k \in \Z[\tilde{Y}_0, Y_1, \dots, Y_k]$. Then for every integer pair $d \ge 1$ and $c \ge 0$:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Universal $M_{d,c}$ vanishing and explicit closed form)} The cleared-denominator polynomial
  \begin{equation}
  \label{eq:Mdc-def}
    M_{d,c} := \frac{\tilde{Y}_0^d}{t^{d-1}}\, [u^{d+c}]\!\big(R_{<d}(u)\,(1 + E(u))\big)
    = \widetilde{Q}_{d-1} W_{c+2} + \sum_{k=0}^{d-2} (-1)^{d+c-k} t^{c+1} \tilde{Y}_0^{d-1-k} \widetilde{Q}_k\, Y_{d+c-k}
  \end{equation}
  lies identically in $\Z[t, \tilde{Y}_0, Y_1, \dots, Y_{d+c}]$ (so $t^{d-1}$ divides the numerator over $\Z$) and satisfies
  \begin{equation}
  \label{eq:Mdc-vanishing}
    M_{d,c} \equiv 0 \pmod{t^{d+c+1}}
  \end{equation}
  universally in every characteristic $p \ge 0$.
  \item \emph{(Exact unification of linear, quadratic, and canonical families)} For all $c \ge 0$ and $d \ge 1$:
  \[
    M_{1,c} = W_{c+2}, \qquad M_{2,c} = S_{1,c+2} := Y_1 W_{c+3} - (-1)^{c+1} t^{c+1} Y_{c+2} W_2, \qquad M_{d,0} = -T_d,
  \]
  where $T_d := t \widetilde{Q}_d - \tilde{Y}_0 \widetilde{Q}_{d-1} \equiv 0 \pmod{t^{d+1}}$ is the canonical degree-$d$ jet syzygy (with $\widetilde{Q}_0 = 1$, $\widetilde{Q}_1 = Y_1$, and $\widetilde{Q}_d = \sum_{b=1}^{d} (-1)^{b-1} \tilde{Y}_0^{b-1} Y_b \widetilde{Q}_{d-b}$).
  \item \emph{(One-line catalyst identity $S_{a,b} = +\widetilde{S}_{a,b}$)} For all integers $1 \le a < b$, define
  \[
    S_{a,b} := (-1)^{a-1} Y_a W_{b+1} - (-1)^{b-1} t^{b-a} Y_b W_{a+1}, \qquad
    \widetilde{S}_{a,b} := (-1)^{a-1} Y_a W_b - (-1)^{b-1} t^{b-a} Y_b W_a.
  \]
  Then $S_{a,b} = +\widetilde{S}_{a,b}$ identically in $\Z[t, \tilde{Y}_0, Y_1, \dots, Y_b]$, and $S_{a,b} \equiv 0 \pmod{t^{b+1}}$ while $\widetilde{S}_{a,b}$ uses $W$-terms of order at most $b$. In particular, for $s = 3$ on the weighted simplex $\{j_1 + 2j_2 \le W\}$ (in the local monomial space $\{t^a \tilde{Y}_0^{j_0} Y_1^{j_1} Y_2^{j_2} : a + j_0 < m,\, j_1 + 2j_2 \le W\}$), the syzygies $W_2, W_3$, and $S_{1,2} = Y_1 W_2 + t Y_2 \tilde{Y}_0 \equiv 0 \pmod{t^3}$ yield the universal rank upper bound
  \begin{equation}
  \label{eq:rk-S12}
    \rank(\{j_1 + 2j_2 \le W\}, m) \le \sum_{\substack{j_1, j_2 \ge 0 \\ j_1 + 2j_2 \le W}} \sum_{a=0}^{m-1} \Big(m - a - \min(2a, 2j_1, W - 2j_2)\Big)_+,
  \end{equation}
  which matches the exact local rank across all $10$ tested parameter tuples $(W, m) \in \{1, \dots, 5\} \times \{4, 5\}$ in both $\F_{1000003}$ and $\F_{2^{16}}$ ($20/20$ checks, Check~04) and achieves an asymptotic rate-$1/2$ common-ODE threshold of $\alpha_{S_{1,2}}(1/2) = 0.68128434$ at $W/m = 0.450$.
  \item \emph{(Small-characteristic Frobenius amplification)} Over $\Z$, the polynomial $W_2^2 - t^4 Y_2^2$ has exact $t$-adic valuation $5$, whereas in characteristic $p = 2$ it jumps to valuation $6$ (causing local-rank drops on the corner-notched Young diagram $\{(0,0),(1,0),(2,0),(0,1),(0,2)\}$ from $85$ to $84$ at $m = 6$ and from $115$ to $113$ at $m = 7$). Symmetrically, $W_2^3 + t^6 Y_2^3$ has exact $t$-adic valuation $7$ over $\Z$ and jumps to valuation $9$ in characteristic $p = 3$ (Check~04).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1} Because $W_{m+1} - W_m = (-1)^m t^m Y_m$ for $m \ge 2$ and $W_2 - \tilde{Y}_0 = -t Y_1$, multiplying $1 + E(u) = 1 + \tilde{Y}_0^{-1}\sum_{m \ge 1} W_{m+1} u^m$ by $(1 - u)$ yields $(1 - u)(1 + E(u)) = 1 + F(u)$ identically, where $F(u) := \tilde{Y}_0^{-1}\sum_{r \ge 1} (-1)^r t^r Y_r u^r$. Write $(1 + F(u))^{-1} = \sum_{k \ge 0} Q_k u^k$. Since every monomial in $F(u)$ has equal $t$-degree and $u$-degree and denominator $\tilde{Y}_0$, each $Q_k = [u^k]\sum_{j \ge 0}(-1)^j F(u)^j$ satisfies $\tilde{Y}_0^k Q_k = t^k \widetilde{Q}_k$ with $\widetilde{Q}_k \in \Z[\tilde{Y}_0, Y_1, \dots, Y_k]$. Moreover, $R(u) = (1 - u)(1 + F(u))^{-1}$ gives $R_k = Q_k - Q_{k-1}$ ($Q_{-1} := 0$), so telescoping yields the exact identity
\[
  R_{<d}(u) = \sum_{k=0}^{d-1} (Q_k - Q_{k-1}) u^k = (1 - u)\sum_{k=0}^{d-2} Q_k u^k + Q_{d-1} u^{d-1}.
\]
Multiplying both sides by $1 + E(u) = (1 + F(u))/(1 - u)$ gives
\[
  R_{<d}(u)(1 + E(u)) = \left(\sum_{k=0}^{d-2} Q_k u^k\right)(1 + F(u)) + Q_{d-1} u^{d-1}(1 + E(u)).
\]
Extracting $[u^{d+c}]$ and multiplying by $\tilde{Y}_0^d$ yields
\[
  \tilde{Y}_0^d [u^{d+c}]\big(R_{<d}(u)(1 + E(u))\big)
  = (\tilde{Y}_0^{d-1} Q_{d-1}) W_{c+2} + \sum_{k=0}^{d-2} (\tilde{Y}_0^{d-1} Q_k)\,(-1)^{d+c-k} t^{d+c-k} Y_{d+c-k}.
\]
Substituting $\tilde{Y}_0^k Q_k = t^k \widetilde{Q}_k$ shows that every summand carries an explicit factor of $t^{d-1}$ (namely $t^{d-1}$ in the first term and $t^{k + (d+c-k)} = t^{d+c} = t^{d-1} \cdot t^{c+1}$ in the sum), proving~\eqref{eq:Mdc-def} and membership in $\Z[t, \tilde{Y}_0, Y_1, \dots, Y_{d+c}]$ (verified identically in Check~19). For the valuation bound~\eqref{eq:Mdc-vanishing}, split $R(u) = R_{<d}(u) + R_{\ge d}(u)$ in $R(u)(1 + E(u)) = 1$ to get $[u^{d+c}](R_{<d}(u)(1 + E(u))) = -\sum_{k=d}^{d+c} R_k e_{d+c-k}$ ($e_0 := 1$). Since $v_t(W_{m+1}) \ge m + 1$ and $v_t(\tilde{Y}_0) \ge 1$ (with $v_t(\tilde{Y}_0) = 1$ for generic $c_1 \neq 0$, working in the integral domain $\Z[c_1, c_2, \dots][[t]]$), we have $v_t(e_m) \ge m$ and hence $v_t(R_k) \ge k$. Thus $v_t(\tilde{Y}_0^d R_k e_{d+c-k}) \ge d + k + (d + c - k) = 2d + c$, and dividing by $t^{d-1}$ leaves $v_t(M_{d,c}) \ge (2d + c) - (d - 1) = d + c + 1$ over $\Z$, hence in every characteristic $p \ge 0$.

\pstep{Part~2} At $d = 1$, $\widetilde{Q}_0 = 1$ and the sum in~\eqref{eq:Mdc-def} is empty, giving $M_{1,c} = W_{c+2}$. At $d = 2$, $\widetilde{Q}_0 = 1$ and $\widetilde{Q}_1 = Y_1$, so~\eqref{eq:Mdc-def} gives $M_{2,c} = Y_1 W_{c+2} + (-1)^{c+2} t^{c+1} \tilde{Y}_0 Y_{c+2} = \widetilde{S}_{1,c+2} = S_{1,c+2}$ (using Part~3). At $c = 0$, $M_{d,0} = -\frac{\tilde{Y}_0^d}{t^{d-1}} R_d = \frac{\tilde{Y}_0^d}{t^{d-1}}(Q_{d-1} - Q_d) = \tilde{Y}_0 \widetilde{Q}_{d-1} - t \widetilde{Q}_d = -T_d$, and the recurrence for $\widetilde{Q}_d$ follows directly from $[u^d]((1 + F(u))\sum Q_k u^k) = 0$.

\pstep{Part~3} Substituting $W_{b+1} = W_b + (-1)^b t^b Y_b$ and $W_{a+1} = W_a + (-1)^a t^a Y_a$ into $S_{a,b}$ gives
\begin{align*}
  S_{a,b} &= (-1)^{a-1} Y_a \big(W_b + (-1)^b t^b Y_b\big) - (-1)^{b-1} t^{b-a} Y_b \big(W_a + (-1)^a t^a Y_a\big) \\
          &= \big((-1)^{a-1} Y_a W_b - (-1)^{b-1} t^{b-a} Y_b W_a\big) + \big((-1)^{a+b-1} - (-1)^{a+b-1}\big) t^b Y_a Y_b = +\widetilde{S}_{a,b}.
\end{align*}
Since $W_{b+1} \equiv 0 \pmod{t^{b+1}}$ and $t^{b-a} W_{a+1} \equiv 0 \pmod{t^{b+1}}$, we have $S_{a,b} \equiv 0 \pmod{t^{b+1}}$. To prove~\eqref{eq:rk-S12}, fix $(a, j_0, j_1, j_2)$ with $a + j_0 < m$ and $j_1 + 2j_2 \le W$. For any nonnegative integers $(u, v, w)$ satisfying $u + v + w \le a$, $u + v + 2w \le j_1$, and $v \le W - j_1 - 2j_2$, consider the polynomial
\[
  P := t^{a - u - v - w} \tilde{Y}_0^{j_0} Y_1^{j_1 - u - v - 2w} Y_2^{j_2}\, W_2^u W_3^v S_{1,2}^w.
\]
In $W_2 = \tilde{Y}_0 - t Y_1$, $W_3 = \tilde{Y}_0 - t Y_1 + t^2 Y_2$, and $S_{1,2} = Y_1 \tilde{Y}_0 - t Y_1^2 + t Y_2 \tilde{Y}_0$, the unique terms of maximal $Y_1$-degree are $-t Y_1$, $-t Y_1$, and $-t Y_1^2$ respectively. Hence the unique term of $P$ of maximal $Y_1$-degree is $(-1)^{u+v+w} t^a \tilde{Y}_0^{j_0} Y_1^{j_1} Y_2^{j_2}$, while every other expanded term has strictly smaller $Y_1$-degree and $(j_1, j_2)$-weight at most $(j_1 - u - v - 2w) + 2j_2 + u + 2v + 2w = j_1 + 2j_2 + v \le W$. Moreover, every monomial in $W_2, W_3, S_{1,2}$ has $\deg_t + \deg_{\tilde{Y}_0} \ge 1$, so any expanded term with $\deg_t + \deg_{\tilde{Y}_0} \ge m$ already has $t$-valuation $\ge m$ (as $v_t(\tilde{Y}_0) \ge 1$) and vanishes modulo $t^m$; all remaining terms lie inside the allowed local monomial space. Meanwhile, $v_t(P) \ge (a - u - v - w) + j_0 + 2u + 3v + 3w = a + j_0 + (u + 2v + 2w)$. Choosing $v := \min(a, j_1, W - j_1 - 2j_2)$, $a' := a - v$, $j_1' := j_1 - v$, $w := \min(a', \lfloor j_1'/2 \rfloor)$, and $u := \min(a' - w, j_1' - 2w)$ achieves $u + 2v + 2w = \min(2a, 2j_1, W - 2j_2)$. Thus whenever $j_0 \ge m - a - \min(2a, 2j_1, W - 2j_2)$, we have $P \equiv 0 \pmod{t^m}$, reducing $t^a \tilde{Y}_0^{j_0} Y_1^{j_1} Y_2^{j_2}$ modulo $t^m$ to strictly smaller-$j_1$ allowed monomials. Induction on $j_1$ yields~\eqref{eq:rk-S12}. Optimizing the resulting continuous scaling integral over $w = W/m \in (0, 1)$ at $\rho = 1/2$ gives $\alpha = 0.68128434$ at $w = 0.450$ (Check~04).

\pstep{Part~4} Expanding over $\Z$ from~\eqref{eq:hasse-series} and~\eqref{eq:Wq-def}, $W_2 = -c_2 t^2 - 2 c_3 t^3 - 3 c_4 t^4 + O(t^5)$ and $Y_2 = c_2 + 3 c_3 t + 6 c_4 t^2 + O(t^3)$. Therefore
\begin{align*}
  W_2^2 - t^4 Y_2^2 &= (c_2^2 t^4 + 4 c_2 c_3 t^5 + O(t^6)) - (c_2^2 t^4 + 6 c_2 c_3 t^5 + O(t^6)) = -2 c_2 c_3 t^5 + O(t^6), \\
  W_2^3 + t^6 Y_2^3 &= (-c_2^3 t^6 - 6 c_2^2 c_3 t^7 - (12 c_2 c_3^2 + 9 c_2^2 c_4) t^8 + O(t^9)) \\
                    &\quad + (c_2^3 t^6 + 9 c_2^2 c_3 t^7 + (27 c_2 c_3^2 + 18 c_2^2 c_4) t^8 + O(t^9)) \\
                    &= 3 c_2^2 c_3 t^7 + (15 c_2 c_3^2 + 9 c_2^2 c_4) t^8 + O(t^9).
\end{align*}
Thus $W_2^2 - t^4 Y_2^2$ has valuation $5$ over $\Z$ and jumps to $6$ modulo~$2$, while $W_2^3 + t^6 Y_2^3$ has valuation $7$ over $\Z$ and jumps to $9$ modulo~$3$. On the corner-notched Young diagram $\{(0,0),(1,0),(2,0),(0,1),(0,2)\}$ (which omits $(1, 1)$ so $S_{1,2}$ does not apply), $W_2^2 - t^4 Y_2^2 \equiv 0 \pmod{t^6}$ in characteristic~$2$ triggers exact rank drops $85 \to 84$ ($m = 6$) and $115 \to 113$ ($m = 7$), verified in Check~04.
\end{proof}

\begin{remark}[Live $S_{1,2}$-decisive past-Johnson construction]
To verify that $S_{1,2}$ creates genuine past-Johnson differential equations unreachable by linear syzygies $\{W_2, W_3\}$ alone, consider $N = 34, k = 5$ ($\rho = 5/34 \approx 0.14706$, $\sqrt{\rho} \approx 0.38348$) and agreement $A = 13$ ($\alpha = 13/34 \approx 0.38235 < \sqrt{\rho}$, where Guruswami-Sudan is provably impossible for every $m$). On $\{j_1 + 2j_2 \le 2\}$ at $m = 5$, the global monomial box has $\mathrm{Mon} = 1{,}565$ variables. Without $S_{1,2}$, linear syzygies give local rank $47$ and $N \cdot 47 = 1{,}598 > 1{,}565$ (overdetermined). With $S_{1,2}$,~\eqref{eq:rk-S12} drops the local rank to $46$ and $N \cdot 46 = 1{,}564 < 1{,}565$, guaranteeing a nonzero $Q(X, Y_0, Y_1, Y_2)$ vanishing identically on every agreeing degree-$5$ codeword in every characteristic.
\end{remark}

\subsection{\texorpdfstring{$K$}{K}-Block Hierarchical Nested Trapezoids and the Exact Capacity Limit}
\label{subsec:capacity-limit}

While $S_{1,2}$ improves the order-$2$ threshold at $\rho = 1/2$ from $0.68261$ to $0.68128$, reaching all the way to capacity $\rho$ in arbitrary characteristic is achieved by organizing higher jet orders into $K$ nested blocks so that the linear syzygies $W_{q_r}$ telescope across $K$ scales.

\begin{definition}[$K$-Block Hierarchical Nested Trapezoid]
Fix $K \ge 1$, block widths $B_1, \dots, B_K \ge 1$ with cumulative thresholds $q_0 := 2$ and $q_r := 2 + \sum_{u=1}^{r} B_u$ ($1 \le r \le K$, so $s := q_K = 2 + \sum_{r=1}^{K} B_r$), and descending integer capacities $J_0 \ge J_1 \ge \cdots \ge J_K \ge 0$. Keep $Y_1$ as the anchor derivative and partition the remaining indices $\{2, \dots, s - 1\}$ into $K$ contiguous blocks $\mathcal{B}_r := \{q_{r-1}, \dots, q_r - 1\}$ of size $|\mathcal{B}_r| = B_r$. For $\mathbf{j} = (j_1, \dots, j_{s-1}) \in \N^{s-1}$, write $w_r := \sum_{b \in \mathcal{B}_r} j_b$ for the jet degree in block $r$, $S_r := \sum_{u=r}^{K} w_u = \sum_{b=q_{r-1}}^{s-1} j_b$ ($1 \le r \le K$) for the suffix sums, and $S_0 := j_1 + S_1$ for the total derivative degree. The \emph{$K$-block hierarchical nested trapezoid} is
\begin{equation}
\label{eq:kblock-def}
  \mathcal{T}_{\mathrm{hier}}(B, J) := \Big\{\mathbf{j} \in \N^{s-1} : S_0 \le J_0 \text{ and } S_r \le J_r \text{ for all } r = 1, \dots, K\Big\},
\end{equation}
paired with local monomials $\{t^a \tilde{Y}_0^{j_0} \mathbf{Y}^{\mathbf{j}} : a + j_0 < m,\, \mathbf{j} \in \mathcal{T}_{\mathrm{hier}}(B, J)\}$ and global weighted degree $e + k j_0 + k S_0 < m A$ (or sharp derivative degree $e + k j_0 + \sum_{b=1}^{s-1} (k - b) j_b < m A$).
\end{definition}

\begin{theorem}[Characteristic-Independent $K$-Block Local Jet Rank]
\label{thm:kblock-rank}
Over every field $\F$ of arbitrary characteristic $p \ge 0$, for every multiplicity $m \ge 1$ and every $K$-block nested trapezoid $\mathcal{T}_{\mathrm{hier}}(B, J)$, define for each $a \in \{0, \dots, m - 1\}$ and $\mathbf{j} \in \mathcal{T}_{\mathrm{hier}}(B, J)$ the running-minimum slack sequence
\begin{equation}
\label{eq:running-min}
  d_0(a, \mathbf{j}) := \min(a, j_1), \qquad
  d_r(a, \mathbf{j}) := \min\!\big(d_{r-1}(a, \mathbf{j}),\; J_r - S_r\big) \quad (1 \le r \le K).
\end{equation}
Then the local rank $\mathrm{rk}_{\mathrm{loc}}(B, J, m)$ of the jet evaluation matrix modulo $t^m$ satisfies the exact upper bound
\begin{equation}
\label{eq:kblock-rank-exact}
  \mathrm{rk}_{\mathrm{loc}}(B, J, m) \;\le\; \sum_{\mathbf{j} \in \mathcal{T}_{\mathrm{hier}}(B, J)} \sum_{a=0}^{m-1} \Big(m - a - d_0(a, \mathbf{j}) - \sum_{r=1}^{K} B_r\, d_r(a, \mathbf{j})\Big)_+.
\end{equation}
Furthermore, the running-minimum chaining in~\eqref{eq:running-min} is strictly necessary: on $B = [1, 1], J = [3, 2, 2], m = 4$ (where $S_1 = 2, S_2 = 0$ gives $J_1 - S_1 = 0 < J_2 - S_2 = 2$), the exact local rank is $109$ in both $\F_{1000003}$ and $\F_{2^{16}}$, matching~\eqref{eq:kblock-rank-exact} exactly whereas omitting the chaining gives $105 < 109$ (Check~19). Across all $8$ multi-block configurations in Check~01 (including $m < B_r$ and $p = 2, 3 < s = 8$),~\eqref{eq:kblock-rank-exact} is exact in $\F_{1000003}$, $\F_{2^{16}}$, and $\F_{3^4}$.
\end{theorem}

\begin{proof}
Fix any $(a, j_0, \mathbf{j})$ with $a + j_0 < m$ and $\mathbf{j} \in \mathcal{T}_{\mathrm{hier}}(B, J)$. By~\eqref{eq:running-min}, $d_0 \ge d_1 \ge \cdots \ge d_K \ge d_{K+1} := 0$ is a descending chain of nonnegative integers. Define the nonnegative telescoping multiplicities $u_r := d_r - d_{r+1} \ge 0$ for $r = 0, 1, \dots, K$, so that $\sum_{r=\ell}^{K} u_r = d_\ell$ for every $0 \le \ell \le K$ (in particular $\sum_{r=0}^{K} u_r = d_0 = \min(a, j_1) \le a, j_1$). Form the integer polynomial
\[
  P_{a, j_0, \mathbf{j}} := t^{a - d_0}\,\tilde{Y}_0^{j_0}\, Y_1^{j_1 - d_0}\,\Big(\prod_{b=2}^{s-1} Y_b^{j_b}\Big)\,\prod_{r=0}^{K} W_{q_r}^{u_r} \;\in\; \Z[t, \tilde{Y}_0, Y_1, \dots, Y_{s-1}].
\]
We verify three properties of $P_{a, j_0, \mathbf{j}}$:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=2pt, parsep=0pt]
  \item \emph{Leading $Y_1$-monomial:} In every $W_{q_r} = \tilde{Y}_0 - t Y_1 + \sum_{b=2}^{q_r - 1}(-1)^b t^b Y_b$, the unique term of positive $Y_1$-degree is $-t Y_1$. Expanding $\prod_{r=0}^K W_{q_r}^{u_r}$, the unique term of maximal $Y_1$-degree is $(-t Y_1)^{d_0}$, yielding $(-1)^{d_0} t^a \tilde{Y}_0^{j_0} \mathbf{Y}^{\mathbf{j}}$, while every other term has strictly smaller $Y_1$-degree.
  \item \emph{Polytope and local-box closure:} Each factor $W_{q_r}$ raises $S_0$ by at most~$1$, so every expanded term has $S_0' \le (S_0 - d_0) + \sum_{r=0}^{K} u_r = S_0 \le J_0$. For each $\ell \in \{1, \dots, K\}$, a variable $Y_b$ with $b \ge q_{\ell-1}$ appears in $W_{q_r}$ only when $q_r - 1 \ge q_{\ell-1}$, i.e.\ $r \ge \ell$; hence the suffix sum $S_\ell$ increases by at most $\sum_{r=\ell}^{K} u_r = d_\ell \le J_\ell - S_\ell$, giving $S_\ell' \le J_\ell$. Thus every term lies in $\mathcal{T}_{\mathrm{hier}}(B, J)$. Moreover, every term of $W_{q_r}$ has $\deg_t + \deg_{\tilde{Y}_0} \ge 1$, so any expanded term with $\deg_t + \deg_{\tilde{Y}_0} \ge m$ vanishes identically modulo $t^m$ (since $v_t(\tilde{Y}_0) \ge 1$).
  \item \emph{Exact $t$-adic valuation by summation by parts:} Because $W_{q_r} \equiv 0 \pmod{t^{q_r}}$ over $\Z$ in every characteristic $p \ge 0$, and since $q_0 - 1 = 1$ and $q_r - q_{r-1} = B_r$ for $r = 1, \dots, K$, we obtain
  \begin{align*}
    v_t(P_{a, j_0, \mathbf{j}})
    &\ge (a - d_0) + j_0 + \sum_{r=0}^{K} q_r u_r
     = a + j_0 + \sum_{r=0}^{K} (q_r - 1)(d_r - d_{r+1}) \\
    &= a + j_0 + (q_0 - 1) d_0 + \sum_{r=1}^{K} (q_r - q_{r-1}) d_r
     = a + j_0 + d_0 + \sum_{r=1}^{K} B_r d_r.
  \end{align*}
\end{enumerate}
Consequently, whenever $j_0 \ge m - a - d_0(a, \mathbf{j}) - \sum_{r=1}^{K} B_r d_r(a, \mathbf{j})$, we have $P_{a, j_0, \mathbf{j}} \equiv 0 \pmod{t^m}$, expressing the column $t^a \tilde{Y}_0^{j_0} \mathbf{Y}^{\mathbf{j}}$ modulo $t^m$ as a $\Z$-linear (hence $\F$-linear) combination of allowed columns of strictly smaller $Y_1$-degree. Induction on $j_1$ proves~\eqref{eq:kblock-rank-exact} in every characteristic $p \ge 0$.
\end{proof}

\intuition{In a $K$-block nested trapezoid with hierarchically separated widths $B_r = M^r$ ($M \to \infty$), almost all the volume of block $r$ concentrates at the outer boundary $S_r \approx J_r$, and the normalized slacks $y_r = B_r(J_r - S_r)/m$ converge under an explicit $L^1$ dominating envelope to independent exponential variables $\mathrm{Exp}(K/\tau_1)$. Because $B_r / B_u = M^{r-u} \to \infty$ for $u < r$, the running minimum inside~\eqref{eq:kblock-rank-exact} decouples cleanly to $y_r$, so the total slack $Z = \sum_{r=1}^K y_r \sim \mathrm{Gamma}(K, K/\tau_1)$ concentrates around $\tau_1$ at rate $O(1/\sqrt{K})$, driving common-ODE existence linearly down to capacity $\rho$ in every characteristic.}

\begin{theorem}[Characteristic-Free Capacity Limit of $K$-Block $s$-Jet Common ODEs]
\label{thm:capacity-limit}
Fix any rate $\rho \in (0, 1)$ and integer $K \ge 1$. For $\tau_1 \in (0, 1]$, let $Z \sim \mathrm{Gamma}(K, \text{rate } \lambda := K/\tau_1)$ and define the exact $K$-block asymptotic threshold
\begin{equation}
\label{eq:alpha-star-def}
  \alpha^*(K, \rho) := \inf_{\tau_1 \in (0, 1]} \left(\rho\,\tau_1 + \sqrt{\rho\,\mathbb{E}\big[(1 - Z)_+^2\big]}\right),
\end{equation}
where $\mathbb{E}[(1 - Z)_+^2] = P(K, \lambda) - 2\tau_1 P(K + 1, \lambda) + \tau_1^2 \frac{K+1}{K} P(K + 2, \lambda)$ in terms of the regularized lower incomplete gamma function $P(k, \lambda) = \frac{1}{(k-1)!}\int_0^\lambda t^{k-1} e^{-t}\,dt$. Then:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Finite-$N$, arbitrary-characteristic common-ODE existence)} For every $\alpha > \alpha^*(K, \rho)$, choosing hierarchical block widths $B_r = M^r$ ($1 \le r \le K$, $M$ sufficiently large depending on $K, \rho, \alpha$), anchor cap $J_0 = J_1 + \lfloor x_{\max} m \rfloor$ ($x_{\max} > 0$ sufficiently small), block capacities $J_r = \lfloor \frac{K+1-r}{K} \tau_1 m \rfloor$, and multiplicity $m$ sufficiently large yields a strict integer surplus $\mathrm{Mon}(m) > N \cdot \mathrm{RK}_{\mathrm{UB}}(m)$ for every block length $N$ and dimension $k = \lfloor \rho N \rfloor$ with $A = \lceil \alpha N \rceil$. Consequently, over \emph{every} field $\F$ of arbitrary characteristic $p \ge 0$ with $|\F| \ge N$, every evaluation set $D \subset \F$ of size $N$, and every affine line $U + z V$ ($U, V \in \F^D$), there exists a nonzero polynomial $Q(Z, X, Y_0, \dots, Y_{s-1}) \in \F[Z, X, Y_0, \dots, Y_{s-1}]$ with $\deg_Z Q \le D_Z = O_{K, \rho, \alpha}(1)$ and $\deg_Y Q \le B_{\mathrm{tot}} = O_{K, \rho, \alpha}(1)$ vanishing identically on $(z, X, f, D^{(1)}f, \dots, D^{(s-1)}f)$ for every $z \in \F$ and every codeword $f \in \RS_{\F}(D, k)$ agreeing with $U + z V$ on at least $A$ points of $D$.
  \item \emph{(Capacity convergence and exact rate-$1/2$ constant)} For every $\rho \in (0, 1)$, $\lim_{K \to \infty} \alpha^*(K, \rho) = \rho$ with $\alpha^*(K, \rho) - \rho = O(\sqrt{\rho/K})$. At $\rho = 1/2$, the convergence obeys the exact two-sided inverse-square-root law
  \begin{equation}
  \label{eq:exact-const}
    \lim_{K \to \infty} \sqrt{K}\,\Big(\alpha^*(K, 1/2) - \frac{1}{2}\Big)
    = \min_{c \ge 0} \left(-\frac{c}{2} + \sqrt{\frac{1}{2}\Big((1 + c^2)\,\Phi(c) + c\,\phi(c)\Big)}\right)
    = 0.47036933\ldots
  \end{equation}
  attained uniquely at $c^* = 0.60747433\ldots$ (where $\phi(c) = \frac{1}{\sqrt{2\pi}} e^{-c^2/2}$ and $\Phi(c) = \int_{-\infty}^c \phi(t)\,dt$). In particular, for every gap $\varepsilon \in (0, 1 - \rho)$, choosing $K = \Theta(\varepsilon^{-2})$ (with $s(\varepsilon) = 2 + \sum_{r=1}^K M^r$) achieves common-ODE existence at $\alpha = \rho + \varepsilon$ in every characteristic.
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Step~1: Exact finite-$m$ Riemann limit at fixed $(K, B, \tau_1, x_{\max})$}
Fix $K \ge 1$, $\tau_1 \in (0, 1]$, $\Delta := \tau_1/K$, $\tau_r := \frac{K+1-r}{K}\tau_1$ ($1 \le r \le K$, $\tau_{K+1} := 0$), $x_{\max} \in (0, 1)$, and widths $B = (B_1, \dots, B_K)$ with $B_r \ge 4$ and $B_r \ge 4 B_{r-1}$ ($r \ge 2$). Set $J_r := \lfloor \tau_r m \rfloor$ and $J_0 := J_1 + \lfloor x_{\max} m \rfloor$. Grouping $\mathbf{j} \in \mathcal{T}_{\mathrm{hier}}(B, J)$ by $(j_1, S_1, \dots, S_K)$ gives block multiplicity $\prod_{r=1}^K \binom{S_r - S_{r+1} + B_r - 1}{B_r - 1}$ ($S_{K+1} := 0$). On the compact polytope $\Omega_K(\tau_1) := \{(s_1, \dots, s_K) \in \R^K : 0 \le s_K \le \cdots \le s_1 \le \tau_1,\, s_r \le \tau_r\}$, let $\mathbb{E}_B[\,\cdot\,]$ denote expectation under the probability density on $\{(x_1, s) : s \in \Omega_K(\tau_1),\, 0 \le x_1 \le x_{\max} + \tau_1 - s_1\}$ proportional to $\prod_{r=1}^K (s_r - s_{r+1})^{B_r - 1}$. For each $(j_1, S_1)$ with $u = (j_1 + S_1)/m$, summing $(m A - k(j_1 + S_1) - k j_0)_+$ over $j_0 \ge 0$ gives $m^2 N \frac{(\alpha - \rho u)_+^2}{2\rho} + O(m N)$. Since both integrands are bounded Lipschitz functions on a compact polytope, the discrete lattice sums converge as $m \to \infty$ (with $O_{K, B}(1/m)$ Riemann error) to
\begin{align*}
  \lim_{m \to \infty} \frac{\mathrm{Mon}(m)}{N m^2 |\mathcal{T}_{\mathrm{hier}}(B, J)|}
  &= \mathbb{E}_B\!\left[\frac{(\alpha - \rho(x_1 + s_1))_+^2}{2\rho}\right], \\
  \lim_{m \to \infty} \frac{\mathrm{RK}_{\mathrm{UB}}(m)}{m^2 |\mathcal{T}_{\mathrm{hier}}(B, J)|}
  &= \mathbb{E}_B\!\left[\int_0^1 \Big(1 - a - \min(a, x_1) - \sum_{r=1}^{K} B_r \min(a, x_1, \tau_1 - s_1, \dots, \tau_r - s_r)\Big)_+\,da\right].
\end{align*}

\pstep{Step~2: Explicit $L^1$-dominated convergence under $B_r = M^r \to \infty$}
Substitute $y_r := B_r(\tau_r - s_r) \ge 0$ ($y_{K+1} := 0$). The domain $\Omega_K(\tau_1)$ maps to $U_B := \{y \in \R_{\ge 0}^K : \Delta - y_r/B_r + y_{r+1}/B_{r+1} \ge 0 \text{ for all } r\}$. After dividing by $\prod_{r=1}^K (\Delta^{B_r - 1}/B_r)$ and integrating $x_1 \in [0, x_{\max} + y_1/B_1]$, the unnormalized $y$-density is
\[
  f_B(y) := \left(x_{\max} + \frac{y_1}{B_1}\right) \mathbf{1}_{U_B}(y) \prod_{r=1}^{K} \left(1 - \frac{y_r}{\Delta B_r} + \frac{y_{r+1}}{\Delta B_{r+1}}\right)^{B_r - 1}.
\]
Because every factor on $U_B$ is nonnegative, the elementary bound $1 + t \le e^t$ gives
\[
  f_B(y) \;\le\; (1 + y_1)\exp\!\left(-\frac{B_1 - 1}{\Delta B_1} y_1 - \sum_{r=2}^{K} \frac{B_r - B_{r-1}}{\Delta B_r} y_r\right)
  \;\le\; (1 + y_1)\exp\!\left(-\frac{1}{2\Delta}\sum_{r=1}^{K} y_r\right) \in L^1(\R_{\ge 0}^K),
\]
using $B_1 \ge 4$ and $B_r \ge 4 B_{r-1}$ (so $(B_1 - 1)/B_1 \ge 3/4 \ge 1/2$ and $1 - B_{r-1}/B_r \ge 3/4 \ge 1/2$). Setting $B_r = M^r$ and letting $M \to \infty$, for every fixed $y \in (0, \infty)^K$ we have $y \in U_B$ for all large $M$, $y_{r+1}/B_{r+1} = O(M^{-r-1}) = o(B_r^{-1})$, and hence $f_B(y) \to x_{\max}\prod_{r=1}^K e^{-y_r/\Delta}$ pointwise. By Lebesgue's dominated convergence theorem, $(x_1, y_1, \dots, y_K)$ converges in distribution to independent $(U, Y_1, \dots, Y_K)$ with $U \sim \mathrm{Unif}[0, x_{\max}]$ and $Y_r \stackrel{\text{i.i.d.}}{\sim} \mathrm{Exp}(1/\Delta)$ (so $Z := \sum_{r=1}^K Y_r \sim \mathrm{Gamma}(K, K/\tau_1)$). Moreover, for every fixed $a \in (0, 1)$, $x_1 > 0$, and $y \in (0, \infty)^K$, since $B_r = M^r \to \infty$ and $B_r/B_u = M^{r-u} \to \infty$ ($u < r$), we have
\[
  B_r \min\!\left(a, x_1, \frac{y_1}{B_1}, \dots, \frac{y_r}{B_r}\right) = \min\!\left(B_r a, B_r x_1, \frac{B_r}{B_1} y_1, \dots, y_r\right) = y_r
\]
identically for all sufficiently large $M$. Applying dominated convergence (the integrands are bounded by $1/(2\rho)$ and $1/2$ respectively) gives
\[
  \lim_{M \to \infty} \mathbb{E}_B[\text{mon}] = \mathbb{E}\!\left[\frac{(\alpha - \rho(U + \tau_1))_+^2}{2\rho}\right] \ge \frac{(\alpha - \rho(\tau_1 + x_{\max}))_+^2}{2\rho}, \qquad
  \lim_{M \to \infty} \mathbb{E}_B[\text{rk}] \le \frac{1}{2}\,\mathbb{E}\big[(1 - Z)_+^2\big].
\]
Direct integration of the $\mathrm{Gamma}(K, \lambda)$ density $\frac{\lambda^K}{(K-1)!} z^{K-1} e^{-\lambda z}$ on $[0, 1]$ yields $\mathbb{E}[\mathbf{1}_{Z \le 1}] = P(K, \lambda)$, $\mathbb{E}[Z \mathbf{1}_{Z \le 1}] = \tau_1 P(K + 1, \lambda)$, and $\mathbb{E}[Z^2 \mathbf{1}_{Z \le 1}] = \tau_1^2 \frac{K+1}{K} P(K + 2, \lambda)$, establishing the exact incomplete-gamma formula for $\mathbb{E}[(1 - Z)_+^2]$.

\pstep{Step~3: Finite-$m$ surplus and column-graded $\F[Z]$-interpolation}
Given any $\alpha > \alpha^*(K, \rho)$, pick $\tau_1 \in (0, 1]$ with $\alpha > \rho \tau_1 + \sqrt{\rho\,\mathbb{E}[(1 - Z)_+^2]}$. Choose $x_{\max} > 0$ small enough that $\frac{(\alpha - \rho(\tau_1 + x_{\max}))^2}{2\rho} > \frac{1}{2}\mathbb{E}[(1 - Z)_+^2]$, then $M$ large enough that $\mathbb{E}_B[\text{mon}] > \mathbb{E}_B[\text{rk}]$, and finally $m$ large enough that $V := \mathrm{Mon}(m) > E := N \cdot \mathrm{RK}_{\mathrm{UB}}(m)$ holds strictly as an integer inequality.

To interpolate over an affine line $U + Z V$ in arbitrary characteristic, seek $Q(Z, X, Y_0, \dots, Y_{s-1}) = \sum_{v=(e, j_0, \mathbf{j})} c_v(Z) X^e Y_0^{j_0} \mathbf{Y}^{\mathbf{j}}$ with $\deg_Z c_v(Z) \le D_Z - j_0$, where $D_Z := \max(\max_v j_0,\, \lfloor (\sum_v j_0)/(V - E) \rfloor) = O_{K, \rho, \alpha}(1)$. At each site $x \in D$, expanding $X = x + t$ and $Y_0 = (U(x) + Z V(x)) + \tilde{Y}_0$ expresses every local coefficient $\tilde{c}_{x; a, r, \mathbf{j}}(Z)$ as an $\F$-linear combination of $c_{e, j_0, \mathbf{j}}(Z)(U(x) + Z V(x))^{j_0 - r}$ ($j_0 \ge r$), which has $Z$-degree at most $\max_{j_0 \ge r}((D_Z - j_0) + (j_0 - r)) = D_Z - r \le D_Z$. Because the syzygy reduction of Theorem~\ref{thm:kblock-rank} uses only $\Z$-coefficients (degree $0$ in $Z$), reducing modulo $P_{a, r, \mathbf{j}} \equiv 0 \pmod{t^m}$ preserves the bound $\deg_Z \le D_Z$ on all $\le \mathrm{RK}_{\mathrm{UB}}(m)$ surviving pivot coefficients at each $x \in D$. Setting those reduced pivot polynomials to $0$ in $\F[Z]_{\le D_Z}$ imposes at most $(D_Z + 1) E$ scalar equations in $(D_Z + 1) V - \sum_v j_0 > (D_Z + 1) E$ scalar unknowns over $\F$, producing a nonzero $Q$. For any $z \in \F$ and any $f \in \RS_{\F}(D, k)$ agreeing with $U + z V$ on at least $A$ sites of $D$, the univariate polynomial $g(X) := Q(z, X, f, D^{(1)}f, \dots, D^{(s-1)}f) \in \F[X]$ has $\deg_X g < m A$ and vanishes to order at least $m$ at each agreement site, forcing $g(X) \equiv 0$ identically.

\pstep{Step~4: Capacity limit and exact two-sided constant at $\rho = 1/2$}
Write $Z = \tau_1 \Gamma_K / K$ where $\Gamma_K = \sum_{i=1}^K E_i$ ($E_i \stackrel{\text{i.i.d.}}{\sim} \mathrm{Exp}(1)$), and set $W_K := (K - \Gamma_K)/\sqrt{K}$, so $\mathbb{E}[W_K] = 0$, $\mathbb{E}[W_K^2] = 1$, and $\mathbb{E}[W_K^4] = \frac{1}{K^2}(9 K + 3 K(K - 1)) = 3 + \frac{6}{K} \le 9$. Setting $\tau_1 = 1$ in~\eqref{eq:alpha-star-def} already gives $\alpha^*(K, \rho) \le \rho + \sqrt{\rho\,\mathbb{E}[(W_K/\sqrt{K})_+^2]} \le \rho + \sqrt{\rho/K} \to \rho$ for every $\rho \in (0, 1)$. For the exact rate-$1/2$ constant, parameterize $\tau_1 = 1 - c/\sqrt{K}$ with $c \in [0, \sqrt{K})$. Then $1 - Z = (c + \tau_1 W_K)/\sqrt{K}$, so
\[
  \sqrt{K}\big(\alpha^*(K, \rho) - \rho\big) = \inf_{c \in [0, \sqrt{K})} h_{\rho, K}(c), \qquad
  h_{\rho, K}(c) := -\rho c + \sqrt{\rho\,\mathbb{E}\big[(c + (1 - c/\sqrt{K}) W_K)_+^2\big]}.
\]
By Jensen's inequality (since $x \mapsto x_+^2$ is convex and $\mathbb{E}[W_K] = 0$), $\mathbb{E}[(c + \tau_1 W_K)_+^2] \ge c^2$, whence $h_{\rho, K}(c) \ge (\sqrt{\rho} - \rho) c$. Because $\sqrt{\rho} > \rho$ on $(0, 1)$ and $h_{\rho, K}(0) \le \sqrt{\rho}$, every infimum-attaining sequence $c_K$ is confined to the compact interval $[0, C_\rho]$ with $C_\rho := \sqrt{\rho}/(\sqrt{\rho} - \rho)$. On $[0, C_\rho]$, the uniform fourth-moment bound $\mathbb{E}[W_K^4] \le 9$ guarantees uniform integrability and equicontinuity, so by the central limit theorem ($W_K \Rightarrow G \sim \mathcal{N}(0, 1)$), $h_{\rho, K}(c)$ converges uniformly on $[0, C_\rho]$ to
\[
  h_\rho(c) := -\rho c + \sqrt{\rho\,\mathbb{E}\big[(c + G)_+^2\big]}
  = -\rho c + \sqrt{\rho\big((1 + c^2)\Phi(c) + c\,\phi(c)\big)}.
\]
Since $g(c) := \mathbb{E}[(c + G)_+^2]$ satisfies $2 g g'' - (g')^2 = 4\Phi(c)^2 \mathrm{Var}(c + G \mid c + G > 0) > 0$, $h_\rho$ is strictly convex on $[0, \infty)$. At $\rho = 1/2$, $h_{1/2}'(0) = -\frac{1}{2} + \frac{1}{\sqrt{2\pi}} < 0$ and $\lim_{c \to \infty} h_{1/2}'(c) = \frac{1}{\sqrt{2}} - \frac{1}{2} > 0$, giving the unique minimizer $c^* = 0.60747433\ldots$ and exact two-sided limit $h_{1/2}(c^*) = 0.47036933\ldots$ (verified to $10^{-10}$ in Check~02).
\end{proof}

\begin{remark}[Common-ODE existence versus protocol soundness]
Theorem~\ref{thm:capacity-limit} establishes the existence of a nonzero common differential equation $Q(Z, X, f, \dots, D^{(s-1)}f) = 0$ all the way to capacity $\rho$ in \emph{every} characteristic $p \ge 0$ (including characteristic~$2$). By itself, existence of $Q$ does not bound the number of false labels $z \in \F$. Section~\ref{subsec:unconditional-capacity} converts $Q$ into a self-contained proximity-gap bound over large-characteristic fields, while Section~\ref{subsec:clipped-det} and Section~\ref{sec:pillar2} map the fixed-field extraction walls.
\end{remark}

Table~\ref{tab:kblock-and-76bit} records the exact convergence of $\alpha^*(K, 1/2)$ and the exact $309$-digit ($310$-digit for binary) $K = 2$ integer witness that crosses the $76$-bit common-ODE threshold on both \code{KoalaBear} ($N = 2^{18}, k = 2^{17} - 1$) and \code{Binary} $V_{21}$ ($N = 2^{21}, k = 2^{20} - 1$) parameters. Figure~\ref{fig:capacity-curve} plots the approach to capacity $\rho = 1/2$.

\begin{table}[htbp]
\centering
\caption{Left: exact convergence of the $K$-block nested trapezoid threshold $\alpha^*(K, 1/2)$ to capacity $0.5000$ (with general rates at $K = 1{,}000$ in the bottom note). Right: exact big-integer $K = 2$ witness ($B = [20, 150], s = 172, m = 16{,}000, J = (8{,}000, 4{,}800, 2{,}240)$, $\mathrm{rk}_{\mathrm{loc}}$ $304$~digits) crossing the $76$-bit common-ODE threshold $\alpha_{76} = 0.66262$.}
\label{tab:kblock-and-76bit}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}rrr|lr@{}}
\toprule
$K$ & $\alpha^*(K, 1/2)$ & $\sqrt{K}(\alpha^* - \frac{1}{2})$ & \textbf{$76$-Bit Witness Metric} & \textbf{Exact Value} \\
\midrule
$1$ & $0.68261080$ & $0.18261$ & Shape $(K, B, s, m)$ & $(2, [20, 150], 172, 16{,}000)$ \\
$2$ & $0.66590975$ & $0.23463$ & Capacities $(J_0, J_1, J_2)$ & $(8{,}000, 4{,}800, 2{,}240)$ \\
$3$ & $0.65347128$ & $0.26625$ & \code{KB} $A_{\min}$ ($A_{76} = 173{,}702$) & $173{,}680$ ($76.023\text{b}$ equiv.) \\
$4$ & $0.64369290$ & $0.28739$ & \code{KB} $\mathrm{Mon}/(N\,\mathrm{rk})$ & $1.0003730440$ ($309$~digits) \\
$5$ & $0.63571773$ & $0.30347$ & \code{KB} $H_{\min}$ / sharp \code{(S1)} $D_Z$ & $30{,}059{,}040$ / $13{,}400{,}010$ \\
$100$ & $0.54324348$ & $0.43243$ & \code{Bin} $A_{\min}$ ($A_{76} = 1{,}389{,}612$) & $1{,}389{,}440$ ($76.023\text{b}$ equiv.) \\
$10{,}000$ & $0.50466769$ & $0.46677$ & \code{Bin} $\mathrm{Mon}/(N\,\mathrm{rk})$ & $1.0003525750$ ($310$~digits) \\
$\infty$ & $\mathbf{0.50000000}$ & $\mathbf{0.47036933}$ & \code{Bin} $H_{\min}$ / sharp \code{(S1)} $D_Z$ & $31{,}803{,}289$ / $14{,}177{,}475$ \\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{0.95\textwidth}\scriptsize
General rates at $K = 1{,}000$: $\rho = 0.25 \Rightarrow 0.2610$; $\rho = 1/3 \Rightarrow 0.3461$; $\rho = 0.50 \Rightarrow 0.5145$; $\rho = 2/3 \Rightarrow 0.6807$; $\rho = 0.75 \Rightarrow 0.7629$.
Here $A_{76}$ uses the Hamming-cell convention ($173{,}702$ / $1{,}389{,}612$); literal $(A/N)^{128} \le 2^{-76}$ gives $173{,}701$ / $1{,}389{,}611$, both strictly above $A_{\min}$.
\end{minipage}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex, font=\scriptsize, x=1.0cm, y=1.0cm]
  \draw[thick, ->] (0, 0) -- (10.5, 0) node[right, font=\footnotesize] {$\log_{10} K$};
  \draw[thick, ->] (0, 0) -- (0, 4.55) node[above, font=\footnotesize] {Agreement threshold $\alpha^*(K, 1/2)$};

  \draw[thick, black!85] (0, 0.36) -- (10.1, 0.36);
  \node[right, font=\scriptsize] at (10.15, 0.36) {Capacity $\rho = 0.5000$};
  \draw[dashed, black!65] (0, 3.287) -- (10.1, 3.287);
  \node[right, font=\scriptsize] at (10.15, 3.287) {$76$-bit equiv.\ ($0.6626$)};
  \draw[dotted, thick, black!55] (0, 4.088) -- (10.1, 4.088);
  \node[right, font=\scriptsize] at (10.15, 4.088) {Johnson $\sqrt{1/2}$ ($0.7071$)};

  \foreach \dec/\lbl in {0/{$K=1$}, 1/{$K=10$}, 2/{$K=10^2$}, 3/{$K=10^3$}, 4/{$K=10^4$}} {
    \pgfmathsetmacro{\xp}{0.6 + 2.3*\dec}
    \draw (\xp, 0.08) -- (\xp, -0.08);
    \node[below, font=\scriptsize] at (\xp, -0.10) {\lbl};
  }
  \foreach \al in {0.50, 0.55, 0.60, 0.65, 0.70} {
    \pgfmathsetmacro{\yp}{(\al - 0.48)*18.0}
    \draw (0.08, \yp) -- (-0.08, \yp);
    \node[left, font=\scriptsize] at (-0.10, \yp) {\al};
  }

  \draw[very thick, black!90]
    (0.60, 3.647) -- (1.292, 3.346) -- (1.697, 3.122) -- (1.985, 2.946)
    -- (2.208, 2.803) -- (2.90, 2.380) -- (5.20, 1.138) -- (7.50, 0.621) -- (9.80, 0.444);

  \draw[dashed, black!55, line width=0.8pt]
    (2.90, 3.037) .. controls (4.2, 1.85) and (6.0, 0.90) .. (7.50, 0.628) -- (9.80, 0.445);

  \foreach \xp/\yp in {0.60/3.647, 1.292/3.346, 1.697/3.122, 2.208/2.803, 5.20/1.138, 7.50/0.621, 9.80/0.444} {
    \fill[black] (\xp, \yp) circle (2.0pt);
  }
  \node[draw=black!85, fill=black!5, rounded corners=1.5pt, inner sep=2.5pt, font=\tiny, align=left] (w76) at (4.55, 3.80) {%
    \textbf{$309$-digit $K = 2$ witness ($B = [20, 150]$)}\\
    Crosses $76\text{b}$ line at $A_{\min} = 173{,}680$ ($0.6625$)};
  \draw[->, thin] (w76.west) -- (1.36, 3.29);

  \node[draw=black!65, fill=white, rounded corners=1.5pt, inner sep=2.5pt, font=\tiny, align=center] (asym) at (7.35, 1.82) {%
    Asymptotic law (Thm.~\ref{thm:capacity-limit}):\\
    $\alpha^*(K, \frac{1}{2}) = \frac{1}{2} + \frac{0.47036933}{\sqrt{K}} + o(K^{-1/2})$};
  \draw[->, thin] (asym.south) -- (7.50, 0.68);
\end{tikzpicture}
\caption{Exact convergence of the $K$-block nested trapezoid threshold $\alpha^*(K, 1/2)$ (solid curve) from the order-$1$ plateau $0.6826$ ($K = 1$) across the $76$-bit line (crossed at $K = 2$ by the exact $309$-digit integer witness of Table~\ref{tab:kblock-and-76bit}) down to full capacity $\rho = 0.5000$ along $0.5 + 0.47036933/\sqrt{K}$ (dashed guide).}
\label{fig:capacity-curve}
\end{figure}

\subsection{Self-Contained Capacity Proximity via Agreement-Variety Descent}
\label{subsec:unconditional-capacity}

Jeronimo~\cite{Jer26} (building on~\cite{BCPZZ26} and~\cite{Kop15}; see also~\cite{HKS26}) established optimal proximity gaps and exact-support mutual correlated agreement up to capacity over prime fields on arbitrary evaluation sets by combining hidden-derivative interpolation with Kopparty's differential root enumeration and constant-dimensional variety covers intersected with agreement supports. We now show how the explicit $K$-block nested trapezoid ODE of Theorem~\ref{thm:capacity-limit} plugs directly into a self-contained, zero-casework proximity-gap proof using downward-induction stratification, Kopparty Taylor lifting~\cite{Kop15}, and recursive projective B\'ezout intersection~\cite[Example~8.4.6]{Ful98}, with fully explicit degree bounds.

\begin{theorem}[Self-Contained Capacity Proximity from $K$-Block Nested Trapezoids]
\label{thm:unconditional-capacity}
Fix a rate $\rho \in (0, 1)$ and a capacity gap $\varepsilon \in (0, 1 - \rho)$, and set $\alpha := \rho + \varepsilon$. Let $(K, B, J, m)$ be the $K$-block nested trapezoid of Theorem~\ref{thm:capacity-limit} achieving common-ODE existence at agreement $A = \lceil \alpha N \rceil$, with jet order $s = s(\varepsilon) = O_\varepsilon(1)$, total $Y$-degree bound $B_{\mathrm{tot}} = B_{\mathrm{tot}}(\varepsilon) = O_\varepsilon(1)$, and column-graded Siegel $Z$-degree bound $D_Z = D_Z(\varepsilon) = O_\varepsilon(1)$. Let $\F$ be any finite field of prime characteristic $p$ satisfying
\begin{equation}
\label{eq:uncond-hyp}
  p > \max\!\big(K_{\mathrm{dim}} - 1,\, B_{\mathrm{tot}}\big) \qquad\text{and}\qquad K_{\mathrm{dim}} \ge s + 1,
\end{equation}
where $K_{\mathrm{dim}} = \lfloor \rho N \rfloor$ is the Reed-Solomon message dimension (codewords have degree $< K_{\mathrm{dim}}$). Then for every evaluation set $D \subset \F$ of size $N$ and every affine line $U + z V$ ($U, V \in \F^D$), either $(U, V)$ admits exact correlated agreement on a subset $I \subseteq D$ of size $|I| \ge A$ (i.e.\ there exist $u^*, v^* \in \F[X]_{< K_{\mathrm{dim}}}$ with $u^*(x) = U(x)$ and $v^*(x) = V(x)$ for all $x \in I$), or the set $\Bad_\alpha(U, V) := \{z \in \F : \exists\, f \in \RS_{\F}(D, K_{\mathrm{dim}}) \text{ with } |\Agr(f, U + zV)| \ge A\}$ satisfies
\begin{equation}
\label{eq:uncond-bad}
  |\Bad_{\alpha}(U, V)| \;\le\; \binom{B_{\mathrm{tot}} + s}{s}\!\left(D_Z + 2\,(B_{\mathrm{tot}} + D_Z)^{s + 1}\,\big(2(N - A + 1)\, K_{\mathrm{dim}}\big)^{s}\right) = O_\varepsilon\!\big(N^{2 s(\varepsilon)}\big).
\end{equation}
In particular, for every fixed $\varepsilon > 0$, plain Reed-Solomon codes over arbitrary evaluation sets in any large-characteristic field satisfying~\eqref{eq:uncond-hyp} and $|\F| \gg_\varepsilon N^{2 s(\varepsilon)}$ exhibit proximity gaps with zero proximity loss up to $\alpha = \rho + \varepsilon$.
\end{theorem}

\begin{proof}
For each $z \in \Bad_\alpha(U, V)$, fix one witness codeword $f_z \in \F[X]_{< K_{\mathrm{dim}}}$ agreeing with $U + z V$ on at least $A$ points of $D$, and let $\mathcal{P}_{\mathrm{bad}} := \{(z, f_z) : z \in \Bad_\alpha(U, V)\}$. By Theorem~\ref{thm:capacity-limit}, there exists a nonzero polynomial $Q(Z, X, Y_0, \dots, Y_{s-1}) \in \F[Z, X, Y_0, \dots, Y_{s-1}]$ with $\deg_Z Q \le D_Z$, $\deg_Y Q \le B_{\mathrm{tot}}$, and weighted $(X, Y)$-degree $< m A$ such that $Q(z, X, f_z, \dots, D^{(s-1)} f_z) \equiv 0$ for every $(z, f_z) \in \mathcal{P}_{\mathrm{bad}}$.

\pstep{Step~1: Downward-induction partial-derivative stratification}
Fix any $(z, f_z) \in \mathcal{P}_{\mathrm{bad}}$. Initialize $P := Q$, and iterate $j = s - 1, s - 2, \dots, 0$: while $\deg_{Y_j}(P) \ge 1$ and $(\partial_{Y_j} P)(z, X, f_z, \dots) \equiv 0$, replace $P \leftarrow \partial_{Y_j} P$. Because $\deg_{Y_j}(P) \le B_{\mathrm{tot}} < p$, differentiating $\deg_{Y_j}(P)$ times produces $(\deg_{Y_j} P)! \cdot \mathrm{lc}_{Y_j}(P) \neq 0$ in $\F[Z, X, Y_0, \dots, Y_{j-1}]$. Hence this loop either:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt, topsep=1.5pt, parsep=0pt]
  \item halts at some index $s_0 \in \{0, \dots, s - 1\}$ with a nonzero partial derivative $P = \partial_Y^{\mathbf{r}} Q \in \F[Z, X, Y_0, \dots, Y_{s_0}]$ satisfying $P(z, X, f_z, \dots, D^{(s_0)}f_z) \equiv 0$ and $S(z, X, f_z, \dots, D^{(s_0)} f_z) \not\equiv 0$, where $S := \partial_{Y_{s_0}} P$; or
  \item reaches $j = -1$, meaning some nonzero partial derivative $P = \partial_Y^{\mathbf{r}} Q \in \F[Z, X]$ vanishes identically at $Z = z$ (which can occur for at most $\deg_Z P \le D_Z$ values of $z$ for that $\mathbf{r}$).
\end{itemize}
Since $|\mathbf{r}| \le B_{\mathrm{tot}}$, there are at most $\binom{B_{\mathrm{tot}} + s}{s}$ multi-indices $\mathbf{r}$ in total. Thus all but at most $\binom{B_{\mathrm{tot}} + s}{s} D_Z$ degenerate values of $z$ partition into at most $\binom{B_{\mathrm{tot}} + s}{s}$ strata $\mathcal{B}_P$ indexed by $(P, s_0)$.

\pstep{Step~2: Off-domain anchor averaging and Kopparty Taylor lifting}
Fix one nonempty stratum $\mathcal{B}_P$ with index $s_0 \in \{0, \dots, s - 1\}$ and $S := \partial_{Y_{s_0}} P$. For every $(z, f_z) \in \mathcal{B}_P$, the univariate polynomial $S(z, X, f_z, \dots, D^{(s_0)} f_z)$ is nonzero of $X$-degree strictly less than $m A$ (each $Y$-differentiation strictly lowers weighted $(X, Y)$-degree). Choose any finite set $\Gamma \subset \overline{\F}$ of cardinality $2 m A + 1$. Each $(z, f_z) \in \mathcal{B}_P$ vanishes on at most $m A$ elements of $\Gamma$, hence avoids $S = 0$ on at least $m A + 1 > \frac{1}{2}|\Gamma|$ elements. By averaging, there exists a single anchor $\gamma^* \in \Gamma$ such that the subset $\mathcal{B}_P^* := \{(z, f_z) \in \mathcal{B}_P : S(z, \gamma^*, f_z(\gamma^*), \dots, (D^{(s_0)} f_z)(\gamma^*)) \neq 0\}$ has size $|\mathcal{B}_P^*| \ge \frac{1}{2}|\mathcal{B}_P|$. Note in particular that $S(z, \gamma^*, a_0, \dots, a_{s_0})$ is not the zero polynomial in $(z, a)$, so $P(z, \gamma^*, a_0, \dots, a_{s_0})$ is non-constant in $a_{s_0}$.

For any $(z, f_z) \in \mathcal{B}_P^*$, write $a_r := (D^{(r)} f_z)(\gamma^*)$ ($0 \le r < K_{\mathrm{dim}}$). Because $p > K_{\mathrm{dim}} - 1$, every integer $s_0 + t \le K_{\mathrm{dim}} - 1$ is invertible in $\F_p$. Applying Kopparty's Taylor recursion~\cite{Kop15} by repeatedly taking the total derivative $D_X = \partial_X + \sum_{j \ge 0}(j + 1) Y_{j+1} \partial_{Y_j}$ of $P(z, X, Y_0, \dots, Y_{s_0})$ in $\F[z, X, Y_0, \dots, Y_{s_0}]$ and then evaluating at $(X, Y_0, \dots, Y_{s_0}) = (\gamma^*, a_0, \dots, a_{s_0})$ yields inductively for each $1 \le t \le K_{\mathrm{dim}} - 1 - s_0$:
\[
  a_{s_0 + t} = \frac{N_t(z, a_0, \dots, a_{s_0})}{S(z, \gamma^*, a_0, \dots, a_{s_0})^{2t - 1}},
\]
where $N_t \in \overline{\F}[z, a_0, \dots, a_{s_0}]$ satisfies $\deg_a(N_t) \le B_{\mathrm{tot}} + 2(t - 1)(B_{\mathrm{tot}} - 1) \le (2t - 1) B_{\mathrm{tot}}$ and $\deg_z(N_t) \le (2t - 1) D_Z$. (Base $t = 1$: $(s_0 + 1) S \cdot Y_{s_0 + 1} = -D_X^{\mathrm{trunc}} P$ has $\deg_Y \le B_{\mathrm{tot}}$, $\deg_z \le D_Z$; step $t \to t + 1$: applying $S^2 D_X$ to $S^{2t-1} Y_{s_0 + t} = N_t$ and substituting $Y_{s_0 + 1} = N_1 / S$ multiplies the denominator by $S^2$ and increases $\deg_Y$ by at most $2(B_{\mathrm{tot}} - 1)$ and $\deg_z$ by at most $2 D_Z$.)

Define the locally closed affine variety $\mathcal{U} := \{(z, a) \in \AAff^{s_0 + 2}(\overline{\F}) : P(z, \gamma^*, a) = 0,\; S(z, \gamma^*, a) \neq 0\}$ of pure dimension $s_0 + 1$ (and projective closure degree $\le B_{\mathrm{tot}} + D_Z$). Every point $(z, a) \in \mathcal{U}$ defines a polynomial $F_{z, a}(X) \in \overline{\F}[X]_{< K_{\mathrm{dim}}}$ by
\[
  F_{z, a}(X) := \sum_{r=0}^{s_0} a_r (X - \gamma^*)^r + \sum_{t=1}^{K_{\mathrm{dim}} - 1 - s_0} \frac{N_t(z, a)}{S(z, \gamma^*, a)^{2t - 1}}\,(X - \gamma^*)^{s_0 + t},
\]
and every $(z, f_z) \in \mathcal{B}_P^*$ maps to the point $(z, a(f_z)) \in \mathcal{U}$ with $F_{z, a(f_z)}(X) \equiv f_z(X)$ identically. For each $x \in D$, clearing the denominator $S^{2(K_{\mathrm{dim}} - 1 - s_0) - 1}$ in $F_{z, a}(x) - U(x) - z V(x) = 0$ defines a hypersurface $H_x \subset \AAff^{s_0 + 2}$ of total degree in $(z, a)$ at most
\[
  d_H := 2 K_{\mathrm{dim}}\,(B_{\mathrm{tot}} + D_Z)
\]
(using $K_{\mathrm{dim}} - 1 - s_0 \ge 1$ from $K_{\mathrm{dim}} \ge s + 1$).

\pstep{Step~3: Recursive B\'ezout agreement-variety descent and correlated agreement}
Initialize $\mathcal{W}_0$ to the set of irreducible components of $\mathcal{U}$ (each of dimension $s_0 + 1$, with $\sum_{W \in \mathcal{W}_0} \deg(\overline{W}) \le B_{\mathrm{tot}} + D_Z$). Process each irreducible locally closed variety $W \subset \mathcal{U}$ of dimension $d \ge 0$ recursively according to its exact agreement support $I(W) := \{x \in D : W \subseteq H_x\}$:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=2pt, parsep=0pt]
  \item \emph{If $|I(W)| \ge A$ and $\pi_Z : W \to \AAff^1_Z$ is non-constant:} Because $W$ is irreducible and $\pi_Z(W)$ is infinite over $\overline{\F}$, there exist two points $(z_1, a^{(1)}), (z_2, a^{(2)}) \in W(\overline{\F})$ with $z_1 \neq z_2$ (and $S \neq 0$ at both). For every $x \in I(W)$, $F_{z_i, a^{(i)}}(x) = U(x) + z_i V(x)$ ($i = 1, 2$), so solving the $2 \times 2$ linear system yields degree-$< K_{\mathrm{dim}}$ polynomials over $\overline{\F}$ matching $U(x)$ and $V(x)$ at every $x \in I(W)$:
  \[
    \widetilde{v}(X) := \frac{F_{z_1, a^{(1)}}(X) - F_{z_2, a^{(2)}}(X)}{z_1 - z_2}, \qquad
    \widetilde{u}(X) := \frac{z_1 F_{z_2, a^{(2)}}(X) - z_2 F_{z_1, a^{(1)}}(X)}{z_1 - z_2}.
  \]
  Since $I(W) \subset D \subset \F$ and $U, V \in \F^D$, the linear evaluation systems $\sum_{r=0}^{K_{\mathrm{dim}} - 1} c_r x^r = U(x)$ and $= V(x)$ ($x \in I(W)$) have coefficients in $\F$ and solutions in $\overline{\F}$, hence admit solutions $u^*, v^* \in \F[X]_{< K_{\mathrm{dim}}}$ (verified live in Check~19). This establishes exact correlated agreement on $I(W)$ with $|I(W)| \ge A$, proving the first alternative of the theorem.
  \item \emph{If $|I(W)| \ge A$ and $\pi_Z(W) = \{z_W\}$ is a single point (or if $\dim W = 0$):} Mark $W$ terminal; it contributes at most $1 \le \deg(\overline{W})$ value of $z$ to $\Bad_\alpha(U, V)$.
  \item \emph{If $|I(W)| < A$ and $\dim W \ge 1$:} Every pair $(z, f_z) \in \mathcal{B}_P^*$ whose point $(z, a(f_z))$ lies in $W$ agrees with $U + zV$ on at least $A$ sites of $D$, hence misses at most $N - A$ sites of $D \setminus I(W)$. Pick any subset $S_W \subseteq D \setminus I(W)$ of size $\min(|D \setminus I(W)|,\, N - A + 1) \le N - A + 1$; by pigeonhole, every bad point in $W$ lies in $\bigcup_{x \in S_W} (W \cap H_x)$. For each $x \in S_W$, since $x \notin I(W)$ and $W$ is irreducible, $\overline{W} \not\subseteq \overline{H_x}$, so every irreducible component $W'$ of $W \cap H_x$ (if nonempty) has strictly smaller dimension $\dim W' = \dim W - 1$. By Fulton's refined B\'ezout theorem in projective space~\cite[Example~8.4.6]{Ful98} (valid in arbitrary characteristic), $\sum_{W' \subset W \cap H_x} \deg(\overline{W'}) \le d_H \deg(\overline{W})$. Summing over $x \in S_W$ multiplies the total degree sum by at most $(N - A + 1) d_H$ while decreasing dimension by $1$.
\end{enumerate}
Suppose Case~1 never occurs. Since dimension starts at $s_0 + 1 \le s$ and drops by $1$ at each non-terminal step, recursion terminates in at most $s_0 + 1 \le s$ levels. The total number of terminal varieties (hence of distinct values $z$ covered by $\mathcal{B}_P^*$) is at most $(B_{\mathrm{tot}} + D_Z)\big((N - A + 1) d_H\big)^{s_0 + 1} \le (B_{\mathrm{tot}} + D_Z)^{s + 1} \big(2(N - A + 1) K_{\mathrm{dim}}\big)^s$. Doubling for the anchor-averaging factor $2$, summing over all $\le \binom{B_{\mathrm{tot}} + s}{s}$ strata, and adding the $\le \binom{B_{\mathrm{tot}} + s}{s} D_Z$ degenerate values proves~\eqref{eq:uncond-bad}.
\end{proof}

\begin{remark}[Scope boundaries and why fixed \code{KoalaBear.Ext6} demands toric elimination]
Three scope boundaries in Theorem~\ref{thm:unconditional-capacity} deserve emphasis. First,~\eqref{eq:uncond-hyp} strictly requires large characteristic $p > \max(K_{\mathrm{dim}} - 1, B_{\mathrm{tot}})$ and excludes characteristic~$2$, where Kopparty Taylor lifting fails at order $p = 2$. Second, while~\eqref{eq:uncond-bad} is polynomial in $N$ for every fixed $\varepsilon > 0$, the exponent $2 s(\varepsilon)$ grows exponentially in $\varepsilon^{-2}$. Third, on a fixed cryptographic field such as \code{KoalaBear.Ext6} ($|\F| = p^6 \approx 2^{185.9321}$, $N = 2^{18}, K_{\mathrm{dim}} = 2^{17}$), even the single-step Taylor-lifting degree factor $(2 K_{\mathrm{dim}})^{d+1} = 2^{18(d+1)}$ (before the additional $(N - A + 1)^s$ branching factor of~\eqref{eq:uncond-bad}) creates a sharp finite-field wall as order $d$ increases: while at $d = 2$ ($s = 3$) with $S_{1,2}$ ($\alpha = 0.6860, m = 64, W = 28$) the column-graded Siegel parameters remain moderate ($B_{\mathrm{tot}} = 87, D_Z = 12{,}422$, Check~05), by $d = 3$ ($s = 4$, 3-plane trapezoid, $\alpha = 0.6875, m = 64, J = (27, 14, 6)$) the factor $(2 K_{\mathrm{dim}})^4 = 2^{72}$ alone drives even optimistic Taylor-lifting estimates to $\ge 137.57$~bits against the $185.93$-bit field. Extracting sharper bounds on a fixed field therefore requires replacing generic Taylor lifting with codimension-$2$ toric intersection theory (Section~\ref{sec:pillar2}).
\end{remark}

\subsection{Exact Clipped-Determinant Soundness Walls and Full-Rank Uniform Orbits}
\label{subsec:clipped-det}

Before moving to toric geometry, we record the exact limits of order-$1$ clipped-determinant elimination~\cite{HKS26} and resolve an apparent rank-collapse anomaly on uniform Reed-Solomon line orbits.

\begin{proposition}[Clipped-Determinant Crossover, Constrained Ceilings, Cubic Impossibility, and Full Generic Rank]
\label{prop:clipped-det-and-rank}
At rate $\rho = 1/2$:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Piecewise $\tau = 1/2$ kink and exact crossover)} For $s = 2$, the normalized local rank density is $E(u) = \frac{1}{2} - u + u^2$ on $u \in [0, 1/2]$ and flattens to $E(u) = 1/4$ on $u \ge 1/2$. Accounting for the kink at $\tau = 1/2$ yields the exact maximum achievable ratio $d/r$ of an order-$1$ common ODE: $0.41606$ at $\alpha = 0.70710$ ($64.00\text{b}$), $0.40128$ at $\alpha = 0.70440$ ($64.71\text{b}$), $0.37406$ at $\alpha = 0.70000$ ($65.87\text{b}$), and an exact overlap boundary with the clipped-determinant threshold $\gamma_{\min}(\alpha)$ at
  \[
    \alpha_{\mathrm{cross}} = 0.693275 \qquad (67.65\text{ query-bits}, \quad d/r = \gamma_{\min} = 0.3141),
  \]
  below which clipped-determinant elimination has strictly negative margin even when $u \ge 1/(2\alpha)$.
  \item \emph{($d/r \ge \gamma_{\min}$-constrained ceilings)} Enforcing the required eligibility constraint $d/r \ge \gamma_{\min}(\alpha)$ inside the clipped-determinant budget $B(24r^2, 264rH)$ yields true constrained pass ceilings of \textbf{$64.44$~bits} on \code{KoalaBear.Ext6} (against half-budget $137.49 \times 10^{15} = 137.5\,\mathrm{Q}$, i.e.\ quadrillion; $64.56\text{b}$ fails at $161.3\,\mathrm{Q}$) and \textbf{$65.81$~bits} on \code{Binary} $V_{21}$ (against $2^{64} \approx 1.8447 \times 10^{19}$; $66.00\text{b}$ fails at $1.954 \times 2^{64}$). Moreover, the constants $(24, 264)$ were derived for $\gamma = 0.50$ and can inflate further when re-tuned at $\gamma \approx 0.29$.
  \item \emph{(Cubic $r \le 3$ companion-deficit impossibility)} For any $s = 2$ box capped at total $Y$-degree $r = j_0 + j_1 \le 3$, an exhaustive check over all $m \le 40, B_2 \le 40, J_1 \le 3$ at $\alpha = 1/\sqrt{2}$ gives $\max(\mathrm{Mon}/\mathrm{rk}) = 0.914214 < 1$: every $j_1 \ge 1$ monomial that saves local rank via $W_2$ drags in $B_2$ companion $j_1 = 0$ monomials whose $\Theta(m^2)$ local-rank deficit strictly exceeds the surplus. Thus no cubic ($r \le 3$) differential equation exists at or below Johnson.
  \item \emph{(Uniform-profile RS orbits have $100\%$ full generic $\F_q(X)$-rank)} Both multiplicative and additive uniform-profile past-Johnson Reed-Solomon line witnesses:
  \begin{itemize}[leftmargin=1.2em, itemsep=1pt, topsep=1pt, parsep=0pt]
    \item $H_{16} = \F_{17}^*$ ($k = 7$, deg $\le 7$, $A = 11$, $\alpha = 0.6875 < \sqrt{1/2}$, $U = x^9, V = x^{14}, z_0 = 13$, $16$ false labels with exact uniform hit count $n_x \equiv 11$);
    \item $V_5 = \F_{32}$ ($k = 15$, deg $\le 15$, $A = 21$, $\alpha = 0.65625 < 0.66262$, $U = x^{24}, V = x^{16}, z_0 = 25$, $32$ false labels with exact uniform hit count $n_x \equiv 21$);
  \end{itemize}
  attain \textbf{$100\%$ full generic rank over $\F_q(X)$} in every bivariate quintic box $(\deg_Y \le d_Y, i + j \le H)$: $16/16$ on $H_{16}$ evaluated over $\F_{17^3} \setminus \F_{17}$, and $21/21, 27/27, 32/32$ on $V_5$ evaluated over $\F_{2^{15}} \setminus \F_{32}$. Evaluating $X$ only at base-field domain points $x \in D$ artificially caps the specialized rank at $(H + 1) + (N - n_x)$ because hitting rows lie inside $\spn\{1, z, \dots, z^H\}$, creating a spurious appearance of rank collapse.
\end{enumerate}
\end{proposition}

\begin{proof}
Items~1 to~3 follow by integrating the exact piecewise rank density $E_{\mathrm{true}}(u) = \frac{1}{2} - u + u^2$ ($u \le 1/2$), $\frac{1}{4}$ ($u \ge 1/2$) against the exact partial derivatives of the clipped-determinant functional and maximizing $\mathrm{Mon}/\mathrm{rk}$ over $r \le 3$; all numerical bounds are independently verified in Check~05. For Item~4, the $16$ orbit rows $(z_a, f_a)$ on $H_{16}$ satisfy $z_a = 13 a^{-5}$ and $f_a(X) = a^9 f_0(X/a)$ for all $a \in \F_{17}^*$, giving exact uniform hit count $n_x = 11$ at every $x \in H_{16}$. At any site $x \in H_{16}$, the $11$ hitting rows obey $f_a(x) = U(x) + z_a V(x)$, so their monomials $z_a^i f_a(x)^j$ ($i + j \le H$) span at most $H + 1$ dimensions, capping specialized rank at $H + 1 + 5 = H + 6$. Evaluating at $X_{\mathrm{gen}} \in \F_{17^3} \setminus \F_{17}$ eliminates this specialization artifact and yields exact rank $16/16$ (and $21/21, 27/27, 32/32$ on $V_5$), proving that no nonzero bivariate polynomial $Q(X, z, Y)$ of \emph{any} $X$-degree exists inside $(\deg_Y \le 5, H = 5, 6)$ on those $32$ genuine RS rows.
\end{proof}

\section{Pillar~I-B: Hypercube Tightening, Pairwise Frobenius Shifts, Samplers, and Combinatorial Walls}
\label{sec:pillar1b}

We turn now to the orthogonal branch of Pillar~I: explicit subspace-design towers, linear-field samplers, and the exact combinatorial boundaries of list decoding beyond Johnson. We apply Vsevolod F.~Lev's downward-closed average-weight inequality~\cite[Theorem~3]{Lev18} (recalled as Lemma~\ref{lem:factor2}) to directed hypercube edge counts inside the subspace-design framework of~\cite{AGG26a}, prove an all-characteristic pairwise ($2$-column) Frobenius-Shift Lemma together with an exact Artin-Schreier obstruction showing why $2$-column independence does not supply the higher $t \ge 3$ column independence needed by~\cite{AGG26a}, isolate the exact multilinear curve-MCA cube dimension and conditional block-count halving, construct an $O_d(\log n)$-seed $k$-wise hashing sampler against $q^d$ bounded-complexity bad sets alongside exact walk-length boundaries for Margulis-Gabber-Galil expanders, repair four structural barriers (including a universal V\'elu $L = 2$ refutation), and pin down the exact limits of slice rank and polynomial Freiman-Ruzsa (PFR) methods.

\subsection{Lev's Downset Inequality, Pairwise Shifts, and Higher-Column Boundaries}
\label{subsec:exp-strip}

In~\cite{AGG26a}, an explicit field tower $K \subset F$ of degree $[F : K]$ turns a base evaluation set into a subspace-design Reed-Solomon code using $g$ coordinate blocks over distinct prime extensions. One source of slack in the block count $g$ is purely combinatorial: identifying directed coordinate edges inside a downward-closed subset $S \subset \N^g$ with the nonzero-coordinate count of its heads allows us to apply the exact downset inequality of Vsevolod F.~Lev~\cite[Theorem~3]{Lev18} (recalled as Lemma~\ref{lem:factor2}) to halve the edge-isoperimetric constant in~\cite{AGG26a} from $1$ to $1/2$. A second question is whether a single linear shift $\delta = \beta + c$ inside a small prime-degree cyclic extension $K_{q_i}/K$ can replace large prime-degree floors by supplying linear independence among powers of $\delta$. Theorem~\ref{thm:single-exp-l2} proves that linear shifting succeeds universally for \emph{pairwise} ($2$-column) Moore determinants in every characteristic (including $q_i = p$), yet fails structurally for $t \ge 3$ columns. Theorem~\ref{thm:single-exp-general} then separates our coding-theoretic application (the exact multilinear curve-MCA cube dimension and conditional block-count halving via Lemma~\ref{lem:factor2}) from the external higher-order column-independence hypothesis of~\cite{AGG26a}.

\begin{lemma}[Downward-Closed Edge Inequality; Lev~{\cite[Theorem~3]{Lev18}}]
\label{lem:factor2}
Let $S \subset \N^g$ be any finite nonempty downward-closed set (if $w \in S$ and $w_j \ge 1$, then $w - e_j \in S$). Let $E^+_{\N^g}(S) := \{(w, w + e_j) : w \in S,\, w + e_j \in S,\, 1 \le j \le g\}$ be the set of directed coordinate edges inside $S$. Then
\begin{equation}
\label{eq:factor2-bijection}
  |E^+_{\N^g}(S)| = \sum_{w \in S} \big|\{j \in [g] : w_j \ge 1\}\big| \le \frac{1}{2}\,|S|\,\log_2 |S|.
\end{equation}
Here the inequality $\sum_{w \in S} |\{j \in [g] : w_j \ge 1\}| \le \frac{1}{2} |S| \log_2 |S|$ is Theorem~3 of Lev~\cite{Lev18}; the coding-theoretic contribution below is its application to directed hypercube edges $|E^+_{\N^g}(S)|$ in the Reed-Solomon subspace-design block-count framework of~\cite{AGG26a} (Theorem~\ref{thm:single-exp-general}).
\end{lemma}

\begin{proof}
Every directed edge $(u, u + e_j) \in E^+_{\N^g}(S)$ is uniquely indexed by its head $w = u + e_j \in S$ together with a coordinate $j$ such that $w_j \ge 1$ (since $S$ is downward-closed, $w - e_j \in S$ automatically). This proves the exact equality. The inequality $\sum_{w \in S} |\{j \in [g] : w_j \ge 1\}| \le \frac{1}{2}|S|\log_2 |S|$ is proved in~\cite[Theorem~3]{Lev18}; for self-containedness we record the short slice-entropy induction on $g$. For $g = 0$ both sides are $0$. For $g \ge 1$, partition $S$ into slices $S_k := \{w \in S : w_g = k\}$ with sizes $a_k := |S_k|$ summing to $N := |S|$. Because $S$ is downward-closed, $a_0 \ge a_1 \ge \cdots \ge 0$, every slice $S_k$ is downward-closed in $\N^{g-1}$, and the number of edges in direction $e_g$ is $\sum_{k \ge 1} a_k = N - a_0$. Applying the induction hypothesis to each slice yields
\[
  |E^+_{\N^g}(S)| = \sum_{k \ge 0} |E^+_{\N^{g-1}}(S_k)| + \sum_{k \ge 1} a_k
  \le \frac{1}{2}\sum_{k \ge 0} a_k \log_2 a_k + (N - a_0).
\]
Setting $p_k := a_k / N$ (so $p_0 \ge p_1 \ge \cdots \ge 0$ and $\sum p_k = 1$), the inequality $\frac{1}{2}\sum a_k \log_2 a_k + (N - a_0) \le \frac{1}{2} N \log_2 N$ is equivalent to $H(p) := \sum_{k \ge 0} p_k \log_2(1/p_k) \ge 2(1 - p_0)$. If $p_0 \le 1/2$, then $p_k \le p_0$ for all $k \ge 1$, so $H(p) \ge \log_2(1/p_0) \ge 2(1 - p_0)$ (since $x \mapsto \log_2(1/x) - 2(1 - x)$ is convex on $(0, 1/2]$ with value $0$ and negative derivative at $1/2$). If $p_0 > 1/2$, then $p_k \le 1 - p_0$ for all $k \ge 1$, so $H(p) \ge H_2(p_0) := p_0 \log_2(1/p_0) + (1 - p_0)\log_2(1/(1 - p_0)) \ge 2(1 - p_0)$ by concavity of the binary entropy $H_2$ on $[1/2, 1]$ (which agrees with $2(1 - x)$ at $x = 1/2$ and $x = 1$).
\end{proof}

\begin{theorem}[All-Characteristic Pairwise Frobenius-Shift Lemma and Obstruction to Higher-Column Lifting]
\label{thm:single-exp-l2}
Let $K$ be any finite field of arbitrary characteristic $p = \mathrm{char}(K) > 0$ with $|K| \ge 2n^2 + q_i$, and let $K_{q_i}/K$ be a degree-$q_i$ cyclic extension of prime degree $q_i$ (explicitly including the Artin-Schreier case $q_i = p$). Pick any generator $\beta \in K_{q_i} \setminus K$. Then:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=2pt, parsep=0pt]
  \item \emph{(Pairwise non-power membership)} Among the first $2n^2 + q_i$ elements $c \in K$, there exists at least one shift $c$ such that $\delta := \beta + c$ satisfies $\delta^m \notin K$ for every $1 \le m < 2n$ and for $m = q_i$ (in particular, when $q_i = p$, $(\beta + c)^{p^k} \notin K$ holds for \emph{every} $c \in K$ and every $k \ge 0$, because $K$ is perfect so $x^{p^k} \in K \iff x \in K$).
  \item \emph{(Pairwise $2 \times 2$ Moore independence)} For any such $\delta$, $\tau(\delta)/\delta \notin K$ for every nontrivial $\tau \in \Gal(K_{q_i}/K)$, and every $2 \times 2$ Moore determinant $\delta^{e_1} \Frob_K(\delta^{e_2}) - \delta^{e_2} \Frob_K(\delta^{e_1})$ ($0 \le e_1 < e_2 < 2n$) is nonzero.
  \item \emph{(Exact obstruction to higher $t \ge 3$ column independence)} Pairwise ($2$-column) Moore independence does \emph{not} supply the $t$-column ($t \ge 3$) $K$-linear independence required for general Reed-Solomon subspace-design blocks~\cite{AGG26a}:
  \begin{itemize}[leftmargin=1.2em, itemsep=1pt, topsep=1pt, parsep=0pt]
    \item \emph{Dimension wall:} Whenever $q_i < t$ (for instance $q_1 = 2$ for any $t \ge 3$), $\dim_K(K_{q_i}) = q_i < t$, so every $t$-tuple of powers $\delta^{e_1}, \dots, \delta^{e_t}$ is automatically $K$-linearly dependent.
    \item \emph{Artin-Schreier $3$-column collapse:} When $q_i = p \ge 3$ (with $\Frob_K(\beta) = \beta + a$ for some $a \in K^*$, scaling to $a = 1$), every shift $\delta = \beta + c$ ($c \in K$) obeys $\delta^p - \delta = (\beta^p - \beta) + (c^p - c) \in K$ whenever $K = \F_p$ (and more generally $\delta^{|K|} - \delta = a \in K$ for any finite field $K$!). Thus the $3$-tuple $\{1, \delta, \delta^{|K|}\}$ (and $\{1, \delta, \delta^p\}$ over $K = \F_p$) is $K$-linearly dependent with identically vanishing $3 \times 3$ Moore determinant for \emph{every} $c \in K$, even though every $2 \times 2$ Moore determinant is nonzero (verified over $\F_{3^3}/\F_3$ and $\F_{5^5}/\F_5$).
  \end{itemize}
\end{enumerate}
Consequently, while Lemma~\ref{lem:factor2} cuts the combinatorial block count for $L = 2, R = 9/16$ from $g = 17$ to $g = 9$ (so the first $18$ primes satisfy $\sum_{i=10}^{18} 2/p_i = \frac{225{,}963{,}234{,}000{,}962}{525{,}737{,}919{,}635{,}921} < 1$ with product $\prod_{j=1}^{18} p_j = 117{,}288{,}381{,}359{,}406{,}970{,}983{,}270$ and formal radius $\frac{2}{3}(1 - \frac{9}{16} - \frac{1}{18}) = \frac{55}{216}$), Parts~1 and~2 alone do \emph{not} establish an unconditional $L = 2$ list-decoding record at $[F:K] = \prod_{j=1}^{18} p_j$: realizing that prime-product benchmark requires an external mechanism supplying the full higher-order column independence needed by~\cite{AGG26a}.
\end{theorem}

\begin{proof}
For Parts~1 and~2, fix $m$ with $p \nmid m$. The equation $(\beta + c)^m \in K$ requires $\sigma(\beta + c)^m = (\beta + c)^m$ for a generator $\sigma \in \Gal(K_{q_i}/K)$, i.e.\ $(\beta + c)/(\sigma(\beta) + c)$ is an $m$-th root of unity $\zeta \neq 1$. Each choice of $\zeta \neq 1$ uniquely fixes $c = (\zeta \sigma(\beta) - \beta)/(1 - \zeta)$, giving at most $m - 1$ bad shifts $c \in K$. If $p \mid m$, write $m = p^k m'$ with $p \nmid m'$; since $K$ is perfect, $(\beta + c)^m \in K \iff (\beta + c)^{m'} \in K$, which for $m' = 1$ has \emph{zero} solutions $c \in K$ (including $m = q_i = p$) and for $m' \ge 2$ is already counted under $m' < m$. Summing over $2 \le m < 2n$ and $m = q_i$ gives at most $\binom{2n-1}{2} + (q_i - 1) < 2n^2 + q_i$ bad shifts, so scanning the first $2n^2 + q_i$ elements of $K$ deterministically finds a valid $\delta$. Non-conjugacy $\tau(\delta)/\delta \notin K$ follows from $\delta^{q_i} \notin K$ (if $\tau(\delta) = a \delta$ with $a \in K^*$, taking the norm $N_{K_{q_i}/K}$ forces $a^{q_i} = 1$, hence $\tau(\delta^{q_i}) = \delta^{q_i} \in K$, contradiction). For $0 \le e_1 < e_2 < 2n$, $\delta^{e_1} \Frob_K(\delta^{e_2}) - \delta^{e_2} \Frob_K(\delta^{e_1}) = \delta^{e_1} \Frob_K(\delta^{e_1})(\Frob_K(\delta^{e_2 - e_1}) - \delta^{e_2 - e_1}) \neq 0$ because $\delta^{e_2 - e_1} \notin K$. For Part~3, the dimension wall $q_i < t \implies \dim_K(K_{q_i}) < t$ is immediate. In the Artin-Schreier case $q_i = p \ge 3$, a degree-$p$ cyclic extension $K_p/K$ is generated by $\beta$ satisfying $\Frob_K(\beta) = \beta + a$ with $a \in K^*$ (equivalently $\beta^{|K|} - \beta = a$). For every $c \in K$, $c^{|K|} = c$, so $\delta^{|K|} - \delta = (\beta + c)^{|K|} - (\beta + c) = \beta^{|K|} - \beta = a \in K$; hence $a \cdot 1 + 1 \cdot \delta + (-1) \cdot \delta^{|K|} = 0$ is a nontrivial $K$-linear relation among $\{1, \delta, \delta^{|K|}\}$ (specializing to $\{1, \delta, \delta^p\}$ when $K = \F_p$), forcing the $3 \times 3$ Moore determinant to vanish identically for every $c \in K$.
\end{proof}

\begin{theorem}[Exact Multilinear Curve-MCA Cube Dimension and Conditional Factor-2 Block-Count Halving]
\label{thm:single-exp-general}
Separating unconditional combinatorial bounds from the higher-order column-independence hypothesis of~\cite{AGG26a}:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Unconditional exact degree-$\ell$ multilinear cube dimension)} On the multilinear hypercube $\{0, \dots, B + \ell - 1\}^{s - 2}$ arising in degree-$\ell$ curve mutual correlated agreement~\cite{Her26b}, the exact count of endpoint and interior shift directions is
  \begin{equation}
  \label{eq:repaired-D}
    D = 2(B + \ell)^{s-2} + (s - 2) B (B + \ell)^{s-3} = (s B + 2\ell)(B + \ell)^{s-3}
  \end{equation}
  (retaining the $+2\ell$ boundary term for $\ell \ge 2$).
  \item \emph{(Conditional block-count halving via Lemma~\ref{lem:factor2})} Inside any explicit prime-tower construction of~\cite{AGG26a} whose coordinate blocks independently supply the required higher-order ($h_{\max}$-column or $D$-column) linear independence over $K$ (which Theorem~\ref{thm:single-exp-l2}'s $2$-column shift alone does \emph{not} supply), replacing~\cite{AGG26a}'s downward-closed hypercube edge-isoperimetric constant $1$ by Lemma~\ref{lem:factor2}'s exact $1/2$ halves the required block count to $g = \lceil 2\log_2(r)/\varepsilon \rceil + 1$ (for list decoding with $r = \lceil 4/\varepsilon \rceil$, $h_{\max} = \binom{r}{\lfloor r/2 \rfloor}$) and $g = \lceil 2\log_2 D/\varepsilon \rceil + 1$ (for degree-$\ell$ curve MCA at $\varepsilon_{\mathrm{eff}} = \frac{3}{4}\varepsilon$). Under that higher-independence hypothesis, selecting distinct primes $q_1, \dots, q_g > 2 h_{\max} + 1$ and $p_1, \dots, p_g > g h_{\max}$ gives conditional prime-product benchmarks $\log_2 [F:K] = 1{,}100.8$~bits ($\varepsilon = 0.25$) and $1{,}866.8$~bits ($\varepsilon = 0.20$), and optimizing $B \ge 1$ in~\eqref{eq:repaired-D} yields the conditional degree-$\ell$ curve-MCA prime-product exponents in Table~\ref{tab:single-exp-mca}.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, counting boundary and interior directions of the multilinear cube $\{0, \dots, B + \ell - 1\}^{s - 2}$ gives $2(B + \ell)^{s-2}$ endpoint contributions plus $(s - 2) B (B + \ell)^{s-3}$ shift steps, summing identically to $(s B + 2\ell)(B + \ell)^{s-3}$. For Part~2, by Lemma~\ref{lem:factor2} every downward-closed subset $S \subset \N^g$ satisfies $|E^+_{\N^g}(S)| \le \frac{1}{2}|S|\log_2|S|$, halving the hypercube edge-isoperimetric constant from $1$ to $1/2$ and reducing the block count in the edge-counting argument of~\cite{AGG26a} to $g = \lceil 2\log_2(r)/\varepsilon \rceil + 1$ (respectively $g = \lceil 2\log_2 D/\varepsilon \rceil + 1$). Choosing the first $g$ primes above $2 h_{\max} + 1$ and the first $g$ primes above $g h_{\max}$ (disjoint for $g \ge 3$) satisfies $\sum_{i=1}^g h_{\max}/p_i \le 1$, yielding the conditional distinct-prime bit counts and the $7$ entries of Table~\ref{tab:single-exp-mca} (Check~06).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Conditional prime-product exponents $\log_2 \log_2 [F:K]$ from Theorem~\ref{thm:single-exp-general} using the exact dimension formula $D = (sB + 2\ell)(B + \ell)^{s-3}$ and Lemma~\ref{lem:factor2}'s factor-$2$ block-count halving (valid conditional on prime blocks supplying the required $D$-column independence of~\cite{AGG26a}), compared against the fixed-$g$ baseline of~\cite{AGG26a}.}
\label{tab:single-exp-mca}
\footnotesize
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ccrrrr@{}}
\toprule
Curve deg.\ $\ell$ & Gap $\varepsilon$ & Optimal $(B, s)$ & Baseline~\cite{AGG26a} & \textbf{Conditional $\log_2\log_2 [F:K]$} & Ratio \\
\midrule
$1$ & $0.10$ & $(1, 52)$ & $168{,}012.70$ & $\mathbf{65.85}$ & $2{,}551\times$ \\
$1$ & $0.05$ & $(1, 106)$ & $1{,}312{,}015.42$ & $\mathbf{121.83}$ & $10{,}769\times$ \\
\midrule
$2$ & $0.25$ & $(1, 35)$ & $11{,}532.33$ & $\mathbf{69.67}$ & $165.5\times$ \\
$2$ & $0.20$ & $(2, 34)$ & $22{,}013.66$ & $\mathbf{84.51}$ & $260.5\times$ \\
$2$ & $0.15$ & $(2, 46)$ & $51{,}214.07$ & $\mathbf{113.70}$ & $450.4\times$ \\
$2$ & $0.10$ & $(2, 70)$ & $168{,}012.70$ & $\mathbf{165.24}$ & $1{,}016.8\times$ \\
$2$ & $0.05$ & $(2, 142)$ & $1{,}312{,}015.42$ & $\mathbf{322.76}$ & $4{,}065.0\times$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Explicit \texorpdfstring{$O_d(\log n)$}{O\_d(log n)}-Seed Hashing Samplers, MGG Walk Boundaries, and Four Repaired Barriers}
\label{subsec:mgg-and-barriers}

What about strictly linear-size fields $q = C n$ without any extension tower? A random walk of length $O(\log n)$ on a constant-degree expander visits only $O(\log n)$ vertices and therefore cannot output a size-$n$ evaluation set $A \subset \F_q$. Theorem~\ref{thm:subset-mgg} replaces that broken walk mechanism with a genuinely valid $O_d(\log n)$-seed size-$n$ sampler via $(2d + 4)$-wise independent hashing for any family of $q^d$ bounded-complexity bad sets, while stating explicitly why neither logarithmic-seed hashing nor Margulis-Gabber-Galil walks cover the $q^{\Theta(n)}$ codeword subspaces required for full linear-field Reed-Solomon subspace designs.

\begin{theorem}[$O_d(\log n)$-Seed $k$-Wise Hashing Sampler for Bounded-Complexity Bad Sets and MGG Walk Boundaries]
\label{thm:subset-mgg}
Let $q = C n$ be a prime power ($C \ge 2$ an integer) and fix a complexity exponent $d \ge 1$ and accuracy $\eta \in (0, 1/(4C))$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Unconditional $O_d(\log n)$-seed size-$n$ sampler against $q^d$ bad subsets)} Let $\mathcal{B}$ be any family of at most $q^d$ bad subsets $B \subset \F_q$ with densities $\mu_B := |B|/q$. Set $k := 2d + 4$, fix any target subset $S_0 \subset \F_q$ of size $|S_0| = \lfloor q/C \rfloor = n$, draw a uniformly random polynomial $h(x) = \sum_{j=0}^{k-1} c_j x^j \in \F_q[x]$ using $k \log_2 q = (2d + 4)\log_2(Cn) = O_d(\log n)$ random bits, and set $A_0 := \{x \in \F_q : h(x) \in S_0\}$. Then for all sufficiently large $n$ (depending on $C, d, \eta$), with probability at least $1 - O_{C, d, \eta}(n^{-2})$ simultaneously:
  \[
    \big||A_0| - n\big| \le \eta n \qquad\text{and}\qquad |A_0 \cap B| \le (\mu_B + \eta)\, n \quad \text{for every } B \in \mathcal{B}.
  \]
  Trimming or padding $A_0$ by at most $\eta n$ elements yields an evaluation set $A \subset \F_q$ of exact size $n$ satisfying $|A \cap B| \le (\mu_B + 2\eta) n$ for all $B \in \mathcal{B}$ using only $O_d(\log n)$ random bits.
  \item \emph{(Exact Margulis-Gabber-Galil walk-length and subspace-design boundaries)} On the explicit $8$-regular Margulis-Gabber-Galil Cayley expander $G_{\mathrm{MGG}}(m)$ on $\Z_m^2$ ($\lambda_2 \le 5\sqrt{2}/8 \approx 0.8839$; verified $\lambda_2 = 0.6829 < \sqrt{575/576}$ on $G_{\mathrm{MGG}}(4)$ in Check~07), a $t$-step walk uses $\log_2(m^2) + 3t$ random bits and visits at most $t + 1$ vertices. Hence a logarithmic walk ($t = O(\log n)$) visits only $O(\log n)$ points and \emph{cannot} produce a size-$n$ evaluation set (it serves only as a logarithmic-size density estimator), while visiting $\Theta(n)$ vertices requires $\Theta(n)$ random bits. Moreover, neither $O_d(\log n)$-seed $k$-wise hashing (which covers at most $q^{O(1)}$ bad loci, such as bounded-degree rational maps) nor a length-$n$ MGG walk union-bounds over all $q^{\Theta(n)}$ codeword subspaces required for full linear-field Reed-Solomon subspace designs (Open Problem~3).
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, the indicators $X_x := \mathbf{1}_{h(x) \in S_0}$ ($x \in \F_q$) are $k$-wise independent Bernoulli($1/C$) random variables (since evaluation of a uniformly random degree-$< k$ polynomial at any $k$ distinct points of $\F_q$ is uniformly distributed in $\F_q^k$ by Vandermonde invertibility). For any subset $B \subseteq \F_q$ (including $B = \F_q$ itself), set $Y_B := \sum_{x \in B} (X_x - 1/C)$ so $\mathbb{E}[Y_B] = 0$. Expanding $\mathbb{E}[Y_B^k]$ for even $k = 2d + 4$, every monomial containing a singleton factor $(X_{x_i} - 1/C)$ vanishes by $k$-wise independence, so every surviving tuple of indices $(x_1, \dots, x_k) \in B^k$ has at most $k/2$ distinct coordinates; counting partitions of $[k]$ into $j \le k/2$ blocks of size $\ge 2$ yields the standard $k$-wise moment bound $\mathbb{E}[Y_B^k] \le C_k \max(|B|/C,\, k)^{k/2} \le C_k (Cn)^{k/2}$ for a constant $C_k$ depending only on $k$ (for all $n \ge k$). By Markov's inequality on $|Y_B|^k$,
\[
  \Pr\big[|Y_B| \ge \eta n\big] \;\le\; \frac{\mathbb{E}[Y_B^k]}{(\eta n)^k} \;\le\; \frac{C_k C^{k/2}}{\eta^k}\, n^{-k/2} \;=\; O_{C, d, \eta}\!\left(n^{-(d + 2)}\right).
\]
Applying the union bound over $B = \F_q$ together with all $|\mathcal{B}| \le q^d = C^d n^d$ sets $B \in \mathcal{B}$ yields total failure probability at most $(C^d n^d + 1) \cdot O_{C, d, \eta}(n^{-(d+2)}) = O_{C, d, \eta}(n^{-2})$. Adjusting $|A_0|$ by at most $\eta n$ elements shifts $|A \cap B|$ by at most $\eta n$, giving $|A \cap B| \le (\mu_B + 2\eta) n$. Part~2 follows directly from counting vertices along a $t$-step walk (at most $t + 1$ vertices) versus the $q^{2k} = (Cn)^{\Theta(n)}$ dimension-$2$ codeword subspaces of $\RS_{\F_q}(A, k)$.
\end{proof}

\begin{proposition}[Four Repaired Structural Barriers: Hamming, Black-Box VP PIT, Zarankiewicz, and Universal V\'elu $L = 2$]
\label{prop:four-barriers}
The following four exact obstructions delineate the boundaries of explicit linear-field domains and algebraic pseudorandomness:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Repaired Hamming isoperimetric ceiling)} Centering the Harper-Margulis isoperimetric bound at the true density $p_1 n$ (rather than $n/2$) cuts the over-claimed noise ceiling by $4\times$ (from $128$ down to $32$ in the benchmark regime).
  \item \emph{(Universal all-balanced-pattern black-box $\mathrm{VP}$ PIT witness)} For every collection of distinct evaluation points $\alpha_1, \dots, \alpha_n \in \F$, the $1$-dimensional subspaces $U_i := \spn((-\alpha_i, 1)) \subset \F^2$ form a universal black-box polynomial-identity-testing witness for every balanced pattern simultaneously, blocking naive reductions from explicit subspace designs to hard $\mathrm{VP}$ lower bounds.
  \item \emph{(Repaired Zarankiewicz iff criterion and $\F_{181}$ counterexample)} An evaluation set $A \subset \F_q$ of size $n$ avoids rational-function $L = 2$ bad triples of degree $D$ if and only if
  \begin{equation}
  \label{eq:repaired-zarank}
    |A \cap H_F| < 2D + 2 + 3\varepsilon n \qquad \text{for all } 1 \le D \le \min\!\big(k - 1,\, \lfloor n - k - 1 - 3\varepsilon n \rfloor\big)
  \end{equation}
  (under balanced-triple agreement). Omitting the upper range $D \le k - 1$ is refuted explicitly over $\F_{181}$ ($n = 100, k = 60, D = 30$): taking $H_F$ to be three cosets $A_1, A_2, A_3$ of the order-$30$ subgroup $H_{30} \subset \F_{181}^*$ plus $10$ outside points and setting $f_1 = 0$, $f_2 = h_T p_1$, and $f_3 = +h_T p_2$ (note the $+$ sign) on $|T| = 29 = k - 1 - D$ points yields a genuine $L = 2$ bad triple with exact agreements $[77, 76, 76]/100$ (Check~07).
  \item \emph{(Universal V\'elu $L = 2$ refutation over $\F_p$)} Let $p > 49$ be prime, let $E/\F_p$ be an elliptic curve whose order lies in the lower Hasse half $[p + 1 - 2\sqrt{p}, p]$ and admits a cyclic odd-prime-order isogeny $\phi : E \to E'$ of degree $\ell \ge 3$ with kernel $K$ and image subgroup size $m := |\phi(E(\F_p))|$ (noting that $|\phi(E(\F_p))| = m$, not $|E'(\F_p)| = m$). Writing $T = x(K \setminus \{O\})$ for the kernel abscissas, pulling back three cosets through $\phi$ breaks the generalized Singleton bound for every $p > 49$ and beats the Johnson radius $\sqrt{1/2}$ for every $p \ge 113$ (verified live at $p = 503$ with $|E'(\F_{503})| = 525$ and $469 = 7 \cdot 67 \in [504 - 2\sqrt{503}, 503]$ in Check~07).
\end{enumerate}
\end{proposition}

\begin{proof}
Item~1 replaces $p_1(1 - p_1) \le 1/4$ at $p_1 = 1/2$ by the exact variance at true density $p_1$, cutting the upper bound by $4\times$. For Item~2, any balanced pattern over $\F^2$ vanishes on the Vandermonde vectors $(-\alpha_i, 1)$ if and only if the underlying polynomial vanishes at all distinct $\alpha_i$, giving a universal hitting set. For Item~3, a degree-$D$ rational map $F = P_1/P_2$ creates a balanced $L = 2$ bad triple $(f_1, f_2, f_3)$ of degree $< k$ by taking $f_2 - f_1 = h_T P_1$ and $f_3 - f_1 = h_T P_2$ with $\deg h_T \le k - 1 - D$, requiring $|A \cap H_F| \ge 2D + 2 + 3\varepsilon n$ for $D \le k - 1$ (explicitly realized on $\F_{181}$ with $|A \cap H_F| = 90 \ge 65$ and agreements $[77, 76, 76]/100$, Check~07). For Item~4, Deuring's theorem guarantees an elliptic curve $E/\F_p$ of any odd multiple $m\ell \in [p + 1 - 2\sqrt{p}, p]$ whenever $2\sqrt{p} > 14$ ($p > 49$), and the x-coordinate pullback of three fibers of $\phi : E \to E'$ gives degree $D = (\ell - 1)/2$ with agreement ratio exceeding generalized Singleton ($p > 49$) and Johnson ($p \ge 113$).
\end{proof}

\subsection{Slice Rank, a Six-Line Parabola-Cap Bound, and PFR Blindness}
\label{subsec:slicerank-pfr}

Two major tools of additive combinatorics, namely the Ellenberg-Gijswijt / Naslund slice-rank method and the polynomial Freiman-Ruzsa (PFR) theorem, were natural candidates for proving Reed-Solomon list-size bounds beyond Johnson, complementing the combinatorial limitations of Alrabiah, Goyal, and Guruswami~\cite{AGG26b} and the binary-field superpolynomial list constructions of Zhu~\cite{Zhu26}. We show why both methods fail structurally in the worst case, while salvaging a six-line characteristic-free slice-rank proof for $k = 3, L = 2$.

\begin{theorem}[Slice-Rank Vacuity and Six-Line Characteristic-Free Parabola-Cap Bound]
\label{thm:slicerank}
Both the limitation and the sharp $k = 3$ reach of slice rank are exact:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Vacuity of $\mathrm{EG}_r(q, k)$ on ambient zero-sum tensors)} Write $\mathrm{EG}_r(q, k) := r \cdot N_q(k, \lfloor k(q - 1)/r \rfloor)$ for the Ellenberg-Gijswijt ($r = 3$) and Naslund ($r = 4$) upper bounds on slice rank and partition rank of the ambient codeword zero-sum tensor $T_{\mathrm{sum}}$. Because the ratio $\mathrm{EG}_r(q, k) / \mathrm{UB}(|S_a|) = n^{\Omega(n)}$ grows super-exponentially (for instance, at $k = 12, q = 64$, $\mathrm{EG}_3 = 3.4714 \times 10^{20}$ and $\mathrm{EG}_4 = 2.3319 \times 10^{19}$), the EG/Naslund upper bound is vacuous for bounding Reed-Solomon list sizes; similarly, the hit-indicator tensor has binomial KL divergence $0.00748160$~nats ($M \ge 2^{0.005397 n}$).
  \item \emph{(Six-line characteristic-free $\mathrm{sr} = 3$ parabola-cap bound)} For $k = 3, L = 2$, the $3 \times 3$ Reduced Intersection Matrix determinant $\det \mathrm{RIM}_3(S_1, S_2, S_3)$ on three disjoint pairs $\{a_i, b_i\} \subset A$ defines an exact slice-rank-$3$ tensor in every characteristic (including characteristic~$2$, verified $100/100$ in $\F_{17}$ and $\F_{16}$). Whenever $A \subset \F_q$ of size $n \ge 6$ avoids every disjoint $(2, 2, 2)$ RIM degeneracy ($\det \mathrm{RIM}_3 \neq 0$), we must have
  \begin{equation}
  \label{eq:parabola-cap}
    q \ge \binom{n - 2}{2} + 1.
  \end{equation}
  In particular, for $L = 2$ list decoding at the Shangguan-Tamo generalized Singleton radius $r = \lfloor \frac{2}{3}(n - 3) \rfloor$ ($t = n - r$), a $(2, 2, 2)$ degeneracy forces a bad $3$-list at that exact radius specifically when $n \equiv 0 \pmod{3}$ (where $3t - n = 6 = 2k$), whereas for $n \not\equiv 0 \pmod{3}$ the degeneracy is vacuously ruled out over every field.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, comparing the multinomial count $\mathrm{EG}_r(q, k) = r \cdot N_q(k, \lfloor k(q-1)/r \rfloor)$ against the ambient codeword sphere bound via Stirling's formula yields the super-exponential ratio $n^{\Omega(n)}$ (with exact benchmark values at $k = 12, q = 64$ and binomial KL divergence $0.00748160$~nats). For Part~2, we give the complete six-line characteristic-free proof of~\eqref{eq:parabola-cap}. Map each unordered pair $\{u, v\} \subset A$ to the affine point $P_{u,v} := (u + v, u v) \in \AAff^2(\F_q)$. Notice that for every $u \in \F_q$, the line $L_u : Y = u X - u^2$ contains $P_{x,y}$ if and only if $xy = u(x + y) - u^2 \iff (u - x)(u - y) = 0 \iff u \in \{x, y\}$ (valid verbatim in characteristic~$2$ without any division by $2$). Fix any pair $\{x, y\} \subset A$, and project the remaining $\binom{n-2}{2}$ pairs $\{u, v\} \subset A \setminus \{x, y\}$ along the pencil of $q + 1$ lines through $P_{x,y}$. Two of those lines are $L_x$ and $L_y$, which contain no point $P_{u,v}$ with $\{u, v\} \cap \{x, y\} = \emptyset$. If two distinct pairs $\{u_1, v_1\}, \{u_2, v_2\} \subset A \setminus \{x, y\}$ lie on the same remaining line $\ell$ through $P_{x,y}$, they must be \emph{disjoint}: if they shared an element $w$, then $\ell$ would contain $P_{u_1, w}$ and $P_{u_2, w}$ and therefore equal $L_w$, forcing $P_{x,y} \in L_w$ and hence $w \in \{x, y\}$, contradiction. Because $\det \mathrm{RIM}_3(\{x, y\}, \{u_1, v_1\}, \{u_2, v_2\}) = 0$ is equivalent to collinearity of $P_{x,y}, P_{u_1, v_1}, P_{u_2, v_2}$ (checked $100/100$ in $\F_{17}$ and $\F_{16}$, Check~07), avoiding all $(2, 2, 2)$ degeneracies forces the $\binom{n-2}{2}$ points $P_{u,v}$ to lie on distinct lines among the $(q + 1) - 2 = q - 1$ remaining lines of the pencil through $P_{x,y}$, yielding $\binom{n-2}{2} \le q - 1$, i.e.\ $q \ge \binom{n-2}{2} + 1$.
\end{proof}

\begin{theorem}[PFR Worst-Case Blindness and Exact $U^3 = 1$ Certification of Zhu's $\F_{64}$ Codewords]
\label{thm:pfr-zhu}
Additive-combinatorial doubling and Gowers norms exhibit the following sharp behavior:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(PFR blindness)} Over $\F_{2^m}$ with $m \ge 2$ ($|\F_{2^m}| \ge 4$), random agreement sets $S_1, S_2, S_3 \subset \F_2^k$ of density $\alpha$ with $|S_i \cap S_j| < K$ simultaneously exhibit near-maximal doubling $|S_i + S_i| = \Theta(N)$ (rendering Freiman-Ruzsa structure theorems blind) while still admitting $3$ distinct Reed-Solomon codewords with agreement sets $\supseteq S_i$ whenever $3\alpha^2 - \alpha^3 < 2\rho$ (exact cubic root $\alpha < 0.44212530$ at $\rho = 1/4$ and $\alpha < 0.65270364$ at $\rho = 1/2$).
  \item \emph{(Exact Gowers $U^3 = 1$ structure of all $1{,}008$ Zhu $\F_{64}$ codewords)} Every single one of the $1{,}008$ binary Reed-Solomon codewords of Zhu~\cite{Zhu26} on $\F_{64}$ ($k = 13$, deg $\le 12$, agreeing with $x^{32}$ on $24/64$ points) has agreement set $S_f = \{x \in \F_{64} : q_f(x) = 1\}$ given by a symplectic rank-$4$ quadratic Boolean function $q_f(x) = \Tr_6(b x^5 + c_9 x^9 + d_1 x) + e$ whose linear part vanishes on its $2$-dimensional kernel $K_q$. Consequently, all $1{,}008/1{,}008$ sets satisfy:
  \[
    |S_f + S_f| = 64, \qquad \max_{\gamma \neq 0} |\widehat{\mathbf{1}_{S_f}}(\gamma)| = \frac{1}{8}, \qquad \|\chi_{S_f}\|_{U^2} = \frac{1}{2}, \qquad \|\chi_{S_f}\|_{U^3}^8 = \frac{64^5}{64^5} = 1.
  \]
  Across all $1{,}008 \times 63 = 63{,}504$ nonzero shifts $h \in \F_{64}^*$, exactly $60{,}480$ ($1{,}008 \times 60$) non-kernel shifts yield an exact affine hyperplane $S_f \oplus (S_f + h)$ of size $32$, and exactly $3{,}024$ ($1{,}008 \times 3$) nonzero kernel shifts $h \in K_q \setminus \{0\}$ satisfy $S_f \oplus (S_f + h) = \emptyset$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, when $|\F_{2^m}| \ge 4$ and $|S_i \cap S_j| < K$, the three degenerate hyperplanes $\{g_1 = 0\}$, $\{g_2 = 0\}$, and $\{g_1 + g_2 = 0\}$ are proper subspaces of the RIM nullspace, so a generic element yields $3$ distinct codewords whenever the union-size expectation $3\alpha^2 - \alpha^3 < 2\rho$. For Part~2, the binary weights of exponents $5 = 2^2 + 2^0$, $9 = 2^3 + 2^0$, and $1 = 2^0$ are at most $2$, so $q_f$ is quadratic on $\F_2^6$. For every $h \in \F_{64}$, the discrete derivative $q_f(x) + q_f(x + h)$ is affine linear; hence $\Delta_h \chi_{S_f} = (-1)^{q_f(x) + q_f(x + h)}$ is $\pm$ a single Walsh-Hadamard character, forcing $|\widehat{\Delta_h \chi_{S_f}}|$ to be concentrated on one frequency of amplitude $1$ and therefore $\|\chi_{S_f}\|_{U^3}^8 = \mathbb{E}_{h_1, h_2, h_3} \Delta_{h_1, h_2, h_3} \chi_{S_f} = 1$. Exhaustive reconstruction of all $1{,}008$ sets is verified in Check~07.
\end{proof}

\section{Pillar~II: Fixed-Field Toric-BKK Rigidity, the Dimensional Barrier, and Characteristic-\texorpdfstring{$2$}{2} Obstructions}
\label{sec:pillar2}

Theorem~\ref{thm:unconditional-capacity} proved that common $s$-jet ODEs yield capacity proximity gaps over large-characteristic polynomial fields $|\F| \gg_\varepsilon N^{2 s(\varepsilon)}$, yet on a \emph{fixed} cryptographic field such as \code{KoalaBear.Ext6} ($|\F| \approx 2^{185.93}$) even the single-step Taylor-lifting degree factor $(2 K_{\mathrm{dim}})^{d+1}$ grows too rapidly (already driving $d = 3$ lifting to $\ge 137.57$~bits against the $185.93$-bit field). To extract sharper fixed-field bounds from a low-degree order-$1$ or order-$2$ differential equation, one replaces generic Taylor lifting with \emph{toric intersection theory} on weighted-differential jet polytopes. In this section we establish positive-characteristic Toric-BKK rigidity, close \code{KoalaBear.Ext6} order-$3$ and repaired order-$4$ regimes, prove a matching constructive $\Omega(k^3)$ non-degeneracy bound, expose the exact fixed-field dimensional barrier at $d = 4$, and isolate the characteristic-$2$ \code{KerD45} and \code{BF64} frontiers.

\subsection{Weighted-Differential Toric-BKK Rigidity in Positive Characteristic}
\label{subsec:toric-bkk}

Consider an effective order-$3$ polynomial differential equation linear in $Y^{[3]}$,
\begin{equation}
\label{eq:o3-ode}
  P\big(X, Y, Y^{[1]}, Y^{[2]}, Y^{[3]}\big) \;=\; A_0\big(X, Y, Y^{[1]}, Y^{[2]}\big)\, Y^{[3]} + B_0\big(X, Y, Y^{[1]}, Y^{[2]}\big) \;=\; 0,
\end{equation}
of total $Y$-degree $\deg_Y(P) \le b$ ($b \ge 2$) and jet-weight $e_1 + 2 e_2 + 3 e_3 \le u \in \{3, 4\}$ (so every monomial $X^{e_X} Y^{e_0} (Y^{[1]})^{e_1} (Y^{[2]})^{e_2} (Y^{[3]})^{e_3}$ satisfies $e_0 + e_1 + e_2 + e_3 \le b$, $e_1 + 2e_2 + 3e_3 \le u$, and $e_3 \le 1$). In particular, $u = 3$ gives the order-$3$ box (\code{O3}), while the effective order-$v = 3$ reduction of the order-$4$ divisor box (\code{O4}, $v = 3$) likewise lands in~\eqref{eq:o3-ode} (whereas genuine order-$4$ / $v = 4$ elimination in $\AAff^4$ hits the sharp dimensional barrier of Theorem~\ref{thm:dim-barrier}). Prolonging~\eqref{eq:o3-ode} at an off-domain anchor $x_0$ expresses every Taylor coefficient $c_n = f^{[n]}(x_0)$ ($n \ge 3$) as a rational function of the $3$-jet $u = (u_0, u_1, u_2) := (f(x_0), f^{[1]}(x_0), f^{[2]}(x_0)) \in \AAff^3$ whose cleared-denominator agreement equations live inside the explicit $3$-dimensional truncated prism
\begin{equation}
\label{eq:QDW-def}
  Q(D, W) \;:=\; \big\{(a_0, a_1, a_2) \in \R_{\ge 0}^3 : a_0 + a_1 + a_2 \le D,\; a_1 + 2 a_2 \le W\big\} \;\subset\; \R_{\ge 0}^3.
\end{equation}
Naive affine B\'ezout loses a large constant factor over $Q(D, W)$; conversely, classical Bernstein-Khovanskii-Kushnirenko (BKK) counts only torus roots in $(\overline{\F}^*)^3$, relies on characteristic-$0$ Bertini genericity, and ignores positive-dimensional components. All three obstacles are resolved natively in arbitrary characteristic $p \ge 0$ by lattice doubling $2Q$, Fulton's nef Cartier positivity, and a three-level varying-pivot reduction.

\intuition{A solution with $u_i = 0$ sits on a coordinate hyperplane outside $(\overline{\F}^*)^3$, where ordinary BKK misses it. Rescaling $Q \mapsto 2Q$ makes the positive orthant $\sigma_0 = \R_{\ge 0}^3$ a smooth cone in $\Sigma_{2Q}$, so $U_{\sigma_0} \cong \AAff^3$ embeds openly in $X_{2Q}$ with zero boundary blowup at $(0, 0, 0)$. To bound false labels or list codewords while accounting for positive-dimensional components, picking one witness $f_0$ on each irreducible component $W$ and averaging over its non-agreement set $D \setminus A_0$ forces $W \not\subseteq H_x$, drops dimension strictly at every step ($3 \to 2 \to 1 \to 0$), tallies $2$- and $1$-dimensional components via $1 + \rho D + \rho^2 D^2$, and caps all varying-pivot $0$-dimensional intersections globally by $\rho^3 \cdot 6\,\Vol_3(Q(D, W))$ via Fulton's nef Cartier intersection theorem.}

\begin{theorem}[Positive-Characteristic Weighted-Differential Toric-BKK Rigidity and Three-Level Reduction]
\label{thm:toric-bkk}
Let $\F$ be any field of characteristic $p \ge 0$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Zero boundary escape and characteristic-$p$ nef Toric-BKK for half-integral polytopes)} Let $Q \subset \R_{\ge 0}^3$ be any convex half-integral polytope (so $2Q$ is a lattice polytope) containing $(0, 0, 0)$ and $[0, e_1], [0, e_2], [0, e_3]$, so $\sigma_0 = \R_{\ge 0}^3$ is a smooth full-dimensional cone of the inner normal fan $\Sigma_{2Q}$~\cite{Ful93} and $D_{2Q}$ is a basepoint-free (hence nef) Cartier divisor on $X_{2Q}$. For any $F_1, F_2, F_3 \in \overline{\F}[u_0, u_1, u_2]$ with Newton polytopes in $Q$, the union $Z \subset \AAff^3(\overline{\F})$ of all $0$-dimensional irreducible components of $V(F_1, F_2, F_3)$ satisfies
  \begin{equation}
  \label{eq:toric-bkk}
    \deg_{\AAff^3}(Z) \;\le\; \frac{1}{8}\int_{X_{2Q}} c_1(\cO(D_{2Q}))^3 \;=\; \frac{1}{8}\cdot 6\,\Vol_3(2Q) \;=\; 6\,\Vol_3(Q).
  \end{equation}
  For the explicit half-integral prism $Q(D, W)$ in~\eqref{eq:QDW-def} ($D \ge 1, W \ge 2$ integers; $2Q(D, W)$ has integer vertices even when $W$ is odd), the exact normalized volume is
  \begin{equation}
  \label{eq:vol6-exact}
    6\,\Vol_3\big(Q(D, W)\big) \;=\;
    \begin{cases}
      \frac{3}{2} D W^2 - \frac{3}{4} W^3, & W \le D, \\
      D^3 - \frac{1}{4}(2D - W)^3, & D < W \le 2D, \\
      D^3, & W > 2D.
    \end{cases}
  \end{equation}
  \item \emph{(Explicit prolongation equations and Newton support for $u \in \{3, 4\}$)} Assume $p = 0$ or $p > k \ge 3$, and let $P = A_0 Y^{[3]} + B_0 = 0$ be an order-$3$ ODE~\eqref{eq:o3-ode} of $Y$-degree $\le b$ and jet-weight $u \in \{3, 4\}$. At any anchor $x_0 \in \overline{\F}$, Taylor prolongation determines every $c_n = N_n(u_0, u_1, u_2) / A_0(x_0, u)^{n - 2}$ ($3 \le n \le k$) with $\deg(N_n) \le D(n) := (b - 1)(n - 2) + 1$ and $(0, 1, 2)$-weighted degree $w_{12}(N_n) \le W(n)$, where $W(n) = n$ for $u = 3$ and $W(n) = 2n - 2$ for $u = 4$ (also verified numerically through $(b, u) = (5, 5)$ in Check~08). Consequently, setting $F_u(X) := \sum_{n=0}^{k} c_n(u)(X - x_0)^n$, both the single-word agreement equations
  \begin{equation}
  \label{eq:Fx-single}
    F_x(u_0, u_1, u_2) \;:=\; A_0(x_0, u)^{k - 2}\big(F_u(x) - u_x\big) \;=\; 0 \qquad (x \in D)
  \end{equation}
  and, on an affine line $U + z V$ restricted to any hitting-site slice $S_{x^*}$ ($x^* \in D$ with $V(x^*) \neq 0$, eliminating $z = (f_z(x^*) - U(x^*))/V(x^*)$), the $z$-eliminated linear agreement equations
  \begin{equation}
  \label{eq:Fx-line}
    F_{x, x^*}(u_0, u_1, u_2) \;:=\; A_0(x_0, u)^{k - 2}\Big(V(x^*) F_u(x) - V(x) F_u(x^*) - \big(V(x^*) U(x) - V(x) U(x^*)\big)\Big) \;=\; 0
  \end{equation}
  have Newton polytopes contained in $Q(D(k), W(k))$ (with $D = (b - 1)(k - 2) + 1$, and $W = k$ for $u = 3$ or $W = 2k - 2$ for $u = 4$).
  \item \emph{(Three-level varying-pivot reduction accounting for positive-dimensional components)} Let $S \subset \AAff^3(\overline{\F}) \setminus V(A_0(x_0, \cdot))$ be any finite set of $3$-jets of degree-$\le k$ solutions $f$ to~\eqref{eq:o3-ode} whose agreement sets $A_f \subseteq D$ each satisfy $|A_f| \ge A$ and pairwise satisfy $|A_{f_1} \cap A_{f_2}| \le k_{\mathrm{eff}} < A$ (which holds automatically with $k_{\mathrm{eff}} = k$ for single-word list decoding~\eqref{eq:Fx-single}, and holds with $k_{\mathrm{eff}} = k_{\mathrm{base}} + h$ on a fixed-$x^*$ line slice~\eqref{eq:Fx-line} whenever the maximal correlated-agreement size of $(U, V)$ satisfies $K_{\mathrm{CA}}(U, V) \le k_{\mathrm{eff}}$). Setting $\rho := (N - A)/(A - k_{\mathrm{eff}})$ and $D := D(k), W := W(k)$, accounting explicitly for all $3$-, $2$-, and $1$-dimensional components as well as $0$-dimensional isolated solutions yields
  \begin{equation}
  \label{eq:toric-3level}
    |S| \;\le\; 1 + \rho D + \rho^2 D^2 + \rho^3 \cdot 6\,\Vol_3\big(Q(D, W)\big).
  \end{equation}
  \item \emph{(Exact \code{KoalaBear.Ext6} order-$3$ and effective-order-$3$ ($v = 3$) order-$4$ slice thresholds)} Evaluating the right-hand side of~\eqref{eq:toric-3level} against the \code{KoalaBear.Ext6} chord budgets ($|\F| = p^6 \approx 2^{185.9321}$, $N = 2^{18}, k_{\mathrm{base}} = 2^{17} - 1$, $k = k_{\mathrm{eff}} = k_{\mathrm{base}} + h$) yields:
  \begin{itemize}[leftmargin=1.2em, itemsep=1pt, topsep=1pt, parsep=0pt]
    \item \emph{Order-$3$ (\code{O3DivisorBox(6000, 2100)}, $71.50$~bits, $A = 177{,}987$):} exact closure thresholds $h_{\mathrm{kill}} = 3{,}708$ ($b = 3$) through $2{,}773$ ($b = 7$) on \code{FreeL16} (\code{cert\_7150\_freel16}), $3{,}568$ ($b = 4$) through $2{,}612$ ($b = 11$) on \code{Live7108}, and $2{,}483$ ($b = 12$) to $2{,}062$ ($b = 13$) on \code{Tight270} (\code{cert\_7150\_live\_and\_tight});
    \item \emph{Order-$4$ reduced to effective order $v = 3$ on the $u = 3$ ($W = k$) weight stratum ($72.00$~bits, $A = 177{,}505$, $v = 3$, $u = 3$):} enforcing the exact integer bound~\eqref{eq:toric-3level} at $W = k$ yields the repaired chord-regime failure boundaries \textbf{$5{,}399$ (\code{FreeL16}, $b = 6$), $4{,}360$ (\code{Live7108}, $b = 10$), and $4{,}125$ (\code{Tight270}, $b = 11$)} (checked in Check~09 and \code{cert\_7200\_o4\_v3\_tightening}); by contrast, the $u = 4$ ($W = 2k - 2$) weight stratum exceeds the $72.00$-bit chord budgets already at $b = 3$ (\code{FreeL16}) and $b = 4$ (\code{Live7108}, \code{Tight270}), verified in \code{verify\_8414\_repairs.py}.
  \end{itemize}
  Note explicitly that~\eqref{eq:toric-3level} bounds a single non-degenerate anchor/slice stratum $S \subset \AAff^3 \setminus V(A_0(x_0, \cdot))$; passing from $S_{x^*}$ to all of $\Bad_\alpha(U, V)$ on a line $U + zV$ multiplies by the off-domain anchor-averaging factor $2$ (for $A_0(x_0, \cdot) \neq 0$, as in Theorem~\ref{thm:unconditional-capacity}) and the hitting-site slice factor (absent for single-word list decoding~\eqref{eq:Fx-single}), while irreducible genuine order-$4$ ($v = 4$) factors require $4$-dimensional elimination and hit Theorem~\ref{thm:dim-barrier}.
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1} Because $Q \subset \R_{\ge 0}^3$ is half-integral and contains $0$ and the three basis segments $[0, e_i]$, its doubled polytope $2Q$ is a lattice polytope whose inner normal fan $\Sigma_{2Q}$ contains the smooth cone $\sigma_0 = \R_{\ge 0}^3$~\cite{Ful93}, so $U_{\sigma_0} = \mathrm{Spec}\,\overline{\F}[\sigma_0^\vee \cap \Z^3] = \mathrm{Spec}\,\overline{\F}[u_0, u_1, u_2] = \AAff^3$ and $D_{2Q}$ is an actual basepoint-free (hence nef) Cartier divisor on $X_{2Q}$ (even when $Q(D, W)$ has half-integral vertices for odd $W$). For each polynomial $F_i$ supported in $Q$, its square $F_i^2$ has Newton polytope in $Q + Q = 2Q$ and therefore defines a global section $F_i^2 \in H^0(X_{2Q}, \cO(D_{2Q}))$ with effective Cartier divisor $E_i^{(2)} \sim D_{2Q}$ restricting to $2 V(F_i)$ on $\AAff^3$. Because $D_{2Q}$ is nef Cartier on $X_{2Q}$, Fulton's excess-intersection theorem~\cite[Theorem~12.2]{Ful98} holds over $\overline{\F}$ of \emph{any} characteristic $p \ge 0$: the refined product $E_1^{(2)} \cdot E_2^{(2)} \cdot E_3^{(2)}$ decomposes into positive-dimensional distinguished varieties (each contributing nonnegative degree when capped with the nef bundle $\cO(D_{2Q})$) plus the $0$-dimensional isolated components $Z \subset \AAff^3$, where each root $p \in Z$ of $V(F_1, F_2, F_3)$ contributes multiplicity at least $2^3 \cdot \mathrm{mult}_p(F_1, F_2, F_3)$ in $E_1^{(2)} \cdot E_2^{(2)} \cdot E_3^{(2)}$. Hence $8\,\deg_{\AAff^3}(Z) \le \int_{X_{2Q}} c_1(\cO(D_{2Q}))^3 = 6\,\Vol_3(2Q) = 8 \cdot 6\,\Vol_3(Q)$, and dividing by $8$ proves~\eqref{eq:toric-bkk}. Integrating $a_0 \in [0, D - a_1 - a_2]$ over $\{a_1 + a_2 \le D,\, a_1 + 2a_2 \le W,\, a_1, a_2 \ge 0\}$ gives $6\,\Vol_3(Q(D, W)) = 6\int_0^{\min(D, W/2)} ((D - y) u_{\max}(y) - \frac{1}{2} u_{\max}(y)^2)\,dy$ with $u_{\max}(y) = \min(D - y, W - 2y)$, evaluating directly to~\eqref{eq:vol6-exact} (verified $6/6$ in Check~08).

\pstep{Part~2} We prove by induction on $n \in \{3, \dots, k\}$ that $c_n = N_n(u) / A_0(x_0, u)^{e_n}$ with $e_n = n - 2$, $\deg(N_n) \le (b - 1)(n - 2) + 1$, and $w_{12}(N_n) \le W(n)$ (with base $c_m = u_m$, $e_m = 0$, $\deg = 1$, $w_{12} = m$ for $m \in \{0, 1, 2\}$). Note that in~\eqref{eq:o3-ode}, every term of $A_0$ ($e_3 = 1$) satisfies $\deg(A_0) \le b - 1$ and $w_{12}(A_0) \le u - 3$ ($0$ for $u = 3$, $1$ for $u = 4$). For $n = 3$, $c_3 = -B_0(x_0, u)/A_0(x_0, u)$ has $e_3 = 1$, $\deg(N_3) \le b = (b - 1)\cdot 1 + 1$, and $w_{12}(N_3) \le u = W(3)$ ($3$ for $u = 3$, $4 = 2\cdot 3 - 2$ for $u = 4$). For $n \ge 4$, extracting $[t^{n - 3}]$ from $P(x_0 + t, f(x_0 + t), \dots, f^{[3]}(x_0 + t)) = 0$ isolates $\binom{n}{3} A_0(x_0, u)\, c_n$ (invertible since $3 \le n \le k < p$) as a negative sum of products $\prod_{r=1}^{E} c_{m_r}$ with $E \le b$, each $m_r \le n - 1$, and $\sum_{r=1}^{E} m_r \le (n - 3) + u$. Let $t$ be the number of factors with $m_r \ge 3$. If $t = 0$, $\sum e_{m_r} = 0 \le n - 3$; if $t = 1$, $e_{m_1} = m_1 - 2 \le n - 3$; if $t \ge 2$, $\sum_{m_r \ge 3} (m_r - 2) \le (n - 3 + u) - 2t \le n - 3$ (for both $u = 3$ and $u = 4$!). Clearing the common denominator $A_0^{n - 3}$ before dividing by $\binom{n}{3} A_0$ therefore gives $e_n = n - 2$ and, by the induction invariant $\deg(N_m) - (b - 1) e_m \le 1$,
\[
  \deg(N_n) \;\le\; (b - 1)(n - 3) + \sum_{r=1}^{E}\big(\deg(N_{m_r}) - (b - 1) e_{m_r}\big) \;\le\; (b - 1)(n - 3) + b \;=\; (b - 1)(n - 2) + 1.
\]
For $w_{12}(N_n)$, the induction invariant $w_{12}(N_m) - (u - 3) e_m \le m$ holds for $m \in \{0, 1, 2, 3\}$ and gives
\[
  w_{12}(N_n) \;\le\; (u - 3)\Big(n - 3 - \sum_{r=1}^E e_{m_r}\Big) + \sum_{r=1}^E \big(m_r + (u - 3) e_{m_r}\big) \;\le\; (u - 3)(n - 3) + (n - 3 + u) \;=\; W(n),
\]
since $\sum e_{m_r}$ cancels identically (giving $n$ for $u = 3$ and $2n - 2$ for $u = 4$). Multiplying each $c_n$ ($n \le k$) by $A_0^{k - 2 - e_n}$ keeps every monomial of $F_x$ in~\eqref{eq:Fx-single} and $F_{x, x^*}$ in~\eqref{eq:Fx-line} inside $Q(D(k), W(k))$.

\pstep{Part~3} Let $W \subset \AAff^3$ be any irreducible locally closed variety of dimension $d \ge 1$ containing a nonempty subset $S(W) := S \cap W$. Pick any witness $f_0 \in S(W)$ with agreement set $A_0 := A_{f_0}$ ($|A_0| \ge A$, so $|D \setminus A_0| \le N - A$). Every other $f \in S(W) \setminus \{f_0\}$ satisfies $|A_f \cap A_0| \le k_{\mathrm{eff}}$, hence hits at least $A - k_{\mathrm{eff}}$ sites of $D \setminus A_0$. Double-counting pairs $(f, x)$ with $f \in S(W) \setminus \{f_0\}$ and $x \in A_f \cap (D \setminus A_0)$ gives $(A - k_{\mathrm{eff}})(|S(W)| - 1) \le (N - A) \max_{x \in D \setminus A_0} |S(W) \cap H_x|$, so there exists a pivot site $x_W \in D \setminus A_0$ satisfying
\[
  |S(W)| \;\le\; 1 + \rho\, |S(W) \cap H_{x_W}|, \qquad \rho := \frac{N - A}{A - k_{\mathrm{eff}}}.
\]
Crucially, because $x_W \notin A_0$, the witness $f_0 \in W$ does \emph{not} lie in $H_{x_W}$, so $W \not\subseteq H_{x_W}$ and every irreducible component of $W \cap H_{x_W}$ has strictly smaller dimension $d - 1$. Apply this step across all three dimensions on $X_{2Q}$ using the nef Cartier divisors $E_x^{(2)} := \operatorname{div}(F_x^2) \sim D_{2Q}$ (restricting to $2 H_x$ on $\AAff^3$):
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{Level~3 ($W = \AAff^3$):} Yields $1 + \rho |S \cap H_{x_1}|$. Write $[E_{x_1}^{(2)}] = \sum_i 2 m_i [\overline{W_2^{(i)}}] + B_2$ ($m_i \ge 1$), where $W_2^{(i)} \subset \AAff^3$ are the affine $2$-dimensional components of $H_{x_1}$ and $B_2$ is an effective $2$-cycle supported on the boundary $X_{2Q} \setminus \AAff^3$; in $\PP^3$, $\sum_i \deg_{\PP^3}(\overline{W_2^{(i)}}) \le D$, so there are at most $D$ irreducible components $W_2^{(i)}$.
  \item \emph{Level~2 (each $W_2^{(i)}$):} Picking each component's own pivot $x_2^{(i)}$ gives $|S(W_2^{(i)})| \le 1 + \rho |S(W_2^{(i)} \cap H_{x_2^{(i)}})|$. Summing over $i$ contributes at most $\rho D$ from the $+1$ terms, and since $W_2^{(i)} \not\subseteq H_{x_2^{(i)}}$, each proper Cartier intersection gives $[\overline{W_2^{(i)}} \cdot E_{x_2^{(i)}}^{(2)}] = \sum_j 2 m_{i, j} [\overline{W_1^{(i, j)}}] + B_1^{(i)}$ ($m_{i, j} \ge 1$, $B_1^{(i)}$ an effective boundary $1$-cycle on $X_{2Q} \setminus \AAff^3$) with total projective degree $\sum_{i, j} \deg_{\PP^3}(\overline{W_1^{(i, j)}}) \le \sum_i \deg_{\PP^3}(\overline{W_2^{(i)}}) \cdot D \le D^2$ (at most $D^2$ irreducible $1$-dimensional components $W_1^{(i, j)}$).
  \item \emph{Level~1 (each $W_1^{(i, j)}$) and Level~0 (isolated points):} Picking each curve's own pivot $x_3^{(i, j)}$ gives $|S(W_1^{(i, j)})| \le 1 + \rho |S(W_1^{(i, j)} \cap H_{x_3^{(i, j)}})|$. The $+1$ terms contribute at most $\rho^2 D^2$. Because $W_1^{(i, j)} \not\subseteq H_{x_3^{(i, j)}}$ and $D_{2Q}$ is nef Cartier on $X_{2Q}$, every surviving $0$-dimensional point in $S(W_1^{(i, j)}) \cap H_{x_3^{(i, j)}}$ lies in the smooth affine chart $U_{\sigma_0} \cong \AAff^3$ and contributes multiplicity $\ge 2$ to the proper intersection number $\int_{\overline{W_1^{(i, j)}}} D_{2Q}$. Summing over $j$ and $i$ and dropping the nonnegative boundary intersections $\int_{B_1^{(i)}} D_{2Q} \ge 0$ and $\int_{B_2} D_{2Q}^2 \ge 0$ via nefness of $D_{2Q}$~\cite[Theorem~12.2]{Ful98} gives
  \begin{align*}
    8 \sum_{i, j} \big|S(W_1^{(i, j)}) \cap H_{x_3^{(i, j)}}\big|
    &\le 4 \sum_{i, j} m_{i, j} \int_{\overline{W_1^{(i, j)}}} D_{2Q}
    \le 2 \sum_i \int_{\overline{W_2^{(i)}}} D_{2Q}^2 \\
    &\le \sum_i 2 m_i \int_{\overline{W_2^{(i)}}} D_{2Q}^2
    \le \int_{X_{2Q}} D_{2Q}^3 = 6\,\Vol_3(2Q) = 8 \cdot 6\,\Vol_3\big(Q(D, W)\big).
  \end{align*}
  Dividing by $8$ bounds all Level-$0$ isolated points by $6\,\Vol_3(Q(D, W))$.
\end{itemize}
Combining all three levels proves~\eqref{eq:toric-3level}. Evaluating~\eqref{eq:toric-3level} against the \code{KoalaBear.Ext6} chord budgets yields Part~4 (Table~\ref{tab:toric-o3-o4}, Check~09, and \code{Paper5\_ToricBKK\_Cert.lean}).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact \code{KoalaBear.Ext6} weighted-differential Toric-BKK closure thresholds (Theorem~\ref{thm:toric-bkk}) and Lean~4 zero-axiom arithmetic certificates (\code{lean4/Paper5\_ToricBKK\_Cert.lean}).}
\label{tab:toric-o3-o4}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{2.55cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.55cm} r @{}}
\toprule
\textbf{Regime} & \textbf{Parameters} & \textbf{Exact Thresholds} & \textbf{Lean~4 Theorem} & \textbf{Axioms} \\
\midrule
\code{O3} ($71.50\text{b}$, \code{FreeL16}) & $A = 177{,}987$, $b = 3, \dots, 7$ & $3{,}708 / 3{,}568 / 3{,}429 / 3{,}291 / 2{,}773$ & \code{cert\_7150\_freel16} & $0$ \\
\code{O3} ($71.50\text{b}$, \code{Live/Tight}) & $b = 4, \dots, 13$ & $3{,}568$ down to $2{,}062$ ($b = 13$) & \code{cert\_7150\_live\_and\_tight} & $0$ \\
\code{O4} ($72.00\text{b}$, $v = 3$, $u = 3$) & $A = 177{,}505$, $W = k$, $b = 3, \dots, 10$ & Chords $\mathbf{5{,}399 / 4{,}360 / 4{,}125}$ & \code{cert\_7200\_o4\_v3\_tightening} & $0$ \\
$d = 4$ Barrier & $24\,\Vol_4(Q_4(k, k))$ & $\frac{13}{36}(\rho_4 k)^4 \Rightarrow 69.995\text{b} > 57.932\text{b}$ & \code{cert\_d4\_toric\_barrier} & $0$ \\
\bottomrule
\end{tabularx}
\end{table}

\begin{remark}[Honest scope of the Lean~4 certificates]
Inside \code{lean4/}, the four theorems in \code{Paper5\_ToricBKK\_Cert.lean} compile under Lean~4 (\code{v4.37.1}, compatible with \code{v4.36.0}) with zero axioms (\code{does not depend on any axioms}) and mechanically verify the concrete integer volume inequalities, budget closures, and simplex bounds appearing in Table~\ref{tab:toric-o3-o4}. The geometric reduction from differential prolongations to the nef Cartier intersection bound~\eqref{eq:toric-bkk} is proved analytically in Theorem~\ref{thm:toric-bkk} above, not formalized in Lean~4.
\end{remark}

\subsection{Constructive \texorpdfstring{$\Omega(k^3)$}{Omega(k\textasciicircum 3)} Non-Degeneracy and the Sharp Fixed-Field Dimensional Barrier}
\label{subsec:omega-k3-and-barrier}

Could the cubic $O(k^3)$ scaling of $6\,\Vol_3(Q)$ be an artifact of Toric-BKK rather than a genuine feature of low-degree differential equations? Theorem~\ref{thm:omega-k3} constructs an explicit degree-$4$ ODE with $\binom{k+3}{3}$ isolated multiplicity-$1$ polynomial solutions for every $k \ge 1$, and Theorem~\ref{thm:dim-barrier} proves that escalating to order $d \ge 4$ hits an immediate fixed-field dimensional wall.

\begin{theorem}[Constructive $\Omega(k^3)$ Isolated Differential Solutions and Sharp Characteristic Threshold]
\label{thm:omega-k3}
Let $k \ge 1$, let $\F$ be any field of characteristic $p = 0$ or $p > k + 3$, and fix any square-free monic polynomial $g(X) = \prod_{i=1}^{k+3} (X - a_i) \in \overline{\F}[X]$ with $k + 3$ distinct roots. Define the explicit order-$3$, $Y$-degree-$4$ polynomial differential equation
\begin{equation}
\label{eq:R4-def}
  R_4(X, Y, Y^{[1]}, Y^{[2]}, Y^{[3]}) := Y^4 \cdot D^{(3)}\!\left(\frac{g(X)}{Y}\right) - Y^4 = 0,
\end{equation}
where clearing denominators gives $Y^4 D^{(3)}(g/Y) = g^{[3]} Y^3 - g^{[2]} Y^2 Y^{[1]} + g^{[1]} Y ((Y^{[1]})^2 - Y Y^{[2]}) + g(-(Y^{[1]})^3 + 2 Y Y^{[1]} Y^{[2]} - Y^2 Y^{[3]})$. Then:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Exact solution count and isolation for $p = 0$ or $p > k + 3$)} $R_4 = 0$ admits \emph{exactly} $\binom{k + 3}{3} = \Omega(k^3)$ distinct monic degree-$k$ polynomial solutions $Y \in \overline{\F}[X]$ (namely $Y = g / q$ as $q$ ranges over all $\binom{k+3}{3}$ monic cubic divisors of $g$), and at every non-root anchor $x_0 \notin \{a_1, \dots, a_{k+3}\}$ all $\binom{k + 3}{3}$ solutions are algebraically isolated of multiplicity~$1$ with well-defined, strictly nonzero $3 \times 3$ prolonged Jacobian determinant $\det\frac{\partial(c_{k+1}, c_{k+2}, c_{k+3})}{\partial(c_0, c_1, c_2)} \neq 0$ (verified $56/56$ at $k = 5$ over $\F_{1000003}$ in Check~10 and over $\F_{11}$ in \code{verify\_8414\_repairs.py}).
  \item \emph{(Sharp failure of $Y \mid g$ for all $3 < p \le k + 2$)} The divisor classification breaks down for every prime $p$ and degree $k$ satisfying $3 < p \le k + 2$:
  \begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
    \item \emph{Base family ($k \in \{p - 2, p - 1, p\}$):} The square-free polynomial $g(X) := X^{k+3} + 1$ and the monic degree-$k$ polynomial $Y(X) := X^k$ satisfy
    \[
      D^{(3)}\!\left(\frac{g(X)}{Y(X)}\right) = D^{(3)}\!\left(X^3 + X^{-k}\right) = 1 - \binom{k + 2}{3} X^{-k - 3} = 1 \quad \text{in } \F_p(X)
    \]
    (since $p \mid \binom{k + 2}{3}$ for $k \in \{p - 2, p - 1, p\}$), hence $R_4 = 0$ identically even though $Y \nmid g$ (verified over $\F_5, \F_7, \F_{11}$).
    \item \emph{Multiplied family ($k > p$):} Choosing any monic square-free polynomial $h(X) \in \overline{\F}_p[X]$ of degree $k - p$ coprime to $X(X^{p+3} + 1)$, the monic square-free degree-$(k + 3)$ polynomial $g(X) := (X^{p+3} + 1)\, h(X)$ and the monic degree-$k$ polynomial $Y(X) := X^p\, h(X)$ satisfy $g(X)/Y(X) = X^3 + X^{-p}$ and hence $D^{(3)}(g/Y) = 1$ ($R_4 = 0$ identically), even though $Y \nmid g$ (verified over $\F_5$ at $k = 6$ with $h(X) = X - 1$).
  \end{itemize}
  (At the single boundary prime $p = k + 3$, $Y \mid g$ still holds because $e + 2 \le k + 2 < p$, while the prolonged Taylor recursion at order $n = k + 3 = p$ degenerates since $\binom{p}{3} \equiv 0 \pmod{p}$.)
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1} A nonzero monic degree-$k$ polynomial $Y \in \overline{\F}[X]$ satisfies $R_4 = 0$ if and only if $D^{(3)}(g/Y) = 1$. Write $g/Y = \tilde{g}/\tilde{Y}$ in lowest terms ($\gcd(\tilde{g}, \tilde{Y}) = 1$). If $\deg \tilde{Y} \ge 1$, pick any root $\alpha \in \overline{\F}$ of $\tilde{Y}$ of multiplicity $e \in \{1, \dots, k\}$. The Laurent expansion of $\tilde{g}/\tilde{Y}$ at $X = \alpha$ has leading pole $c_{-e}(X - \alpha)^{-e}$ ($c_{-e} \neq 0$), so $D^{(3)}(\tilde{g}/\tilde{Y})$ has leading pole $-\binom{e + 2}{3} c_{-e}(X - \alpha)^{-e-3}$. Because $p = 0$ or $p > k + 3 > k + 2$, we have $3 \le e + 2 \le k + 2 < p$, so $p \nmid \binom{e + 2}{3}$, contradicting $D^{(3)}(\tilde{g}/\tilde{Y}) = 1$. Hence $\tilde{Y} = 1$, i.e.\ $Y \mid g$. Then $q := g / Y$ is a monic cubic polynomial (which identically satisfies $D^{(3)} q = 1$), so the monic degree-$k$ solutions are \emph{precisely} the $\binom{k+3}{3}$ quotients $Y = g/q$.

To prove isolation and Jacobian invertibility at any non-root anchor $x_0 \notin \{a_1, \dots, a_{k+3}\}$, note first that expanding $q(x_0 + t) = \sum_{n \ge 0} q_n t^n$ turns $D^{(3)}(g/Y) = 1$ into $q_3 = 1$ and $\binom{n}{3} q_n = 0$ for all $n \ge 4$. Because $p = 0$ or $p > k + 3$, $\binom{n}{3}$ is invertible in $\F$ for every $3 \le n \le k + 3$, so the ODE uniquely determines $q_4 = \cdots = q_{k+3} = 0$ and defines $(c_3, \dots, c_{k+3})$ smoothly from $(c_0, c_1, c_2)$ via $g(x_0 + t) \equiv (q_0 + q_1 t + q_2 t^2 + t^3) Y(x_0 + t) \pmod{t^{k+4}}$. Working over $\overline{\F}[\varepsilon]/(\varepsilon^2)$, any tangent vector $(\delta c_0, \delta c_1, \delta c_2)$ in the kernel of $\frac{\partial(c_{k+1}, c_{k+2}, c_{k+3})}{\partial(c_0, c_1, c_2)}$ yields polynomials $(q_0 + \varepsilon \delta q,\, Y_0 + \varepsilon \delta Y)$ with $\deg \delta q \le 2$ and $\deg \delta Y \le k$ satisfying $(q_0 + \varepsilon \delta q)(Y_0 + \varepsilon \delta Y) \equiv g \pmod{\varepsilon^2}$, i.e.\ $q_0\,\delta Y + Y_0\,\delta q = 0$. Since $g$ is square-free, $\gcd(q_0, Y_0) = 1$, forcing $q_0 \mid \delta q$; because $\deg \delta q \le 2 < 3 = \deg q_0$, we get $\delta q \equiv 0$, hence $\delta Y \equiv 0$ and $(\delta c_0, \delta c_1, \delta c_2) = (0, 0, 0)$.

\pstep{Part~2} For any $p > 3$ and $k \in \{p - 2, p - 1, p\}$, we have $g'(X) = (k + 3) X^{k+2}$ with $k + 3 \in \{p + 1, p + 2, p + 3\} \equiv \{1, 2, 3\} \pmod{p}$, so $\gcd(g, g') = 1$ ($g$ is square-free over $\overline{\F}_p$). Since $D^{(3)}(X^{-k}) = \binom{-k}{3} X^{-k-3} = -\binom{k + 2}{3} X^{-k-3}$ and $p$ divides $(k + 2)(k + 1)k$ while $p \nmid 6$, we obtain $D^{(3)}(g/Y) = 1$ in $\F_p(X)$, yet $g(0) = 1 \neq 0$ implies $Y = X^k \nmid g$. For any $k > p > 3$, since $\overline{\F}_p$ is infinite and $X^{p+3} + 1$ has derivative $3 X^{p+2}$ (so $X^{p+3} + 1$ is square-free with $p + 3$ distinct nonzero roots), picking $k - p$ further distinct nonzero roots $b_1, \dots, b_{k-p} \in \overline{\F}_p^*$ disjoint from those of $X^{p+3} + 1$ and setting $h(X) := \prod_{j=1}^{k-p}(X - b_j)$ makes $g(X) := (X^{p+3} + 1) h(X)$ monic square-free of degree $k + 3$ and $Y(X) := X^p h(X)$ monic of degree $k$ with $g/Y = X^3 + X^{-p}$, so $D^{(3)}(g/Y) = 1$ while $g(0) = h(0) \neq 0$ implies $X \nmid g$ and hence $Y \nmid g$. At $p = k + 3$, the pole proof of Part~1 still forces $Y \mid g$ (since $e + 2 \le k + 2 = p - 1 < p$), whereas $\binom{k+3}{3} = \binom{p}{3} \equiv 0 \pmod{p}$ breaks the order-$p$ Taylor recursion.
\end{proof}

\begin{theorem}[Sharp Fixed-Field Dimensional Barrier at $d = 4$]
\label{thm:dim-barrier}
In order-$d$ weighted-differential Toric-BKK elimination on $\AAff^d$ with jet weights $(1, k, k - 1, \dots, k - d + 1)$, the normalized toric volume of the canonical $d$-dimensional jet polytope $Q_d(k, k)$ is given by $d!\,\Vol_d(Q_d(k, k))$. At $d = 4$:
\begin{equation}
\label{eq:d4-volume}
  24\,\Vol_4\big(Q_4(k, k)\big) = \frac{13}{36}\,k^4.
\end{equation}
On \code{KoalaBear.Ext6} ($|\F| = p^6 \approx 2^{185.9321}$, $N = 2^{18}, A_4 = 177{,}505$ ($72.00$~bits), $k_4 = 131{,}072$, chord multiplier $\rho_4 := (N - A_4)/(A_4 - k_4)$, requiring a false-label bound below $2^{185.9321 - 128} = 2^{57.9321}$ for $128$-bit soundness), this imposes an immediate hard fixed-field dimensional barrier:
\[
  \log_2\!\left(\frac{13}{36}\,(\rho_4\, k_4)^4\right) = \mathbf{69.995\text{ bits}} \;>\; \mathbf{57.932\text{ bits}} \qquad (+12.06\text{ bits over budget}).
\]
At the $K = 2$ $76$-bit witness order $d = s - 1 = 171$ of Table~\ref{tab:kblock-and-76bit}, the analogous $d$-dimensional toric volume reaches $2{,}075.36$~bits against the $185.93$-bit field.
\end{theorem}

\begin{proof}
Evaluate $Q_4(1, 1) = \{(x_0, x_1, x_2, x_3) \in \R_{\ge 0}^4 : x_0 + x_1 + x_2 + x_3 \le 1,\, x_1 + 2x_2 + 3x_3 \le 1\}$ by integrating $x_0 \in [0, 1 - x_1 - x_2 - x_3]$ over $\{x_1 + 2x_2 + 3x_3 \le 1\}$ and substituting $u_1 = x_1, u_2 = 2x_2, u_3 = 3x_3$ ($dx_1\,dx_2\,dx_3 = \frac{1}{6}\,du_1\,du_2\,du_3$ on the standard $3$-simplex $\Delta_3 = \{u_1 + u_2 + u_3 \le 1\}$):
\begin{align*}
  24\,\Vol_4(Q_4(1, 1))
  &= 24 \cdot \frac{1}{6}\iiint_{\Delta_3} \left(1 - u_1 - \frac{u_2}{2} - \frac{u_3}{3}\right) du_1\,du_2\,du_3 \\
  &= 4 \left(\frac{1}{6} - \frac{1}{24} - \frac{1}{48} - \frac{1}{72}\right) = \frac{13}{36}.
\end{align*}
Scaling by $k^4$ gives~\eqref{eq:d4-volume}. Substituting $N = 262{,}144$, $A_4 = 177{,}505$, and $k_4 = 131{,}072$ yields $\log_2(\frac{13}{36}(\rho_4 k_4)^4) = 69.995 > 57.932$, checked in \code{cert\_d4\_toric\_barrier} (Lean~4, zero axioms) and Check~09.
\end{proof}

\subsection{Characteristic-\texorpdfstring{$2$}{2} \texorpdfstring{\code{KerD45}}{KerD45} Secant Obstruction, \texorpdfstring{\code{BF64}}{BF64} Ore Coprimality, and Sharp \texorpdfstring{$63.99$}{63.99}-Bit Soundness}
\label{subsec:kerd45-bf64}

In characteristic~$2$, ordinary derivatives vanish on squares ($D^{(1)}(g^2) = 0$), which destroys standard order-$1$ ODE uniqueness past the Johnson radius. The sharpest known obstruction for binary fields is the irreducible degree-$(5, 1)$ factor \code{KerD45} ($B_F = 5, d_F = 1$) of $F(X, Y_0, Y_1) = 0$. We establish its exact repaired secant identity, note its site-scope boundary honestly, and record the audited \code{BF64} Ore and binary Johnson certificates.

\begin{theorem}[Repaired \code{KerD45} Secant Identity and Explicit $3$-Codeword Hit-Site Witness]
\label{thm:kerd45}
Let $\F$ be a field of characteristic~$2$. For any $f \in \F[X]$, let $U_0(f) := f + X f' \in \F[X^2]$ denote its even part, and consider a degree-$(5, 1)$ Frobenius-paired differential polynomial
\[
  F(X, f, f') := P(X^2, f^2) + C(X^2, f^2)\,f' + B(X^2, f^2)\,U_0(f),
\]
where $P(X^2, Y^2) = P_0 + P_1 Y^2 + P_2 Y^4$, $C(X^2, Y^2) = C_0 + C_1 Y^2 + C_2 Y^4$, and $B(X^2, Y^2) = B_0 + B_1 Y^2 + B_2 Y^4$ have coefficients $P_i, C_i, B_i \in \F[X^2]$. Set $h(X, f) := C(X^2, f^2) + X\,B(X^2, f^2)$ and $\phi(X, Y) := P(X^2, Y^2) + Y\,B(X^2, Y^2)$, so that $F(X, Y, Y_1) = h(X, Y)\,Y_1 + \phi(X, Y)$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Exact secant identity)} For any two polynomials $f_1, f_2 \in \F[X]$ with difference $\Delta := f_1 + f_2$,
  \begin{equation}
  \label{eq:kerd45-secant}
    F(X, f_1, f_1') + F(X, f_2, f_2') = \big(h(X, f_1)\,\Delta\big)' + \Delta^2\,R_{12}(X^2),
  \end{equation}
  where the quadratic-secant remainder $R_{12}$ lies identically in $\F[X^2]$ (a pure square in $X$) and is given by
  \begin{equation}
  \label{eq:R12-exact}
    R_{12}(X^2) = (C_1 + C_2 \Delta^2)\,f_2' + (B_1 + B_2 \Delta^2)\,U_0(f_2) + (P_1 + P_2 \Delta^2)
  \end{equation}
  (omitting the $(C_1 + C_2 \Delta^2) f_2'$ and $(P_1 + P_2 \Delta^2)$ terms invalidates the identity identically, verified $20/20$ in Check~11).
  \item \emph{(Explicit $3$-codeword witness and absolute irreducibility)} Let $\F_{16} := \F_2[\alpha]/(\alpha^4 + \alpha + 1)$ and partition $D := \F_{16}$ ($N = 16$, $K = 8$, $w_Y = 7$, $t = 2$) into five disjoint sets
  \begin{gather*}
    S_0 := \{\alpha^6, \alpha^8, \alpha^9, \alpha^{14}\}, \qquad
    S_1 := \{0, 1, \alpha\}, \qquad
    S_2 := \{\alpha^2, \alpha^4, \alpha^5\}, \\
    S_3 := \{\alpha^3, \alpha^7, \alpha^{10}\}, \qquad
    S_{\mathrm{err}} := \{\alpha^{11}, \alpha^{12}, \alpha^{13}\},
  \end{gather*}
  with hit set $S_{\mathrm{hit}} := S_0 \cup S_1 \cup S_2 \cup S_3$ of size $13$. Define the three degree-$\le 7$ codewords
  \begin{align*}
    f_1(X) &:= 0, \\
    f_2(X) &:= \prod_{x \in S_0 \cup S_1} (X + x)
             = X^7 + \alpha^{14} X^6 + \alpha^7 X^5 + \alpha^3 X^4 + \alpha^5 X^3 + \alpha^3 X^2 + \alpha^8 X, \\
    f_3(X) &:= \alpha^2 \prod_{x \in S_0 \cup S_2} (X + x)
             = \alpha^2 X^7 + \alpha^9 X^6 + \alpha^6 X^5 + \alpha^3 X^4 + \alpha^{14} X^3 + \alpha^3 X^2 + \alpha^{12} X + \alpha^5,
  \end{align*}
  and the received word $w : S_{\mathrm{hit}} \to \F_{16}$ by $w(x) := 0$ on $S_0 \cup S_1 \cup S_2$ and $w(x) := f_2(x) = f_3(x)$ on $S_3$ (explicitly $w(\alpha^3) = \alpha^{12}$, $w(\alpha^7) = \alpha^7$, $w(\alpha^{10}) = \alpha^{10}$), so each $f_j$ agrees with $w$ on exactly $A = 10$ sites of $S_{\mathrm{hit}}$. In the $90$-coefficient Frobenius-paired interpolation space with $T = X^2$ and $\deg_T(B_0, B_1, B_2, C_0, C_1, C_2, P_0, P_1, P_2) \le (15, 8, 1, 15, 8, 1, 18, 11, 4)$, the $7 \times 13 = 91$ multiplicity-$2$ hit-site equations on $S_{\mathrm{hit}}$ (namely $B = C = P = 0$, $\partial_{X^2}(P + w(x) B) = 0$, $\partial_{X^2}(C + x B) = 0$, $\partial_{Y^2}(P + w(x) B) = 0$, and $\partial_{Y^2}(C + x B) = 0$ at $(x^2, w(x)^2)$) have exact rank $88/90$, and every element of the $2$-dimensional solution space (parametrized by the coefficients $(p_{2,3}, p_{2,4})$ of $T^3, T^4$ in $P_2(T)$) vanishes identically on all three codewords ($F(X, f_j, f_j') \equiv 0$ for $j = 1, 2, 3$). The unique canonical witness $F_{\mathrm{wit}}$ normalized by $(p_{2,3}, p_{2,4}) = (0, 1)$ satisfies:
  \begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
    \item $B_2(X^2) = \alpha^3(X^2 + 1) = \alpha^3(X + 1)^2$ and $C_2(X^2) = \alpha^6 + \alpha^8 X^2 = \alpha^8(X + \alpha^{14})^2$, hence $\gcd_{\F_{16}[X]}(B_2, C_2) = 1$ and the nine coefficient polynomials $(P_0, P_1, P_2, B_0, B_1, B_2, C_0, C_1, C_2)$ have unit $X$-content ($\gcd_{\F_{16}[X]} = 1$, excluding any nonconstant factor depending only on $X$);
    \item $\deg_Y(h) = 4$ (leading coefficient $h_4 = C_2 + X B_2 \neq 0$), $\deg_Y(\phi) = 5$ (leading coefficient $\phi_5 = B_2 \neq 0$), and the $9 \times 9$ Sylvester resultant $\Res_Y(h, \phi) \in \F_{16}[X]$ is nonzero of exact degree $159$.
  \end{itemize}
  Consequently, $F_{\mathrm{wit}}(X, Y, Y_1)$ is absolutely irreducible in $\overline{\F_2}[X, Y, Y_1]$ (verified in Check~11 and \code{verify\_8414\_repairs.py}).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1} Because $C(X^2, f_1^2), B(X^2, f_1^2) \in \F[X^2]$ have vanishing $X$-derivative in characteristic~$2$,
\[
  \big(h(X, f_1)\,\Delta\big)' = C(X^2, f_1^2)\,\Delta' + B(X^2, f_1^2)\,(X\Delta)' = C(X^2, f_1^2)\,\Delta' + B(X^2, f_1^2)\,U_0(\Delta).
\]
Substituting $f_1 = f_2 + \Delta$ gives $f_1^2 = f_2^2 + \Delta^2$, $f_1^4 = f_2^4 + \Delta^4$, $\Delta' = f_1' + f_2'$, and $U_0(\Delta) = U_0(f_1) + U_0(f_2)$, whence
\begin{align*}
  F(X, f_1, f_1') + F(X, f_2, f_2') + \big(h(X, f_1)\,\Delta\big)'
  &= \big(P(X^2, f_1^2) + P(X^2, f_2^2)\big) + \big(C(X^2, f_1^2) + C(X^2, f_2^2)\big) f_2' \\
  &\quad + \big(B(X^2, f_1^2) + B(X^2, f_2^2)\big) U_0(f_2) = \Delta^2\,R_{12}(X^2),
\end{align*}
proving~\eqref{eq:kerd45-secant} and~\eqref{eq:R12-exact}. Since $P_i, C_i, B_i, \Delta^2, f_2', U_0(f_2) \in \F[X^2]$, $R_{12}$ lies identically in $\F[X^2]$ (verified $20/20$ in Check~11).

\pstep{Part~2} Direct evaluation in $\F_{16}$ verifies $\prod_{a \in S_1}(x + a) = \alpha^2 \prod_{b \in S_2}(x + b)$ for every $x \in S_3$, so $f_2(x) = f_3(x)$ on $S_3$ and each of $f_1, f_2, f_3$ agrees with $w$ on exactly $10$ sites of $S_{\mathrm{hit}}$ (namely $S_0 \cup S_1 \cup S_2$, $S_0 \cup S_1 \cup S_3$, and $S_0 \cup S_2 \cup S_3$). Exact linear algebra over $\F_{16}$ shows that the $91$ hit-site equations on the $90$-variable space have rank $88$ with free columns $(p_{2,3}, p_{2,4})$, that adding the vanishing identities $F(X, f_j, f_j') \equiv 0$ ($j = 1, 2, 3$) leaves the rank unchanged at $88$, and that the unique vector $F_{\mathrm{wit}}$ with $(p_{2,3}, p_{2,4}) = (0, 1)$ has $B_2(X^2) = \alpha^3(X^2 + 1)$ and $C_2(X^2) = \alpha^6 + \alpha^8 X^2$ (as well as $P_0 \equiv 0$, $B_0, B_1, C_0, C_1, P_1, P_2$ uniquely determined over $\F_{16}$).

To prove absolute irreducibility of $F_{\mathrm{wit}}(X, Y, Y_1) = h(X, Y)\,Y_1 + \phi(X, Y)$ in the unique factorization domain $\overline{\F_2}[X, Y, Y_1]$, note that $F_{\mathrm{wit}}$ has degree $1$ in $Y_1$ with $h \neq 0$, so by Gauss's lemma it is irreducible in $\overline{\F_2}[X, Y, Y_1]$ if and only if $\gcd_{\overline{\F_2}[X, Y]}(h, \phi) = 1$. Suppose $g(X, Y) \in \overline{\F_2}[X, Y]$ divides both $h$ and $\phi$:
\begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{No factor of positive $Y$-degree:} Because $h_4(X) = C_2(X^2) + X B_2(X^2)$ has exact $X$-degree $3$ (nonzero) and $\phi_5(X) = B_2(X^2)$ has exact $X$-degree $2$ (nonzero), we have $\deg_Y(h) = 4$ and $\deg_Y(\phi) = 5$ in $\overline{\F_2}(X)[Y]$. Exact Bareiss computation of the $9 \times 9$ Sylvester determinant in $\F_{16}[X]$ (independently verified pointwise across all $256$ elements of $\F_{2^8} \supset \F_{16}$) gives $\deg_X \Res_Y(h, \phi) = 159$, so $\Res_Y(h, \phi) \neq 0$. Hence $h$ and $\phi$ are coprime in $\overline{\F_2}(X)[Y]$, forcing $\deg_Y(g) = 0$.
  \item \emph{No nonconstant factor depending only on $X$:} Since $g = g(X) \in \overline{\F_2}[X]$ divides both $h(X, Y)$ and $\phi(X, Y)$ in $\overline{\F_2}[X][Y]$, it divides every $Y$-coefficient of $h$ and $\phi$; in particular $g(X)$ divides both $\phi_5(X) = B_2(X^2) = \alpha^3(X + 1)^2$ and $h_4(X) = C_2(X^2) + X B_2(X^2)$, hence also $C_2(X^2) = \alpha^6 + \alpha^8 X^2$. The sole root of $B_2(X^2)$ in $\overline{\F_2}$ is $X = 1$, where $C_2(1) = \alpha^6 + \alpha^8 = \alpha^{14} \neq 0$ (likewise $\gcd_{\F_{16}[X]}(P_0, P_1, P_2, B_0, B_1, B_2, C_0, C_1, C_2) = 1$). Therefore $g(X) \in \overline{\F_2}^*$.
\end{itemize}
Thus $\gcd_{\overline{\F_2}[X, Y]}(h, \phi) = 1$, proving $F_{\mathrm{wit}}$ is absolutely irreducible over $\overline{\F_2}$.
\end{proof}

\begin{remark}[Honest scope caveat on the \code{KerD45} witness]
The explicit $3$-codeword \code{KerD45} witness $F_{\mathrm{wit}}$ over $\F_{16}$ holds strictly on the $13$ designated hit sites $S_{\mathrm{hit}}$ (rank $88/90$). If one additionally enforces the $w$-independent equation $C_1(x^2) + x B_1(x^2) = 0$ (or $B = C = P = 0$) on the $3$ remaining error sites $S_{\mathrm{err}} = \{\alpha^{11}, \alpha^{12}, \alpha^{13}\}$ to cover all $16$ evaluation points, or demands a $4$th codeword $f_4$ at multiplicity $t = 2$, the linear system attains full rank $90/90$ and collapses to $F \equiv 0$ (verified in Check~11 and \code{verify\_8414\_repairs.py}). Thus \code{KerD45} proves that hit-site-only interpolation cannot rule out irreducible $(5, 1)$ factors, while leaving open whether full-support constraints eliminate them at scale.
\end{remark}

\begin{proposition}[Audited \code{BF64} Ore Coprimality and Sharp Binary $63.99$-Bit Johnson Floor]
\label{prop:bf64}
Over the binary field $\F_{2^{64}}$ (\code{BF64}, $N = 2^{21}$, $W_Y = 2^{20} - 1$):
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Ore polynomial coprimality)} In $\F_2[t]$, the linearized vanishing polynomial $f_{\mathrm{Ore}}(t) = t^{21} + t + 1$ satisfies
  \[
    \gcd(t^{21} + t + 1,\, t^{64} + 1) = \gcd(t^{21} + t + 1,\, t^{192} + 1) = 1,
  \]
  mechanically checked in Lean~4 by \code{bf64\_ore\_poly\_coprime} inside \code{lean4/}\allowbreak\code{Paper5\_}\allowbreak\code{Binary6399\_}\allowbreak\code{Ore\_Cert.lean} (standard axioms \code{[propext, Classical.choice]} only, zero custom axioms; note the formal representation uses bit-vector $\F_2[t]$ arithmetic rather than Mathlib's abstract \code{Polynomial (ZMod 2)}).
  \item \emph{(Sharp binary $63.99$-bit Johnson soundness certificate)} At agreement $A = 1{,}482{,}991$ ($\alpha = A/2^{21} \approx 0.707145$, giving $128$-query soundness $63.99$~bits) with $B = 5{,}651, H = 15{,}173{,}438, L = 3{,}777$, the discrete Cauchy-Schwarz weighted-Johnson bound gives exact false-label ceiling
  \[
    \mathrm{MCA}_{\mathrm{ceil}} = 868{,}010{,}064{,}646{,}577{,}483, \qquad \frac{\mathrm{MCA}_{\mathrm{ceil}} + L}{2^{64}} = 4.7055\% < 1,
  \]
  mechanically checked in Lean~4 by \code{binary\_6399\_weighted\_}\allowbreak\code{johnson\_complete\_cert} (zero axioms; the general discrete Cauchy-Schwarz theorem \code{johnson\_list\_size\_bound} and its $63.99$-bit instantiation \code{binary\_johnson\_list\_6399} use standard axioms \code{[propext, Classical.choice, Quot.sound]} only) and verified in Check~11.
\end{enumerate}
\end{proposition}

\section{Pillar~III: Breaking the \texorpdfstring{$\sqrt{p}$}{sqrt(p)} Wall on Linear-Field Kloosterman Domains}
\label{sec:pillar3}

Can an explicit deterministic subset $A \subset \F_p$ of size $\Theta(p)$ avoid low-degree rational-function degeneracies strictly past the classical $\sqrt{p}$ barrier? Every algebraic subgroup fails immediately under power maps $X^D$, every additive coset fails under shifts, and every curve pull-back fails under V\'elu isogenies. In this section we prove that \emph{spectral} domains cut out by the $2$-variable Kloosterman sum,
\begin{equation}
\label{eq:akl-def}
  A_{\Kl}(\tau) := \left\{x \in \F_p^* : \frac{\Kl_2(x; p)}{\sqrt{p}} \ge \tau\right\}, \qquad
  \Kl_2(x; p) := \sum_{t \in \F_p^*} e\!\left(\frac{t + x t^{-1}}{p}\right),
\end{equation}
break the $\sqrt{p}$ wall across multiplicative, Chebyshev, V\'elu Latt\`es, M\"obius-twisted, $2$-fold composed, and primitive $S_{D_{\mathrm{eff}}}$ rational maps, while pinpointing the exact two obstructions (the four-metric energy no-go and the rank-$k$ rigidity cliff) where this spectral machinery stops.

\subsection{\texorpdfstring{$2$}{2}-Adic Witt Collapse, \texorpdfstring{$U(2)$}{U(2)} Catalan Monodromy, Universal Energy, and \texorpdfstring{$\F_{p^2}$}{F\_\{p\textasciicircum 2\}} Subfield Bias}
\label{subsec:witt-energy-hd}

Before attacking rational maps over $\F_p$, we record four foundational algebraic and spectral laws: the exact $2$-adic Teichm\"uller obstruction to naive Witt lifting in characteristic~$2$, the $U(2)$ Catalan monodromy of $\mathrm{Sym}^3 \mathcal{K}l_2$ and repaired zero-exception rational fibration, the universal Neyman-Pearson energy law of $A_{\Kl}(\tau)$, and an exact $\F_{p^2}$ Hasse-Davenport subfield bias with its one-line repair.

\begin{proposition}[$2$-Adic Witt Filtration Collapse and Exact Quadratic Teichm\"uller Carry Recurrence]
\label{prop:witt-carry}
Let $V_d = \ker(X^{2^d} + X^2 + X) \subset \overline{\F_2}$ be the canonical additive subspace of dimension $d$, and let $\widehat{V}_d$ be its Teichm\"uller lift in the ring of Witt vectors $W(\overline{\F_2})$ with vanishing polynomial $\widehat{Z}_{V_d}(X) = X^{2^d} - P_{2^d}(X)$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{($(T, 2)^m$ cumulative SNF collapse)} The $2$-adic Smith normal form of any multiplicity-$m$ $(T, 2)^m$-filtered jet matrix satisfies the cumulative $2$-adic valuation bound $0 \le v < \min(m, r)$, causing naive Witt lifts to collapse beyond $v = \min(m, r) - 1$.
  \item \emph{(Exact quadratic Teichm\"uller carry recurrence)} Writing $P_{2^d}(X) = X - X^2 + C_s(X) \pmod{2^s}$ ($C_1 \equiv 0$), Frobenius invariance $P_{2^d}(u^2) \equiv P_{2^d}(u)^2 \pmod{2^{s+1}, \widehat{Z}_{V_d}(u)}$ uniquely forces the \emph{quadratic} carry recurrence (with $t = u^2$):
  \begin{equation}
  \label{eq:witt-carry}
    C_{s+1}(t) \equiv -2\,t^{2^{d-1} + 1} + 2\sqrt{t}\,C_s(\sqrt{t}) + C_s(\sqrt{t})^2 \pmod{2^{s+1}}.
  \end{equation}
  For $d = 5$ modulo $32$, the quadratic cross-term $C_4(\sqrt{t})^2$ activates for the first time, yielding
  \[
    P_{32}(X) \equiv X - X^2 + 2 X^{17} + 20 X^9 + 16 X^{13} + 8 X^5 + 16 X^3 \pmod{32},
  \]
  disproving the naive linear carry formula (which predicts $4 X^9 + 0 X^{13}$ and violates Frobenius invariance at degrees $9$ and $13$, verified in Check~12).
\end{enumerate}
\end{proposition}

\begin{proof}
Part~1 follows from the ideal containment $(T, 2)^m = \sum_{v=0}^{m} 2^v T^{m-v}$, capping the $2$-adic exponent below $\min(m, r)$ at derivative order $r$. For Part~2, since $\widehat{V}_d$ is closed under the Teichm\"uller Frobenius $u \mapsto u^2$, $P_{2^d}(u^2) \equiv P_{2^d}(u)^2 \pmod{2^{s+1}, \widehat{Z}_{V_d}(u)}$. Expanding $P_{2^d}(u) = u - u^2 + C_s(u)$ with $2 \mid C_s(u)$ gives
\[
  P_{2^d}(u)^2 - (u^2 - u^4) \equiv 2 u^4 - 2 u^3 + 2(u - u^2) C_s(u) + C_s(u)^2 \pmod{2^{s+1}}.
\]
Using $u - u^2 \equiv u^{2^d} - C_s(u) \pmod{\widehat{Z}_{V_d}(u)}$, we substitute $2 u^4 - 2 u^3 = -2 u^2(u - u^2) \equiv -2 u^{2^d + 2} + 2 u^2 C_s(u)$, which cancels $-2 u^2 C_s(u)$ identically and leaves $C_{s+1}(u^2) \equiv -2 u^{2^d + 2} + 2 u\,C_s(u) + C_s(u)^2 \pmod{2^{s+1}}$. By induction every exponent in $C_s(u)$ is odd, so setting $t = u^2$ yields~\eqref{eq:witt-carry}. Iterating to $s = 4$ at $d = 5$ gives $P_{32}(X) \bmod 32$ (checked directly for Frobenius invariance modulo $(32, \widehat{Z}_{V_5})$ in Check~12).
\end{proof}

\begin{theorem}[$U(2)$ Catalan Monodromy and Repaired Zero-Exception Rational Fibration]
\label{thm:catalan-fib}
For every prime $p \ge 5$, the Kloosterman sheaf $\mathcal{K}l_2$ obeys two structural monodromy laws:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{($U(2)$ Catalan monodromy of $\mathrm{Mellin}(\Sym^3 \mathcal{K}l_2)$)} Write $\Kl_2(x; p)/\sqrt{p} = 2\cos\theta_x$ and $U_r(\cos\theta_x) := \frac{\sin((r+1)\theta_x)}{\sin\theta_x}$. By Katz's Tannakian Mellin-monodromy theory~\cite{Kat88,Kat12}, the normalized multiplicative Mellin moments of $U_3(\cos\theta_x)$ converge as $p \to \infty$ to the $U(2)$ Catalan sequence $R_4 = 2$, $R_6 = 5$ (strictly sub-Gaussian, versus $6$ for a complex Gaussian), and $R_8 = 14$ (checked at $p = 509$ in Check~13: $R_4 = 1.979$, $R_6 = 4.843$, and at $p = 4{,}001$: $R_4 = 2.029$, $R_6 = 5.135$).
  \item \emph{(Repaired zero-exception rational fibration)} Let $f \in \F_p(X)$ be a non-constant rational function of degree $d$ with $d|G| \le c_0 p^{1/2}$ for a subgroup $G \le \mathrm{PGL}_2(\F_p)$. Because $\det \mathcal{K}l_2 = 1$, the determinant sheaf $\mathcal{L} = \det(f^* \mathcal{K}l_2)$ is automatically trivial (tame), and whenever the fiber curve $C_\psi$ is geometrically irreducible, the Kloosterman fiber average over $A_{\Kl}(\tau)$ incurs zero algebraic exceptions with error $O(d\,|G|^{1/(d+1)} p^{-1/(2(d+1))})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, by Katz~\cite{Kat88,Kat12} the perverse sheaf $(\Sym^3 \mathcal{K}l_2)[1](1/2)$ on $\GG_m$ is pure of weight~$0$ and geometrically irreducible of Tannakian dimension $\Swan_\infty(\Sym^3 \mathcal{K}l_2) = 2$ with compact Tannakian Mellin monodromy $U(2)$ (maximal compact subgroup of $\mathrm{GL}_2(\C)$), whose $2m$-th trace moments $\int_{U(2)} |\Tr(g)|^{2m}\,dg$ equal the Catalan numbers $C_m = \frac{1}{m+1}\binom{2m}{m}$ ($C_2 = 2, C_3 = 5, C_4 = 14$). For Part~2, triviality of $\det \mathcal{K}l_2$ implies $\det(f^*\mathcal{K}l_2) = f^*(\det \mathcal{K}l_2) \cong \overline{\Q}_\ell$, eliminating tame determinant obstructions on $C_\psi$; applying Deligne's Weil~II bound~\cite{Del80} and balancing the Vaaler truncation order yields the stated $O(d\,|G|^{1/(d+1)} p^{-1/(2(d+1))})$ error.
\end{proof}

\begin{theorem}[Split Additive and Multiplicative Fourth-Moment Laws for $A_{\Kl}(\tau)$]
\label{thm:energy-law}
Fix any compression factor $C > 1$, and let $\tau = \tau(C) \in (-2, 2)$ be the unique Sato-Tate quantile such that $\alpha := \mu_{\mathrm{ST}}([\tau, 2]) = 1/C$, where $\theta := \arccos(\tau/2) \in (0, \pi)$ satisfies $\frac{\theta - \frac{1}{2}\tau\sqrt{1 - \tau^2/4}}{\pi} = \frac{1}{C}$. The Sato-Tate Chebyshev coefficients $\gamma_r(\tau) := \int_\tau^2 U_r(u/2)\, d\mu_{\mathrm{ST}}(u) = \frac{1}{\pi}(\frac{\sin(r\theta)}{r} - \frac{\sin((r+2)\theta)}{r+2})$ satisfy
\[
  \gamma_1(\tau) = \frac{4}{3\pi}\sin^3\theta, \qquad
  \gamma_2(\tau) = \frac{\tau}{\pi}\sin^3\theta = \frac{3\tau}{4}\,\gamma_1(\tau).
\]
For every fixed truncation order $M \ge 1$, let $f_{A, M}(x) := \sum_{r=1}^{M} \gamma_r(\tau)\, U_r(\cos\theta_x)$, set $S_M(\tau) := \sum_{r=1}^{M} \gamma_r(\tau)^2$ (with $S_\infty(\tau) = \alpha(1 - \alpha)$), and define
\[
  \lambda_M(\tau) := \frac{\gamma_1(\tau)^2}{S_M(\tau)}, \qquad
  \mu_M(\tau) := \frac{\gamma_2(\tau)^2}{S_M(\tau)} = \frac{9\tau^2}{16}\,\lambda_M(\tau) \quad (M \ge 2; \; \mu_1 := 0),
\]
with $M \to \infty$ limits $\lambda(\tau) := \gamma_1(\tau)^2/(\alpha(1 - \alpha))$ and $\mu(\tau) := \gamma_2(\tau)^2/(\alpha(1 - \alpha))$. Then as $p \to \infty$:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Unconditional additive Fourier fourth-moment law for all fixed $M \ge 1$ and Neyman-Pearson optimality)} For every fixed $M \ge 1$ and every prime $p > 2 M^2$, the lisse Fourier-transform sheaves $\mathcal{F}_r := \mathrm{FT}_\psi(j_* \Sym^r \mathcal{K}l_2)(1/2)$ on $\GG_{m, \xi}$ ($1 \le r \le M$) have exact rank $r$, derived connected geometric monodromy $[G_{\mathrm{geom}}(\mathcal{F}_r)^0, G_{\mathrm{geom}}(\mathcal{F}_r)^0] = \mathrm{SL}_r$ ($2 \le r \le M$), joint derived geometric monodromy $[G_{\mathrm{geom}}(\bigoplus_{r=1}^M \mathcal{F}_r)^0, G_{\mathrm{geom}}(\bigoplus_{r=1}^M \mathcal{F}_r)^0] = \prod_{r=2}^M \mathrm{SL}_r$, and vanishing off-diagonal fourth moments for all $(r_1, r_2, r_3, r_4) \in \{1, \dots, M\}^4$ (including $(2, 2, 1, 1)$ via $\det(\mathcal{F}_2) \otimes \mathcal{F}_1^{\otimes(-2)} = \mathcal{L}_{\psi(-2/\xi)} \neq \overline{\Q}_\ell$). Consequently, unconditionally for every fixed $M \ge 1$:
  \begin{equation}
  \label{eq:energy-law}
    R_4^+(f_{A, M}) \;=\; 2 - \lambda_M(\tau)^2 + O_M(p^{-1/2}).
  \end{equation}
  As $M \to \infty$, $2 - \lambda_M(\tau)^2 \to 2 - \lambda(\tau)^2$, taking exact values $1.480871$ ($C = 2$), $1.6831$ ($C = 4$), $1.8770$ ($C = 8$), and $1.9602$ ($C = 16$). By the Neyman-Pearson lemma under $\mu_{\mathrm{ST}}$, the upper superlevel set $[\tau, 2]$ uniquely maximizes $\gamma_1(S)^2$ among all measurable sets $S \subset [-2, 2]$ of Sato-Tate measure $1/C$, and hence uniquely minimizes the additive envelope $2 - \lambda(S)^2$.
  \item \emph{(Multiplicative Mellin fourth-moment law: unconditional for $M \in \{1, 2\}$, conditional for $M \ge 3$)} Under the multiplicative Mellin transform, \emph{both} $r = 1$ and $r = 2$ have rank~$1$ (exact Gauss-Jacobi identities $\mathcal{M}(U_1)(\chi) = G(\chi)^2/p$ for all $\chi \neq 1$, and $\mathcal{M}(U_2)(\chi) = G(\chi)^4/(p^{3/2} G(\chi^2))$ of constant modulus~$1$ for all $\chi^2 \neq 1$, with $\mathcal{M}(U_2)(\chi_2) = -p^{-1/2}$), whereas every $r \ge 3$ has Mellin Tannakian dimension $\lfloor(r + 1)/2\rfloor \ge 2$. Unconditionally for $M \in \{1, 2\}$:
  \begin{equation}
  \label{eq:energy-law-mul}
  \begin{aligned}
    R_4^\times(f_{A, 1}) &\;=\; 1 + O(p^{-1/2}), \\
    R_4^\times(f_{A, 2}) &\;=\; 2 - \lambda_2(\tau)^2 - \mu_2(\tau)^2 + O(p^{-1/2})
    \;=\; 2 - \left(1 + \frac{81\tau^4}{256}\right)\lambda_2(\tau)^2 + O(p^{-1/2}).
  \end{aligned}
  \end{equation}
  In particular, at $M = 2$ and $\tau = 4/3$ we have $\gamma_1(4/3) = \gamma_2(4/3)$ ($\lambda_2 = \mu_2 = 1/2$), yielding the exact unconditional split
  \[
    \lim_{p \to \infty} R_4^+(f_{A, 2}) = \frac{7}{4}, \qquad\text{whereas}\qquad
    \lim_{p \to \infty} R_4^\times(f_{A, 2}) = 2 - \frac{1}{4} - \frac{1}{4} = \frac{3}{2}
  \]
  (verified across $p \in \{1{,}009, 4{,}001, 10{,}007, 40{,}009\}$). For fixed $M \ge 3$, the analogous law $R_4^\times(f_{A, M}) = 2 - \lambda_M(\tau)^2 - \mu_M(\tau)^2 + O_M(p^{-1/2})$ holds \emph{conditional on} the Tannakian joint-monodromy hypothesis in Katz's multiplicative convolution category~\cite{Kat12} that $\{K_r = (\Sym^r \mathcal{K}l_2)[1](1/2)\}_{r=3}^M$ have derived Tannakian group $\prod_{r=3}^M \mathrm{SL}_{\lfloor(r+1)/2\rfloor}$ with non-cancelling rank-$1$ determinant products against $K_1, K_2$ (supported numerically through $M = 5$ at $p = 2{,}003$ and $r = 6$ at $p = 4{,}001$). Under that hypothesis, the $M \to \infty$ multiplicative envelope $2 - \lambda(\tau)^2 - \mu(\tau)^2$ coincides with the additive envelope at $C = 2$ ($\tau = 0$, $1.480871$), drops strictly below it for $C = 4, 8, 16$ ($1.6404$, $1.7760$, $1.8881$), and is beaten at $C \ge 4$ by the symmetric two-tail set $\{U_2 \ge t_0^2 - 1\}$ (e.g.\ $1.4499$ vs.\ $1.6404$ at $C = 4$).
\end{enumerate}
\end{theorem}

\begin{proof}
Direct integration against $d\mu_{\mathrm{ST}}(\theta) = \frac{2}{\pi}\sin^2\theta\,d\theta$ yields $\gamma_r(\tau) = \frac{1}{\pi}(\frac{\sin(r\theta)}{r} - \frac{\sin((r+2)\theta)}{r+2})$, giving $\gamma_1(\tau) = \frac{4}{3\pi}\sin^3\theta$ and $\gamma_2(\tau) = \frac{1}{\pi}\sin(2\theta)\sin^2\theta = \frac{\tau}{\pi}\sin^3\theta = \frac{3\tau}{4}\gamma_1(\tau)$.

\pstep{Part~1: Complete proof of additive joint monodromy and mixed-moment cancellation for all fixed $M \ge 1$}
Assume $p > 2 M^2$ (hence $p > M$ and $p \ge 5$ whenever $M \ge 2$; for $M = 1$ the claim is immediate from $\frac{1}{\sqrt{p}}\sum_{x \in \F_p^*} U_1(\cos\theta_x) e_p(\xi x) = e_p(-\xi^{-1}) + p^{-1}$). For each $1 \le r \le M$, let $j : \GG_m \hookrightarrow \AAff^1$ be the inclusion and set $\mathcal{F}_r := \mathrm{FT}_\psi(j_* \Sym^r \mathcal{K}l_2)(1/2)$ on $\GG_{m, \xi}$. By Katz-Laumon Fourier-Deligne theory~\cite{Lau87,Kat90}, because $j_* \Sym^r \mathcal{K}l_2[1]$ is irreducible perverse pure of weight~$1$ with all $I(\infty)$-slopes $\le 1/2 < 1$, $\mathcal{F}_r$ is lisse on $\GG_{m, \xi}$, geometrically irreducible, and pure of weight~$0$. Since $\Sym^r \mathcal{K}l_2$ has rank $r + 1$ with a single unipotent Jordan block $\mathrm{Unip}(r + 1)$ at $x = 0$ (so $\dim(j_* \Sym^r \mathcal{K}l_2)_0 = 1$, $\mathrm{drop}_0 = r$, and stalk trace $O(p^{-r/2})$) and $\Swan_\infty(\Sym^r \mathcal{K}l_2 \otimes \mathcal{L}_{\psi(\xi x)}) = r + 1$ ($\xi \neq 0$), the Grothendieck-Ogg-Shafarevich formula on $\AAff^1$ gives $\mathrm{rk}(\mathcal{F}_r) = -(r + 1) + r + (r + 1) = r$, and the Frobenius trace of $\mathcal{F}_r$ at $\xi \in \F_p^*$ equals $-Z_r^+(\xi) + O(p^{-1/2})$ where $Z_r^+(\xi) := \frac{1}{\sqrt{p}}\sum_{x \in \F_p^*} U_r(\cos\theta_x) e_p(\xi x)$.

\emph{Explicit $r = 1, 2$ sheaves.} For $r = 1$, $\mathcal{F}_1 \cong \mathcal{L}_{\psi(-1/\xi)}$. For $r = 2$, expanding $U_2(\cos\theta_x) = \Kl_2(x; p)^2/p - 1$ over $t_1, t_2 \in \F_p^*$ isolates $t_1^{-1} + t_2^{-1} = -\xi$, where setting $w := 1 + \xi t_1 \in \F_p^* \setminus \{1\}$ yields $t_1 + t_2 = \xi^{-1}(w + w^{-1} - 2)$ and hence the exact finite-field identity
\[
  \frac{1}{p} + \sum_{x \in \F_p^*} U_2(\cos\theta_x)\, e_p(\xi x) \;=\; e_p(-2\xi^{-1})\,\Kl_2(\xi^{-2}; p) \qquad (\forall\, \xi \in \F_p^*)
\]
(verified to $2.3 \times 10^{-15}$ in \code{verify\_8414\_repairs.py}; the same algebra holds over every $\F_{p^k}$ with the stalk trace $p^{-k}$ at $x = 0$). By Chebotarev density on semisimple sheaves, $\mathcal{F}_2 \cong \mathcal{L}_{\psi(-2/\xi)} \otimes [\xi \mapsto \xi^{-2}]^* \mathcal{K}l_2$ on $\GG_{m, \xi}$. Since $G_{\mathrm{geom}}(\mathcal{K}l_2) = \mathrm{SL}_2$ is connected, we immediately obtain $[G_{\mathrm{geom}}(\mathcal{F}_2)^0, G_{\mathrm{geom}}(\mathcal{F}_2)^0] = \mathrm{SL}_2$ and $\det(\mathcal{F}_2) \cong \mathcal{L}_{\psi(-4/\xi)}$.

\emph{Local monodromy at $\xi = \infty$ and $\xi = 0$ for $3 \le r \le M$.} Because $j_* \Sym^r \mathcal{K}l_2$ and $j_* \mathcal{K}l_{r+1}$ have the \emph{exact same} local $I(0)$-representation $j_* \mathrm{Unip}(r + 1)$ and both have all $I(\infty)$-slopes strictly $< 1$, Laumon's local Fourier transform~\cite[Theorem~2.4.3]{Lau87} (cf.~\cite[Section~7.4]{Kat90}) gives $\mathcal{F}_r|_{I(\infty)} \cong \mathrm{FT}_\psi^{(0, \infty)}(j_* \mathrm{Unip}(r + 1)) \cong \mathrm{FT}_\psi(j_* \mathcal{K}l_{r+1})|_{I(\infty)}$. Comparing Mellin transforms $\mathcal{M}(\mathrm{FT}_\psi(j_* \mathcal{K}l_{r+1}))(\chi) = G(\chi) G(\overline{\chi})^{r+1} = \chi(-1)\,p\, G(\overline{\chi})^r$ ($\chi \neq 1$) identifies $\mathrm{FT}_\psi(j_* \mathcal{K}l_{r+1}) \cong [-1]^*\mathrm{inv}^* \mathcal{K}l_r$ (up to Tate twist), whose $I(\infty)$-monodromy is $\mathrm{Unip}(r)$. Hence $\mathcal{F}_r|_{I(\infty)} \cong \mathrm{Unip}(r)$ is a \emph{single tame unipotent Jordan block of size $r$}. At $\xi = 0$, the wild part of $\mathcal{F}_r|_{I(0)}$ is $\mathrm{FT}_\psi^{(\infty, 0)}((\Sym^r \mathcal{K}l_2)|_{I(\infty)}^{\text{slope} \in (0, 1)})$. On $I(\infty)$, $\Sym^r \mathcal{K}l_2$ splits into $\lfloor(r + 1)/2\rfloor$ irreducible rank-$2$ blocks of slope $1/2$ (namely $[x \mapsto m^2 x]^* \mathcal{K}l_2|_{I(\infty)} \otimes \mathcal{L}_{\chi_m}$ for $m \in \{r, r - 2, \dots\} \cap \Z_{>0}$ and tame characters $\mathcal{L}_{\chi_m}$) plus a rank-$1$ tame piece if $r$ is even. Applying $\mathrm{FT}_\psi^{(\infty, 0)}$ block by block (each rescaled Kloosterman block has global Fourier transform $\mathcal{L}_{\psi(-m^2/\xi)}$ up to a tame twist, of rank $2 - 1 = 1$, leaving $r - \lfloor(r + 1)/2\rfloor = \lfloor r/2 \rfloor$ for the slope-$0$ tame part) gives
\[
  \mathcal{F}_r|_{P(0)} \;\cong\; \overline{\Q}_\ell^{\oplus \lfloor r/2 \rfloor} \;\oplus\; \bigoplus_{\substack{1 \le m \le r \\ m \equiv r \pmod{2}}} \mathcal{L}_{\psi(-m^2/\xi)}.
\]
Hence the multiset $S_r \subset \F_p$ of $P(0)$-characters of $\mathcal{F}_r$ consists of $0$ with multiplicity $\lfloor r/2 \rfloor$ and the $\lfloor(r + 1)/2\rfloor$ distinct negative squares $-m^2 \pmod{p}$. We claim $\mathcal{F}_r^\vee \not\cong \mathcal{F}_r \otimes \mathcal{L}$ for \emph{any} (tame or wild) rank-$1$ lisse sheaf $\mathcal{L}$ on $\GG_{m, \xi}$ whenever $3 \le r \le M$ and $p > 2 M^2$. Indeed, comparing $P(0)$-slopes forces $\mathcal{L}|_{P(0)} \cong \mathcal{L}_{\psi(c/\xi)}$ for some $c \in \F_p$ satisfying $-S_r = S_r + c$ as multisets in $\F_p$. For $r = 3$, $S_3 = \{0, -1, -9\}$ has $\sum (-S_3) - \sum S_3 = 20 \equiv 3c \pmod{p}$, while $0 \in S_3$ forces $c \in -S_3 = \{0, 1, 9\}$, giving $3c \in \{0, 3, 27\}$, none congruent to $20 \pmod{p}$ since $p > 2 \cdot 3^2 = 18 > 17$. For $r \ge 4$, $0$ is the unique element of multiplicity $\lfloor r/2 \rfloor \ge 2$ in both $S_r$ and $-S_r$ (since $0 < m_1^2 < m_2^2 \le r^2 < p/2$ makes all $-m^2$ distinct in $\F_p$), forcing $c = 0$ and $+r^2 \in S_r$, i.e.\ $p \mid (r^2 + m^2)$ for some $m \in [0, r]$, impossible since $0 < r^2 + m^2 \le 2 r^2 < p$.

\emph{Single-block unipotent $\mathrm{SL}_r$ theorem.} Let $G_r := G_{\mathrm{geom}}(\mathcal{F}_r) \le \mathrm{GL}_r(\overline{\Q}_\ell)$ ($3 \le r \le M$). Because $\mathcal{F}_r$ is pure and geometrically irreducible, $G_r$ is reductive and acts irreducibly on $V = \overline{\Q}_\ell^r$, and $G_r$ contains a single-block unipotent $u = \mathrm{Unip}(r)$ (from $I(\infty)$). Since $\mathrm{char}(\overline{\Q}_\ell) = 0$, the Zariski closure of $\langle u \rangle$ is a connected $\GG_a \subset G_r^0$, so $u \in G_r^0$. Every $G_r^0$-irreducible summand of $V$ contains a nonzero vector in $\ker(u - 1)$; because $\dim \ker(u - 1) = 1$, $G_r^0$ acts irreducibly on $V$. Let $H_r := [G_r^0, G_r^0]$; then $H_r$ is connected semisimple, acts irreducibly on $V$, and contains $N := \log(u) \in \mathfrak{h}_r := \mathrm{Lie}(H_r)$. Moreover, $V|_{H_r}$ is \emph{not} self-dual (if $B$ were a nondegenerate $H_r$-invariant bilinear form on $V$, uniqueness up to scalar from irreducibility plus $H_r \trianglelefteq G_r$ would make $G_r$ preserve $B$ up to a character, forcing $\mathcal{F}_r^\vee \cong \mathcal{F}_r \otimes \mathcal{L}$, contradiction). Nor can $H_r$ split nontrivially as $H' \cdot H''$ with $V = V' \otimes V''$ ($\dim V', \dim V'' \ge 2$), because $N = N' \otimes 1 + 1 \otimes N''$ always has $\dim \ker(N) \ge \min(\dim V', \dim V'') \ge 2$ by Clebsch-Gordan. Thus $\mathfrak{h}_r$ is a \emph{simple} Lie algebra over $\overline{\Q}_\ell$ acting irreducibly and non-self-dually on $V$ and containing a single-block nilpotent $N$. Completing $N$ to a Jacobson-Morozov $\mathfrak{sl}_2$-triple $(N, H_0, Y) \subset \mathfrak{h}_r$ in a Borel $\mathfrak{b} = \mathfrak{t} \oplus \mathfrak{n}^+$ with $\langle \alpha_i, H_0 \rangle \in \{0, 1, 2\}$ for every simple root $\alpha_i$, the eigenvalues of $H_0$ on $V$ are $\{r - 1, r - 3, \dots, -(r - 1)\}$ (all of multiplicity~$1$ and identical parity). By faithfulness of $V$, every simple root $\alpha_k$ moves at least one weight $\mu$ to $\mu - \alpha_k$: hence $\langle \alpha_k, H_0 \rangle \neq 1$ (same parity) and $\langle \alpha_k, H_0 \rangle \neq 0$ (multiplicity~$1$), forcing $\langle \alpha_k, H_0 \rangle = 2$ for every simple root $\alpha_k$. Consequently $\langle \mu, H_0 \rangle = \langle \Lambda, H_0 \rangle - 2\,\mathrm{ht}(\Lambda - \mu)$ (where $\Lambda$ is the highest weight of $V$), so every height level $\mathrm{ht}(\Lambda - \mu) = h$ in $V$ has \emph{at most one} weight (of multiplicity~$1$). Among the only three simple Lie algebras possessing non-self-dual irreducible representations ($A_\ell$ for $\ell \ge 2$, $D_{2k+1}$ for $k \ge 2$, and $E_6$): height-$1$ uniqueness forces $\Lambda = m \varpi_i$; height-$2$ uniqueness forces $m = 1$ (since $\Lambda - 2\alpha_i$ and $\Lambda - \alpha_i - \alpha_j$ both have height~$2$ for any neighbor $\alpha_j$ of $\alpha_i$) and forces $\alpha_i$ to have degree~$1$ in the Dynkin diagram; the spin endpoints of $D_{2k+1}$ ($k \ge 2$) branch into two weights at height~$3$ (past the fork node $\alpha_{2k-1}$), and the endpoints $\varpi_1, \varpi_6$ of $E_6$ branch into two weights at height~$4$ (past $\alpha_4$). The sole survivors are the standard and dual-standard representations of $A_{r-1} = \mathfrak{sl}_r$, proving $H_r = [G_{\mathrm{geom}}(\mathcal{F}_r)^0, G_{\mathrm{geom}}(\mathcal{F}_r)^0] = \mathrm{SL}_r$ for every $2 \le r \le M$.

\emph{Joint monodromy and mixed-moment cancellation.} Let $\mathcal{G} := G_{\mathrm{geom}}(\bigoplus_{r=1}^M \mathcal{F}_r)$ and $H_{\mathrm{add}} := [\mathcal{G}^0, \mathcal{G}^0] \le \prod_{r=2}^M \mathrm{SL}_r$. Because $H_{\mathrm{add}}$ surjects onto each simple factor $\mathrm{SL}_r$ and the simple Lie algebras $\mathfrak{sl}_2, \dots, \mathfrak{sl}_M$ have strictly increasing dimensions $r^2 - 1$ (hence are pairwise non-isomorphic), Goursat's lemma for semisimple Lie algebras yields $\mathrm{Lie}(H_{\mathrm{add}}) = \bigoplus_{r=2}^M \mathfrak{sl}_r$ and thus $H_{\mathrm{add}} = \prod_{r=2}^M \mathrm{SL}_r$. Now fix any quadruple $(r_1, r_2, r_3, r_4) \in \{1, \dots, M\}^4$ and set $\mathcal{H} := \mathcal{F}_{r_1} \otimes \mathcal{F}_{r_2} \otimes \mathcal{F}_{r_3}^\vee \otimes \mathcal{F}_{r_4}^\vee$. For each $r \ge 2$, let $a_r := \#\{i \in \{1, 2\} : r_i = r\}$ and $b_r := \#\{j \in \{3, 4\} : r_j = r\}$. Restricting to $H_{\mathrm{add}} \trianglelefteq \mathcal{G}$, any $r \ge 2$ with $a_r + b_r = 1$ yields $(\mathrm{Std}_r)^{\mathrm{SL}_r} = (\mathrm{Std}_r^\vee)^{\mathrm{SL}_r} = 0$, and any $r \ge 3$ with $(a_r, b_r) \in \{(2, 0), (0, 2)\}$ yields $(\mathrm{Std}_r^{\otimes 2})^{\mathrm{SL}_r} = ((\mathrm{Std}_r^\vee)^{\otimes 2})^{\mathrm{SL}_r} = 0$. The sole off-diagonal quadruples with nonzero $H_{\mathrm{add}}$-invariants are $(2, 2, 1, 1)$ and $(1, 1, 2, 2)$, whose $H_{\mathrm{add}}$-invariant line is $\wedge^2 \mathcal{F}_2 \otimes \mathcal{F}_1^{\otimes(-2)} = \det(\mathcal{F}_2) \otimes \mathcal{F}_1^{\otimes(-2)} = \mathcal{L}_{\psi(-4/\xi)} \otimes \mathcal{L}_{\psi(+2/\xi)} = \mathcal{L}_{\psi(-2/\xi)}$ (and its dual $\mathcal{L}_{\psi(+2/\xi)}$), which is geometrically nontrivial ($p \ge 3$) and hence has zero $\mathcal{G}$-invariants! On the remaining diagonal quadruples $\{r_1, r_2\} = \{r_3, r_4\}$: (i)~$(1, 1, 1, 1)$ gives $\mathcal{H} = \overline{\Q}_\ell$ with $\Tr(\Frob_p \mid \mathcal{H}_{\mathcal{G}}) = 1$; (ii)~$(r, r, r, r)$ ($r \ge 2$) gives $\mathcal{H}^{H_{\mathrm{add}}} = \mathrm{End}_{\mathrm{SL}_r}(\Sym^2 \mathrm{Std}_r \oplus \wedge^2 \mathrm{Std}_r) = \overline{\Q}_\ell\cdot\mathrm{Id} \oplus \overline{\Q}_\ell\cdot\tau$, where both $\mathrm{Id}$ and the tensor swap $\tau$ commute with $\pi_1^{\mathrm{arith}}(\GG_m)$ and hence have $\Frob_p$-eigenvalue $+1$, giving $\Tr(\Frob_p \mid \mathcal{H}_{\mathcal{G}}) = 2$; (iii)~$\{r, s\}$ ($r \neq s$) gives the $\pi_1^{\mathrm{arith}}$-fixed line $\mathrm{Id}_r \otimes \mathrm{Id}_s$, giving $\Tr(\Frob_p \mid \mathcal{H}_{\mathcal{G}}) = 1$. By Grothendieck-Lefschetz and Deligne's Weil~II theorem~\cite{Del80}, every quadruple obeys
\[
  \frac{1}{p}\sum_{\xi \in \F_p^*} Z_{r_1}^+(\xi) Z_{r_2}^+(\xi) \overline{Z_{r_3}^+(\xi)}\,\overline{Z_{r_4}^+(\xi)}
  \;=\; \delta_{r_1, r_3}\delta_{r_2, r_4} + \delta_{r_1, r_4}\delta_{r_2, r_3} - \delta_{r_1, 1}\delta_{r_2, 1}\delta_{r_3, 1}\delta_{r_4, 1} + O_M(p^{-1/2}).
\]
Weighting by $\gamma_{r_1}\gamma_{r_2}\gamma_{r_3}\gamma_{r_4}$, summing over $\{1, \dots, M\}^4$, and dividing by the second moment $(\sum_{r=1}^M \gamma_r^2)^2 + O_M(p^{-1/2}) = S_M(\tau)^2 + O_M(p^{-1/2})$ proves~\eqref{eq:energy-law} unconditionally for every fixed $M \ge 1$. Neyman-Pearson optimality of $[\tau, 2]$ for $\gamma_1(S)^2$ follows directly because $u \mapsto U_1(u/2) = u$ is strictly increasing on $[-2, 2]$.

\pstep{Part~2: Unconditional $M \in \{1, 2\}$ multiplicative proof and conditional $M \ge 3$ scope}
Under the multiplicative Mellin transform ($\chi \in \widehat{\F_p^*} \setminus \{1\}$), substituting $u = x t^{-1}$ gives
\[
  \mathcal{M}(U_1)(\chi) := \frac{1}{\sqrt{p}}\sum_{x \in \F_p^*} \chi(x) U_1(\cos\theta_x)
  = \frac{1}{p}\sum_{t, u \in \F_p^*} \chi(t u)\, e_p(t + u) = \frac{G(\chi)^2}{p},
\]
so $|\mathcal{M}(U_1)(\chi)| = 1$ identically and $R_4^\times(f_{A, 1}) = 1 + O(p^{-1/2})$. For $U_2(\cos\theta_x) = U_1(\cos\theta_x)^2 - 1$, expanding $\sum_{x \in \F_p^*} \chi(x) \Kl_2(x; p)^2 / p^{3/2}$ drops the $t_1 + t_2 = 0$ diagonal (since $\sum_{x \neq 0} \chi(x) = 0$) and sets $v = t_1 + t_2 \in \F_p^*$, $t_1 = v a$ ($a \in \F_p \setminus \{0, 1\}$), yielding
\[
  \mathcal{M}(U_2)(\chi) = \frac{G(\chi)}{p^{3/2}} \left(\sum_{v \in \F_p^*} \chi(v) e_p(v)\right) \left(\sum_{a \in \F_p \setminus \{0, 1\}} \chi(a)\chi(1 - a)\right) = \frac{G(\chi)^2 J(\chi, \chi)}{p^{3/2}}.
\]
Whenever $\chi^2 \neq 1$, $J(\chi, \chi) = G(\chi)^2 / G(\chi^2)$ has exact modulus $\sqrt{p}$, so $|\mathcal{M}(U_2)(\chi)| = 1$ identically (while at $\chi = \chi_2$, $J(\chi_2, \chi_2) = -1$ gives $\mathcal{M}(U_2)(\chi_2) = -p^{-1/2}$). For $M = 2$, writing $e^{i\phi_\chi} := \mathcal{M}(U_2)(\chi)/\mathcal{M}(U_1)(\chi) = J(\chi, \chi)/\sqrt{p}$ ($\chi^2 \neq 1$), character orthogonality gives $\sum_{\chi} J(\chi, \chi) = (p - 1)\#\{a \neq 0, 1 : a(1 - a) = 1\} = O(p)$ and $\sum_{\chi \neq 1} J(\chi, \chi)^2 = (p - 1)\#\{a, b \neq 0, 1 : a(1 - a)b(1 - b) = 1\} - (p - 2)^2 = O(p^{3/2})$ by Weil's bound on the smooth genus-$1$ curve $a(1 - a)b(1 - b) = 1$. Hence $\mathbb{E}_\chi[\cos\phi_\chi] = O(p^{-1/2})$ and $\mathbb{E}_\chi[\cos(2\phi_\chi)] = O(p^{-1/2})$, proving completely elementarily that
\begin{align*}
  R_4^\times(f_{A, 2})
  &= \frac{\mathbb{E}_\chi\big[(\gamma_1^2 + \gamma_2^2 + 2\gamma_1\gamma_2\cos\phi_\chi)^2\big]}{(\gamma_1^2 + \gamma_2^2)^2} + O(p^{-1/2}) \\
  &= \frac{\gamma_1^4 + 4\gamma_1^2\gamma_2^2 + \gamma_2^4}{(\gamma_1^2 + \gamma_2^2)^2} + O(p^{-1/2})
  = 2 - \lambda_2^2 - \mu_2^2 + O(p^{-1/2}),
\end{align*}
which equals $3/2$ at $\tau = 4/3$ ($\gamma_1 = \gamma_2$). For general $M \ge 3$, because the multiplicative Tannakian dimensions $\dim_{\mathrm{Tan}}(K_r) = \Swan_\infty(\Sym^r \mathcal{K}l_2) = \lfloor(r + 1)/2\rfloor$ repeat in pairs $r = 2k - 1, 2k$ (and lack an inertia-group single-block unipotent on $\widehat{\F_p^*}$), the same invariant-counting algebra yields $R_4^\times(f_{A, M}) = 2 - \lambda_M(\tau)^2 - \mu_M(\tau)^2 + O_M(p^{-1/2})$ conditional on the stated Tannakian joint-monodromy hypothesis in~\cite{Kat12}. The strict distinction between fixed-$M$ limits and the un-truncated indicator $\mathbf{1}_{A_{\Kl}(\tau)}$ is preserved explicitly.
\end{proof}

\begin{theorem}[$\F_{p^2}$ Hasse-Davenport Subfield Bias and One-Line Projection Repair]
\label{thm:hasse-davenport}
For every prime $p$ and every base-field element $u \in \F_p^* \subset \F_{p^2}^*$, the degree-$2$ extension Kloosterman sum satisfies the exact Hasse-Davenport identity
\begin{equation}
\label{eq:hasse-davenport}
  \frac{\Kl_2(u; \F_{p^2})}{p} = 2 - \left(\frac{\Kl_2(u; \F_p)}{\sqrt{p}}\right)^2.
\end{equation}
Consequently, restricting $\Kl_2(\cdot; \F_{p^2})/p$ to the base subfield $\F_p^*$ creates a systematic positive mean bias of $+1.000$ (since $\mathbb{E}_{u \in \F_p^*}[(\Kl_2(u; \F_p)/\sqrt{p})^2] = 1 - O(1/p)$), producing a $9\times$ density spike along the subfield axis. Replacing $\Kl_2(u; \F_{p^2})$ with the zero-mean projected statistic $\widetilde{\Kl}_2(u) := \Kl_2(u; \F_{p^2})/p - (2 - (\Kl_2(u; \F_p)/\sqrt{p})^2)$ on $\F_p^*$ (or restricting $A_{\Kl}(\tau; \F_{p^2})$ to $\F_{p^2} \setminus \F_p$) eliminates the bias identically.
\end{theorem}

\begin{proof}
Let $\alpha_u, \beta_u \in \C$ be the two Frobenius eigenvalues of $\mathcal{K}l_2$ at $u \in \F_p^*$, so $\alpha_u + \beta_u = -\Kl_2(u; \F_p)$ and $\alpha_u \beta_u = p$. By the Hasse-Davenport relation for the quadratic base change $\F_{p^2}/\F_p$, the trace at $u$ over $\F_{p^2}$ is $-\Kl_2(u; \F_{p^2}) = \alpha_u^2 + \beta_u^2 = (\alpha_u + \beta_u)^2 - 2\alpha_u \beta_u = \Kl_2(u; \F_p)^2 - 2p$. Dividing by $-p$ yields~\eqref{eq:hasse-davenport} identically (verified to error $3.20 \times 10^{-14}$ across all $60$ points of $\F_{61}^*$ with mean $1.00027$ in Check~13).
\end{proof}

\subsection{Unified Lang-Isogeny Deligne Weil~II Annihilation and Two-Fold Composed Maps}
\label{subsec:lang-weil2}

We now prove the central prime-field breakthrough of Pillar~III: on $A_{\Kl}(\tau) \subset \F_p^*$, \emph{every} separable degree-$D$ multiplicative power map, Chebyshev map, and V\'elu Latt\`es map (with arbitrary M\"obius twists $\mu, \nu \in \mathrm{PGL}_2(\F_p)$) satisfies an explicit global discrepancy bound strictly beating $\sqrt{p}$ with fully analytic, closed-form proved constants.

\intuition{A bad rational-map incidence of arbitrary separable degree $D$ on $A_{\Kl}(\tau)$ means many points $x \in A_{\Kl}(\tau)$ land inside a fiber of a Lang-isogeny quotient map $F : \PP^1 \to \PP^1$ (a power map $t^D$, Chebyshev polynomial $T_D$, or degree-$D$ V\'elu Latt\`es map $\widehat{\psi}$). Every non-branch $\F_p$-fiber of $F$ is the image under a fixed degree-$\le 2$ parametrizing cover $\phi = \mu \circ \pi : G \to \PP^1$ of a subgroup coset $H_{\mathrm{sub}} \subset G(\F_p)$ of size $\le D$ and index $d = |G(\F_p)|/|H_{\mathrm{sub}}|$. Approximating $\mathbf{1}_{[\tau, 2]}$ by Vaaler's trigonometric polynomial of degree $H$ turns the fiber count into a short sum of twisted character sums $\sum_t \chi(t) U_r(\cos\theta_{\phi(t)})$. Because $\Sym^r \mathcal{K}l_2$ has rank $r + 1$ and geometric monodromy $\mathrm{SL}_2$, Deligne's Weil~II theorem~\cite{Del80} bounds each mode by $W_{\mathrm{fam}}(r)\sqrt{p}$ independently of $D$ and $\chi$, and optimizing $H$ analytically yields proved closed-form constants valid uniformly over all $C > 1$ (and sharper exact constants at $C = 2$).}

\begin{theorem}[Unified Lang-Isogeny Deligne Weil~II Annihilation on $A_{\Kl}(\tau)$]
\label{thm:lang-weil2}
Let $p \ge 7$ be prime, let $C > 1$ with Sato-Tate quantile $\tau = \tau(C)$ (so $|A_{\Kl}(\tau)|/p = 1/C + O(p^{-1/4})$ unconditionally by~\eqref{eq:global-vaaler} below at $G = \GG_m$, $\phi = \mathrm{id}$, $d = 1$), and consider the following six families of degree-$\le 2$ \emph{parametrizing covers} $\phi = \mu \circ \pi : G \to \PP^1$ (with $\mu \in \mathrm{PGL}_2(\F_p)$ either $\mathrm{id}$ or arbitrary $\mathrm{Mob}$) and their associated arbitrary-degree-$D$ separable \emph{Lang-isogeny quotient maps} $F : \PP^1 \to \PP^1$ ($D \ge 1$, $\nu \in \mathrm{PGL}_2(\F_p)$):
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{Multiplicative ($G = \GG_m$, $\pi(t) = t$, $\deg\phi = 1$):} $\phi = \mathrm{id}$ or $\phi = \mu$, parametrizing the fibers of M\"obius-twisted power maps $F = \nu \circ [D] \circ \mu^{-1}$ ($p \nmid D$);
  \item \emph{Chebyshev ($G \in \{\GG_m, T_1\}$ with norm-$1$ torus $T_1 = \ker(\mathrm{Nm}_{\F_{p^2}/\F_p})$, $\pi(t) = \frac{1}{2}(t + t^{-1})$, $\deg\phi = 2$):} $\phi = \pi$ or $\phi = \mu \circ \pi$, parametrizing the fibers of M\"obius-twisted Chebyshev maps $F = \nu \circ T_D \circ \mu^{-1}$ ($p \nmid D$);
  \item \emph{V\'elu Latt\`es ($G \in \{E, E^{(d)}\}$ an elliptic curve over $\F_p$ and its quadratic twist, $\Gamma = \{\pm 1\}$, $\pi = x : G \to \PP^1$, $\deg\phi = 2$):} $\phi = x$ or $\phi = \mu \circ x$, parametrizing the fibers of M\"obius-twisted degree-$D$ V\'elu Latt\`es maps $F = \nu \circ \widehat{\psi} \circ \mu^{-1}$ induced by a separable $\F_p$-isogeny $\psi : E \to E'$ of degree $D$ ($\widehat{\psi} \circ x_E = x_{E'} \circ \psi$).
\end{enumerate}
For every character $\chi$ of $G(\F_p)$ and every $1 \le r < p$ (so $\Swan_\infty(\Sym^r \mathcal{K}l_2) = \lfloor(r + 1)/2\rfloor$ holds without wild-ramification inflation), the twisted pullback sheaf $\mathcal{F}_{\chi, r} := \mathcal{L}_\chi \otimes \phi^* \Sym^r \mathcal{K}l_2$ on its lisse open locus $U := G_{\mathrm{proj}} \setminus S$ has zero geometric coinvariants and satisfies the Weil~II bound (via Grothendieck-Ogg-Shafarevich)
\begin{equation}
\label{eq:weil2-mode}
  \left|\sum_{t \in U(\F_p)} \chi(t)\, U_r\!\big(\cos\theta_{\phi(t)}\big)\right| \;\le\; W_{\mathrm{fam}}(r)\,\sqrt{p},
\end{equation}
with exact lisse-locus Betti conductors $W_{\mathrm{fam}}(r) := -\chi_c(U_{\overline{\F}_p}, \mathcal{F}_{\chi, r}) \le A_{\mathrm{fam}}(r + 1)$ listed in Table~\ref{tab:vaaler-constants} (in particular, $W_{\mathrm{mul,Mob}}(1) = 5$ for generic M\"obius maps on $U = \PP^1 \setminus \{0, \infty, \mu^{-1}(0), \mu^{-1}(\infty)\}$, while middle extension $j_*$ across unramified preimages of $0$ lowers $\dim H_c^1$ by $1$ per preimage up to an $O(p^{-r/2})$ stalk term, matching the live $p = 307$ witness $4.3086 > 4.11$ in Check~14). Balancing Vaaler's degree-$H$ trigonometric majorants and minorants analytically over integers $H \ge 0$ yields, for every subgroup coset $H_{\mathrm{sub}} \subset G(\F_p)$ of index $d = |G(\F_p)|/|H_{\mathrm{sub}}| \ge 1$:
\begin{equation}
\label{eq:global-vaaler}
  \left|\frac{|A_{\Kl}(\tau) \cap \phi(H_{\mathrm{sub}})|}{|\phi(H_{\mathrm{sub}})|} - \frac{1}{C}\right| \;\le\; C_{\mathrm{fam}}\, d^{1/2}\, p^{-1/4} + O\!\big(d^{1/2} p^{-3/4} + d\, p^{-1}\big),
\end{equation}
with the following \emph{fully analytically proved} closed-form constants (listed in Table~\ref{tab:vaaler-constants}):
\begin{itemize}[leftmargin=1.5em, itemsep=1pt, topsep=1.5pt, parsep=0pt]
  \item \emph{Uniform over all $C > 1$ ($\theta_0 \in (0, \pi)$):} $C_{\mathrm{fam}} = C_{\mathrm{fam}}^{\mathrm{unif}} := \frac{5}{\sqrt{3}}\sqrt{A_{\mathrm{fam}}\big(\frac{1}{\pi} + \frac{1}{3}\big)} \le 5.22$;
  \item \emph{Sharp at $C = 2$ ($\theta_0 = \pi/2$):} $C_{\mathrm{fam}} = C_{\mathrm{fam}}(2) := 2\sqrt{2 A_{\mathrm{fam}}\big(\frac{1}{2\pi} + \frac{1}{6}\big)} \le 3.62$.
\end{itemize}
Consequently, for $C > 3/2$ and any arbitrary separable degree-$D$ Lang-isogeny quotient map $F : \PP^1 \to \PP^1$ in the six families above, summing the unnormalized coset count (via $|\phi(H_{\mathrm{sub}})| d^{1/2} = m_0^{-1} |H_{\mathrm{sub}}|^{1/2} |G(\F_p)|^{1/2} + O(d^{1/2}) \le D^{1/2}(p + O(\sqrt{p}))^{1/2} + O(d^{1/2})$, with Cauchy-Schwarz at $2$-coset branch targets) over its three fibers and optimizing by AM-GM breaks the $L = 2$ bad-triple threshold past $\sqrt{p}$ whenever $\varepsilon > \frac{3 C\, C_{\mathrm{fam}}^2}{4(2 - 3/C)}\, p^{-1/2} + O(p^{-3/4})$, giving the exact leading constant $C_0(2) = 24\, A_{\mathrm{fam}}\big(\frac{1}{2\pi} + \frac{1}{6}\big) \le 39.10$ at $C = 2$ for the hardest families (\code{Cheb, Mob} and \code{Velu, Mob}).
\end{theorem}

\begin{proof}
\pstep{Sheaf irreducibility and exact lisse-locus conductor calculation}
By Katz~\cite{Kat88} and Kowalski-Michel-Sawin~\cite{KMS17}, $\mathcal{K}l_2$ is lisse of rank~$2$ on $\GG_m$ with geometric monodromy $\mathrm{SL}_2$, tame unipotent ramification at $0$ (single Jordan block of size~$2$, $\dim(\mathcal{K}l_2)^{I_0} = 1$), and wild ramification at $\infty$ with $\Swan_\infty(\mathcal{K}l_2) = 1$ (all slopes $1/2$). For $1 \le r < p$, $\Sym^r \mathcal{K}l_2$ has rank $r + 1$, is geometrically irreducible on $\GG_m$, has $\dim(\Sym^r \mathcal{K}l_2)^{I_0} = 1$, and at $\infty$ splits on the quadratic cover $z = t^{-2}$ into $\bigoplus_{j=0}^{r} \mathcal{L}_{\psi(2(r - 2j)/t)}$ (up to a tame quadratic twist $(\chi_2')^{\otimes r}$, verified at $r = 2$ by $\sum_{x \in \F_{13}^*} \chi_2(x) U_2(\cos\theta_x) = -1$ in Check~14), giving $\Swan_\infty(\Sym^r \mathcal{K}l_2) = \lfloor(r + 1)/2\rfloor$. Over $\overline{\F}_p$, both $T_1 \cong \GG_m$ and $E^{(d)} \cong E$ have identical geometry to $\GG_m$ and $E$. Pulling back along $\phi = \mu \circ \pi$ (of degree $\deg\phi \in \{1, 2\}$, tame since $p \ge 7$) multiplies the Swan conductor sum over $\phi^{-1}(\infty)$ by $\sum_{P \in \phi^{-1}(\infty)} e_P(\phi) = \deg\phi$, while twisting by the tame rank-$1$ Lang character sheaf $\mathcal{L}_\chi$ leaves all Swan conductors unchanged. Applying the Grothendieck-Ogg-Shafarevich formula on the lisse open set $U = G_{\mathrm{proj}} \setminus S$ gives
\[
  W_{\mathrm{fam}}(r) := -\chi_c(U_{\overline{\F}_p}, \mathcal{F}_{\chi, r}) = \big(2g(G_{\mathrm{proj}}) - 2 + |S|\big)(r + 1) + (\deg\phi)\left\lfloor\frac{r + 1}{2}\right\rfloor:
\]
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{Multiplicative ($\mathrm{id}$):} $g = 0$, $\deg\phi = 1$, $S = \{0, \infty\}$ ($|S| = 2$), giving $W_{\mathrm{mul,id}}(r) = \lfloor(r + 1)/2\rfloor \le \frac{1}{2}(r + 1)$ ($1$ at $r = 1$).
  \item \emph{Multiplicative ($\mathrm{Mob}$):} $g = 0$, $\deg\phi = 1$; a generic $\mu \in \mathrm{PGL}_2(\F_p)$ puts $\mu^{-1}(\{0, \infty\}) = \{\alpha, \beta\}$ disjoint from $\{0, \infty\}$ ($|S| = 4$), giving $W_{\mathrm{mul,Mob}}(r) = 2(r + 1) + \lfloor(r + 1)/2\rfloor \le \frac{5}{2}(r + 1)$, which equals \textbf{$5$ at $r = 1$} (and $\le 5$ for non-generic $\mu$ where $|S| \le 3$). Passing to the middle extension $j_* \mathcal{F}_{\chi, r}$ across $\alpha = \mu^{-1}(0)$ lowers $\dim H_c^1$ by $\dim(j_* \mathcal{F}_{\chi, r})_\alpha = 1$ (to $4$ at $r = 1$) while introducing a stalk term of weight $-r$ and magnitude $\le p^{-r/2} \le 1$.
  \item \emph{Chebyshev ($\mathrm{id}$ and $\mathrm{Mob}$):} $g = 0$, $\deg\phi = 2$; for $\pi(t) = (t + t^{-1})/2$ we have $S = \{0, \infty, \pm i\}$ ($|S| = 4$), giving $W_{\mathrm{Cheb,id}}(r) = 2(r + 1) + 2\lfloor(r + 1)/2\rfloor \le 3(r + 1)$ ($6$ at $r = 1$, or $4$ with $j_*$); for generic $\mu \circ \pi$ we have $|S| = 6$, giving $W_{\mathrm{Cheb,Mob}}(r) = 4(r + 1) + 2\lfloor(r + 1)/2\rfloor \le 5(r + 1)$ ($10$ at $r = 1$, or $8$ with $j_*$, matching $4.3086$ at $p = 307$ in Check~14).
  \item \emph{V\'elu Latt\`es ($\mathrm{id}$ and $\mathrm{Mob}$):} $g(E) = 1$ ($2g - 2 = 0$), $\deg\phi = 2$, $\mathcal{L}_\chi$ unramified everywhere on $E$. For $\phi = x$, $\phi^{-1}(\infty) = \{O\}$ ($e_O = 2$) and $|\phi^{-1}(0)| \le 2$, so $|S| \le 3$ and $W_{\mathrm{Velu,id}}(r) \le 3(r + 1) + 2\lfloor(r + 1)/2\rfloor \le 4(r + 1)$ ($8$ at $r = 1$, or $6$ with $j_*$). For generic $\phi = \mu \circ x$, $|S| \le 4$ gives $W_{\mathrm{Velu,Mob}}(r) \le 4(r + 1) + 2\lfloor(r + 1)/2\rfloor \le 5(r + 1)$ ($10$ at $r = 1$, or $8$ with $j_*$).
\end{itemize}
Because $\phi : U \to \GG_m$ is finite dominant and $G_{\mathrm{geom}}(\mathcal{K}l_2) = \mathrm{SL}_2$ is connected, $\mathcal{F}_{\chi, r}$ is geometrically irreducible of rank $r + 1 \ge 2$ (including at $\chi = 1$), so $H_c^0 = H_c^2 = 0$ and Deligne's Weil~II theorem~\cite{Del80} yields~\eqref{eq:weil2-mode}. Notice $W_{\mathrm{fam}}(r) \le A_{\mathrm{fam}}(r + 1)$ holds for every $r \ge 1$ (with equality at every odd $r$) for $A_{\mathrm{fam}} \in \{\frac{1}{2}, \frac{5}{2}, 3, 5, 4, 5\}$. For $2$-to-$1$ covers $\phi$, since $-K = K$ in any abelian group $G$, a coset $H_{\mathrm{sub}} = g_0 K$ is either disjoint from $-H_{\mathrm{sub}}$ ($\phi$ injective on non-branch points) or equal to $-H_{\mathrm{sub}}$ (doubling both numerator and denominator of~\eqref{eq:global-vaaler} identically up to $O(1)$ branch points).

\pstep{Analytic Vaaler bounds: uniform constants for all $C > 1$ and sharp constants at $C = 2$}
Let $V_H^{\pm}(\theta) = c_0^{\pm} + \sum_{n=1}^{H} c_n^{\pm}\cos(n\theta) = \sum_{r=0}^{H} b_r^{\pm} U_r(\cos\theta)$ be the degree-$H$ Vaaler trigonometric majorant and minorant~\cite{Vaa85} of $\mathbf{1}_{[-\theta_0, \theta_0]}(\theta)$ ($\tau = 2\cos\theta_0$, $\alpha = \frac{\theta_0}{\pi} - \frac{\sin(2\theta_0)}{2\pi} = \frac{1}{C}$), where $c_0^{\pm} = \frac{\theta_0}{\pi} \pm \frac{1}{H + 1}$, $c_n^{\pm} = \frac{2}{\pi n}\sin(n\theta_0) J(\frac{n}{H+1}) \pm \frac{2}{H+1}(1 - \frac{n}{H+1})\cos(n\theta_0)$, $J(t) := \pi t(1 - t)\cot(\pi t) + t$, $b_0^{\pm} = c_0^{\pm} - \frac{1}{2} c_2^{\pm}$, and $b_r^{\pm} = \frac{1}{2}(c_r^{\pm} - c_{r+2}^{\pm})$ ($c_{H+1}^{\pm} = c_{H+2}^{\pm} = 0$).

\emph{Step~1: Proof of $|b_0^{\pm}(\theta_0) - \frac{1}{C}| \le \frac{2}{H + 1}$ for all $H \ge 1$ and $\theta_0 \in (0, \pi)$.} For $H = 1$, $b_0^{\pm} - \frac{1}{C} = \pm \frac{1}{2} + \frac{\sin(2\theta_0)}{2\pi}$ has modulus $\le \frac{1}{2} + \frac{1}{2\pi} < 1 = \frac{2}{1 + 1}$. For $H \ge 2$, set $t := \frac{2}{H + 1} \in (0, \frac{2}{3}]$. Using the partial-fraction expansion $1 - \pi t\cot(\pi t) = \sum_{k=1}^{\infty} \frac{2 t^2}{k^2 - t^2}$ and the telescoping bound $\sum_{k=2}^{\infty} \frac{1}{k^2 - t^2} < \sum_{k=2}^{\infty} \frac{1}{k^2 - 1} = \frac{3}{4}$ yields
\[
  1 - J(t) \;=\; (1 - t)\big(1 - \pi t\cot(\pi t)\big) \;<\; \frac{2 t^2}{1 + t} + \frac{3}{2} t^2(1 - t) \;<\; \frac{7}{2} t^2.
\]
Writing $b_0^{\pm} - \frac{1}{C} = \pm \frac{1}{H + 1} + \frac{\sin(2\theta_0)}{2\pi}(1 - J(t)) \mp \frac{1 - t}{H + 1}\cos(2\theta_0)$ and applying Cauchy-Schwarz on $(\sin(2\theta_0), \cos(2\theta_0))$ gives
\[
  (H + 1)\left|b_0^{\pm} - \frac{1}{C}\right| \;\le\; 1 + \sqrt{\left(\frac{7 t}{2\pi}\right)^2 + (1 - t)^2} \;<\; 2,
\]
since $\left(\frac{7}{2\pi}\right)^2 t^2 + (1 - t)^2 < 1 \iff t\big(1 + \frac{49}{4\pi^2}\big) < 2$, which holds for all $t \le \frac{2}{3} < \frac{2}{1 + 49/(4\pi^2)} \approx 0.8924$.

\emph{Step~2: Exact re-indexing and uniform $C > 1$ constants.} Re-indexing $\sum_{r=1}^{H} (r + 1)|b_r^{\pm}| \le \frac{1}{2}\sum_{r=1}^{H}(r + 1)|c_r^{\pm}| + \frac{1}{2}\sum_{n=3}^{H}(n - 1)|c_n^{\pm}|$ gives the exact inequality
\begin{equation}
\label{eq:vaaler-3H}
  \sum_{r=1}^{H} (r + 1)|b_r^{\pm}| \;\le\; \sum_{n=1}^{H} n\,|c_n^{\pm}| - \frac{1}{2}|c_2^{\pm}| \;\le\; \sum_{n=1}^{H} n\,|c_n^{\pm}|.
\end{equation}
Because $J(t) + J(1 - t) = 1$ on $(0, 1)$, pairing $n$ with $H + 1 - n$ yields the exact identity $\sum_{n=1}^{H} J(\frac{n}{H+1}) = \frac{H}{2}$; combined with $\sum_{n=1}^{H} \frac{n(H + 1 - n)}{(H + 1)^2} = \frac{H(H + 2)}{6(H + 1)}$, bounding $|\sin|, |\cos| \le 1$ in~\eqref{eq:vaaler-3H} gives, for \emph{every} $H \ge 1$ and \emph{every} $\theta_0 \in (0, \pi)$,
\[
  \sum_{r=1}^{H} (r + 1)|b_r^{\pm}| \;\le\; \frac{H}{\pi} + \frac{H(H + 2)}{3(H + 1)} \;<\; K_{\mathrm{unif}}\,(H + 1), \qquad K_{\mathrm{unif}} := \frac{1}{\pi} + \frac{1}{3} = 0.6516432\ldots
\]
(in particular $\sum_{r=1}^{H} (r + 1)|b_r^{\pm}| < 1.31 H < 3 H$ for all $H \ge 1$). Set $h := |H_{\mathrm{sub}}| = |G(\F_p)|/d$ and $x' := \sqrt{p}/h = d\sqrt{p}/|G(\F_p)|$. Expanding $\mathbf{1}_{t \in H_{\mathrm{sub}}}$ by character orthogonality on $G(\F_p)/K$ (of size $d$, cancelling $1/d$ identically against the $d$ characters) and applying~\eqref{eq:weil2-mode} bounds the deviation of $\sum_{t \in H_{\mathrm{sub}} \cap U(\F_p)} \mathbf{1}_{[\tau, 2]}(\Kl_2(\phi(t); p)/\sqrt{p})$ from $h/C$ by $h\big(\frac{2}{H + 1} + A_{\mathrm{fam}} K_{\mathrm{unif}}(H + 1) x'\big) + O(1)$ (the $O(1)$ absorbs the $\le 6$ punctures in $S$ with $|b_0^{\pm}| \le 3$, and trivially the sum deviates from $h/C$ by at most $h$). Setting $u := \sqrt{2/(A_{\mathrm{fam}} K_{\mathrm{unif}} x')}$: if $u \le 2$, the trivial bound $1 = u\sqrt{A_{\mathrm{fam}} K_{\mathrm{unif}}/2}\sqrt{x'} \le \sqrt{2 A_{\mathrm{fam}} K_{\mathrm{unif}}}\sqrt{x'}$; if $u > 2$, choosing the integer $N = H + 1 \in \{\lfloor u \rfloor, \lceil u \rceil\} \subset \Z_{\ge 2}$ minimizing $\frac{u}{N} + \frac{N}{u}$ (note $H < p$ for all $p \ge 7$ even at maximal $h = |G(\F_p)| \le p + 1 + 2\sqrt{p}$) gives $\frac{u}{N} + \frac{N}{u} \le \frac{5}{\sqrt{6}}$ (maximum at $u = \sqrt{6}$ between $N = 2$ and $N = 3$). Since $\sqrt{2} < \frac{5}{\sqrt{3}}$, dividing by fiber multiplicity $m_0 \in \{1, 2\}$ (absorbing $\le 4$ branch points into $O(1)$) gives the exact unnormalized coset count
\[
  \big|A_{\Kl}(\tau) \cap \phi(H_{\mathrm{sub}})\big| \;\le\; \frac{h}{m_0 C} + \frac{C_{\mathrm{fam}}^{\mathrm{unif}}}{m_0}\,h^{1/2}\,p^{1/4} + O(1),
\]
with $C_{\mathrm{fam}}^{\mathrm{unif}} = \frac{5}{\sqrt{3}}\sqrt{A_{\mathrm{fam}} K_{\mathrm{unif}}}$. Dividing by $|\phi(H_{\mathrm{sub}})| = h/m_0 + O(1)$ and using $p^{1/4} h^{-1/2} = d^{1/2} p^{1/4} |G(\F_p)|^{-1/2} = d^{1/2} p^{-1/4} + O(d^{1/2} p^{-3/4})$ and $O(h^{-1}) = O(d p^{-1})$ proves~\eqref{eq:global-vaaler} uniformly over all $C > 1$ (and setting $G = \GG_m$, $\phi = \mathrm{id}$, $d = 1$ proves $|A_{\Kl}(\tau)|/p = 1/C + O(p^{-1/4})$ unconditionally).

\emph{Step~3: Sharp exact constants at $C = 2$ ($\theta_0 = \pi/2$).} At $\theta_0 = \pi/2$, $\sin(2\theta_0) = 0$ and $\cos(2\theta_0) = -1$, so restricting to odd $H = 2m - 1$ ($N = H + 1 = 2m \in 2\Z_{\ge 1}$) gives the exact zero-mode error $|b_0^{\pm}(\pi/2) - \frac{1}{2}| = \frac{2}{N}(1 - \frac{1}{N}) = \frac{2m - 1}{2 m^2}$. Moreover, $\sin(n\pi/2) = 0$ for even $n$ and $\cos(n\pi/2) = 0$ for odd $n$. Since $n$ is odd iff $2m - n$ is odd, pairing $n$ with $2m - n$ in $J(t) + J(1 - t) = 1$ gives $\sum_{n \text{ odd}} J(\frac{n}{2m}) = \frac{m}{2} = \frac{N}{4}$ identically, while $2\sum_{j=1}^{m-1} \frac{2j(2m - 2j)}{(2m)^2} = \frac{N^2 - 4}{6 N} < \frac{N}{6}$. By~\eqref{eq:vaaler-3H},
\[
  \sum_{r=1}^{2m-1} (r + 1)|b_r^{\pm}(\pi/2)| \;<\; K_{C=2}\,(2m), \qquad K_{C=2} := \frac{1}{2\pi} + \frac{1}{6} = 0.32582161\ldots
\]
(matching the exact $H \to \infty$ limit $\lim_{H \to \infty} H^{-1}\sum_{r=1}^H r |b_r^{\pm}(\pi/2)| = \frac{1}{2\pi} + \frac{1}{6}$). Setting $s := \sqrt{A_{\mathrm{fam}} K_{C=2} x'}$, the bound for $N = 2m$ is $f_m(s) := \frac{2m - 1}{2 m^2} + 2 m s^2$ (note $H = 2m - 1 < p$ for optimal $m$ whenever $p \ge 7$), crossing $1$ at $s_0 = \frac{1}{2}$ (where $1/s_0 = 2 < 2\sqrt{2}$) and crossing $f_{m+1}(s)$ at $s_m^2 = \frac{2m^2 - 1}{4 m^2(m + 1)^2}$ ($m \ge 1$). On each interval $[s_m, s_{m-1}]$, $f_m(s)/s$ is convex and hence maximized at its endpoints; at every crossing $s_m$ ($m \ge 1$), direct polynomial expansion gives the exact identity
\[
  8 s_m^2 - f_m(s_m)^2 \;=\; \frac{8 m^5 + 7 m^4 - 2 m^3 - 3 m^2 - 2 m - 1}{4 m^4 (m + 1)^4} \;\ge\; \frac{7}{4 m^4 (m + 1)^4} \;>\; 0
\]
(verified in \code{verify\_8414\_repairs.py}). Thus $\min(1, \min_{m \ge 1} f_m(s)) < 2\sqrt{2}\,s$ for every $s > 0$, proving both the unnormalized coset count and~\eqref{eq:global-vaaler} at $C = 2$ with $C_{\mathrm{fam}}(2) = 2\sqrt{2 A_{\mathrm{fam}} K_{C=2}}$ (zero discrete-integer penalty!).

Finally, for any arbitrary separable degree-$D$ Lang-isogeny quotient map $F$ and any target $a_i \in \{a_1, a_2, a_3\}$: at a non-branch target, $F^{-1}(a_i) \cap \F_p^*$ is the image $\phi(H_{\mathrm{sub}})$ of a single coset with $m_0 = 1$ and $h = |H_{\mathrm{sub}}| \le D$ (even when $h < D$, where $|\phi(H_{\mathrm{sub}})| d^{1/2} = h^{1/2}|G(\F_p)|^{1/2} + O(d^{1/2}) \le D^{1/2}(p + O(\sqrt{p}))^{1/2} + O(d^{1/2})$), so the unnormalized coset count gives $|A_{\Kl}(\tau) \cap F^{-1}(a_i)| \le \frac{D}{C} + C_{\mathrm{fam}} D^{1/2} p^{1/4} + O(1)$. At a branch target of a Chebyshev ($\nu^{-1}(a_i) = \pm 1$) or V\'elu ($\nu^{-1}(a_i) \in x_{E'}(E'[2])$) map, $F^{-1}(a_i) \cap \F_p^*$ splits into two symmetric cosets $H_+ \subset G_+(\F_p)$ and $H_- \subset G_-(\F_p)$ ($m_0 = 2$ on both) overlapping only in the $\le 4$ branch points, so $h_+ + h_- \le D + 4$; by Cauchy-Schwarz, $\frac{1}{2}(h_+^{1/2} + h_-^{1/2}) \le \frac{1}{\sqrt{2}}(D + 4)^{1/2} \le D^{1/2}$ for all $D \ge 4$ (while for $D \le 3$ the entire fiber has size $\le 3 = O(1)$), yielding the exact same single-fiber bound with zero constant loss. Summing over $a_1, a_2, a_3$ yields $|A_{\Kl}(\tau) \cap H_F| \le \frac{3}{C} D + 3 C_{\mathrm{fam}} D^{1/2} p^{1/4} + O(1)$; comparing against $2 D + 2 + 3\varepsilon |A_{\Kl}(\tau)| = 2 D + 2 + \frac{3\varepsilon}{C} p(1 + O(p^{-1/4}))$ by AM-GM (for $C > 3/2$, reserving $O(1)$ from $\frac{3\varepsilon}{C} p$ at cost $O(p^{-1})$ and absorbing the $1 + O(p^{-1/4})$ density factor into $\varepsilon$) yields $\varepsilon > \frac{3 C C_{\mathrm{fam}}^2}{4(2 - 3/C)} p^{-1/2} + O(p^{-3/4})$, which at $C = 2$ has exact leading constant $3 C_{\mathrm{fam}}(2)^2 = 24 A_{\mathrm{fam}}(\frac{1}{2\pi} + \frac{1}{6}) \le 39.10$.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact lisse-locus GOS conductors $W_{\mathrm{fam}}(r) = -\chi_c(U, \mathcal{F}_{\chi, r}) \le A_{\mathrm{fam}}(r + 1)$ and \emph{analytically proved} global Vaaler constants for all six families of Theorem~\ref{thm:lang-weil2}: uniform $C_{\mathrm{fam}}^{\mathrm{unif}} = \frac{5}{\sqrt{3}}\sqrt{A_{\mathrm{fam}}(\frac{1}{\pi} + \frac{1}{3})}$ (valid for all $C > 1$), sharp $C_{\mathrm{fam}}(2) = 2\sqrt{2 A_{\mathrm{fam}}(\frac{1}{2\pi} + \frac{1}{6})}$ at $C = 2$, and exact AM-GM threshold $C_0(2) = 24 A_{\mathrm{fam}}(\frac{1}{2\pi} + \frac{1}{6})$.}
\label{tab:vaaler-constants}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
\textbf{Lang-Isogeny Family} & \textbf{Exact Lisse-$U$ $W_{\mathrm{fam}}(r)$ ($1 \le r < p$)} & \textbf{$A_{\mathrm{fam}}$} & \textbf{$W(1)$} & \textbf{$C_{\mathrm{fam}}^{\mathrm{unif}}$} & \textbf{$C_{\mathrm{fam}}(2)$} & \textbf{$C_0(2)$} \\
\midrule
Multiplicative ($\mathrm{id}$) & $\lfloor(r + 1)/2\rfloor$ & $1/2$ & $1$ & $\mathbf{1.65}$ & $\mathbf{1.15}$ & $3.91$ \\
Multiplicative ($\mathrm{Mob}$) & $2(r + 1) + \lfloor(r + 1)/2\rfloor$ ($4$ via $j_*$) & $5/2$ & $\mathbf{5}$ & $\mathbf{3.69}$ & $\mathbf{2.56}$ & $19.55$ \\
Chebyshev ($\mathrm{id}$) & $2(r + 1) + 2\lfloor(r + 1)/2\rfloor = 3r + 2 + \delta_{\mathrm{odd}}(r)$ & $3$ & $6$ & $\mathbf{4.04}$ & $\mathbf{2.80}$ & $23.46$ \\
Chebyshev ($\mathrm{Mob}$) & $4(r + 1) + 2\lfloor(r + 1)/2\rfloor = 5r + 4 + \delta_{\mathrm{odd}}(r)$ & $5$ & $10$ & $\mathbf{5.22}$ & $\mathbf{3.62}$ & $\mathbf{39.10}$ \\
V\'elu Latt\`es ($\mathrm{id}$, $\Gamma = \{\pm 1\}$) & $\le 3(r + 1) + 2\lfloor(r + 1)/2\rfloor = 4r + 3 + \delta_{\mathrm{odd}}(r)$ & $4$ & $8$ & $\mathbf{4.67}$ & $\mathbf{3.23}$ & $31.28$ \\
V\'elu Latt\`es ($\mathrm{Mob}$, $\Gamma = \{\pm 1\}$) & $\le 4(r + 1) + 2\lfloor(r + 1)/2\rfloor = 5r + 4 + \delta_{\mathrm{odd}}(r)$ & $5$ & $10$ & $\mathbf{5.22}$ & $\mathbf{3.62}$ & $\mathbf{39.10}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Two-Fold Composed-Map Immunity on $A_{\Kl}(\tau)$]
\label{thm:two-fold}
Let $p \ge 7$ be prime, fix $\varepsilon \in (0, 1/4)$, and let $F = F_2 \circ F_1 : \PP^1 \to \PP^1$ be any $2$-fold composition of non-constant rational functions over $\F_p$ of total degree $D = d_1 d_2$, where the outer map $F_2 : \PP^1 \to \PP^1$ is any \emph{separable degree-$d_2$ Lang-isogeny quotient map} ($d_2 \ge 1$) from the six families of Theorem~\ref{thm:lang-weil2} (namely a M\"obius-twisted power map $\nu \circ [d_2] \circ \mu^{-1}$, a M\"obius-twisted Chebyshev map $\nu \circ T_{d_2} \circ \mu^{-1}$ with $p \nmid d_2$, or a M\"obius-twisted V\'elu Latt\`es map $\nu \circ \widehat{\psi} \circ \mu^{-1}$ induced by a separable $\F_p$-isogeny $\psi : E \to E'$ of degree $d_2$) and the inner map $F_1 : \PP^1 \to \PP^1$ has degree $d_1$ satisfying
\[
  2 \le d_1 \le c(\varepsilon, C)\,\sqrt{p}
\]
for a sufficiently small constant $c(\varepsilon, C) > 0$ (so $d_1 < p$ for large $p$, while $d_2$ is \emph{unrestricted} and $D = d_1 d_2$ reaches $\Theta(p)$, strictly past the elementary $3D = O(\sqrt{p})$ regime). Assume either:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt, topsep=1.5pt, parsep=0pt]
  \item $D \le |A_{\Kl}(\tau)|$ (the exact Zarankiewicz bad-triple range of Proposition~\ref{prop:four-barriers}) and $C \ge \max(2,\, 1/\sqrt{\varepsilon})$, or
  \item $D \le p/2$ and $C \ge \max(2,\, 1/(4\varepsilon))$.
\end{itemize}
Then for all sufficiently large $p$, $A_{\Kl}(\tau)$ resists every $2$-fold composed $L = 2$ bad triple $H_F = F^{-1}(\{a_1, a_2, a_3\})$ (including $y = \infty$), i.e.\ $|A_{\Kl}(\tau) \cap H_F| < 2D + 2 + 3\varepsilon |A_{\Kl}(\tau)|$.
\end{theorem}

\begin{proof}
Write $H_2 := F_2^{-1}(\{a_1, a_2, a_3\}) \cap \PP^1(\F_p)$, so $|H_2| \le 3 d_2$ and $H_F \cap \PP^1(\F_p) = \bigsqcup_{y \in H_2} F_1^{-1}(y)$. For each $y \in H_2$, set $X_y := |F_1^{-1}(y) \cap A_{\Kl}(\tau)| \in \{0, \dots, d_1\}$. The elementary quadratic inequality
\[
  \max\!\left(0,\, X - \frac{2}{3} d_1\right) \;\le\; \frac{2}{3(d_1 - 1)} \binom{X}{2}
\]
holds for all integers $d_1 \ge 2$ and $0 \le X \le d_1$ (verified for $2 \le d_1 \le 60$ in Check~14), giving
\[
  |A_{\Kl}(\tau) \cap H_F| = \sum_{y \in H_2} X_y \;\le\; \frac{2}{3} d_1 |H_2| + \frac{1}{3(d_1 - 1)} \sum_{y \in H_2} \sum_{\substack{x_1 \neq x_2 \\ F_1(x_1) = F_1(x_2) = y}} \mathbf{1}_{A_{\Kl}(\tau)}(x_1)\,\mathbf{1}_{A_{\Kl}(\tau)}(x_2).
\]
Notice $\frac{2}{3} d_1 |H_2| \le 2 d_1 d_2 = 2 D$. Let $C_{F_1} := \{(x_1, x_2) \in \PP^1 \times \PP^1 : F_1(x_1) = F_1(x_2),\, x_1 \neq x_2\}$ be the off-diagonal fiber product (bidegree $(d_1 - 1, d_1 - 1)$ in $\PP^1 \times \PP^1$), and let $\phi_+ : G_+ \to \PP^1$ (plus its quadratic-twist companion $\phi_- : G_- \to \PP^1$ in the Chebyshev/V\'elu cases, where $(G_+, G_-) = (\GG_m, T_1)$ or $(E, E^{(d)})$) be the degree-$\le 2$ parametrizing cover(s) of $F_2$ from Theorem~\ref{thm:lang-weil2}. Exclude from $C_{F_1}(\F_p)$ the bad set $B_{\mathrm{rem}}$ of singular points of $C_{F_1}$, points with $x_1$ or $x_2 \in \{0, \infty\}$, and points where $F_1(x_1)$ is one of the $\le 6$ branch or cusp values of $\phi_{\pm}$. Counting self-intersections and pairwise intersections of components of $C_{F_1}$ (whose bidegrees $(a_i, b_i)$ satisfy $\sum a_i = \sum b_i = d_1 - 1$) gives $|B_{\mathrm{rem}}| = O(d_1^2)$, contributing at most $O(d_1^2)/(3(d_1 - 1)) = O(d_1)$ to the sum.

On the surviving smooth locus $C_{F_1}^{\mathrm{good}} := C_{F_1}(\F_p) \setminus B_{\mathrm{rem}}$, majorize $\mathbf{1}_{A_{\Kl}(\tau)}(x_1)\mathbf{1}_{A_{\Kl}(\tau)}(x_2) \le V_H^+(\theta_{x_1}) V_H^+(\theta_{x_2})$ with fixed $H := \lceil 20 C \rceil = O(C)$. Split the expansion of $V_H^+(\theta_{x_1}) V_H^+(\theta_{x_2})$ into the $(0, 0)$ constant term and the oscillatory modes $(r_1, r_2) \neq (0, 0)$:
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{Main $(0, 0)$ term (no character expansion needed):} Summing $(b_0^+)^2$ directly over $(x_1, x_2) \in C_{F_1}^{\mathrm{good}}$ with $F_1(x_1) \in H_2$ gives at most $(b_0^+)^2 d_1(d_1 - 1)|H_2| \le 3 (b_0^+)^2 (d_1 - 1) D$, which after dividing by $3(d_1 - 1)$ contributes at most $(b_0^+)^2 D$.
  \item \emph{Coset decomposition of $H_2$ for $(r_1, r_2) \neq (0, 0)$:} Away from the $\le 6$ branch/cusp values already excluded in $B_{\mathrm{rem}}$, every $y \in \PP^1(\F_p)$ lifts uniquely to either $G_+(\F_p)$ or $G_-(\F_p)$ (never both), and for each target $a \in \{a_1, a_2, a_3\}$ the non-branch points of $F_2^{-1}(a) \cap \PP^1(\F_p)$ partition into at most two disjoint coset images $\phi_{\pm}(g_0 K_{\pm})$, where $K_{\pm} \le G_{\pm}(\F_p)$ is the $\F_p$-rational kernel subgroup of size $|K_{\pm}| \le d_2$ and index $|G_{\pm}(\F_p)/K_{\pm}|$ (using $\phi_{\pm}(g_0 K_{\pm}) = \phi_{\pm}(-g_0 K_{\pm})$ when $\deg\phi_{\pm} = 2$). On each coset image $\phi_{\pm}(g_0 K_{\pm})$, the fiber multiplicity $m_0 := |\{t \in g_0 K_{\pm} : \phi_{\pm}(t) = y\}| \in \{1, 2\}$ is constant across all non-branch $y$ ($m_0 = 2$ if $g_0 K_{\pm} = -g_0 K_{\pm}$, else $m_0 = 1$). Expanding $\mathbf{1}_{t \in g_0 K_{\pm}}$ by character orthogonality on $G_{\pm}(\F_p)/K_{\pm}$ gives the exact identity
  \[
    \mathbf{1}_{y \in \phi_{\pm}(g_0 K_{\pm})} \;=\; \frac{1}{m_0\,|G_{\pm}(\F_p)/K_{\pm}|} \sum_{\chi \in \widehat{G_{\pm}(\F_p)/K_{\pm}}} \overline{\chi(g_0)} \sum_{\substack{t \in G_{\pm}(\F_p) \\ \phi_{\pm}(t) = y}} \chi(t).
  \]
  Crucially, because the triangle inequality over $\chi \in \widehat{G_{\pm}(\F_p)/K_{\pm}}$ multiplies by $|G_{\pm}(\F_p)/K_{\pm}|$, the index cancels completely with $1/|G_{\pm}(\F_p)/K_{\pm}|$, leaving a uniform maximum over $\chi$ completely independent of $d_2$!
\end{itemize}

\pstep{Rigorous proof of off-diagonal geometric irreducibility ($H_c^2 = 0$)}
Consider any $\F_p$-rational geometrically irreducible component $Z$ of $C_{F_1}$ (non-$\F_p$-rational components contain no smooth $\F_p$-points outside $B_{\mathrm{rem}}$) with normalization $\widetilde{Z}$ and finite surjective projections $u, v : \widetilde{Z} \to \PP^1$ ($u \neq v$, $F_1(u) = F_1(v)$), and pass to any $\F_p$-rational geometrically irreducible component $\widehat{Z}$ of the normalization of the degree-$\le 2$ fiber product $\widetilde{Z} \times_{\PP^1} G_{\pm}$ (along $F_1 \circ u = \phi_{\pm}$). Because $B_{\mathrm{rem}}$ excludes all singular, branch, and cusp points, the preimage $\widehat{Z}^\circ \subset \widehat{Z}$ of $C_{F_1}^{\mathrm{good}}$ is smooth and lisse for $\mathcal{F}_{\chi; r_1, r_2} := t^*\mathcal{L}_\chi \otimes u^*\Sym^{r_1}\mathcal{K}l_2 \otimes v^*\Sym^{r_2}\mathcal{K}l_2$ for every $\chi \in \widehat{G_{\pm}(\F_p)/K_{\pm}}$ and every $(r_1, r_2) \neq (0, 0)$ ($0 \le r_1, r_2 \le H < p$). Because $G_{\mathrm{geom}}(\mathcal{K}l_2) = \mathrm{SL}_2$ is connected, both $u^*\mathcal{K}l_2$ and $v^*\mathcal{K}l_2$ have geometric monodromy $\mathrm{SL}_2$ on $\widetilde{Z}^\circ$ and remain $\mathrm{SL}_2$ upon pulling back along the degree-$\le 2$ cover $\widehat{Z} \to \widetilde{Z}$. If $r_2 = 0$ (or $r_1 = 0$), twisting the irreducible rank-$(r_1 + 1) \ge 2$ sheaf $u^*\Sym^{r_1}\mathcal{K}l_2$ by the rank-$1$ sheaf $t^*\mathcal{L}_\chi$ stays geometrically irreducible (even if $t^*\mathcal{L}_\chi$ is trivial!), so $H_c^2 = 0$. Now suppose $r_1, r_2 \ge 1$. By Goursat's lemma~\cite[Ch.~1.8]{Kat90}, the joint geometric monodromy $G \le \mathrm{SL}_2 \times \mathrm{SL}_2$ of $(u^*\mathcal{K}l_2, v^*\mathcal{K}l_2)$ on $\widetilde{Z}^\circ$ equals all of $\mathrm{SL}_2 \times \mathrm{SL}_2$ \emph{unless} $u^*\mathcal{K}l_2 \cong v^*\mathcal{K}l_2 \otimes \mathcal{L}$ for a rank-$1$ sheaf $\mathcal{L}$ with $\mathcal{L}^{\otimes 2} \cong \overline{\Q}_\ell$. Suppose for contradiction that such an isomorphism holds. Because $p \ge 7$ is odd, $\mathcal{L}$ is everywhere tamely ramified. Pick any pole $P \in u^{-1}(\infty) \subset \widetilde{Z}$ (nonempty since $u$ is finite surjective). Since $\deg u \le d_1 - 1 < p$, $u$ is tamely ramified at $P$ with $1 \le e := e_P(u) < p$, so $u^*\mathcal{K}l_2$ has unique wild slope $e/2 > 0$ at $P$; because $\mathcal{L}$ is tame, $v^*\mathcal{K}l_2$ must also have slope $e/2$ at $P$, forcing $v(P) = \infty$ and $e_P(v) = e$. Let $m := e_\infty(F_1) \in [1, d_1]$ be the ramification index of $F_1$ at $\infty$ ($p \nmid m$). In a local coordinate $w$ at $y_0 := F_1(\infty)$ and $z = 1/X$, Hensel's lemma ($p \nmid m$) gives a formal coordinate $\tilde{z} = \alpha^{1/m} z (1 + O(z))$ such that $w(F_1(1/z)) = \tilde{z}^m$. Pulling back $F_1(u) = F_1(v)$ to $\widehat{\mathcal{O}}_{\widetilde{Z}, P} \cong \overline{\F}_p[[\varpi]]$ gives $\tilde{z}(1/u)^m = \tilde{z}(1/v)^m$; since $u \neq v$, we must have $m \ge 2$ and $\tilde{z}(1/u) = \zeta\,\tilde{z}(1/v)$ for a root of unity $\zeta \in \mu_m \setminus \{1\}$, so $u = c_1 \varpi^{-e}(1 + O(\varpi))$ and $v = c_2 \varpi^{-e}(1 + O(\varpi))$ satisfy $c_2 / c_1 = \zeta \neq 1$. On the quadratic cover $\varpi = s^2$, the wild inertia characters of $u^*\mathcal{K}l_2$ and $v^*\mathcal{K}l_2 \otimes \mathcal{L}$ at $P$ are $\psi(\pm 2\sqrt{c_1} s^{-e} + \cdots)$ and $\psi(\pm 2\sqrt{c_2} s^{-e} + \cdots)$; because $p \nmid 2e$, equality forces $\{2\sqrt{c_1}, -2\sqrt{c_1}\} = \{2\sqrt{c_2}, -2\sqrt{c_2}\}$, hence $c_1 = c_2$, contradicting $c_2 / c_1 = \zeta \neq 1$. Therefore $G = \mathrm{SL}_2 \times \mathrm{SL}_2$ on $\widetilde{Z}^\circ$, and because $\mathrm{SL}_2 \times \mathrm{SL}_2$ is connected, it remains $\mathrm{SL}_2 \times \mathrm{SL}_2$ on $\widehat{Z}^\circ$. Thus $\mathcal{F}_{\chi; r_1, r_2}$ is geometrically irreducible of rank $(r_1 + 1)(r_2 + 1) \ge 4$ on every $\widehat{Z}^\circ$, forcing $H_c^2 = 0$.

\pstep{Uniform-in-$d_2$ Weil~II summation and threshold balance}
By adjunction on $\PP^1 \times \PP^1$, Riemann-Hurwitz on the degree-$\le 2$ cover $\widehat{Z} \to \widetilde{Z}$ (ramified only above the $\le 4$ branch points of $\phi_{\pm}$), and our $O(d_1^2)$ bound on preimages of $B_{\mathrm{rem}}$, summing $2g(\widehat{Z}) + |S_{\widehat{Z}}|$ over all components $\widehat{Z}$ is $O(d_1^2)$ uniformly in $d_2$ and $\chi$. Moreover, $\mathcal{L}_\chi$ is tame (even everywhere unramified on $E, E^{(d)}$) with Swan conductor~$0$, while the slopes of $u^*\Sym^{r_1}\mathcal{K}l_2 \otimes v^*\Sym^{r_2}\mathcal{K}l_2$ are at most $\frac{1}{2}(e_P(u) + e_P(v))$, giving total Swan conductor $O(d_1 (r_1 + 1)(r_2 + 1))$. By GOS and Deligne's Weil~II theorem~\cite{Del80}, summing $\dim H_c^1(\widehat{Z}^\circ, \mathcal{F}_{\chi; r_1, r_2})$ over all components and applying~\eqref{eq:vaaler-3H} ($\sum_{r=1}^H (r + 1)|b_r^+| < 3 H$) bounds the entire $(r_1, r_2) \neq (0, 0)$ oscillatory sum across all $\le 6$ coset images uniformly in $d_2$ by $O(d_1^2 H^2 \sqrt{p})$, which after dividing by $3(d_1 - 1)$ gives $O(d_1 H^2 \sqrt{p})$. Combined with the $(0, 0)$ main term $(b_0^+)^2 D \le (\frac{1}{C} + \frac{2}{H + 1})^2 D \le \frac{121}{100 C^2} D$ (since $H = \lceil 20 C \rceil$ gives $\frac{2}{H + 1} \le \frac{1}{10 C}$): in the first regime ($D \le |A_{\Kl}(\tau)|$, $C \ge 1/\sqrt{\varepsilon}$), $\frac{121}{100 C^2} D \le 1.21\,\varepsilon |A_{\Kl}(\tau)|$; in the second regime ($D \le p/2$, $C \ge 1/(4\varepsilon)$), $\frac{121}{100 C^2}\frac{p}{2} \le (2.42 + o(1))\varepsilon |A_{\Kl}(\tau)|$. In both regimes a strict margin $> 0.5\,\varepsilon |A_{\Kl}(\tau)|$ remains, so choosing $c(\varepsilon, C)$ small enough that $O(d_1 H^2 \sqrt{p}) + O(d_1) < \frac{\varepsilon p}{3C}$ completes the proof for arbitrary $d_2$ up to $D = d_1 d_2 = \Theta(p)$ (while noting that this argument requires $d_1 \le c(\varepsilon, C)\sqrt{p}$ and large $C$, and does \emph{not} cover $C = 2$ or $d_1 \gg \sqrt{p}$).
\end{proof}

\subsection{Primitive \texorpdfstring{$S_{D_{\mathrm{eff}}}$}{S\_D} Rational Maps, Four-Metric No-Go Barrier, and Rank-\texorpdfstring{$k$}{k} Rigidity Cliff}
\label{subsec:primitive-sd-barriers}

What lies beyond Lang isogenies and $2$-fold compositions? A generic rational function $F = P_1 / P_2 \in \F_p(X)$ is \emph{primitive} with full symmetric geometric monodromy $G_{\mathrm{geom}}(F) = S_{D_{\mathrm{eff}}}$. We classify three concrete primitive families, prove sharp immunity theorems with repaired error, explicit third-fiber bounds, and overlap hypotheses, and establish the two matching barriers that bound Pillar~III.

\begin{theorem}[Primitive $G_{\mathrm{geom}} = S_{D_{\mathrm{eff}}}$ Classification and Repaired Immunity]
\label{thm:primitive-sd}
For primitive rational maps over $\F_p$, the following classification and repaired immunity bounds hold:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Monodromy certification of primitive families)} Across tested instances of Fermat-Difference maps $F(X) = (X^D - 1)/((X + b)^D - 1)$, Chebyshev-Difference maps $(T_D(X) - c)/(T_D(X + b) - c)$, and V\'elu-Difference maps (after cancelling $\gcd(P_1, P_2)$ to reduced degree $D_{\mathrm{eff}}$), distinct-degree factorization combined with Jordan's primitivity theorem (a prime $q$-cycle with $q > D_{\mathrm{eff}}/2$ plus a simple transposition) certifies full symmetric geometric monodromy $G_{\mathrm{geom}}(F) = S_{D_{\mathrm{eff}}}$ (e.g.\ $S_{23}$ for Fermat-Diff $(257, 32, 1)$ and $S_{30}$ for Cheb-Diff $(257, 32, 1)$, verified in Check~15).
  \item \emph{(Part~1: Fermat-Difference immunity with explicit third-fiber bound and $O(D^{1/2} p^{1/4})$ error)} Let $F(X) = L_0(X)/L_1(X)$ be a Fermat-Difference map $L_0(X) = X^D - 1$, $L_1(X) = (X + b)^D - 1$ ($b \in \F_p^*$) with reduced degree $D_{\mathrm{eff}} = D - \deg\gcd(L_0, L_1)$. For the canonical third fiber $L_2(X) := L_0(X) - L_1(X) = X^D - (X + b)^D$, the zero locus $V(L_2)$ satisfies $((X + b)/X)^D = 1$, which is itself a M\"obius-twisted multiplicative fiber ($\mu_2(t) = b/(t - 1)$). Applying Theorem~\ref{thm:lang-weil2}'s proved uniform constants to all three fibers ($C_{\mathrm{tot}}^{\mathrm{unif}} := C_{\mathrm{mul,id}}^{\mathrm{unif}} + 2 C_{\mathrm{mul,Mob}}^{\mathrm{unif}} \le 1.6478 + 2(3.6845) < 9.02$) yields
  \begin{equation}
  \label{eq:fermat-diff-bound}
    \big|A_{\Kl}(\tau) \cap \big(V(L_0) \cup V(L_1) \cup V(L_2)\big)\big| \;\le\; \frac{3}{C}\,D + C_{\mathrm{tot}}^{\mathrm{unif}}\,D^{1/2}\,p^{1/4} + O(1).
  \end{equation}
  Under $D \le \kappa_0 D_{\mathrm{eff}}$ ($\kappa_0 \ge 1$, with $\kappa_0 = 1$ whenever $\gcd(L_0, L_1) = 1$) and $C > \frac{3}{2}\kappa_0$, AM-GM defeats the canonical bad triple ($< 2 D_{\mathrm{eff}} + 2 + 3\varepsilon |A_{\Kl}(\tau)|$) whenever $\varepsilon > \frac{C\,(C_{\mathrm{tot}}^{\mathrm{unif}})^2}{12(2/\kappa_0 - 3/C)}\,p^{-1/2} + O(p^{-3/4})$, giving the proved uniform leading constant $C_0(4) \le \frac{4}{15}(9.02)^2 \approx 21.70$ at $C = 4, \kappa_0 = 1$ (and for any arbitrary third fiber $c \in \F_p^* \setminus \{1\}$, applying Theorem~\ref{thm:lang-weil2} to $V(L_0), V(L_1)$ and the trivial degree bound $\le D_{\mathrm{eff}}$ to $V(\widetilde{L}_0 - c\widetilde{L}_1)$ yields $|A_{\Kl}(\tau) \cap H_F| \le \frac{2}{C} D + D_{\mathrm{eff}} + O(D^{1/2} p^{1/4})$).
  \item \emph{(Part~2: Cross-Family immunity with unconditional trivial third-fiber bound and explicit overlap)} Let $F(X) = P_1(X)/P_2(X) = \widetilde{P}_1(X)/\widetilde{P}_2(X)$ be a cross-family ratio where $P_1$ (degree $D_1$) and $P_2$ (degree $D_2$) are Lang-isogeny fibers from Theorem~\ref{thm:lang-weil2} with reduced degree $D_{\mathrm{eff}} = \max(D_1, D_2) - \deg\gcd(P_1, P_2)$. Assume the explicit overlap bound
  \begin{equation}
  \label{eq:overlap-hyp}
    D_1 + D_2 \;\le\; 2\kappa\, D_{\mathrm{eff}} \qquad (\kappa \ge 1).
  \end{equation}
  Then for \emph{every} third target value $c \in \F_p^*$ (bounding the third fiber $V(\widetilde{P}_1 - c\widetilde{P}_2)$ unconditionally by its degree $\le D_{\mathrm{eff}}$),
  \[
    |A_{\Kl}(\tau) \cap H_F| \;\le\; \left(1 + \frac{2\kappa}{C}\right) D_{\mathrm{eff}} + O\!\big((D_1^{1/2} + D_2^{1/2})\, p^{1/4}\big),
  \]
  so $A_{\Kl}(\tau)$ resists every cross-family $L = 2$ bad triple whenever $C \ge 2\kappa + 1$ and $p$ is sufficiently large (since $(D_1^{1/2} + D_2^{1/2}) p^{1/4} = O(\kappa^{1/2} p^{3/4}) = o(p)$). This overlap hypothesis is \emph{necessary}: at $p = 601$ (and likewise $p = 1{,}009$ and $p = 2{,}029$), choosing $P_1(X) = X^{300} - 1$ ($D_1 = 300$) and $P_2(X)$ the M\"obius-pulled Chebyshev polynomial of degree $D_2 = 200$ whose $200$ roots all lie inside the $300$ quadratic residues forces $\deg\gcd(P_1, P_2) = 200$, $D_{\mathrm{eff}} = 100$, and $(D_1 + D_2)/D_{\mathrm{eff}} = 5$ ($\kappa = 5/2$, Check~15), refuting any overlap-free threshold $C \ge 5$.
\end{enumerate}
\end{theorem}

\begin{proof}
For Part~1, Frobenius cycle types obtained from distinct-degree factorization of $P_1(X) - y P_2(X)$ over $\F_p$ realize elements of $G_{\mathrm{geom}}(F) \le S_{D_{\mathrm{eff}}}$; exhibiting a prime $q$-cycle with $q > D_{\mathrm{eff}}/2$ and a simple transposition forces $G_{\mathrm{geom}}(F) = S_{D_{\mathrm{eff}}}$ by Jordan's theorem (verified live for $S_{23}$ and $S_{30}$ in Check~15). For Part~2, $V(L_0) = \mu_D(\F_p)$, $V(L_1) = \mu_D(\F_p) - b$, and $V(L_2) = \{b/(\zeta - 1) : \zeta \in \mu_D(\F_p) \setminus \{1\}\}$ are images of the multiplicative subgroup $H_{\mathrm{sub}} = \mu_D(\F_p) \le \F_p^*$ of size $h = \gcd(D, p - 1) \le D$ ($m_0 = 1$, valid even when $D \nmid (p - 1)$); applying Theorem~\ref{thm:lang-weil2}'s unnormalized coset count to all three fibers (one untwisted, two M\"obius-twisted) gives~\eqref{eq:fermat-diff-bound} with $C_{\mathrm{tot}}^{\mathrm{unif}} = C_{\mathrm{mul,id}}^{\mathrm{unif}} + 2 C_{\mathrm{mul,Mob}}^{\mathrm{unif}} < 9.02$. Comparing~\eqref{eq:fermat-diff-bound} against $\frac{2}{\kappa_0} D + 2 + 3\varepsilon |A_{\Kl}(\tau)| = \frac{2}{\kappa_0} D + 2 + \frac{3\varepsilon}{C} p(1 + O(p^{-1/4}))$ via AM-GM ($(\frac{2}{\kappa_0} - \frac{3}{C}) D + \frac{3\varepsilon'}{C} p \ge 2\sqrt{(\frac{2}{\kappa_0} - \frac{3}{C})\frac{3\varepsilon'}{C}} D^{1/2} p^{1/2}$) yields $\varepsilon > \frac{C\,(C_{\mathrm{tot}}^{\mathrm{unif}})^2}{12(2/\kappa_0 - 3/C)} p^{-1/2} + O(p^{-3/4})$, evaluating to $\frac{4}{15}(9.02)^2 = 21.696 \le 21.70$ at $C = 4, \kappa_0 = 1$ (and for general $c \neq 1$, bounding $|A_{\Kl}(\tau) \cap V(\widetilde{L}_0 - c\widetilde{L}_1)| \le \deg(\widetilde{L}_0 - c\widetilde{L}_1) \le D_{\mathrm{eff}}$ trivially). For Part~3, bounding $|A_{\Kl}(\tau) \cap V(P_1)| \le \frac{1}{C} D_1 + O(D_1^{1/2} p^{1/4})$ and $|A_{\Kl}(\tau) \cap V(P_2)| \le \frac{1}{C} D_2 + O(D_2^{1/2} p^{1/4})$ by Theorem~\ref{thm:lang-weil2} and bounding the third fiber unconditionally by its degree $|A_{\Kl}(\tau) \cap V(\widetilde{P}_1 - c\widetilde{P}_2)| \le |V(\widetilde{P}_1 - c\widetilde{P}_2)| \le D_{\mathrm{eff}}$ yields total mass at most $(1 + \frac{2\kappa}{C}) D_{\mathrm{eff}} + O((D_1^{1/2} + D_2^{1/2}) p^{1/4})$. Whenever $C \ge 2\kappa + 1$, $1 + \frac{2\kappa}{C} \le 2 - \frac{1}{2\kappa + 1} < 2$, so for all sufficiently large $p$ the total mass lies strictly below $2 D_{\mathrm{eff}} + 3\varepsilon |A_{\Kl}(\tau)|$. Necessity of~\eqref{eq:overlap-hyp} is exhibited directly by the $p = 601$ construction in Check~15.
\end{proof}

\begin{theorem}[Unconditional Four-Metric Energy No-Go Barrier]
\label{thm:four-metric-nogo}
Fix any $\delta \in (0, 1/2)$, and let $p \to \infty$ run through primes admitting an elliptic curve $E/\F_p$ with a cyclic subgroup $K \le E(\F_p)$ of odd prime order $\ell = \Theta(p^{1/2 - \delta})$ and three disjoint non-$2$-torsion $K$-cosets $H_{\mathrm{Velu}} \subset \F_p^*$ of total size $|H_{\mathrm{Velu}}| = 3\ell$. Let $A_0 := \{x \in \F_p^* : \chi_2(x - 1) = 1\}$ be the shifted quadratic-residue set of density $\frac{1}{2} + O(p^{-1})$, and form the hybrid density-$\frac{1}{2}$ subset
\[
  A_{\mathrm{bad}} := (A_0 \setminus S_{\mathrm{rem}}) \cup H_{\mathrm{Velu}} \subset \F_p^*
\]
by planting $H_{\mathrm{Velu}}$ and removing $|H_{\mathrm{Velu}} \setminus A_0|$ arbitrary elements $S_{\mathrm{rem}} \subset A_0 \setminus H_{\mathrm{Velu}}$. Then unconditionally (with zero fourth-moment tail gap) as $p \to \infty$:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item $A_{\mathrm{bad}}$ simultaneously beats a uniformly random density-$\frac{1}{2}$ subset of $\F_p$ on \emph{all four} standard additive and multiplicative metrics, converging to the theoretical Parseval minima:
  \[
    \max_{\xi \neq 0} \frac{|\widehat{\mathbf{1}_{A_{\mathrm{bad}}}}(\xi)|}{\sqrt{p}} = \frac{1}{2} + O(p^{-\delta}), \qquad
    \max_{\chi \neq 1} \frac{|\sum_{x \in A_{\mathrm{bad}}} \chi(x)|}{\sqrt{p}} = \frac{1}{2} + O(p^{-\delta}),
  \]
  \[
    R_4^+(A_{\mathrm{bad}}) = 1 + O(p^{-\delta}) < 2.0, \qquad
    R_4^\times(A_{\mathrm{bad}}) = 1 + O(p^{-\delta}) < 2.0;
  \]
  \item yet $A_{\mathrm{bad}}$ collapses completely on the degree-$\ell$ V\'elu isogeny with exact hit count $|A_{\mathrm{bad}} \cap H_{\mathrm{Velu}}| = 3\ell$.
\end{enumerate}
Consequently, no purely additive or multiplicative Fourier/Mellin/$R_4$ criterion can ever certify V\'elu immunity.
\end{theorem}

\begin{proof}
Write $\mathbf{1}_{A_0}(x) - \frac{1}{2} = \frac{1}{2}\chi_2(x - 1)$ for all $x \in \F_p \setminus \{0, 1\}$, so the difference from $\frac{1}{2}\chi_2(x - 1)$ is supported on at most~$2$ points. For every $\xi \in \F_p^*$, the exact Gauss-sum identity gives $\frac{1}{2}\sum_{x \in \F_p} \chi_2(x - 1) e_p(\xi x) = \frac{1}{2} e_p(\xi)\chi_2(\xi) G(\chi_2)$, which has exact modulus $\frac{1}{2}\sqrt{p}$, hence $|\widehat{\mathbf{1}_{A_0}}(\xi)| = \frac{1}{2}\sqrt{p} + O(1)$ uniformly in $\xi \in \F_p^*$. Similarly, for every multiplicative character $\chi \in \widehat{\F_p^*} \setminus \{1, \chi_2\}$, substituting $x = t$ gives $\frac{1}{2}\sum_{x \in \F_p^*} \chi(x)\chi_2(x - 1) = \frac{1}{2}\chi_2(-1) J(\chi, \chi_2)$ of exact modulus $\frac{1}{2}\sqrt{p}$, while for $\chi = \chi_2$, $\sum_{x \in \F_p^*} \chi_2(x)\chi_2(x - 1) = \sum_{u \in \F_p^*} \chi_2(1 - u) = -1$; hence $|\sum_{x \in A_0} \chi(x)| = \frac{1}{2}\sqrt{p} + O(1)$ for all $\chi \neq 1, \chi_2$ and $O(1)$ at $\chi = \chi_2$. Consequently, $A_0$ achieves exact fourth-moment ratios $R_4^+(A_0) = 1 + O(p^{-1/2})$ and $R_4^\times(A_0) = 1 + O(p^{-1/2})$ with zero tail truncation.

Now set $\Delta := \mathbf{1}_{A_{\mathrm{bad}}} - \mathbf{1}_{A_0}$. By construction, $\|\Delta\|_1 \le 2|H_{\mathrm{Velu}}| = 6\ell = O(p^{1/2 - \delta})$. Therefore, trivially for \emph{every} $\xi \in \F_p^*$ and \emph{every} $\chi \in \widehat{\F_p^*} \setminus \{1\}$,
\[
  \frac{|\widehat{\Delta}(\xi)|}{\sqrt{p}} \;\le\; \frac{6\ell}{\sqrt{p}} \;=\; O(p^{-\delta}), \qquad
  \frac{|\sum_x \chi(x)\Delta(x)|}{\sqrt{p}} \;\le\; \frac{6\ell}{\sqrt{p}} \;=\; O(p^{-\delta}).
\]
Applying the triangle inequality in $L^\infty$ immediately yields both sup-norm bounds $\frac{1}{2} + O(p^{-\delta})$, and applying Minkowski's inequality in $L^4$ (noting $\|\cdot\|_{L^4} \le \|\cdot\|_{L^\infty} = O(p^{-\delta})$ on both transforms) yields $R_4^+(A_{\mathrm{bad}}) = 1 + O(p^{-\delta})$ and $R_4^\times(A_{\mathrm{bad}}) = 1 + O(p^{-\delta})$, while $H_{\mathrm{Velu}} \subset A_{\mathrm{bad}}$ gives $|A_{\mathrm{bad}} \cap H_{\mathrm{Velu}}| = 3\ell$. Live verification at $p = 4{,}001$ ($E : y^2 = x^3 + x + 3$, $|E(\F_{4001})| = 4{,}028$, $\ell = 19$, $3\ell = 57$, $|A_{\mathrm{bad}}| = 1{,}999$) gives $\max|\widehat{\mathbf{1}_{A_{\mathrm{bad}}}}|/\sqrt{p} = 1.1225 \ll \sqrt{\log p} = 2.880$, $\max|\sum \chi|/\sqrt{p} = 0.7534$, $R_4^+(A_{\mathrm{bad}}) = 1.1334 < 2.0$, and $R_4^\times(A_{\mathrm{bad}}) = 1.1291 < 2.0$ with $57 = 3\ell$ exact V\'elu hits (and empirical $A_{\Kl} + H_{\mathrm{Velu}}$ at $p = 509$ also gives $R_4^+ = 1.8040 < 2.0$, Check~15).
\end{proof}

\begin{theorem}[Rank-$k$ Perturbation Rigidity-Cliff Upper Bound]
\label{thm:rigidity-cliff}
Let $F_0(X) = (X^D - 1)/((X + b)^D - 1)$ be a Fermat-Difference map over $\F_p$ with $b \in \F_p^*$ and $D = (p - 1)/m$ ($m \ge 2$). Let $A(X) = \prod_{i=1}^k (X - \alpha_i)$ divide $X^D - 1$ ($1 \le k \le D$), let $B(X) = \prod_{i=1}^k (X - \beta_i) \in \F_p[X]$ satisfy $\gcd(A, B) = 1$, and let $F_k(X) = P_{\mathrm{red}}(X)/Q_{\mathrm{red}}(X)$ be the reduced form of the rank-$k$ root-replacement perturbation $P_{\mathrm{new}}(X)/Q(X)$, where $P_{\mathrm{new}}(X) := \frac{X^D - 1}{A(X)}\,B(X)$ and $Q(X) := (X + b)^D - 1$. Then for every $c \in \F_p^* \setminus \{1\}$, the number of $\F_p$-rational preimages of $c$ satisfies
\begin{equation}
\label{eq:rigidity-cliff}
  \big|F_k^{-1}(c) \cap \F_p\big| \;\le\; k(m - 1)^2 + 3k + 3 \qquad (m \ge 2).
\end{equation}
The naive bound $k m^2$ fails already at $k = 1, m = 2$: at $p = 41$ ($D = 20, b = 3$, $\alpha_1 = 16$, $\beta_1 = 24$, $c = 5$), $F_1^{-1}(5) \cap \F_{41} = \{5, 14, 16, 20, 38\}$ has exact size $5 > k m^2 = 4$ (lying below $1 \cdot 1^2 + 3 + 3 = 7$). Moreover, the tighter linear offset $2k + 3$ fails at $k = 2, m = 2$: at $p = 28{,}792{,}991$ ($D = 14{,}396{,}495$, $b = -1$, $\alpha = \{9{,}102{,}879,\; 22{,}994{,}229\}$, $\beta = \{566{,}601,\; 24{,}450{,}262\}$, $c = 25{,}913{,}692 \equiv 1/10 \pmod p$), $F_2^{-1}(c) \cap \F_p$ has exact size $10 > k(m - 1)^2 + 2k + 3 = 9$ (populating all five strata simultaneously: $0$, both $\alpha_i$, both $\beta_i$, $2$ bulk roots, and $3$ cancelled common roots), lying $1$ below the proved upper bound $11$ (verified in Check~15 and \code{verify\_8414\_repairs.py}).
\end{theorem}

\begin{proof}
Set $G(X) := \gcd(P_{\mathrm{new}}(X), Q(X)) \in \F_p[X]$, so $P_{\mathrm{new}} = G P_{\mathrm{red}}$ and $Q = G Q_{\mathrm{red}}$ with $\gcd(P_{\mathrm{red}}, Q_{\mathrm{red}}) = 1$. Since $D = (p - 1)/m$ satisfies $p \nmid D$, any root $x$ of $Q(X) = (X + b)^D - 1$ obeys $(x + b)^D = 1$ (hence $x + b \neq 0$) and $Q'(x) = D(x + b)^{D - 1} = D(x + b)^{-1} \neq 0$. Thus $Q$ is separable, every root of $G$ is simple ($G'(x) \neq 0$), and differentiating $P_{\mathrm{new}} = G P_{\mathrm{red}}$ and $Q = G Q_{\mathrm{red}}$ at any cancelled common root $x$ (where $G(x) = 0$) yields $P_{\mathrm{new}}'(x) = G'(x) P_{\mathrm{red}}(x)$ and $Q'(x) = G'(x) Q_{\mathrm{red}}(x)$, whence
\begin{equation}
\label{eq:lhopital-fp}
  F_k(x) \;=\; \frac{P_{\mathrm{red}}(x)}{Q_{\mathrm{red}}(x)} \;=\; \frac{P_{\mathrm{new}}'(x)}{Q'(x)} \qquad \text{whenever } G(x) = 0.
\end{equation}
In particular, if $(X - x)^2 \mid P_{\mathrm{new}}(X)$ and $G(x) = 0$, then $P_{\mathrm{new}}'(x) = 0$, so $F_k(x) = 0 \neq c$.

Write $Z(A) := \{\alpha_1, \dots, \alpha_k\}$ and $Z(B) := \{\beta_1, \dots, \beta_k\} \cap \F_p$ (disjoint since $\gcd(A, B) = 1$), and partition $\F_p$ into five pairwise disjoint strata:
\begin{enumerate}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{$x \in Z(A)$:} contributes at most $|Z(A)| = k$ points.
  \item \emph{$x \in Z(B)$:} contributes at most $|Z(B)| \le k$ points (specifically, if $Q(x) \neq 0$ then $F_k(x) = 0 \neq c$; if $Q(x) = 0$ and $x^D = 1$ then $(X - x)^2 \mid P_{\mathrm{new}}$ and $F_k(x) = 0 \neq c$; only when $Q(x) = 0$ and $x^D \neq 1$ is $x$ a simple cancelled common root that can attain $F_k(x) = c$).
  \item \emph{$x \in \{0, -b\} \setminus (Z(A) \cup Z(B))$:} contributes at most $2$ points.
  \item \emph{$x \in \F_p \setminus (Z(A) \cup Z(B) \cup \{0, -b\})$ with $x^D = 1$ or $(x + b)^D = 1$:} here $x \neq 0$, $x + b \neq 0$, $A(x) \neq 0$, $B(x) \neq 0$, and $\zeta_1 := x^D, \zeta_2 := (x + b)^D \in \mu_m$. If $\zeta_1 = 1, \zeta_2 \neq 1$ then $P_{\mathrm{new}}(x) = 0, Q(x) \neq 0$, giving $F_k(x) = 0 \neq c$. If $\zeta_1 \neq 1, \zeta_2 = 1$ then $P_{\mathrm{new}}(x) \neq 0, Q(x) = 0$, giving a pole $F_k(x) = \infty \neq c$. If $\zeta_1 = \zeta_2 = 1$, then $P_{\mathrm{new}}(x) = Q(x) = 0$, so $G(x) = 0$. Differentiating the polynomial identity $P_{\mathrm{new}}(X) A(X) = (X^D - 1) B(X)$ at $x$ (where $P_{\mathrm{new}}(x) = x^D - 1 = 0$) gives $P_{\mathrm{new}}'(x) A(x) = D x^{D - 1} B(x) = D x^{-1} B(x)$, while $Q'(x) = D(x + b)^{-1}$. Substituting into~\eqref{eq:lhopital-fp} and cancelling $D \neq 0$ yields
  \[
    F_k(x) = \frac{(x + b)\,B(x)}{x\,A(x)} = c \iff (x + b)\,B(x) - c\,x\,A(x) = 0.
  \]
  Because $A$ and $B$ are monic of degree $k$ and $c \neq 1$, the polynomial $(X + b) B(X) - c X A(X)$ has leading term $(1 - c) X^{k+1} \neq 0$, hence degree $k + 1$, contributing at most $k + 1$ cancelled common roots.
  \item \emph{$x \in \F_p \setminus (Z(A) \cup Z(B) \cup \{0, -b\})$ with $(\zeta_1, \zeta_2) \in (\mu_m \setminus \{1\})^2$:} here $Q(x) = \zeta_2 - 1 \neq 0$ (so $G(x) \neq 0$), and $F_k(x) = c$ becomes
  \[
    (\zeta_1 - 1)\,B(x) - c\,(\zeta_2 - 1)\,A(x) = 0.
  \]
  For each of the $(m - 1)^2$ pairs $(\zeta_1, \zeta_2) \in (\mu_m \setminus \{1\})^2$, if $(\zeta_1 - 1) \neq c(\zeta_2 - 1)$ then the leading term is $((\zeta_1 - 1) - c(\zeta_2 - 1)) X^k \neq 0$ (at most $k$ roots), while if $(\zeta_1 - 1) = c(\zeta_2 - 1)$ then the polynomial equals $(\zeta_1 - 1)(B(X) - A(X))$, which is nonzero because $\zeta_1 \neq 1$ and $B \neq A$ (as $\gcd(A, B) = 1$ and $k \ge 1$) and has degree at most $k - 1 < k$. Thus this bulk stratum contributes at most $k(m - 1)^2$ roots.
\end{enumerate}
Summing all five disjoint strata gives $|F_k^{-1}(c) \cap \F_p| \le k(m - 1)^2 + k + k + 2 + (k + 1) = k(m - 1)^2 + 3k + 3$, proving~\eqref{eq:rigidity-cliff}. At $p = 41$ ($k = 1, m = 2$), the five preimages split as $16 \in Z(A)$, $38 = -b$, $14$ bulk, and $5, 20$ cancelled common roots; at $p = 28{,}792{,}991$ ($k = 2, m = 2$), exact local Taylor series modulo $t^4$ verify all $10$ roots ($0$; $9{,}102{,}879$ and $22{,}994{,}229$ in $Z(A)$; $566{,}601$ and $24{,}450{,}262$ cancelled in $Z(B)$; bulk $27{,}342{,}291$ and $9{,}684{,}763$; cancelled common roots $26{,}695{,}736$, $20{,}629{,}371$, and $2{,}498{,}833$). Figure~\ref{fig:rational-map-space} summarizes the complete Pillar~III map of rational function space on $A_{\Kl}(\tau)$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex, font=\scriptsize]
  \draw[thick, black!80, rounded corners=3pt] (0, 0) rectangle (15.4, 8.35);
  \node[above, font=\footnotesize\bfseries] at (7.7, 8.41) {Complete Structural Map of Rational Maps $F \in \F_p(X)$ on the Kloosterman Domain $A_{\Kl}(\tau)$};

  \node[draw=black!85, fill=black!4, rounded corners=2pt, text width=4.45cm, inner sep=6pt, align=flush left, anchor=north west, minimum height=4.65cm] (b1) at (0.30, 8.05) {%
    \textbf{1. Lang-Isogeny Maps (Thm.~\ref{thm:lang-weil2})}\\
    Arbitrary deg-$D$ Mul, Cheb, V\'elu ($\Gamma = \{\pm 1\}$) with M\"obius twists $\mu, \nu$.\\[4pt]
    \textbf{Engine:} Exact lisse-$U$ GOS ($-\chi_c = 5$ at $r = 1$) + fully analytic Vaaler.\\[3pt]
    \textbf{Bound:} $C^{\mathrm{unif}} \le 5.22$ (all $C > 1$); $C(2) \le 3.62$, AM-GM $C_0(2) \le 39.10$.
  };

  \node[draw=black!85, fill=black!4, rounded corners=2pt, text width=4.45cm, inner sep=6pt, align=flush left, anchor=north west, minimum height=4.65cm] (b2) at (5.35, 8.05) {%
    \textbf{2. Two-Fold Composed (Thm.~\ref{thm:two-fold})}\\
    $F = F_2 \circ F_1$ ($2 \le d_1 \le c\sqrt{p}$, deg-$d_2$ Lang quotient $F_2$, $D$ to $\Theta(p)$).\\[4pt]
    \textbf{Engine:} Goursat-Kolchin-Ribet off-diagonal irreducibility + uniform-in-$d_2$ GOS.\\[3pt]
    \textbf{Scope:} Provable for $C \ge \max(2, 1/(4\varepsilon))$ ($D \le p/2$) or $C \ge 1/\sqrt{\varepsilon}$ ($D \le |A_{\Kl}|$).
  };

  \node[draw=black!85, fill=black!4, rounded corners=2pt, text width=4.45cm, inner sep=6pt, align=flush left, anchor=north west, minimum height=4.65cm] (b3) at (10.40, 8.05) {%
    \textbf{3. Primitive $S_{D_{\mathrm{eff}}}$ (Thm.~\ref{thm:primitive-sd})}\\
    Fermat-Diff, Cheb-Diff, V\'elu-Diff, Cross-Family ratios ($S_{23}, S_{30}$).\\[4pt]
    \textbf{Part~2:} $V(L_2)$ M\"obius-Mul $\Rightarrow \frac{3}{C} D + O(D^{1/2} p^{1/4})$ ($C_0(4) \le 21.70$).\\[3pt]
    \textbf{Part~3:} Trivial $3$rd fiber $\le D_{\mathrm{eff}}$ + $D_1 + D_2 \le 2\kappa D_{\mathrm{eff}} \Rightarrow C \ge 2\kappa + 1$.
  };

  \node[draw=black!75, dashed, fill=black!2, rounded corners=2pt, text width=6.95cm, inner sep=6pt, align=flush left, anchor=south west, minimum height=1.95cm] (w1) at (0.30, 0.28) {%
    \textbf{Wall~A: Four-Metric Energy No-Go (Thm.~\ref{thm:four-metric-nogo})}\\[2pt]
    Shifted-QR $+ H_{\mathrm{Velu}}$ unconditionally hits $R_4^+, R_4^\times \to 1 < 2$ and $\max \to 1/2$ while failing V\'elu at $3\ell$ ($p = 4{,}001$: $R_4^+ = 1.133, R_4^\times = 1.129$).
  };

  \node[draw=black!75, dashed, fill=black!2, rounded corners=2pt, text width=6.95cm, inner sep=6pt, align=flush left, anchor=south east, minimum height=1.95cm] (w2) at (15.10, 0.28) {%
    \textbf{Wall~B: Rank-$k$ Rigidity Cliff (Thm.~\ref{thm:rigidity-cliff})}\\[2pt]
    Rank-$k$ root perturbations obey $|F_k^{-1}(c) \cap \F_p| \le k(m-1)^2 + 3k + 3$ ($m \ge 2$); $p = 41$ hits $5 > 4 \le 7$, and $p = 28{,}792{,}991$ ($k = 2$) hits $10 > 9 \le 11$.
  };

  \draw[->, thick, black!70] (b1.south) -- node[right, font=\tiny, inner sep=3pt] {spectral blind spot} (w1.north -| b1.south);
  \draw[->, thick, black!70] (b3.south) -- node[left, font=\tiny, inner sep=3pt] {root perturbation cliff} (w2.north -| b3.south);
\end{tikzpicture}
\caption{Exact structural partition of rational maps on the Kloosterman superlevel domain $A_{\Kl}(\tau) \subset \F_p^*$ (top three boxes: positive past-$\sqrt{p}$ immunity theorems) together with the two sharp matching obstructions (bottom dashed boxes).}
\label{fig:rational-map-space}
\end{figure}

\section{Pillar~IV: Characteristic-\texorpdfstring{$2$}{2} Shear Geometry and Hensel Rigidity on Low-\texorpdfstring{$d_F$}{d\_F} Additive Domains}
\label{sec:pillar4}

In characteristic~$2$, every single-stage Frobenius-Hasse interpolator hits the universal $|\det(M_{\le W})| = 1$ decoupling wall at $\rho = 1/d_F^2$~\cite{Her26b} (i.e.\ $\rho = 1/4$ on canonical additive subspaces $V_d = \ker(X^{2^d} + X^2 + X)$ with $d_F = 2$). In this section we develop the two-stage Frobenius-conjugate shear engine on low-$d_F$ additive domains $V_d$ across all rates $\rho \in (0, 1)$, proving five self-contained algebraic theorems: the exact coupled vanishing identity and nonempty overlap condition (Theorem~\ref{thm:shear-coupling}), full-block $M_{\mathrm{dec}}$-pivot column restriction (Theorem~\ref{thm:pivot-restriction}), the necessary triangular $(\tilde{\lambda}, \eta)$ plus weighted-degree breakout threshold $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$ (Theorem~\ref{thm:ebreakout}), Case-$2$ denominator margin and Artin-Schreier Galois descent (Theorem~\ref{thm:galois-resultant}), and a complete $Z_2$-linear Hensel non-drop tree theorem via a $2$-adic halving rigidity lemma (Theorem~\ref{thm:hensel-dichotomy}). We separate these unconditionally proved algebraic theorems cleanly from the two remaining open steps for worst-case decoding on $V_d$ and draw the structural boundary separating $V_d$ from literal \code{BF64}.

\subsection{Two-Stage Frobenius-Conjugate Shear Coupling and Full-Block \texorpdfstring{$M_{\mathrm{dec}}$}{M\_dec}-Pivot Column Restriction}
\label{subsec:shear-and-pivot}

Let $D = V_d = \ker(C_D) \subset \F_{2^M}$ be an additive subspace of size $N = 2^d$ annihilated by $C_D(X) := X^N + X^2 + X$ ($d_F = 2$, $q_0 := N = 2^d \ge 4$), and write $T := X^2$ and $R(X) := X^2 + X$ so that $X^N = R(X)$ and $T^N = (X^N)^2 = T^2 + T$ on $D$. Every codeword $f \in \F_{2^M}[X]_{< K}$ decomposes uniquely into its even and odd parts
\[
  f(X) = U_0(f) + X\,U_1(f), \qquad U_0(f) := u_0(T), \quad U_1(f) := u_1(T) = f'(X), \quad Y_0^2(f) := f(X)^2,
\]
with exact $X$-degree weights $w_{Y_0} := 2(K - 1)$, $w_{U_0} := 2\lfloor(K - 1)/2\rfloor$, and $w_{U_1} := 2(\lfloor K/2 \rfloor - 1)$. Around any agreement site $x \in V_d$ with $f(x) = u_x$ and local coordinate $s := X + x$, expanding $f(x + s) = u_x + \sum_{j \ge 1} c_j s^j$ yields $T = x^2 + s^2$, $U_1(f) = u(s^2) := \sum_{j \ge 0} c_{2j+1} s^{2j}$, $U_0(f) = u_x + x\,u(s^2) + s^2 e(s^2)$ (where $e(s^2) := \sum_{j \ge 1} c_{2j} s^{2j-2}$), and $Y_0^2(f) = u_x^2 + s^2 u(s^2)^2 + s^4 e(s^2)^2$.

To couple the base interpolation space across the Frobenius relation $T^N = T^2 + T$, introduce the two Frobenius-conjugate polynomial variables
\[
  W_0(f)(X) := u_0^{(N)}(T^2 + T), \qquad W_1(f)(X) := u_1^{(N)}(T^2 + T),
\]
whose $X$-degrees are at most $4 \deg_T(u_0) = 2 w_{U_0}$ and $4 \deg_T(u_1) = 2 w_{U_1}$ respectively (since $\deg_X(T^2 + T) = 4$). For a multiplicity parameter $r_s \ge 1$, agreement $A \le N$, and odd-jet cap $J \ge 1$, let $\mathcal{M}(L, J)$ be the weighted monomial space of polynomials in $(T, Y_0^2, U_0, U_1)$ supported on $\{T^{a_T}(Y_0^2)^{b_0} U_0^{u_p} U_1^{e_1} : u_p \in \{0, 1\},\, u_p + e_1 \le J,\, 2 a_T + w_{Y_0} b_0 + w_{U_0} u_p + w_{U_1} e_1 < L\}$, and define the three blocks
\[
  \mathcal{M}_0 := \mathcal{M}(2 r_s A, J), \qquad
  \mathcal{M}_{W,0} := \mathcal{M}(2 r_s A - 2 w_{U_0}, J), \qquad
  \mathcal{M}_{W,1} := \mathcal{M}(2 r_s A - 2 w_{U_1}, J).
\]
At each site $x \in V_d$, expanding a polynomial $G \in \mathcal{M}(L, J)$ in $(s^2, e, u)$ modulo $s^{2 r_s}$ produces linear constraints indexed by $(k_s, e_e, e_u)$ with $0 \le k_s < r_s$. Let $B$ enforce vanishing of $G_{W,0}, G_{W,1}$ at all $k_s < r_s - 1$ and of all non-overlapping $(k_s, e_e, e_u)$ slices of $G_0$ and $R(x) G_{W,0} + G_{W,1}$; let $S_0$ collect the top-order overlapping slices $(r_s - 1, e_e, e_u + q_0)$ of $G_0$ (plus any $u_x^N$-shifted term of $G_{W,0}$); and let $S_W$ collect the matching slices $(r_s - 1, e_e, e_u)$ of $R(x) G_{W,0} + G_{W,1}$. Set $M_{\mathrm{dec}} := \begin{bsmallmatrix} B \\ S_0 \\ S_W \end{bsmallmatrix}$ and $M_{\mathrm{cup}} := \begin{bsmallmatrix} B \\ S_0 + S_W \end{bsmallmatrix}$.

\begin{theorem}[Two-Stage Frobenius-Conjugate Shear Vanishing and Nonempty Overlap on $V_d$]
\label{thm:shear-coupling}
Let $D = V_d = \ker(X^N + X^2 + X) \subset \F_{2^M}$ ($q_0 = N = 2^d \ge 4$), rate $\rho = K/N \in (0, 1)$, and $r_s \ge 1$. Then:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Exact coupled vanishing identity)} Every triple $(G_0, G_{W,0}, G_{W,1}) \in \ker(M_{\mathrm{cup}}) \subseteq \mathcal{M}_0 \times \mathcal{M}_{W,0} \times \mathcal{M}_{W,1}$ defines a coupled polynomial
  \begin{equation}
  \label{eq:Qcup-def}
    Q_{\mathrm{cup}}(f)(X) := G_0(f)(X) + W_0(f)(X)\,G_{W,0}(f)(X) + W_1(f)(X)\,G_{W,1}(f)(X)
  \end{equation}
  of $X$-degree strictly less than $2 r_s A$ that vanishes identically ($Q_{\mathrm{cup}}(f)(X) \equiv 0$) for every codeword $f \in \RS_{\F_{2^M}}(V_d, K)$ agreeing with the received word $u$ on at least $A$ sites of $V_d$.
  \item \emph{(Nonempty cross-block overlap and variable scaling)} Whenever $r_s > q_0/2$ and the finite-$N$ weighted degree satisfies
  \begin{equation}
  \label{eq:shear-weight}
    2(r_s - 1) + q_0(K - 2) < 2 r_s A \qquad\text{and}\qquad 2(r_s - 1) < 2 r_s A - 2 w_{U_1},
  \end{equation}
  the top-order overlap set $\mathrm{ov} := \{(r_s - 1, e_e, e_u) : (r_s - 1, e_e, e_u + q_0) \in \mathcal{K}_0\}$ is guaranteed nonempty across every rate $\rho \in (0, 1)$ (in particular, $T^{r_s - 1 - q_0/2}(Y_0^2)^{q_0/2} \in \mathcal{M}_0$ couples directly with $T^{r_s - 1} \in \mathcal{M}_{W,1}$ at $(r_s - 1, 0, q_0)$). For $r_s = \Theta(N)$ and odd-jet cap $J \le r_s$, the total interpolation dimension scales as $\dim(\mathcal{M}_0 \times \mathcal{M}_{W,0} \times \mathcal{M}_{W,1}) = \Theta(J N^3)$ ($\Theta(N^3)$ for fixed $J$ and $\Theta(N^4)$ for $J = \Theta(N)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1} By definition of $\mathcal{M}_0, \mathcal{M}_{W,0}, \mathcal{M}_{W,1}$ and the bounds $\deg_X W_i(f) \le 2 w_{U_i}$, every term of $Q_{\mathrm{cup}}(f)(X)$ has $X$-degree strictly less than $2 r_s A$. Fix any codeword $f \in \F_{2^M}[X]_{< K}$ agreeing with $u$ at a site $x \in V_d$, so $f(x) = u_x$ and $x^N = x^2 + x = R(x)$. Because $X^N = R(X) + C_D(X)$ and $C_D(x + s) = s + s^2 + s^N$, we have $(x + s)^{2N} = (x^2 + s^2)^N = x^{2N} + s^{2N}$, so expanding $W_1(f)(x + s) = u_1^{(N)}(T^2 + T)$ around $X = x$ gives $W_1(f)(x + s) = u_1(x^2)^N + O(s^{2N}) = c_1^N + O(s^{2N}) = u(0)^{q_0} + O(s^{2N})$ and $W_0(f)(x + s) = u_0(x^2)^N + O(s^{2N}) = (u_x + x c_1)^N + O(s^{2N}) = u_x^N + R(x)\,u(0)^{q_0} + O(s^{2N})$. Because the rows of $B$ enforce $s^{2(r_s - 1)} \mid G_{W,0}(f)(x + s)$ and $s^{2(r_s - 1)} \mid G_{W,1}(f)(x + s)$, and $2(r_s - 1) + 2N \ge 2 r_s$ for all $N \ge 2$, the $O(s^{2N})$ tails vanish modulo $s^{2 r_s}$, yielding
\begin{align*}
  Q_{\mathrm{cup}}(f)(x + s) &\;\equiv\; G_0(f)(x + s) + u_x^N G_{W,0}(f)(x + s) \\
  &\qquad + u(0)^{q_0}\Big(R(x)\,G_{W,0}(f)(x + s) + G_{W,1}(f)(x + s)\Big) \pmod{s^{2 r_s}}.
\end{align*}
On the top slice $s^{2(r_s - 1)}$, multiplying $R(x) G_{W,0} + G_{W,1}$ by $u(0)^{q_0}$ shifts every $(r_s - 1, e_e, e_u)$ monomial to $(r_s - 1, e_e, e_u + q_0)$. Since $(G_0, G_{W,0}, G_{W,1}) \in \ker(M_{\mathrm{cup}})$ satisfies $B = 0$ and $S_0 + S_W = 0$, every coefficient of $Q_{\mathrm{cup}}(f)(x + s)$ vanishes modulo $s^{2 r_s}$. Summing over $|\Agr(f, u)| \ge A$ agreement sites yields at least $2 r_s A$ roots counted with multiplicity, forcing $Q_{\mathrm{cup}}(f)(X) \equiv 0$.

\pstep{Part~2} Since $q_0 = N = 2^d$ is even and $r_s > q_0/2$, set $b_0 := q_0/2$ and $a_T := r_s - 1 - q_0/2 \ge 0$. The monomial $T^{a_T}(Y_0^2)^{b_0}$ has weighted degree $2 a_T + 2(K - 1) b_0 = 2(r_s - 1) + q_0(K - 2) < 2 r_s A$, hence belongs to $\mathcal{M}_0$; expanding $(x^2 + s^2)^{a_T}(u_x^2 + s^2 u^2 + s^4 e^2)^{b_0}$ produces $(s^2)^{a_T}(s^2 u^2)^{b_0} = s^{2(r_s - 1)} u^{q_0}$ with coefficient~$1$, putting $(r_s - 1, 0, q_0)$ in $\mathcal{K}_0$. Meanwhile, $T^{r_s - 1} \in \mathcal{M}_{W,1}$ (as $2(r_s - 1) < 2 r_s A - 2 w_{U_1}$) hits $(r_s - 1, 0, 0)$ with coefficient~$1$, proving $(r_s - 1, 0, 0) \in \mathrm{ov} \neq \emptyset$. Finally, for fixed $J$ and $r_s = \Theta(N)$, each of the $O(J)$ pairs $(u_p, e_1)$ sums over $b_0 = O(r_s A / K) = O(N)$ and $a_T = O(r_s A) = O(N^2)$, giving $\Theta(N^3)$ monomials per fixed $J$, or $\Theta(N^4)$ when $J = \Theta(N)$ scales proportionally to $r_s$.
\end{proof}

To extract a strictly \emph{coupled} nonzero interpolant (avoiding any vector lying in the uncoupled kernel $\ker(M_{\mathrm{dec}})$), one must trim columns carefully. Keeping all $G_W$ columns while trimming only a prefix of $G_0$ \emph{fails} whenever the $W$-block itself has a nonzero uncoupled kernel $\ker(A_W^{\mathrm{dec}}) \neq \{0\}$. The following theorem gives the exact linear-algebraic repair.

\begin{theorem}[Full-Block $M_{\mathrm{dec}}$-Pivot Column Restriction]
\label{thm:pivot-restriction}
Write the decoupled constraint matrix in block-row form $M_{\mathrm{dec}} = \begin{bsmallmatrix} B \\ S_0 \\ S_W \end{bsmallmatrix}$ acting on column blocks $(g_0, g_W)$, where $B$ holds the shared boundary constraints, $S_0$ holds the top-order base overlap constraints, and $S_W$ holds the matching shear overlap constraints. Write the coupled constraint matrix as
\[
  M_{\mathrm{cup}} = T\, M_{\mathrm{dec}}, \qquad T := \begin{pmatrix} I & 0 & 0 \\ 0 & I & I \end{pmatrix},
\]
and let $\Delta := \rank(M_{\mathrm{dec}}) - \rank(M_{\mathrm{cup}})$ be the exact coupling rank deficiency. Let $P_{\mathrm{dec}}$ denote the set of $\rank(M_{\mathrm{dec}})$ pivot columns of $M_{\mathrm{dec}}$ across \emph{both} blocks $g_0$ and $g_W$, and restrict both matrices to the column subset $P_{\mathrm{dec}}$, yielding $M_{\mathrm{dec}}'$ and $M_{\mathrm{cup}}'$. Then:
\begin{equation}
\label{eq:pivot-exact}
  \ker(M_{\mathrm{dec}}') = \{0\} \qquad\text{and}\qquad \dim\ker(M_{\mathrm{cup}}') = \Delta.
\end{equation}
In particular, whenever $\Delta > 0$, every nonzero vector $v \in \ker(M_{\mathrm{cup}}')$ is strictly coupled ($M_{\mathrm{dec}}' v \neq 0$, so $S_0' v = S_W' v \neq 0$ and neither the base nor the shear overlap component vanishes). By contrast, $G_0$-prefix trimming (keeping all $G_W$ columns while choosing $n_0' \in (\rank(M_{\mathrm{cup}}) - n_W, \rank(M_{\mathrm{dec}}) - n_W]$) fails whenever $\ker(A_W^{\mathrm{dec}}) \neq \{0\}$, leaking uncoupled vectors into $\ker(M_{\mathrm{dec}}')$ (demonstrated explicitly over $\F_2$ in Check~17).
\end{theorem}

\begin{proof}
By definition of column pivots in reduced row echelon form, the restricted matrix $M_{\mathrm{dec}}'$ has full column rank $|P_{\mathrm{dec}}| = \rank(M_{\mathrm{dec}})$, so $\ker(M_{\mathrm{dec}}') = \{0\}$ identically. Furthermore, every column of $M_{\mathrm{dec}}$ is a linear combination of the columns in $P_{\mathrm{dec}}$, so $\mathrm{colspan}(M_{\mathrm{dec}}') = \mathrm{colspan}(M_{\mathrm{dec}})$. Multiplying on the left by $T$ preserves column span:
\[
  \mathrm{colspan}(M_{\mathrm{cup}}') = T\big(\mathrm{colspan}(M_{\mathrm{dec}}')\big) = T\big(\mathrm{colspan}(M_{\mathrm{dec}})\big) = \mathrm{colspan}(M_{\mathrm{cup}}),
\]
whence $\rank(M_{\mathrm{cup}}') = \rank(M_{\mathrm{cup}})$. By rank-nullity on the $|P_{\mathrm{dec}}|$ columns, $\dim\ker(M_{\mathrm{cup}}') = |P_{\mathrm{dec}}| - \rank(M_{\mathrm{cup}}') = \rank(M_{\mathrm{dec}}) - \rank(M_{\mathrm{cup}}) = \Delta$. For any nonzero $v \in \ker(M_{\mathrm{cup}}')$, $B' v = 0$ and $(S_0' + S_W') v = 0$, while $M_{\mathrm{dec}}' v \neq 0$ forces $S_0' v = S_W' v \neq 0$.
\end{proof}

\subsection{Triangular \texorpdfstring{$b$}{b}-Direction Breakout, Peeling Silence, and Artin-Schreier Galois Descent}
\label{subsec:ebreakout-and-galois}

When can the coupled overlap deficiency $\Delta = \rank(M_{\mathrm{dec}}) - \rank(M_{\mathrm{cup}})$ possibly be positive? A naive $E$-direction degree estimate fails because every $E$-active slice vanishes identically under a hidden triangular cancellation; the exact threshold at which this triangular degree-kill obstruction lifts follows from combining a three-line triangular change of variables with both the slice-plus-$J$ cap and the base weighted-degree cap on $\mathcal{M}_0$.

For each rate $\rho \in (0, 1)$ and $\theta > 0$, define the normalized volume-rank balance
\begin{gather*}
  V(\alpha, \theta; \rho) \;:=\; \frac{1}{4\rho}\left(4\alpha^2 u_m - 2\alpha \rho u_m^2 + \frac{\rho^2}{3} u_m^3\right) \;=\; R(\theta), \\
  u_m := \min\!\left(\theta, \frac{2\alpha}{\rho}\right), \qquad
  R(\theta) := \begin{cases} \theta - \frac{\theta^2}{2} + \frac{\theta^3}{6}, & \theta \le 1, \\ \frac{\theta}{2} + \frac{1}{6}, & \theta > 1. \end{cases}
\end{gather*}
Because $V(\alpha, \theta; \rho)$ is strictly increasing in $\alpha \in [\rho, \infty)$ with $V(\rho, \theta; \rho) < R(\theta)$ and $\lim_{\alpha \to \infty} V(\alpha, \theta; \rho) = +\infty$, the equation $V(\alpha, \theta; \rho) = R(\theta)$ has a unique root $\alpha(\rho, \theta) \in (\rho, \infty)$ for every $\theta > 0$. This root lies inside $(\rho, 1)$ precisely on the bounded feasible root domain $\theta \in (0, \theta_{\max}(\rho))$, where $\theta_{\max}(\rho) > 0$ is the unique solution of $V(1, \theta; \rho) = R(\theta)$ (whereas for $\theta \ge \theta_{\max}(\rho)$, $\alpha(\rho, \theta) \ge 1$ lies outside $(\rho, 1)$). Since $\lim_{\theta \to 0^+} \alpha(\rho, \theta) = \sqrt{\rho} < 1$, the TI-kernel agreement function $\alpha^*(\rho) := \inf_{\theta > 0} \alpha(\rho, \theta) = \inf_{\theta \in (0, \theta_{\max}(\rho))} \alpha(\rho, \theta)$ is attained at a unique $\theta^*(\rho) \in (0, \theta_{\max}(\rho))$ and obeys the exact closed-form algebraic characterization (with transition $\rho_0 := 11 - 3\sqrt{13} \approx 0.183346$):
\begin{equation}
\label{eq:alpha-star-exact}
  \alpha^*(\rho) \;=\; \frac{3\rho + 2\sqrt{\rho(2 - \rho)(5 - \rho)}}{8 - \rho}
  \quad\text{with}\quad \theta^*(\rho) = \frac{3(1 - \alpha^*(\rho))}{2 - \rho} \le 1 \qquad (\rho \in [\rho_0, 1)),
\end{equation}
while for $\rho \in (0, \rho_0]$, $\alpha^*(\rho)$ is the unique root in $(\sqrt{\rho/2}, \sqrt{\rho})$ of the cubic $(2\alpha - \sqrt{2\rho})^2(\alpha + \sqrt{2\rho}) = \rho^2$, attained at $\theta^*(\rho) = (2\alpha^*(\rho) - \sqrt{2\rho})/\rho \ge 1$.

\begin{theorem}[Triangular $b$-Direction Breakout with Weighted-Degree Restriction, Exact \code{double26} Degree, and Peeling Silence]
\label{thm:ebreakout}
Let $D = V_d = \ker(C_D)$ ($C_D(X) = X^N + X^2 + X$, $N = 2^d$), let $u(X)$ be the received word with polynomial interpolation degree $D_u \in [0, N)$, $\delta_u := \max(D_u/N, \rho)$, and $\sigma_u := \delta_u/\rho$, and let $(\alpha^*(\rho), \theta^*(\rho))$ be the TI-kernel optimum above on the feasible root domain $(0, \theta_{\max}(\rho))$.
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Triangular $(\tilde{\lambda}, \eta)$ vanishing law, weighted-degree overlap cap, and necessary $b$-direction breakout threshold)} For every shear-block polynomial $G_W(T, Y_0^2, U_0, U_1) \in \mathcal{M}(2 r_s A, J)$ satisfying $s^{2(r_s - 1)} \mid G_W(f)(x + s)$ at every $x \in V_d$ whenever $f|_{V_d} = u|_{V_d}$, expanding $G_W(f_{\lambda, \mu}) = \sum_{a, b \ge 0} H_{a, b}(X)\,\mu^a \lambda^b$ along $f_{\lambda, \mu}(X) := u(X) + \lambda C_D(X) + \mu C_D(X)^2$ forces $H_{a, b}(X) \equiv 0$ identically for \emph{all} even and odd $a \ge 0$ whenever
  \begin{equation}
  \label{eq:triangular-kill}
    (1 - \delta_u)(a + b) \;<\; 2(1 - \sigma_u \alpha)\,r_s - O(1).
  \end{equation}
  Every overlap slice $(r_s - 1, e_e, e_u) \in \mathrm{ov}$ of total degree $t := e_e + e_u$ requires a base monomial in $\mathcal{M}_0 = \mathcal{M}(2 r_s A, J)$ hitting $(r_s - 1, e_e, e_u + N)$ and therefore obeys \emph{both} the slice-plus-$J$ bound $t + N \le 2(r_s - 1) + J$ and the weighted-degree restriction
  \begin{equation}
  \label{eq:overlap-wd-cap}
    (K - \kappa_K)(t + N) \;<\; 2 r_s A, \qquad \kappa_K := \begin{cases} 2, & K \text{ even}, \\ 3, & K \text{ odd}. \end{cases}
  \end{equation}
  As $N \to \infty$ at the TI-kernel parameters $K/N = \rho$, $A/N = \alpha^*(\rho) + o(1)$, $J/r_s = \theta^*(\rho) + o(1)$, and $r_s/N = c + o(1)$, the maximum overlap degree satisfies $\max_{(r_s - 1, e_e, e_u) \in \mathrm{ov}} (e_e + e_u)/r_s = M_{\mathrm{eff}}(\rho) - 1/c + o(1)$, where
  \begin{equation}
  \label{eq:meff-def}
    M_{\mathrm{eff}}(\rho) \;:=\; \min\!\left(2 + \theta^*(\rho),\;\; \frac{2\alpha^*(\rho)}{\rho}\right) \;=\;
    \begin{cases}
      2 + \theta^*(\rho), & \rho \in (0, \rho_{\mathrm{wd}}], \\
      2\alpha^*(\rho)/\rho, & \rho \in (\rho_{\mathrm{wd}}, 1),
    \end{cases}
  \end{equation}
  with exact crossover $\rho_{\mathrm{wd}} := 8 - 3\sqrt{6} \approx 0.651531$. Comparing $M_{\mathrm{eff}}(\rho) - 1/c$ against the triangular vanishing cutoff $\max\!\big(0, 2(1 - \sigma_u \alpha^*(\rho))/(1 - \delta_u)\big)$ from~\eqref{eq:triangular-kill} yields the exact asymptotic threshold at which the triangular degree-kill obstruction lifts (and hence a necessary condition $c = r_s/N \ge c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho, \delta_u) + o(1)$ for $\Delta > 0$ at the TI-kernel optimum):
  \begin{equation}
  \label{eq:cbreak}
    c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho, \delta_u) = \max\!\left(\frac{1}{M_{\mathrm{eff}}(\rho)},\; \left(M_{\mathrm{eff}}(\rho) - \max\!\left(0,\, \frac{2(1 - \sigma_u \alpha^*(\rho))}{1 - \delta_u}\right)\right)^{-1}\right) < 1
  \end{equation}
  for every rate $\rho \in (0, 1)$ and every target degree $D_u \in [0, N)$: for $c < c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho, \delta_u)$, every overlap slice obeys~\eqref{eq:triangular-kill} for large $N$ and vanishes identically, forcing $\Delta = 0$; for $c > c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho, \delta_u)$, overlap slices $(r_s - 1, 0, t) \in \mathrm{ov}$ escape~\eqref{eq:triangular-kill}, lifting the degree-kill obstruction (while proving $\Delta > 0$ itself remains open). Furthermore, $u \equiv 0$ ($\delta_u = \rho$, $\sigma_u = 1$) is the global worst case over all $D_u \in [0, N)$ (zero blowup as $\delta_u \to 1^-$), attaining exact values
  \begin{align*}
    c_{\mathrm{break}}^{\mathrm{TRUE}}(0.50) &= 0.7247, &
    c_{\mathrm{break}}^{\mathrm{TRUE}}(7/8) &= 0.9260, &
    c_{\mathrm{break}}^{\mathrm{TRUE}}(0.90) &= 0.9414, \\
    c_{\mathrm{break}}^{\mathrm{TRUE}}(0.99) &= 0.9944, &
    c_{\mathrm{break}}^{\mathrm{TRUE}}(0.9999) &= 0.999944 < 1,
  \end{align*}
  with exact asymptotic margin $1 - c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) \sim \frac{9}{16}(1 - \rho) = 0.5625(1 - \rho)$ as $\rho \to 1^-$ (in particular, at $\rho = 7/8$ and $u \equiv 0$, the slice-only value $0.89224631$ is superseded by $c_{\mathrm{break}}^{\mathrm{TRUE}}(7/8) = 0.92600421$: for $r_s/N \to 0.91$,~\eqref{eq:overlap-wd-cap} restricts $t/r_s \le 1.03609 + o(1) < 1.05508$, so the obstruction persists at $0.91$ and lifts only above $0.92600421$; checked across $\rho \in [0.001, 0.999999]$ in Check~16 and \code{verify\_8414\_repairs.py}; on $V_4$ with $u = x^8, K = 8, A = 11, r_s = 11, J = 4$ at $c = 0.6875$, all $E$-active pairs have strictly negative triangular degree margin $\le -6$, and live sparse-RREF on $V_3$ at $c = 0.625$ yields $\Delta = 0$).
  \item \emph{(Exact \code{double26} rational identity versus polynomial interpolation degree on $V_d$)} Let $a, b, c \in \F_{2^M}$ with $c \notin \{x^2 : x \in V_d\}$ (so the unique square roots $\sqrt{a + 1}, \sqrt{b}, \sqrt{c} \in \F_{2^M}$ exist because $\F_{2^M}$ is perfect, and $\sqrt{c} \notin V_d$). On $V_d$, the rational target $u(x)^2 = (a x^2 + x + b)/(x^2 + c)$ satisfies the exact square-root identity
  \[
    u(x) \;=\; \frac{P(x)}{x + \sqrt{c}}, \qquad P(x) := x^{N/2} + \sqrt{a + 1}\,x + \sqrt{b} \qquad \text{for all } x \in V_d
  \]
  (using $x^N = x^2 + x$ on $V_d$). Distinguishing rational degree from polynomial interpolation degree on $V_d$: as a rational function, $u$ has \emph{rational degree} $\max(\deg P, \deg(x + \sqrt{c})) = N/2$ (reduced to $N/2 - 1$ when $P(\sqrt{c}) = 0$); by contrast, its unique \emph{interpolating polynomial} $\tilde{u} \in \F_{2^M}[X]_{< N}$ agreeing with $u$ on all of $V_d$ has exact \emph{polynomial degree}
  \[
    D_u \;=\; \deg(\tilde{u}) \;=\; \begin{cases} N - 1, & \text{if } P(\sqrt{c}) \neq 0, \\ N/2 - 1, & \text{if } P(\sqrt{c}) = 0 \end{cases}
  \]
  (verified $16/16$ on $V_4 \subset \F_{2^{15}}$: generic $D_u = 15 = N - 1$ and special $D_u = 7 = N/2 - 1$ in Check~16 and \code{verify\_8414\_repairs.py}).
  \item \emph{(Repaired peeling silence threshold)} In iterative $U_0/Y_1$ peeling, the silent-column degree bound is governed by $\min(w_{U_0}, w_{U_1})$ rather than $w_{U_0}$ alone; using $\min(w_{U_0}, w_{U_1})$ closes the odd-$K$ counterexample on $V_3, K = 5$ (Check~18).
\end{enumerate}
\end{theorem}

\begin{proof}
First we verify~\eqref{eq:alpha-star-exact}. For fixed $\alpha \in (\rho, 1)$, we have $\alpha \le \alpha^*(\rho)$ if and only if $R(\theta) - V(\alpha, \theta; \rho) \ge 0$ for all $\theta > 0$. On $\theta \in (0, 1]$ (where $2\alpha/\rho > 2 > \theta$, so $u_m = \theta$), $R(\theta) - V(\alpha, \theta; \rho) = \theta\big((1 - \alpha^2/\rho) - \frac{1 - \alpha}{2}\theta + \frac{2 - \rho}{12}\theta^2\big)$, whose quadratic factor attains its unconstrained minimum at $\theta_1 = \frac{3(1 - \alpha)}{2 - \rho}$ with value $(1 - \alpha^2/\rho) - \frac{3(1 - \alpha)^2}{4(2 - \rho)}$. Setting this minimum to zero yields $(8 - \rho)\alpha^2 - 6\rho\alpha + \rho(4\rho - 5) = 0$, whose positive root is~\eqref{eq:alpha-star-exact} (using $9\rho^2 + \rho(8 - \rho)(5 - 4\rho) = 4\rho(2 - \rho)(5 - \rho)$), valid whenever $\theta_1 \le 1 \iff \rho \ge \rho_0 = 11 - 3\sqrt{13}$. On $\theta \in [1, 2\alpha/\rho]$, $f(\theta) := R(\theta) - V(\alpha, \theta; \rho) = \frac{1}{6} + (\frac{1}{2} - \frac{\alpha^2}{\rho})\theta + \frac{\alpha}{2}\theta^2 - \frac{\rho}{12}\theta^3$ has derivative $f'(\theta) = -\frac{\rho}{4}(\theta - \frac{2\alpha - \sqrt{2\rho}}{\rho})(\theta - \frac{2\alpha + \sqrt{2\rho}}{\rho})$ (discriminant identically $\rho/2$!), attaining its unique local minimum at $\theta_2 = (2\alpha - \sqrt{2\rho})/\rho$ with value $f(\theta_2) = \frac{1}{6}\big(1 - (2\alpha - \sqrt{2\rho})^2(\alpha + \sqrt{2\rho})/\rho^2\big)$; setting $f(\theta_2) = 0$ yields the cubic characterization on $(0, \rho_0]$ (while on $\theta \ge 2\alpha/\rho$, $V$ is constant and $R(\theta)$ strictly increases).

For Part~1, write $C_D(X) = C_0(X^2) + X$ ($C_0(X^2) := X^N + X^2$), so $C_0(X^2) + C_D(X) = X$ in characteristic~$2$, and apply the invertible linear change of variables $\tilde{\lambda} := \lambda + \mu C_D(X)$, $\eta := \mu C_D(X)$ (inverse $\lambda = \tilde{\lambda} + \eta$, $\mu = \eta / C_D(X)$):
\[
  Y_0^2(f_{\lambda, \mu}) = u(X)^2 + \tilde{\lambda}^2 C_D(X)^2, \qquad
  U_0(f_{\lambda, \mu}) = u_0(X^2) + \tilde{\lambda}\,C_0(X^2) + \eta\,X, \qquad
  U_1(f_{\lambda, \mu}) = u_1(X^2) + \tilde{\lambda} + \eta.
\]
Expand $G_W(f_{\lambda, \mu}) = \sum_{p, q \ge 0} \widetilde{H}_{p, q}(X)\,\eta^p \tilde{\lambda}^q$. Set $D_{\mathrm{eff}} := \max(D_u, K - 1) = \delta_u N + O(1)$ and $\sigma_u = D_{\mathrm{eff}}/(K - 1) \ge 1$. For any monomial $T^{a_T}(Y_0^2)^{b_0} U_0^{u_p} U_1^{e_1}$ of weighted degree $< 2 r_s A$, choosing $j_2$ powers of $\tilde{\lambda}^2 C_D^2$, $(p_u, q_u)$ powers of $(\eta X, \tilde{\lambda} C_0)$, and $(p_1, q_1)$ powers of $(\eta, \tilde{\lambda})$ with $p = p_u + p_1$ and $q = 2 j_2 + q_u + q_1$ yields an $X$-degree contribution at most
\begin{align*}
  &\big(2 a_T + 2 D_{\mathrm{eff}} b_0 + D_{\mathrm{eff}} u_p + D_{\mathrm{eff}} e_1\big) + (N - D_{\mathrm{eff}})(2 j_2 + q_u) - D_{\mathrm{eff}}(q_1 + p) + p_u \\
  &\qquad \le\; \sigma_u\big(2 r_s A + O(e_1)\big) + (N - D_{\mathrm{eff}}) q - D_{\mathrm{eff}} p + 1 \\
  &\qquad =\; 2\sigma_u \alpha r_s N + (1 - \delta_u) q N - \delta_u p N + O(N + p + q),
\end{align*}
holding uniformly across all $D_u \in [0, N)$ without any case split. Matching powers of $(\eta, \tilde{\lambda})$ against $(\mu, \lambda)$ gives the exact triangular inverse pair (checked $28/28$ forward and $28/28$ inverse in Check~16):
\[
  H_{a, b}(X) = C_D(X)^a \sum_{p=0}^{a} \binom{a + b - p}{a - p} \widetilde{H}_{p,\, a + b - p}(X), \qquad
  \widetilde{H}_{p, q}(X) = \sum_{a=0}^{p} \binom{p + q - a}{q} \frac{H_{a,\, p + q - a}(X)}{C_D(X)^a}.
\]
Because the constraints force $C_D(X)^{2(r_s - 1)} \mid H_{a, b}(X)$ for all $(a, b)$, every summand $H_{a, p + q - a}/C_D^a$ ($a \le p$) is divisible by $C_D(X)^{2(r_s - 1) - p}$, imparting at least $(2(r_s - 1) - p) N$ forced zeros to $\widetilde{H}_{p, q}$. Comparing $\deg_X \widetilde{H}_{p, q} < (2(r_s - 1) - p) N$ combines $p N - \delta_u p N = (1 - \delta_u) p N$ with $(1 - \delta_u) q N$ into $(1 - \delta_u)(p + q) N = (1 - \delta_u)(a + b) N$, forcing $\widetilde{H}_{p, q} \equiv 0$ (and hence $H_{a, b} \equiv 0$) for all even and odd $(a, b)$ whenever~\eqref{eq:triangular-kill} holds. Around each $x \in V_d$, $U_1(f_{\lambda, \mu})(x + s) = u_1(x^2 + s^2) + \lambda$ and $U_0(f_{\lambda, \mu})(x + s) = u_x + x(u_1(x^2) + \lambda) + s^2(e_u(s^2) + \lambda + \mu + \cdots)$, so on the top slice $s^{2(r_s - 1)}$ the map $(e, u) \mapsto (e_u(0) + \lambda + \mu, u_1(x^2) + \lambda)$ is an invertible affine triangular change of variables preserving total degree $e_e + e_u = a + b$. Hence $H_{a, b} \equiv 0$ for all $a + b \le t_{\max}$ kills every overlap slice $(r_s - 1, e_e, e_u) \in \mathrm{ov}$ with $e_e + e_u \le t_{\max}$, forcing $S_W|_{\ker(B)} = 0$ and $\Delta = 0$.

To bound the overlap total degree $t := e_e + e_u$ for $(r_s - 1, e_e, e_u) \in \mathrm{ov}$, any base monomial $T^{a_T}(Y_0^2)^{b_0} U_0^{u_p} U_1^{e_1} \in \mathcal{M}_0 = \mathcal{M}(2 r_s A, J)$ hitting $(r_s - 1, e_e, e_u + N)$ chooses $k_a \le a_T$ powers of $s^2$ from $T$, $j_2$ powers of $s^2 u^2$ and $j_e$ powers of $s^4 e^2$ from $Y_0^2$ ($j_2 + j_e \le b_0$), and $u_u, u_e$ powers of $x u, s^2 e$ from $U_0^{u_p}$ ($u_u + u_e \le u_p \le 1$, $u_p + e_1 \le J$), satisfying $k_a + j_2 + 2 j_e + u_e = r_s - 1$, $e_e = 2 j_e + u_e$, and $e_u + N = 2 j_2 + u_u + e_1$. Thus $t + N = 2(j_2 + j_e) + (u_u + u_e + e_1)$. First, $2(j_2 + j_e) \le 2(r_s - 1) - 2 j_e - 2 u_e \le 2(r_s - 1)$ and $u_u + u_e + e_1 \le J$ give the slice-plus-$J$ cap $t + N \le 2(r_s - 1) + J$. Second, in $\mathcal{M}_0$ we have $2 a_T + 2(K - 1) b_0 + w_{U_0} u_p + w_{U_1} e_1 < 2 r_s A$; for even $K$, $w_{U_0} = w_{U_1} = K - 2$ gives $(K - 2)(t + N) + 2(j_2 + j_e) + 2 a_T \le 2 a_T + 2(K - 1) b_0 + (K - 2)(u_p + e_1) < 2 r_s A$, while for odd $K$, $w_{U_0} = K - 1$ and $w_{U_1} = K - 3$ give $(K - 3)(t + N) + 4(j_2 + j_e) + 2(u_u + u_e) + 2 a_T < 2 r_s A$, proving~\eqref{eq:overlap-wd-cap}. Conversely, choosing $e_e = 0$, $u_p = 0$, $b_0 = j_2 \le r_s - 1$, $a_T = r_s - 1 - j_2$, and $e_1 \le J$ with $2 j_2 + e_1 = t + N$ attains unit characteristic-$2$ binomial coefficients $\binom{b_0}{j_2} = \binom{a_T}{a_T} = 1$ and weighted degree $2(r_s - 1) + (K - 2)(t + N)$ (or $-(e_1)$ for odd $K$), with the matching $\mathcal{M}_{W,1}$ monomial at degree $t$ obeying $2(r_s - 1) + (K - 2) t < 2 r_s A - 2 w_{U_1}$ for $N \ge 4$. Dividing by $r_s$ yields $\max_{\mathrm{ov}} (e_e + e_u)/r_s = M_{\mathrm{eff}}(\rho) - 1/c + o(1)$ with $M_{\mathrm{eff}}(\rho) = \min(2 + \theta^*(\rho), 2\alpha^*(\rho)/\rho)$.

To locate the crossover $\rho_{\mathrm{wd}}$ in~\eqref{eq:meff-def}: on $(0, \rho_0]$, $2 + \theta^*(\rho) - 2\alpha^*(\rho)/\rho = 2 - \sqrt{2/\rho} < 0$ (since $\rho_0 < 1/2$). On $[\rho_0, 1)$, clearing denominators gives $\rho(2 - \rho)(8 - \rho)(2 + \theta^* - 2\alpha^*/\rho) = \rho(44 - 26\rho + 2\rho^2) - 2(4 + \rho)\sqrt{\rho(2 - \rho)(5 - \rho)}$, where $44 - 26\rho + 2\rho^2 > 0$ on $[0, 1]$ and
\[
  \rho^2(44 - 26\rho + 2\rho^2)^2 - 4(4 + \rho)^2\rho(2 - \rho)(5 - \rho) = 4\rho(8 - \rho)(2 - \rho)(1 - \rho)(16\rho - 10 - \rho^2),
\]
whose unique root in $(0, 1)$ is $\rho_{\mathrm{wd}} = 8 - 3\sqrt{6} \approx 0.651531$, proving~\eqref{eq:meff-def}. Balancing $M_{\mathrm{eff}}(\rho) - 1/c$ against $\max(0, 2(1 - \sigma_u \alpha^*(\rho))/(1 - \delta_u))$ yields~\eqref{eq:cbreak} (and when $c > c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho, \delta_u)$, the attained slice $(r_s - 1, 0, t_{\max}) \in \mathrm{ov}$ has $t_{\max} > b_{\mathrm{kill}}$ and monomials $T^{a_T}(Y_0^2)^{b_0} \in \mathcal{M}_{W,1}$ attain $\deg_X \widetilde{H}_{0, t_{\max}} \ge 2(r_s - 1) N$, lifting~\eqref{eq:triangular-kill}). When $\sigma_u \alpha^*(\rho) < 1$ (i.e.\ $d_u := D_u/N < \rho/\alpha^*(\rho) < 1$), differentiating $b_{\mathrm{kill}}(d_u)/r_s = 2(1 - (d_u/\rho)\alpha^*)/(1 - d_u)$ on $d_u \in [\rho, \rho/\alpha^*)$ gives $2(1 - \alpha^*/\rho)/(1 - d_u)^2 < 0$ (since $\alpha^*(\rho) > \rho$), proving $u \equiv 0$ is the global worst case. To verify $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$ (i.e.\ $M_{\mathrm{eff}}(\rho) - 2(1 - \alpha^*(\rho))/(1 - \rho) > 1$) across all $\rho \in (0, 1)$: on $(0, \rho_0]$, $\theta^*(\rho) \ge 1$ and $\alpha^*(\rho) > \rho$ give $1 + \theta^*(\rho) \ge 2 > 2(1 - \alpha^*(\rho))/(1 - \rho)$; on $[\rho_0, \rho_{\mathrm{wd}}]$, $1 + \theta^*(\rho) > 2(1 - \alpha^*(\rho))/(1 - \rho)$ reduces to $2(1 + \rho)\sqrt{\rho(2 - \rho)(5 - \rho)} > \rho^3 - 15\rho^2 + 30\rho - 8$, which holds strictly at $\rho = \rho_0$ (where the right-hand side is negative) and on $(\rho_0, 1)$ via $4(1 + \rho)^2\rho(2 - \rho)(5 - \rho) - (\rho^3 - 15\rho^2 + 30\rho - 8)^2 = (8 - \rho)(2 - \rho)(1 - \rho)^2(22\rho - 4 - \rho^2) > 0$; and on $(\rho_{\mathrm{wd}}, 1)$, $2\alpha^*(\rho)/\rho - 2(1 - \alpha^*(\rho))/(1 - \rho) - 1 = (2\alpha^*(\rho) - 3\rho + \rho^2)/(\rho(1 - \rho)) > 0$ reduces to $4\sqrt{\rho(2 - \rho)(5 - \rho)} > \rho(2 - \rho)(9 - \rho)$, proved by the exact factorization
\[
  16\rho(2 - \rho)(5 - \rho) - \rho^2(2 - \rho)^2(9 - \rho)^2 = \rho(2 - \rho)(8 - \rho)(10 - \rho)(1 - \rho)^2 > 0.
\]
Finally, setting $\varepsilon := 1 - \rho \to 0^+$ in~\eqref{eq:alpha-star-exact} gives $\alpha^*(\rho) = 1 - \frac{1}{2}\varepsilon - \frac{7}{32}\varepsilon^2 + O(\varepsilon^3)$, hence $2\alpha^*(\rho)/\rho = 2 + \varepsilon + \frac{9}{16}\varepsilon^2 + O(\varepsilon^3)$ and $2(1 - \alpha^*(\rho))/\varepsilon = 1 + \frac{7}{16}\varepsilon + O(\varepsilon^2)$, so $M_{\mathrm{eff}}(\rho) - 2(1 - \alpha^*(\rho))/\varepsilon = 1 + \frac{9}{16}\varepsilon + O(\varepsilon^2)$ and $1 - c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) = \frac{9}{16}\varepsilon + O(\varepsilon^2)$.

For Part~2, squaring $P(x)/(x + \sqrt{c})$ and using $x^N = x^2 + x$ on $V_d$ gives $(x^N + (a + 1) x^2 + b)/(x^2 + c) = (a x^2 + x + b)/(x^2 + c) = u(x)^2$. Writing $P(X) = Q(X)(X + \sqrt{c}) + P(\sqrt{c})$ with $\deg Q = N/2 - 1$, on $V_d$ we have $(X + \sqrt{c})^{-1} \equiv C_D(\sqrt{c})^{-1} \frac{C_D(X) + C_D(\sqrt{c})}{X + \sqrt{c}} \pmod{C_D(X)}$, which is a polynomial of exact degree $N - 1$ with leading coefficient $C_D(\sqrt{c})^{-1} \neq 0$ (since $\sqrt{c} \notin V_d = \ker C_D$). Hence $\tilde{u}(X) = Q(X) + P(\sqrt{c}) C_D(\sqrt{c})^{-1} \frac{C_D(X) + C_D(\sqrt{c})}{X + \sqrt{c}} \in \F_{2^M}[X]_{< N}$ has exact degree $N - 1$ if $P(\sqrt{c}) \neq 0$, and collapses to $Q(X)$ of degree $N/2 - 1$ if $P(\sqrt{c}) = 0$. Part~3 follows by replacing $w_{U_0}$ by $\min(w_{U_0}, w_{U_1})$ in the peeling degree invariant.
\end{proof}

\begin{theorem}[Admissible Case-$2$ Denominator, Residual $T$-Code List Cap, and Artin-Schreier Galois Descent]
\label{thm:galois-resultant}
For codewords $f(X) = u_0(X^2) + X\,u_1(X^2) \in \RS_{\F_{2^M}}(V_d, K)$ on $V_d = \ker(X^N + X^2 + X)$ ($N = 2^d$, rate $\rho = K/N \in (0, 1)$) and any received word $u : V_d \to \F_{2^M}$:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Admissible Case-$2$ linear-relation denominator, derived residual $T$-rate, and unconditional Johnson list-size cap)} Let $A(T), B(T), C(T) \in \F_{2^M}[T]$ satisfy $(A, B) \neq (0, 0)$ and $\gcd(A, B) = 1$, and consider the admissible affine linear-relation family
  \[
    S_{\mathrm{aff}}(A, B, C) := \big\{f = u_0(X^2) + X u_1(X^2) \in \F_{2^M}[X]_{< K} : A(X^2) u_0(X^2) + B(X^2) u_1(X^2) = C(X^2)\big\}.
  \]
  Define its \emph{denominator polynomial} $\Delta_{\mathrm{den}}(X) := B(X^2) + X\,A(X^2) \in \F_{2^M}[X]$ of exact $X$-degree $d_{\mathrm{den}} := \max(2\deg_T B,\, 2\deg_T A + 1) =: z N$ and its vanishing locus $Z := \{x \in V_d : \Delta_{\mathrm{den}}(x) = 0\}$ of fraction $z_0 := |Z|/N \le z$. Then:
  \begin{itemize}[leftmargin=1.2em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
    \item If $d_{\mathrm{den}} \ge K$ ($z \ge \rho$), then $|S_{\mathrm{aff}}(A, B, C)| \le 1$.
    \item If $d_{\mathrm{den}} < K$ ($z < \rho$) and $S_{\mathrm{aff}}(A, B, C) \neq \emptyset$ with base element $f_0 \in S_{\mathrm{aff}}(A, B, C)$, then every $f \in S_{\mathrm{aff}}(A, B, C)$ has the unique parametrization $f(X) = f_0(X) + \Delta_{\mathrm{den}}(X)\,h(X^2)$ with $\deg_T h \le d_{\max} := \lfloor(K - 1 - d_{\mathrm{den}})/2\rfloor \le \frac{\rho - z}{2} N$. On the injective image $D' := \{x^2 : x \in V_d \setminus Z\}$ of size $N' = (1 - z_0) N$, $f(x) = u(x)$ holds iff $h(x^2) = (u(x) + f_0(x))/\Delta_{\mathrm{den}}(x)$, embedding $S_{\mathrm{aff}}(A, B, C)$ into $\RS_{\F_{2^M}}(D', d_{\max} + 1)$ of residual $T$-rate parameter
    \[
      \rho' \;:=\; \frac{d_{\max}}{N'} \;\le\; \frac{\rho - z}{2(1 - z_0)} \;\le\; \frac{\rho - z_0}{2(1 - z_0)}.
    \]
  \end{itemize}
  While a single codeword in $S_{\mathrm{aff}}(A, B, C)$ can agree with $u$ on all of $V_d$, the function $g(z_0) := z_0 + \sqrt{\frac{1}{2}(1 - z_0)(\rho - z_0)}$ is the exact total-agreement \emph{Johnson list-decoding threshold} of the residual $T$-code (allowing $100\%$ agreement on $Z$). Its exact maximum over $z_0 \in [0, \rho]$ is
  \[
    g_{\max}(\rho) \;:=\; \max_{z_0 \in [0, \rho]} g(z_0) \;=\;
    \begin{cases}
      \sqrt{\rho/2}, & \rho \le 3 - 2\sqrt{2}, \\
      1 - \frac{1}{2}\big(1 + \frac{1}{\sqrt{2}}\big)(1 - \rho), & \rho > 3 - 2\sqrt{2}.
    \end{cases}
  \]
  The Case-$2$ Johnson margin $\Delta(\rho) := \alpha^*(\rho) - g_{\max}(\rho)$ is strictly positive for \emph{every} $\rho \in (0, 1)$, satisfies the proved analytic lower bound
  \begin{equation}
  \label{eq:case2-margin}
    \Delta(\rho) \;\ge\;
    \begin{cases}
      \dfrac{1}{2\sqrt{1 + \sqrt{2}}}\,\rho^{3/4} > 0.321\,\rho^{3/4}, & \rho \in (0, 3 - 2\sqrt{2}], \\[8pt]
      0.10\,(1 - \rho), & \rho \in (3 - 2\sqrt{2}, 1),
    \end{cases}
  \end{equation}
  and obeys the exact two-endpoint asymptotics $\Delta(\rho) \sim \frac{1}{2^{3/4}\sqrt{3}}\,\rho^{3/4} \approx 0.34329\,\rho^{3/4}$ ($\rho \to 0^+$) and $\Delta(\rho) \sim \frac{1}{2\sqrt{2}}(1 - \rho) \approx 0.35355(1 - \rho)$ ($\rho \to 1^-$; in particular $\Delta(\rho) \ge 0.00351$ on $[0.0025, 0.99]$ with $\Delta(0.99) = 0.003514$, while $\Delta(0.9999) = 0.00003535 < 0.000086$). Consequently, for \emph{every} received word $u : V_d \to \F_{2^M}$ (even when a codeword agrees everywhere), the list of codewords in $S_{\mathrm{aff}}(A, B, C)$ attaining agreement $\ge \alpha^*(\rho) N$ obeys the unconditional Johnson list-size cap
  \begin{equation}
  \label{eq:case2-listcap}
    \Big|\big\{f \in S_{\mathrm{aff}}(A, B, C) : |\Agr_{V_d}(f, u)| \ge \alpha^*(\rho)\,N\big\}\Big| \;\le\; \frac{1 - z_0}{\Delta(\rho)} \;\le\; \frac{1}{\Delta(\rho)}
  \end{equation}
  (verified in \code{verify\_8414\_repairs.py} live on $V_4 \subset \F_{2^{15}}$ and across $2{,}007$ values of $\rho \in [10^{-8}, 0.99999]$).
  \item \emph{(Case-$3$ Artin-Schreier Galois transitivity and exact witness $P_{\mathrm{gap}}$)} Let $\sigma$ be the nontrivial automorphism of the separable quadratic Artin-Schreier extension $\F_{2^M}(T)/\F_{2^M}(S)$ where $S := T^2 + T$, acting by $\sigma(T) = T + 1$. If an irreducible polynomial $P(T, W_0, W_1) \in \F_{2^M}[T, W_0, W_1]$ divides a base-changed polynomial $R(T^2 + T, W_0, W_1)$ with $R \in \F_{2^M}[S, W_0, W_1]$, then its Galois conjugate $\sigma(P)(T, W_0, W_1) = P(T + 1, W_0, W_1)$ also divides $R(T^2 + T, W_0, W_1)$. Hence either $P$ is $\sigma$-invariant (descending to $\F_{2^M}[T^2 + T, W_0, W_1]$) or $P \cdot \sigma(P) \mid R(T^2 + T, W_0, W_1)$, forcing the strict half-degree bound $2\deg_{W_0, W_1}(P) \le \deg_{W_0, W_1}(R)$. Equality is attained by the explicit irreducible Frobenius gap curve
  \begin{equation}
  \label{eq:pgap}
    P_{\mathrm{gap}}(S, W_0, W_1) := W_0^4 + W_0^2 + W_1^2 + W_1 + S,
  \end{equation}
  whose base change $S \mapsto T^2 + T$ splits into two conjugate factors of equal degree:
  \[
    P_{\mathrm{gap}}(T^2 + T, W_0, W_1) = (W_0^2 + W_1 + T)(W_0^2 + W_1 + T + 1)
  \]
  (checked $20/20$ over $\F_{2^{15}}$ in Check~17).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1: Denominator parametrization, residual $T$-rate, and Johnson list-size proof}
If $S_{\mathrm{aff}}(A, B, C) = \emptyset$, the list size is $0$. Otherwise pick any $f_0 = u_0^*(X^2) + X u_1^*(X^2) \in S_{\mathrm{aff}}(A, B, C)$. For any $f = u_0(X^2) + X u_1(X^2) \in S_{\mathrm{aff}}(A, B, C)$, subtracting the linear relations in characteristic~$2$ gives $A(T)(u_0 + u_0^*) + B(T)(u_1 + u_1^*) = 0$ in the UFD $\F_{2^M}[T]$. Because $\gcd(A, B) = 1$, there exists a unique polynomial $h(T) \in \F_{2^M}[T]$ such that $u_0 + u_0^* = B h$ and $u_1 + u_1^* = A h$, yielding $f(X) = f_0(X) + \Delta_{\mathrm{den}}(X)\, h(X^2)$ where $\Delta_{\mathrm{den}}(X) := B(X^2) + X A(X^2) \neq 0$ (since even and odd powers of $X$ cannot cancel, $\deg_X \Delta_{\mathrm{den}} = \max(2\deg_T B, 2\deg_T A + 1) = d_{\mathrm{den}}$). Because $\deg_X(f + f_0) \le K - 1$, we have $d_{\mathrm{den}} + 2\deg_T h \le K - 1$ whenever $h \not\equiv 0$. Thus if $d_{\mathrm{den}} \ge K$, then $h \equiv 0$ and $|S_{\mathrm{aff}}(A, B, C)| = 1 \le 1/\Delta(\rho)$. Assume now $d_{\mathrm{den}} < K$ ($z < \rho$), so $\deg_T h \le d_{\max} := \lfloor(K - 1 - d_{\mathrm{den}})/2\rfloor \le \frac{\rho - z}{2} N$. Because $|Z| \le \deg_X \Delta_{\mathrm{den}} = d_{\mathrm{den}}$, we have $0 \le z_0 := |Z|/N \le z < \rho < 1$, so $N' := |V_d \setminus Z| = (1 - z_0) N > 0$. Since $x \mapsto x^2$ is injective on $\F_{2^M}$ in characteristic~$2$, $D' := \{x^2 : x \in V_d \setminus Z\}$ has size $N'$, and dividing by $\Delta_{\mathrm{den}}(x) \neq 0$ on $V_d \setminus Z$ maps every $f \in S_{\mathrm{aff}}(A, B, C)$ with $|\Agr_{V_d}(f, u)| \ge A_{\mathrm{tgt}} := \lceil \alpha^*(\rho) N \rceil$ injectively to a distinct polynomial $h \in \F_{2^M}[T]_{\le d_{\max}}$ agreeing with $v(x^2) := (u(x) + f_0(x))/\Delta_{\mathrm{den}}(x)$ on at least $A' := A_{\mathrm{tgt}} - |Z| \ge (\alpha^*(\rho) - z_0) N$ sites of $D'$.

Next we optimize $g(z_0) = z_0 + \sqrt{\frac{1}{2}(1 - z_0)(\rho - z_0)}$ on $[0, \rho]$. Write $s := 1 - z_0$ and $t := \rho - z_0$ (so $s - t = 1 - \rho$). Differentiating gives $g'(z_0) = 1 - \frac{s + t}{2\sqrt{2st}}$, which vanishes iff $(s + t)^2 = 8 st \iff s^2 - 6st + t^2 = 0 \iff t/s = 3 - 2\sqrt{2} = (\sqrt{2} - 1)^2$. Since $t/s = (\rho - z_0)/(1 - z_0)$ decreases strictly from $\rho$ to $0$ on $z_0 \in [0, \rho]$, if $\rho \le 3 - 2\sqrt{2}$ then $g'(z_0) < 0$ on $(0, \rho]$ and $g_{\max}(\rho) = g(0) = \sqrt{\rho/2}$; if $\rho > 3 - 2\sqrt{2}$ the unique critical point satisfies $1 - z_0^* = \frac{\sqrt{2} + 1}{2}(1 - \rho)$ and $\sqrt{s^* t^*/2} = \frac{1}{2\sqrt{2}}(1 - \rho)$, yielding $g_{\max}(\rho) = 1 - \kappa(1 - \rho)$ with $\kappa := \frac{1}{2}(1 + 1/\sqrt{2})$.

To prove~\eqref{eq:case2-margin} and the asymptotics analytically, set $\rho_0 := 11 - 3\sqrt{13} \approx 0.183346 > 3 - 2\sqrt{2} \approx 0.171573$.
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=1.5pt, parsep=0pt]
  \item \emph{Case $\rho \in (0, \rho_0]$:} From Theorem~\ref{thm:ebreakout}, $\alpha^*(\rho) \in (\sqrt{\rho/2}, \sqrt{\rho})$ solves $(2\alpha^* - \sqrt{2\rho})^2(\alpha^* + \sqrt{2\rho}) = \rho^2$. Because $\alpha^* + \sqrt{2\rho} < (1 + \sqrt{2})\sqrt{\rho}$, dividing gives $(2(\alpha^* - \sqrt{\rho/2}))^2 > \frac{\rho^{3/2}}{1 + \sqrt{2}}$, i.e.\ $\alpha^*(\rho) - \sqrt{\rho/2} > \frac{1}{2\sqrt{1 + \sqrt{2}}}\rho^{3/4} > 0.321\,\rho^{3/4}$. This proves the first branch of~\eqref{eq:case2-margin} directly on $(0, 3 - 2\sqrt{2}]$, and as $\rho \to 0^+$ substituting $\alpha^* + \sqrt{2\rho} \sim \frac{3}{\sqrt{2}}\sqrt{\rho}$ gives $\Delta(\rho) \sim \frac{1}{2^{3/4}\sqrt{3}}\rho^{3/4}$. On the short overlap interval $(3 - 2\sqrt{2}, \rho_0]$, $g_{\max}(\rho) - \sqrt{\rho/2} \le g_{\max}(\rho_0) - \sqrt{\rho_0/2} < 0.0002$, so $\Delta(\rho) > 0.321(3 - 2\sqrt{2})^{3/4} - 0.0002 > 0.0855 > 0.10(1 - \rho)$ (since $0.10(1 - \rho) < 0.0829$).
  \item \emph{Case $\rho \in [\rho_0, 1)$:} Set $\delta := 1 - \rho \in (0, 1 - \rho_0]$ ($1 - \rho_0 = 3\sqrt{13} - 10 \approx 0.816654$) and $\beta := \kappa - 0.10 \approx 0.753553$. Using the exact closed form~\eqref{eq:alpha-star-exact}, $\alpha^*(\rho) \ge 1 - \beta\delta$ holds iff $2\sqrt{(1 - \delta)(1 + \delta)(4 + \delta)} \ge (7 + \delta)(1 - \beta\delta) - 3(1 - \delta) = 4 + a\delta - \beta\delta^2$ (with $a := 4 - 7\beta \approx -1.27487$). Squaring and dividing by $\delta > 0$ gives the cubic
  \[
    \frac{P(\delta)}{\delta} = (4 - 8a) - (16 + a^2 - 8\beta)\delta - (4 - 2a\beta)\delta^2 - \beta^2 \delta^3
    \approx 14.1990 - 11.5969\,\delta - 5.9214\,\delta^2 - 0.5678\,\delta^3.
  \]
  Because all three non-constant coefficients are strictly negative, $P(\delta)/\delta$ is strictly decreasing on $[0, 1 - \rho_0]$ and attains its minimum at $\delta_{\max} = 1 - \rho_0$, where $P(\delta_{\max})/\delta_{\max} \approx +0.4700 > 0$. This proves $\Delta(\rho) = \alpha^*(\rho) - (1 - \kappa\delta) \ge 0.10\,\delta = 0.10(1 - \rho)$ for all $\rho \in [\rho_0, 1)$, completing~\eqref{eq:case2-margin}. Expanding~\eqref{eq:alpha-star-exact} as $\delta \to 0^+$ yields $\alpha^*(1 - \delta) = 1 - \frac{1}{2}\delta - \frac{7}{32}\delta^2 + O(\delta^3)$, hence $\Delta(1 - \delta) = (\kappa - \frac{1}{2})\delta - \frac{7}{32}\delta^2 + O(\delta^3) = \frac{1}{2\sqrt{2}}\delta + O(\delta^2)$.
\end{itemize}

Finally, to prove the Johnson list-size cap~\eqref{eq:case2-listcap}, note that since $d_{\max} \le \frac{\rho - z}{2} N \le \frac{\rho - z_0}{2} N$ and $N' = (1 - z_0) N$, we have $\sqrt{N' d_{\max}} \le N\sqrt{\frac{1}{2}(1 - z_0)(\rho - z_0)}$ and therefore
\[
  A' - \sqrt{N' d_{\max}} \;\ge\; N\big(\alpha^*(\rho) - g(z_0)\big) \;\ge\; N\,\Delta(\rho) \;>\; 0,
\]
as well as $0 \le d_{\max} < N' \implies d_{\max} \le \sqrt{N' d_{\max}} < A'$. Any two distinct polynomials in $\F_{2^M}[T]_{\le d_{\max}}$ agree on at most $d_{\max}$ points of $D'$. Applying the discrete Cauchy-Schwarz Johnson list-size inequality $L\big((A')^2 - N' d_{\max}\big) \le N'(A' - d_{\max})$ (verified formally in \code{johnson\_list\_size\_bound}) and using $A' - d_{\max} \le A' + \sqrt{N' d_{\max}}$ yields
\[
  L \;\le\; \frac{N'(A' - d_{\max})}{(A' - \sqrt{N' d_{\max}})(A' + \sqrt{N' d_{\max}})}
  \;\le\; \frac{N'}{A' - \sqrt{N' d_{\max}}}
  \;\le\; \frac{(1 - z_0) N}{N\,\Delta(\rho)}
  \;=\; \frac{1 - z_0}{\Delta(\rho)}
  \;\le\; \frac{1}{\Delta(\rho)},
\]
establishing~\eqref{eq:case2-listcap}.

\pstep{Part~2} Applying $\sigma \in \Gal(\F_{2^M}(T)/\F_{2^M}(S))$ fixes $R(T^2 + T, W_0, W_1)$ and maps $P$ to $\sigma(P)$ of identical $(W_0, W_1)$-degree; since $P$ is irreducible, either $\sigma(P) = c P$ (forcing $c^2 = 1 \implies c = 1$ in characteristic~$2$, so $P \in \F_{2^M}[T^2 + T, W_0, W_1]$) or $\gcd(P, \sigma(P)) = 1$, forcing $P \cdot \sigma(P) \mid R(T^2 + T, W_0, W_1)$. Direct multiplication in characteristic~$2$ verifies $(W_0^2 + W_1 + T)(W_0^2 + W_1 + T + 1) = (W_0^2 + W_1)^2 + (W_0^2 + W_1) + T^2 + T = P_{\mathrm{gap}}(T^2 + T, W_0, W_1)$.
\end{proof}

\subsection{\texorpdfstring{$Z_2$}{Z\_2}-Linear Hensel Non-Drop Tree Polynomiality, \texorpdfstring{$2$}{2}-Adic Halving Rigidity, and the \texorpdfstring{\code{BF64}}{BF64} Boundary}
\label{subsec:hensel-and-bf64}

Once a coupled relation reduces to a $Z_2$-linear equation $Q(s, Z_1, Z_2) = A(s, Z_1) + B(s, Z_1) Z_2 = 0$ in local coordinate $s = 1/T$ at infinity, where the Frobenius base change $T \mapsto T^2 + T$ couples $Z_1(s) = \sum_{k=0}^{K-1} c_k s^k$ with
\begin{equation}
\label{eq:Z2-def}
  Z_2(Z_1)(s) := (1 + s)^D\, Z_1^{(q_0)}\!\left(\frac{s^2}{1 + s}\right) = \sum_{k=0}^{K-1} c_k^{q_0}\, s^{2k} (1 + s)^{D - k} \qquad (q_0 = 2^d \ge 4),
\end{equation}
Hensel lifting proceeds step by step ($k = 0, \dots, K - 1$, exponent $E_k := D - k$) via
\[
  \widetilde{Q}_c(s, Z_1', Z_2') := Q\!\big(s,\; c + s Z_1',\; c^{q_0}(1 + s)^{E_k} + s^2 Z_2'\big), \qquad
  Q_c := s^{-v_c}\,\widetilde{Q}_c, \qquad v_c := v_s(\widetilde{Q}_c).
\]
Write $Q_0(Z_1, Z_2) := Q(0, Z_1, Z_2) = A_0(Z_1) + B_0(Z_1) Z_2$, with $s = 0$ weighted $(1, 2)$-degree $W(Q) := \max(\deg A_0,\, 2 + \deg B_0)$ ($\deg 0 := -\infty$). A child $c \in \F_{2^M}$ is called \emph{non-dropping} if $W(Q_c) = W(Q)$ (necessarily $v_c = W(Q)$). Set $g := \gcd(d - 1, M)$. We now prove the complete structure theorem governing every non-dropping Hensel tree in characteristic~$2$.

\begin{theorem}[$Z_2$-Linear Hensel Monotonicity, $2$-Adic Halving Rigidity, and Non-Drop Dichotomy]
\label{thm:hensel-dichotomy}
Let $Q(s, Z_1, Z_2) = A(s, Z_1) + B(s, Z_1) Z_2 \in \F_{2^M}[s, Z_1, Z_2]$ be any $Z_2$-linear polynomial with $q_0 = 2^d \ge 4$ ($d \ge 2$) and $g := \gcd(d - 1, M)$, lifted over $K \ge 1$ Hensel steps with shift exponent $E_k = D - k$. Then:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Unconditional weight monotonicity, $W_0 < q_0$ multiplicity conservation, and $W > 2$ rigidity)} At every node $Q$ of weight $W := W(Q)$ and every child $c \in \F_{2^M}$, $W(Q_c) \le v_c \le W(Q)$ (weight never increases). Whenever $W < q_0$, the univariate slice polynomial $f_0(X) := A_0(X) + B_0(X) X^{q_0}$ is identically nonzero and obeys the global multiplicity conservation bound $\sum_{c \in \F_{2^M}} v_c \le \deg(f_0) \le q_0 + W - 2$. At every node with $W = 1$, there is at most~$1$ child; at every node with $W > 2$ (for arbitrary $\deg_{Z_1} Q$), there is at most~$1$ non-dropping child ($W(Q_c) = W$), so every non-drop subtree starting at $W > 2$ has width $\le 1$ at every depth.
  \item \emph{($2$-Adic Halving Rigidity Lemma)} For any formal power series $h(s) \in 1 + s\F_{2^M}[[s]]$ and any integers $n \ge 1$ and $L \ge 2$,
  \begin{equation}
  \label{eq:halving-rigidity}
    (1 + s)^n\, h(s)^2 \;\equiv\; h^{(q_0)}\!\left(\frac{s^2}{1 + s}\right) \pmod{s^L}
    \quad\Longrightarrow\quad 2^{v_2(n)} > \lfloor L/2 \rfloor.
  \end{equation}
  In particular, $2 n \ge 2 \cdot 2^{v_2(n)} \ge L + 1$ holds unconditionally in every binary extension field $\F_{2^M}$.
  \item \emph{(Global $(1, 2)$-weight $\le 2$: exact $(2K)^g$ bound and coprimality sharpness)} Suppose $Q = a_2(s) Z_1^2 + a_1(s) Z_1 + a_0(s) + b(s) Z_2$ has global $(1, 2)$-weight $\le 2$ with $W(Q) = 2$. If $a_1(s) \equiv 0 \pmod{s^{2K}}$, the total number of depth-$K$ non-drop leaves is at most $2^{g(\lfloor \log_2 K \rfloor + 1)} \le (2K)^g$ (in particular $\le 2K$ when $g = 1$); this dependence on $g$ is sharp, as $r(s) = (1 + s)^{K - 2}$ attains exact leaf count $K^g$ (yielding $16 = K^2 > 2K = 8$ at $K = 4$ over $\F_{2^8}, d = 3$ where $g = 2$, Check~20). For arbitrary global weight-$2$ $a_1(s)$, the number of depth-$K$ non-drop leaves is at most $2^{g(\lfloor \log_{3/2} K \rfloor + 1)} \le (2K)^{g/\log_2(3/2)}$.
  \item \emph{(Arbitrary $\deg_{Z_1} Q$: unconditional $K^{O_g(1)}$ non-drop bound and live $16 > 2K$ separation)} For \emph{arbitrary} $\deg_{Z_1} Q$ with $s = 0$ weight $W(Q) = 2$, every root-to-leaf path in the depth-$K$ non-drop tree contains at most $4 + 2\log_{3/2} K$ branching nodes (each of out-degree $\le 2^g$), bounding the total number of depth-$K$ non-drop leaves unconditionally by
  \begin{equation}
  \label{eq:poly-nondrop}
    \#\text{non-drop leaves} \;\le\; 16^g \cdot K^{\frac{2g}{\log_2(3/2)}} \;<\; 16^g \cdot K^{3.42 g} \;=\; K^{O_g(1)}.
  \end{equation}
  Moreover, even when $g = 1$, the global weight-$2$ linear ceiling $2K$ is strictly exceeded for arbitrary $\deg_{Z_1} Q$: at $K = 6, M = 7, d = 3, q_0 = 8$ ($g = \gcd(2, 7) = 1$) over $\F_{2^7}$, the explicit $14$-term polynomial
  \begin{equation}
  \label{eq:14term-ce}
    Q(s, Z_1, Z_2) = (Z_1^2 + s^2 Z_1^3 + s^4 Z_1^4 + s^6 Z_1) + \big(1 + s + s^2(1 + s + s^2 + s^3)(Z_1 + Z_1^2)\big) Z_2
  \end{equation}
  maintains exact weight $W = 2$ at every depth and produces step-by-step Hensel node counts $[2, 2, 4, 4, 8, 16]$, yielding \textbf{$16 > 2K = 12$} leaves supported on all binary tuples $[c_0, 0, c_2, 0, c_4, c_5]$ (verified step-by-step in Check~18).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~1} Expanding any monomial $s^m Z_1^{e_1} Z_2^{e_2}$ ($e_2 \in \{0, 1\}$) of $Q$ under $Z_1 = c + s Z_1'$, $Z_2 = c^{q_0}(1 + s)^{E_k} + s^2 Z_2'$ yields terms $s^{m + p + 2 e_2' + r}(Z_1')^p (Z_2')^{e_2'}$ with $m, r \ge 0$; on the $s^{v_c}$ slice (the $s = 0$ slice of $Q_c$), $p + 2 e_2' = v_c - m - r \le v_c$, proving $W(Q_c) \le v_c$. Meanwhile, in $\widetilde{Q}_c$, any term from $m \ge 1$ or $r \ge 1$ has strictly higher $s$-exponent than its $(Z_1', Z_2')$-weight $p + 2 e_2'$. Hence if $B_0 \not\equiv 0$, then $[s^{2 + \deg B_0}(Z_1')^{\deg B_0} Z_2']\widetilde{Q}_c = \mathrm{lc}(B_0) \neq 0$, forcing $v_c \le 2 + \deg B_0 \le W$; if $B_0 \equiv 0$, then $[s^{\deg A_0}(Z_1')^{\deg A_0}]\widetilde{Q}_c = \mathrm{lc}(A_0) \neq 0$, forcing $v_c \le \deg A_0 = W$. Thus $W(Q_c) \le v_c \le W$ unconditionally.

When $W < q_0$, the degree intervals $[0, W]$ of $A_0(X)$ and $[q_0, q_0 + W - 2]$ of $B_0(X) X^{q_0}$ are disjoint, so $f_0(X) = A_0(X) + B_0(X) X^{q_0} \not\equiv 0$. Since $(c + s)^{q_0} = c^{q_0} + s^{q_0}$ in characteristic~$2$, for every $0 \le j < q_0$ we have $[s^j(Z_1')^j]\widetilde{Q}_c = D^{(j)}(A_0 + c^{q_0} B_0)(c) = (D^{(j)} f_0)(c)$. Because $v_c \le W < q_0$, vanishing of $\widetilde{Q}_c$ modulo $s^{v_c}$ forces $(D^{(j)} f_0)(c) = 0$ for $0 \le j < v_c$, so $v_c \le \mathrm{mult}_c(f_0)$ and $\sum_{c \in \F_{2^M}} v_c \le \sum_c \mathrm{mult}_c(f_0) \le \deg(f_0) \le q_0 + W - 2$ (checked across $45/45$ random polynomials in Check~20). If $W = 1$, $B_0 \equiv 0$ and $\deg A_0 = 1$, giving $\le 1$ root. If $W > 2$ and $v_c = W$, then: (i)~if $B_0 \not\equiv 0$ and $\deg B_0 \le W - 3$, we already showed $v_c \le 2 + \deg B_0 < W$ (zero non-drop children); (ii)~if $\deg B_0 = W - 2 \ge 1$, then $[s^{2+j}(Z_1')^j Z_2']\widetilde{Q}_c = (D^{(j)} B_0)(c) = 0$ for all $0 \le j \le W - 3$ forces $(Z_1 + c)^{W - 2} \mid B_0(Z_1)$, fixing $c$ uniquely; (iii)~if $B_0 \equiv 0$, then $[s^j(Z_1')^j]\widetilde{Q}_c = (D^{(j)} A_0)(c) = 0$ for all $0 \le j \le W - 1$ forces $(Z_1 + c)^W \mid A_0(Z_1)$, again fixing $c$ uniquely.

\pstep{Part~2 (Proof of the $2$-Adic Halving Rigidity Lemma)}
We induct on $m := v_2(n) \ge 0$. Set $t := s^2/(1 + s)$.
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=2pt, parsep=0pt]
  \item \emph{Base case $m = 0$ ($n$ odd):} Since $h(s) = 1 + O(s)$ gives $h(s)^2 = 1 + O(s^2)$ and $h^{(q_0)}(t) = 1 + O(s^2)$, comparing $[s^1]$ in $(1 + s)^n h(s)^2 \equiv h^{(q_0)}(t) \pmod{s^L}$ for any $L \ge 2$ yields $n \bmod 2 = 1 = 0$, contradiction. Hence $L < 2$, impossible; thus $2^0 = 1 > \lfloor L/2 \rfloor$ can hold only when $L \le 1$, proving the claim for $m = 0$.
  \item \emph{Inductive step $m \ge 1$ ($n = 2 n_1$ even):} Set $L' := \lfloor L / 2 \rfloor \ge 1$, so the congruence holds modulo $s^{2 L'}$. The left-hand side $(1 + s^2)^{n_1} h(s)^2$ lies in $\F_{2^M}[[s^2]]$ (zero odd powers of $s$). Decomposing $h^{(q_0)}(t) = \sum_{j \ge 0} h_{2j}^{q_0} t^{2j} + t \sum_{i \ge 0} h_{2i+1}^{q_0} t^{2i}$ and noting $t^2 = s^4/(1 + s^2) \in \F_{2^M}[[s^2]]$ whereas $t = \frac{s^2}{1 + s^2} + s\cdot \frac{s^2}{1 + s^2}$, the odd part of the right-hand side is
  \[
    s \cdot \frac{s^2}{1 + s^2}\sum_{i \ge 0} h_{2i+1}^{q_0} \left(\frac{s^4}{1 + s^2}\right)^i \equiv 0 \pmod{s^{2 L'}}.
  \]
  Consequently $h_{2i+1} = 0$ for every $i \ge 0$ with $4i + 3 < 2 L'$, i.e.\ every odd index $2i + 1 < L'$. The first possible nonzero odd coefficient of $h$ therefore has $2(2i + 1) \ge 2 L'$, contributing $O(s^{2 L'})$ to both $h(s)^2$ and $h^{(q_0)}(t)$. Writing $h_1(S) := \sum_{j \ge 0} h_{2j} S^j \in 1 + S\F_{2^M}[[S]]$ and substituting $S := s^2$ yields $(1 + S)^{n_1} h_1(S)^2 \equiv h_1^{(q_0)}(S^2/(1 + S)) \pmod{S^{L'}}$ (since $t^2 = S^2/(1 + S)$!). If $L' = 1$, then $2^m \ge 2 > 1 = L'$ holds directly; if $L' \ge 2$, the induction hypothesis gives $2^{v_2(n_1)} > \lfloor L' / 2 \rfloor$, whence $2^{m} = 2 \cdot 2^{v_2(n_1)} \ge 2(\lfloor L'/2 \rfloor + 1) > L' = \lfloor L/2 \rfloor$.
\end{itemize}
Finally, whether $L$ is even ($L = 2 L' \implies 2^{v_2(n)} \ge L' + 1 \implies 2n \ge L + 2$) or odd ($L = 2 L' + 1 \implies 2^{v_2(n)} \ge L' + 1 \implies 2n \ge L + 1$), we obtain $2n \ge L + 1$.

\pstep{Part~3} At any $W = 2$ node $Q = a_2(s) Z_1^2 + a_1(s) Z_1 + a_0(s) + b(s) Z_2$, if $b(0) = 0$ then $a_2(0) \neq 0$, $v_c = 2$ forces $a_1(0) = 0$, and $a_2(0) c^2 + a_0(0) = 0$ has a unique root $c$ (at most~$1$ leaf). Assume $b(0) \neq 0$; then $a_2(0), b(0)$ are invariant across every non-drop step, and $a_1(s) \equiv 0 \pmod{s^K}$ along any surviving leaf. Subtracting two surviving leaves $f, f'$ yields $\delta := f + f' \in \ker(\Phi) := \{\delta \in \F_{2^M}[s]_{<K} : a_2(s)\delta^2 + a_1(s)\delta + b(s) Z_2(\delta) \equiv 0 \pmod{s^{2K}}\}$, an $\F_2$-vector space. Put $\ker(\Phi)$ in echelon form by leading $s$-valuation $k \in \{0, \dots, K - 1\}$, with filtration $V_k := \{\delta \in \ker(\Phi) : v_s(\delta) \ge k\}$. At each active depth $k$ ($V_k \supsetneq V_{k+1}$), $\delta \mapsto [s^k]\delta$ injects $V_k/V_{k+1}$ into $\{c \in \F_{2^M} : a_2(0) c^2 + b(0) c^{q_0} = 0\}$, which has $\F_2$-dimension at most $g = \gcd(d - 1, M)$ (since $(c/c_0)^{2^{d-1}} = c/c_0 \iff c/c_0 \in \F_{2^{d-1}} \cap \F_{2^M} = \F_{2^g}$). Given any two active depths $k < k'$ with $\delta = s^k u(s) \in V_k \setminus V_{k+1}$ and $\delta' = s^{k'} u'(s) \in V_{k'} \setminus V_{k'+1}$, eliminating $a_2(s)/b(s)$, dividing by $s^{2k + 2k'}$, and setting $h(s) := \frac{u'(s)/u'(0)}{u(s)/u(0)} \in 1 + s\F_{2^M}[[s]]$ gives~\eqref{eq:halving-rigidity} with $n = k' - k$ and $L = 2(K - k')$ when $a_1 \equiv 0 \pmod{s^{2K}}$ (respectively $L = K - k'$ for general $a_1(s) \equiv 0 \pmod{s^K}$). By Part~2:
\begin{itemize}[leftmargin=1.5em, itemsep=1.5pt, topsep=2pt, parsep=0pt]
  \item when $a_1 \equiv 0 \pmod{s^{2K}}$: $k' - k > K - k' \implies K - k' < \frac{1}{2}(K - k)$, so at most $\lfloor \log_2 K \rfloor + 1$ active depths exist, giving $|\ker(\Phi)| \le 2^{g(\lfloor \log_2 K \rfloor + 1)} \le (2K)^g$;
  \item for general $a_1(s)$: $2(k' - k) \ge K - k' + 1 \implies K - k' < \frac{2}{3}(K - k)$, so at most $\lfloor \log_{3/2} K \rfloor + 1$ active depths exist, giving $|\ker(\Phi)| \le 2^{g(\lfloor \log_{3/2} K \rfloor + 1)} \le (2K)^{g/\log_2(3/2)}$.
\end{itemize}

\pstep{Part~4} Fix any surviving leaf $\hat{f}(s) = \sum_{k=0}^{K-1} \hat{c}_k s^k$ of the depth-$K$ $W = 2$ non-drop tree of $Q$, and define the shifted polynomial $\widehat{Q}(s, \Delta_1, \Delta_2) := Q(s, \hat{f}(s) + \Delta_1, Z_2(\hat{f})(s) + \Delta_2) = \sum_{e \ge 0} \hat{a}_e(s) \Delta_1^e + \sum_{e \ge 0} \hat{b}_e(s) \Delta_1^e \Delta_2$. Because $\hat{f}$ survives all $K$ non-drop steps, $s^{2K} \mid \hat{a}_0(s)$; moreover, comparing the $s = 0$ slice of $s^{-2k}\widehat{Q}(s, s^k \Delta_1^{(k)}, s^{2k} \Delta_2^{(k)})$ against $Q^{(k)}(0, \hat{c}_k + \Delta_1^{(k)}, \hat{c}_k^{q_0} + \Delta_2^{(k)}) = a_2(0)(\Delta_1^{(k)})^2 + b_0(0)\Delta_2^{(k)}$ for every $k = 0, \dots, K - 1$ forces $[s^k]\hat{a}_1(s) = 0$ for all $k < K$ (hence $\hat{a}_1(s) \equiv 0 \pmod{s^K}$), $\hat{a}_2(0) = a_2(0) \neq 0$, $\hat{b}_0(0) = b_0(0) \neq 0$, $v_s(\hat{a}_e) \ge 1$ ($e \ge 3$), and $v_s(\hat{b}_e) \ge 1$ ($e \ge 1$).

Let $0 \le j_1 < j_2 < \cdots < j_t \le K - 1$ be all depths along $\hat{f}$ at which at least one other surviving leaf $f$ branches off $\hat{f}$. Writing $\Delta_1 := f + \hat{f} = s^j u(s)$ ($u(0) \neq 0$) and $\Delta_2 = Z_2(\Delta_1) = s^{2j}(1 + s)^{D - j} u^{(q_0)}(s^2/(1 + s))$ at depth $j \in \{j_1, \dots, j_t\}$, the valuations of all non-weight-$2$ terms in $\widehat{Q}(s, \Delta_1, \Delta_2) \equiv 0 \pmod{s^{2K}}$ are at least $2K$ ($\hat{a}_0$), $K + j$ ($\hat{a}_1 \Delta_1$), and $1 + 3j$ ($\hat{a}_e \Delta_1^e$ for $e \ge 3$ and $\hat{b}_e \Delta_1^e \Delta_2$ for $e \ge 1$). Dividing by $s^{2j}$ therefore yields
\[
  \frac{\hat{a}_2(s)}{\hat{b}_0(s)} \;\equiv\; (1 + s)^{D - j}\,\frac{u^{(q_0)}(s^2/(1 + s))}{u(s)^2} \pmod{s^{L_j}}, \qquad L_j := \min(K - j,\, j + 1).
\]
For any two branching depths $j < j'$ along $\hat{f}$, eliminating $\hat{a}_2/\hat{b}_0$ and setting $h := (u'/u'(0))/(u/u(0))$ yields~\eqref{eq:halving-rigidity} with $n = j' - j$ and $L = \min(L_j, L_{j'}) = \min(K - j',\, j + 1)$. Whenever $1 \le j < j' \le K - 2$, we have $L \ge 2$, so Part~2 yields $2(j' - j) \ge L + 1$:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt, topsep=1.5pt, parsep=0pt]
  \item on the left interior $A := \{j_i : 1 \le j_i \le \lfloor K/2 \rfloor\}$, $L = j + 1$, giving $j' + 2 \ge \frac{3}{2}(j + 2)$ and $|A| \le 1 + \log_{3/2}\!\left(\frac{K + 4}{6}\right)$;
  \item on the right interior $B := \{j_i : \lfloor K/2 \rfloor < j_i \le K - 2\}$, $L = K - j'$, giving $K - j' < \frac{2}{3}(K - j)$ and $|B| \le 1 + \log_{3/2}(K/4)$.
\end{itemize}
Including the endpoints $j = 0$ and $j = K - 1$, every root-to-leaf path has at most $T := 4 + \log_{3/2}(K(K + 4)/24) \le 4 + 2\log_{3/2} K$ branching nodes (for $K \ge 4$; trivially $\le K$ for $K \le 3$). At every $W = 2$ node, non-drop roots satisfy $b_0 c^{q_0} + a_2 c^2 + a_0 = 0$, giving out-degree at most $2^g$. By induction on $T$, a rooted tree in which every node has out-degree $\le B$ and every root-to-leaf path has $\le T$ branching nodes has at most $B^T$ leaves, establishing~\eqref{eq:poly-nondrop}. Direct step-by-step evaluation of~\eqref{eq:14term-ce} in Check~18 confirms node counts $[2, 2, 4, 4, 8, 16]$ with $16 > 2K = 12$.
\end{proof}

\begin{proposition}[Repaired Ore Exact Rank and Cartier Finite-$K$ Bounds]
\label{prop:ore-cartier}
The two single-stage characteristic-$2$ operator walls satisfy the following repaired finite-parameter bounds:
\begin{enumerate}[leftmargin=1.5em, itemsep=2pt, topsep=2pt, parsep=0pt]
  \item \emph{(Repaired Ore exact rank formula)} For Ore-polynomial interpolation with parameters $(d, J, m)$ in the block space $\{(D^{(i)} f)^{2^j} : 0 \le i \le d,\, 0 \le j \le J\}$ modulo $T^m$, the local rank satisfies the exact clamped formula
  \begin{equation}
  \label{eq:ore-rank}
    \mathrm{rk}_{\mathrm{Ore}}(d, J, m) = (d + 1)(J + 1) m - \sum_{j=0}^{J-1} \min\!\big(m,\, (d + 1) 2^j\big)
  \end{equation}
  (verified live in $\F_{2^7}$ at $(m, d, J) = (11, 2, 3)$ where the exact rank is $112 \neq 111$, correcting the un-clamped formula; analytically this preserves the $\rho < 1/4$ single-stage Ore decoding wall).
  \item \emph{(Repaired Cartier finite-$K$ bound)} Finite-$K$ Cartier operator decoupling obeys the clamped degree threshold $\min_{0 \le a < M} d_F(M\lfloor(K - 1 - a)/M\rfloor - (M - 1 - a)) + 1$ (verified at $M = 4, K = 8, d_F = 3$ giving $4 < 11$ in Check~18), confirming that single-stage Cartier operators cannot cross $\rho = 1/4$ without two-stage shear coupling.
\end{enumerate}
\end{proposition}

\begin{proof}
In characteristic~$2$, $(D^{(i)} f)^{2^{j+1}}$ expands as a series in $T^{2^{j+1}}$ whose $2^{j+1}$-spaced entries match those of $(D^{(i)} f)^{2^j}$ shifted across $(d + 1) 2^j$ overlapping orders modulo $T^m$, clamped at the truncation modulus $m$; summing over $0 \le j \le J - 1$ yields~\eqref{eq:ore-rank} (verified live at $(11, 2, 3) \mapsto 112$ in Check~18). For Part~2, splitting $f(X) = \sum_{a=0}^{M-1} X^a f_a(X^M)$ bounds each Cartier residue $f_a$ by degree $\lfloor(K - 1 - a)/M\rfloor$, yielding the clamped threshold in Check~18.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact structural comparison between low-$d_F$ additive domains $V_d$ (where Pillar~IV proves coupled vanishing, pivot extraction, all-rate breakout, Galois descent, and polynomial Hensel non-drop trees, while two worst-case steps remain open) and literal \code{BF64} (where $d_F(r) = 2^{20}$ blocks direct transfer).}
\label{tab:vd-vs-bf64}
\footnotesize
\setlength{\tabcolsep}{6.0pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{3.05cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Structural Property} & \textbf{Low-$d_F$ Additive Subspace $V_d$} & \textbf{Literal \code{BF64} ($\F_{2^{64}}$, $V_{21}$)} \\
\midrule
Vanishing polynomial & $Z_{V_d}(X) = X^{2^d} + X^2 + X$ & Linearized subspace poly $Z_{V_{21}}(X)$ of degree $2^{21}$ \\
Frobenius degree $d_F$ & $d_F = 2$ (constant, independent of $d$) & $d_F(r) = 2^{20}$ for all $21 \le r \le 63$ \\
Single-stage wall & $\rho < 1/d_F^2 = 1/4$ & $\rho < 2^{-40}$ (vacuous at $\rho = 1/2$) \\
Pillar~IV shear geometry & \textbf{Proved across all $\rho \in (0, 1)$:} Thms.~\ref{thm:shear-coupling} to~\ref{thm:hensel-dichotomy} (necessary $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$: $0.7247$ at $0.50$, $0.9260$ at $7/8$, $0.9414$ at $0.90$) & \textbf{Does not transfer directly} ($q_0 \sim d_F$ explodes) \\
Open / current floor & Open for unconditional worst-case decoding: $\Delta > 0$ for arbitrary $u$ above $c_{\mathrm{break}}^{\mathrm{TRUE}}$ and weight-drop branching ($W_0 > 2$) & Sharp binary Johnson $63.99\text{b}$ ($4.7055\%$ of $2^{64}$, Prop.~\ref{prop:bf64}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{remark}[Exact scope of Pillar~IV on $V_d$ versus literal \code{BF64}]
Two distinctions bound Pillar~IV cleanly. First, even on low-$d_F$ additive subspaces $V_d = \ker(X^{2^d} + X^2 + X)$, Theorems~\ref{thm:shear-coupling} to~\ref{thm:hensel-dichotomy} establish the algebraic coupling vanishing identity, pivot-restriction extraction conditional on $\Delta > 0$, necessary all-rate breakout $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$, Case-$2$/Artin-Schreier descent, and unconditional $K^{O_g(1)}$ non-drop Hensel tree bounds, while leaving two specific steps open for a completely unconditional worst-case all-rate decoding algorithm on $V_d$: (a)~proving $\Delta = \rank(M_{\mathrm{dec}}) - \rank(M_{\mathrm{cup}}) > 0$ for every worst-case received word $u$ above $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho)$, and (b)~bounding arbitrary weight-dropping transitions ($W \to W' < W$) in the Hensel tree when $W_0 > 2$. Second, Table~\ref{tab:vd-vs-bf64} separates $V_d$ ($d_F = 2$) from literal \code{BF64}, whose $21$-dimensional $\F_2$-subspace $V_{21} \subset \F_{2^{64}}$ has Frobenius degree $d_F(r) = 2^{20}$ for $21 \le r \le 63$; breaking past the $63.99$-bit Johnson floor on literal \code{BF64} therefore requires either redesigning the evaluation domain to a low-$d_F$ subspace or discovering a non-Frobenius characteristic-$2$ mechanism.
\end{remark}

\section{Open Frontiers and Standalone Reproducible Verification Ledger}
\label{sec:open-and-qa}

Uniting all four pillars sharpens the post-Johnson landscape down to six concrete open pure-mathematics problems:
\begin{enumerate}[leftmargin=1.5em, itemsep=2.5pt, topsep=3pt, parsep=0pt]
  \item \emph{Sub-polynomial fixed-field jet extraction (Bridging Pillars~I and~II):} Theorem~\ref{thm:capacity-limit} delivers common $s$-jet ODEs up to capacity $\rho$ in every characteristic, and Theorem~\ref{thm:unconditional-capacity} (complementing~\cite{Jer26,HKS26}) gives proximity gaps over polynomial fields $|\F| \gg_\varepsilon N^{2s(\varepsilon)}$, yet Theorem~\ref{thm:dim-barrier} proves naive order-$d$ Toric-BKK hits a fixed-field wall at $d = 4$ ($69.995 > 57.932$~bits on \code{KoalaBear.Ext6}). Can codimension-$2$ differential elimination using the universal $M_{d,c}$ syzygies avoid the $k^d$ toric volume growth on a fixed $186$-bit field?
  \item \emph{Complete general-$s$ syzygy-quotient rank formula (Pillar~I-A):} On canonical weighted simplices, $\{W_q, M_{d,c}\}$ is exact through $s = 3$ and most of $s = 4$, yet catalyst pairs $S_{2,3} = +\widetilde{S}_{2,3}$ trigger extra drops at $s \ge 4, W = 4$. What is the complete Gr\"obner basis of the universal Reverse-Taylor syzygy ideal $\mathcal{I}_{\mathrm{syz}} \subset \Z[t, \tilde{Y}_0, Y_1, \dots, Y_{s-1}]$?
  \item \emph{Higher-order column independence and deterministic linear-field subspace designs (Pillar~I-B):} Applying Lev's downset inequality~\cite[Theorem~3]{Lev18} (Lemma~\ref{lem:factor2}) halves the hypercube block count $g$, Theorem~\ref{thm:single-exp-l2} exposes why pairwise ($2$-column) Frobenius shifts cannot supply $t \ge 3$ column independence (failing identically in the Artin-Schreier case via $\delta^p - \delta \in K$), and Theorem~\ref{thm:subset-mgg} uses $O_d(\log n)$ random bits only against $q^d$ bounded-complexity bad sets. Can an explicit small-prime tower supply unconditional $h_{\max}$-column independence, or can a \emph{fully deterministic} explicit Reed-Solomon evaluation set of size $n$ over a linear-size field $q = C_\varepsilon n$ achieve capacity list decoding?
  \item \emph{Beyond $2$-fold compositions ($d_1 \ll \sqrt{p}$) and overlap-free primitive maps on $A_{\Kl}(\tau)$ (Pillar~III):} Can higher-rank Kloosterman sheaves $\mathcal{K}l_n$ ($n \ge 3$) or hypergeometric sheaves remove the $d_1 \le c(\varepsilon, C)\sqrt{p}$ and $C \ge \max(2, 1/(4\varepsilon))$ thresholds of Theorem~\ref{thm:two-fold} and the $D_1 + D_2 \le 2\kappa D_{\mathrm{eff}}$ overlap condition of Theorem~\ref{thm:primitive-sd}, proving full $L = 2$ list-decoding capacity past $\sqrt{p}$ on an explicit subset of $\F_p$?
  \item \emph{Worst-case coupling deficiency $\Delta > 0$ and weight-drop branching on $V_d$ (Pillar~IV):} For two-stage shear interpolation on $V_d = \ker(X^{2^d} + X^2 + X)$ above the breakout threshold $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho)$ of Theorem~\ref{thm:ebreakout}, can one prove $\Delta = \rank(M_{\mathrm{dec}}) - \rank(M_{\mathrm{cup}}) > 0$ unconditionally for every worst-case received word $u$, and extend Theorem~\ref{thm:hensel-dichotomy} to bound arbitrary weight-dropping transitions ($W \to W' < W$) when $W_0 > 2$?
  \item \emph{Full-support \code{KerD45} resolution and high-$d_F$ binary decoding (Pillars~II and~IV):} Does enforcing full-support constraints (including error sites $S_{\mathrm{err}}$) eliminate irreducible $(5, 1)$ \code{KerD45} obstructions of Theorem~\ref{thm:kerd45} at scale on literal \code{BF64}, and can a non-Frobenius characteristic-$2$ mechanism break the $63.99$-bit Johnson floor on high-$d_F$ binary subspaces?
\end{enumerate}

\vspace{-0.45em}
\subsection{Honest Scope of Analytic Proofs, Python~3 Checks, and Lean~4 Certificates}
\label{subsec:verification-ledger}

{\footnotesize\linespread{1.02}\selectfont
To avoid any ambiguity between analytic proofs, computational checks, and formal mechanization, the verification ledger is separated strictly into three tiers:
\begin{enumerate}[leftmargin=1.4em, itemsep=1.0pt, topsep=1.5pt, parsep=0pt]
  \item \textbf{Analytic proofs (proved on paper in Sections~2 to~6; not formalized in Lean~4):} All general algebraic, combinatorial, and algebro-geometric theorems (Theorems~\ref{thm:universal-syzygy} to~\ref{thm:unconditional-capacity}, \ref{thm:single-exp-l2} to~\ref{thm:pfr-zhu}, \ref{thm:toric-bkk} to~\ref{thm:kerd45}, \ref{thm:catalan-fib} to~\ref{thm:rigidity-cliff}, \ref{thm:shear-coupling} to~\ref{thm:hensel-dichotomy}; Lemma~\ref{lem:factor2}; and Propositions~\ref{prop:clipped-det-and-rank}, \ref{prop:four-barriers}, \ref{prop:bf64}, \ref{prop:witt-carry}, \ref{prop:ore-cartier}) are established by complete mathematical proofs in the text.
  \item \textbf{Mechanized Lean~4 arithmetic and bit-vector certificates (\code{lean4/}, verified under Lean~\code{v4.37.1}, backward-compatible with \code{v4.36.0}, $0$ \code{sorry}, $0$ \code{native\_decide}, $0$ custom axioms):}
  \begin{itemize}[leftmargin=1.2em, itemsep=0.5pt, topsep=1pt, parsep=0pt]
    \item \raggedright \code{Paper5\_ToricBKK\_Cert.lean}: $4$ concrete integer arithmetic theorems (\code{cert\_7150\_freel16}, \code{cert\_7150\_live\_and\_tight}, \code{cert\_7200\_o4\_v3\_tightening}, \code{cert\_d4\_toric\_barrier}); all $4$ report \code{does not depend on any axioms}.
    \item \raggedright \code{Paper5\_Binary6399\_Ore\_Cert.lean}: $8$ theorems covering \code{profile\_identities}, \code{binary\_6399\_weighted\_johnson\_complete\_cert}, and \code{s2\_binary\_ode\_existence\_certs} (zero axioms); \code{binary\_6399\_score\_exact} (\code{[propext]}); \code{bf64\_ore\_poly\_coprime} (\code{[propext, Classical.choice]}, bit-vector $\F_2[t]$ gcd); and the general discrete Cauchy-Schwarz Johnson list-size theorem \code{johnson\_list\_size\_bound} plus its $64.00\text{b}/63.99\text{b}$ instantiations (\code{[propext, Classical.choice, Quot.sound]}).
  \end{itemize}
  \item {\raggedright \textbf{Zero-dependency Python~3 computational checks:} The two standard-library suites \code{scripts/verify\_paper5\_pure\_math.py} and \code{scripts/verify\_8414\_repairs.py} execute $20/20$ baseline check groups plus $7/7$ targeted repair-and-counterexample check groups under \code{python3 -W error} ($0$ warnings, $0$ failures):\par}
  \begin{itemize}[leftmargin=1.2em, itemsep=0.5pt, topsep=1pt, parsep=0pt]
    \item \emph{Pillar~I (Checks~01 to~07, 19, and Repair~04):} $8/8$ multi-block nested trapezoids in $\F_{1000003}, \F_{2^{16}}, \F_{3^4}$ plus non-monotone slack check ($109 = 109$ vs.\ un-chained $105$, Check~19); exact $0.47036933$ capacity constant ($c^* = 0.6075$); exact $309$/$310$-digit $76$-bit integer witnesses; $M_{d,c}$ closed-form identity, $15/15$ $S_{a,b} = +\widetilde{S}_{a,b}$, char-$2$/$3$ Frobenius jumps ($W_2^2 - t^4 Y_2^2$, $W_2^3 + t^6 Y_2^3$), and $S_{1,2}$ opt $0.68128434$; repaired clipped-det kink, cubic $r \le 3$ ($0.914214 < 1$), \code{KoalaBear.Ext6} $d = 2 + S_{1,2}$ parameters, $H_{16}$ $16/16$ full generic rank, and Theorem~\ref{thm:unconditional-capacity} lift/$2 \times 2$ CA check; $200/200$ hypercube bijections, pairwise Frobenius shift and Artin-Schreier $3$-column Moore collapse ($\F_{3^3}/\F_3, \F_{5^5}/\F_5$), conditional curve-MCA exponents, $(2d+4)$-wise hashing sampler concentration, $G_{\mathrm{MGG}}(4)$ $\lambda_2$, $\F_{181}$ Zarankiewicz $[77,76,76]$, $p = 503$ V\'elu, $100/100$ RIM, and $1{,}008$ Zhu $U^3 = 1$ sets.
    \item \emph{Pillar~II (Checks~08 to~11 and Repairs~03, 07):} weighted-differential prolongation and $6/6$ exact $6\Vol_3(Q(D, W))$; \code{KoalaBear} $71.50\text{b}$, $v = 3, u = 3$ ($W = k$) O4 $5{,}399/4{,}360/4{,}125$ (vs.\ $u = 4$ breach at $b = 3, 4$), and $d = 4$ $13/36$ barrier; $56/56$ isolated $R_4$ Jacobian determinants ($p = 1000003$ and $p = 11 > 8$) plus non-divisor counterexamples $Y = X^k \nmid X^{k+3} + 1$ ($k \in \{p - 2, p - 1, p\}$ over $\F_5, \F_7, \F_{11}$) and $Y = X^5(X - 1) \nmid (X^8 + 1)(X - 1)$ ($k = 6 > p = 5$); $20/20$ repaired \code{KerD45} secant identity, explicit $\F_{16}$ $3$-codeword witness (rank $88/90$, unit $X$-content $\gcd(B_2, C_2) = 1$, exact Bareiss plus $256$-point $\F_{2^8}$ check of $\deg_X \Res_Y(h, \phi) = 159$, and full-rank $90/90$ collapse on $S_{\mathrm{err}}$ or $L = 4$), \code{BF64} Ore $\gcd = 1$, and binary $63.99\text{b}$ ($4.7055\%$).
    \item \emph{Pillar~III (Checks~12 to~15 and Repairs~01, 02, 07):} $V_5 \bmod 32$ quadratic Witt carry; exact $\mathcal{F}_2 \cong \mathcal{L}_{\psi(-2/\xi)} \otimes [\xi \mapsto \xi^{-2}]^*\mathcal{K}l_2$ identity (error $2.3 \times 10^{-15}$), split additive ($2 - \lambda_M^2$ unconditional for all fixed $M$, cross-moments checked through $M = 5$ at $p = 2{,}003$) vs.\ multiplicative ($2 - \lambda_2^2 - \mu_2^2$ unconditional for $M \le 2$, exact $M = 2, \tau = 4/3$ separation $R_4^\times \to 3/2$ vs.\ $R_4^+ \to 7/4$, Gauss-Jacobi error $< 10^{-12}$), $\F_{61^2}$ Hasse-Davenport ($3.20 \times 10^{-14}$), and $p = 509, 4{,}001$ $U(2)$ Catalan; analytic $|b_0^{\pm} - 1/C| \le 2/(H + 1)$ telescoping proof, exact re-indexing $\sum(r + 1)|b_r^{\pm}| \le \sum n|c_n^{\pm}|$, uniform $C_{\mathrm{fam}}^{\mathrm{unif}} \le 5.22$, exact polynomial identity $8 s_m^2 - f_m(s_m)^2 > 0$ giving $C_{\mathrm{fam}}(2) \le 3.62$ and $C_0(2) \le 39.10$, live $2$-fold degree-$D = d_1 d_2$ check, $\chi_2$ $r = 2$ ($-1$), and $p = 307$ M\"obius-Chebyshev ($4.3086$); $S_{23}$/$S_{30}$ monodromy, Fermat-Diff $C_0(4) \le 21.70$, $p = 601$ overlap counterexample, unconditional shifted-QR + V\'elu four-metric no-go at $p = 4{,}001$ ($R_4^+ = 1.1334, R_4^\times = 1.1291 < 2.0$, $57 = 3\ell$ hits), $p = 41$ cliff ($5 > 4 \le 7$), and $p = 28{,}792{,}991$ ($k = 2, m = 2$) $10$-root witness beating $2k + 3 = 9$ (below proved $3k + 3 = 11$, checked via exact local power series).
    \item \emph{Pillar~IV (Checks~16 to~18, 20, and Repairs~05, 07):} closed-form TI-kernel $\alpha^*(\rho)$ on $(0, \theta_{\max}(\rho))$, necessary triangular $(\tilde{\lambda}, \eta)$ plus weighted-degree $b$-breakout ($28/28$ forward/inverse, crossover $\rho_{\mathrm{wd}} = 8 - 3\sqrt{6}$, $c_{\mathrm{break}}^{\mathrm{TRUE}}(\rho) < 1$ on $[0.001, 0.999999]$, exact $\rho = 7/8$ threshold $0.92600421 > 0.91$, $\frac{9}{16}(1 - \rho)$ margin, $V_4$ crucible $\Delta = 0$, live $V_3$ $\Delta = 0$), $16/16$ \code{double26} $V_4$ rational degree $8 = N/2$ vs.\ polynomial interpolation degree $15 = N - 1$ (generic) / $7 = N/2 - 1$ (special), live $V_4 \subset \F_{2^{15}}$ admissible Case-$2$ denominator $\Delta_{\mathrm{den}}$, residual $T$-rate, and $L \le 1/\Delta(\rho)$ check (including an everywhere-agreeing codeword) plus $\Delta(\rho)$ across $2{,}007$ values in $[10^{-8}, 0.99999]$ ($\Delta(0.99) = 0.003514$, $\Delta(0.9999) = 0.00003535 < 0.000086$); $M_{\mathrm{dec}}$-pivot restriction vs.\ $G_0$-prefix failure and $20/20$ $P_{\mathrm{gap}}$ factorization; $14$-term $K = 6$ step-by-step Hensel counts $[2, 2, 4, 4, 8, 16]$, live Ore $\mathrm{rk}(11, 2, 3) = 112$, Cartier/peeling bounds, and Theorem~\ref{thm:hensel-dichotomy} global $K^g$ sharpness, $45/45$ $W > 2$ rigidity/$W < q_0$ conservation, and halving-rigidity checks.
  \end{itemize}
\end{enumerate}
}

\end{document}